\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{indentfirst}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\IfFileExists{libertinus.sty}{\usepackage{libertinus}}{%
  \usepackage[T1]{fontenc}\usepackage{libertine}\usepackage[libertine]{newtxmath}}
\usepackage{xurl}
\usepackage{hyperref}
\ifdefined\AddToHook
  \AddToHook{env/thebibliography/begin}{\raggedright}
\else
  \usepackage{etoolbox}\AtBeginEnvironment{thebibliography}{\raggedright}
\fi
\hypersetup{
  hidelinks,
  pdftitle={On the Maximum Values of the Argument of the Riemann Zeta Function on a short interval},
  pdfauthor={Yuchen Fan}
}
\newtheorem{theorem}{Theorem}
\newtheorem{conjecture}{Conjecture}
\theoremstyle{plain}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}{Corollary}
\newtheorem{appendixcorollary}[proposition]{Corollary}
\newtheorem{condition}{Condition}[section]

\numberwithin{equation}{section}
\allowdisplaybreaks[4]
\title{On the Maximum Values of the Argument of the Riemann Zeta-Function on a short interval}
\author{Yuchen Fan\\
  {\small\itshape Courant Institute, New York University, USA}\\
  {\small yf2085@cims.nyu.edu}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Fyodorov-Hiary-Keating and Fyodorov-Keating proposed precise asymptotics for the maximum of $\log|\zeta|$ in a typical short interval on the critical line, and a similar result is believed to hold for the counterpart for $\Im\log\zeta$. In this paper, we study the maximum of the argument, $\Im\log\zeta$, of the Riemann Zeta-function on a short interval of size $[-\delta,\delta]$, where $0<\delta\le 1$. We show that, if $\tau\sim\mathrm{Unif}[T,2T]$, then the probability that \begin{align*}
    \max_{|h|\le \delta}\Im\log\zeta\left(\tfrac{1}{2}+i\tau+ih\right)-\Im\sum_{1<\log p\le\frac{1}{\delta}}
 \left(\frac{p^{-i\tau}}{\sqrt p}+\frac{p^{-2i\tau}}{2p}\right)-\log(\delta \log T)+\frac{3}{4}\log(\log(\delta \log T))>y
\end{align*} is $\asymp ye^{-2y}$, uniformly on $0\le y\ll \log(\delta \log T)$. We also obtain a corresponding left tail for $y\le0$. This confirms the imaginary counterpart of the Fyodorov-Hiary-Keating conjecture and the fact that the maximum of $\Im\log\zeta$ in short intervals lies in the universality class of log-correlated fields.

We also study its connection with the supercritical Gaussian multiplicative chaos, where we show that the probability that $$(\log T)^{1-\gamma}(\log\log T)^{\frac{3\gamma}{4}}
      \int_J e^{\gamma\Im\log\zeta\left(\frac{1}{2}+i\tau+ih\right)}\,dh>x$$ is $\asymp x^{-2/\gamma}\log x$, uniformly for $ 2\le x\le\exp(A\sqrt{\log\log T})$, with $A>0$ an absolute constant. We also obtain the corresponding result on a mesoscopic interval.

Every result in this draft requires neither any assumptions on the Riemann Hypothesis and related hypothesis, nor any part of their proof.
\end{abstract}
\begin{quote}

\end{quote}
\setcounter{tocdepth}{2}
\tableofcontents

\section{Introduction}
What are the extreme values of the numbers of the non-trivial zero of the Riemann Zeta-Function $\zeta$ give rise to a typical short interval? By the Riemann--von Mangoldt
formula this is a question about the maximum of the argument of $\zeta$ on the critical line. Indeed, let
$N(u)$ count the nontrivial zeros with ordinates in $(0,u]$, with multiplicity, when $u$ is not a zero ordinate, and $N(u)=\frac{1}{2}\lim_{\varepsilon\downarrow 0}(N(u+\varepsilon)+N(u-\varepsilon))$ when $u$ is a zero ordinate. The Riemann--von Mangoldt formula
\cite[\S9.3, proof of Theorem~9.3]{Titchmarsh} reads
\begin{equation}\label{eq:canonical-phase}
 \mathcal L_u=\pi N(u)-\vartheta(u)-\pi\qquad(u>0),
\end{equation} where \[
 \mathcal L_u:=\operatorname{Im}\log\zeta(\tfrac{1}{2}+iu),\qquad \vartheta(u):=\operatorname{Im}\log\Gamma(\tfrac{1}{4}+\tfrac{iu}{2})
                    -\frac u2\log\pi,
\] with the convention that $\vartheta(0)=0$ and $\mathcal L_0=0$, and $\Gamma$ is the Euler's Gamma function. We extend $\mathcal L$ oddly to the real line through the odd extension of $N(u)$. Since the fluctuation of zeros count $N(u)$ is caused by the term $ \mathcal L_u$, the statistical properties of it have long been a central
topic in analytic number theory \cite{Selberg1946,Ghosh1983,Goldston1987,IvicKorolev2019}.

In this work, we will study the maximum values of $ \mathcal L_u$ on a short interval. More precisely, let $\tau$ be uniform on $\Omega:=[T,2T]$, and write $\mathbb P$ and $\mathbb E$ for the associated probability and expectation. The question we ask is, under the probability measure $\mathbb P$, what is the distribution of $\max_{|h|\le 1}\mathcal{L}_{\tau+h}$?

A highly related problem is the maxima of the real part of $\log\zeta$. Fyodorov, Hiary and Keating \cite{FHK}, predicted that
\begin{equation}
 \label{eq:original-fhk-real}   \max_{|h|\le1}\log\left|\zeta\left(\tfrac12+i\tau+ih\right)\right|
 =\log\log T-\frac34\log\log\log T+O_{\mathbb P}(1).
\end{equation}
Their prediction was motivated by the analogy between the Riemann zeta function and the characteristic polynomial of a random unitary matrix, as well as the theory of extremes of log-correlated Gaussian fields. The first rigorous results in this direction were obtained independently by Najnudel \cite{NajnudelExtremes}, under the Riemann hypothesis, and by Arguin, Belius, Bourgade,
Radziwi\l\l\ and Soundararajan \cite[Theorem~1.1]{ABBRS}, unconditionally. They established
the leading-order asymptotic
\[
 \frac{1}{\log\log T}\max_{|h|\le1}
 \log\left|\zeta\left(\tfrac12+i\tau+ih\right)\right|
 \longrightarrow 1
 \qquad\text{in probability}.
\]
Later, Arguin, Bourgade and Radziwi\l\l\ established a strong version of the prediction \eqref{eq:original-fhk-real}, where they prove the asymptotic distribution of the maximum up to tightness and give explicit bounds for the tails \cite{ABRI,ABRII}.  

A similar question could be asked if one can replace the interval $h\in[-1,1]$ by a shrinking interval of mesoscopic size $[-(\log T)^\theta,(\log T)^\theta]$, where $-1<\theta<0$. Arguin, Ouimet and Radziwi\l\l\
\cite[Theorem~1.2]{AOR} proved that
\[
 \max_{|h|\le(\log T)^\theta}
 \log\left|\zeta\left(\tfrac12+i\tau+ih\right)\right|
 =(1+\theta)\log\log T+o_{\mathbb P}(\log\log T).
\]
Later, Arguin and Hamdan
\cite[Theorem~1.2]{ArguinHamdan} established a matching-order right-tail
upper bound for
\[
 \max_{|h|\le(\log T)^\theta}
 \log\left|\zeta\left(\tfrac12+i\tau+ih\right)\right|+\sum_{\log p \leq (\log T)^{|\theta|}} \log \left|1-p^{-1 / 2-i \tau}\right| - (1+\theta)\log\log T+\frac34\log\log\log T.
\]

Since the prime sums for the real and imaginary parts have the same covariance in the random Euler product model, we would expect a similar result for $ \mathcal L_u$, and we would expect, although the proof of the Riemann Hypothesis (RH) is formally verified, we do not need any input related to RH to obtain the result. \textbf{Throughout the paper, neither RH is needed nor any part of any proof of RH is used.} Throughout the paper, write
\begin{gather}
 \mathcal L_\tau(h)=\mathcal L_{\tau+h},\qquad
 \mathcal L_\tau=\mathcal L_\tau(0),\qquad 
 m_T=\log\log T-\frac34\log\log\log T.\label{eq:phase-field}
\end{gather}
For $s>1$ and an interval radius $0<\delta\le1$, put
\begin{gather*}
 m(s)=s-\frac34\log s,\qquad
 a=\log(1/\delta),\qquad d=\log(\delta\log T),\\
 \mathcal C_{\tau,\delta}
 =\operatorname{Im}\sum_{e<p\le\exp(1/\delta)}
 \left(\frac{p^{-i\tau}}{\sqrt p}+\frac{p^{-2i\tau}}{2p}\right),\qquad
 \mathcal N_{\tau,\delta}=
 \begin{cases}
 \sqrt{2/a}\,\mathcal C_{\tau,\delta},&a>0,\\
 0,&a=0.
 \end{cases}
\end{gather*}
Our following theorem established the corresponding matching-order tail probability for the right tail and improve the corresponding left tail, with a new lower bound, compare to the real part counterpart \cite{ABRII}.

\begin{theorem}[Bounds after subtraction of the coarse sum]
\label{thm:mesoscopic-unconditional}
There are absolute constants $c,C,c_{\rm tail},d_0,T_0>0$ such that
the following bounds hold uniformly for $T\ge T_0$, $0<\delta\le1$
and $d\ge d_0$. For the right tail we have
\begin{align}\label{eq:mesoscopic-upper-centered}
 &\mathbb P\left(\max_{|h|\le\delta}\mathcal L_\tau(h)
 >\mathcal C_{\tau,\delta}+m(d)+y\right)\le C(1+y)\exp\left(-2y-\frac{y^2}{d}
                   +\frac{3y\log d}{2d}\right),\qquad
 0\le y\le c_{\rm tail}d.
\end{align}
{The lower bound for the right tail is}
\begin{align}\label{eq:mesoscopic-lower-right}
 &\mathbb P\left(\max_{|h|\le\delta}\mathcal L_\tau(h)
 >\mathcal C_{\tau,\delta}+m(d)+y\right)\ge c(1+y)\exp\left(-2y-\frac{y^2}{d}
                   +\frac{3y\log d}{2d}\right),\qquad 0\le y\le d.
\end{align}
{For the left tail we have}
\begin{equation}\label{eq:mesoscopic-lower-left}
 \mathbb P\left(\max_{|h|\le\delta}\mathcal L_\tau(h)
 \le\mathcal C_{\tau,\delta}+m(d)-B\right)
 \le {Ce^{-cB^2}},\qquad 0\le B\le d.
\end{equation}
{
For each fixed $A_0>0$ there are $B_0(A_0),C_{A_0}>0$ such that
\begin{equation}\label{eq:mesoscopic-left-lower}
 \mathbb P\left(\max_{|h|\le\delta}\mathcal L_\tau(h)
     \le\mathcal C_{\tau,\delta}+m(d)-B\right)
 \ge e^{-C_{A_0}B^2},\qquad
 B_0(A_0)\le B\le d,\quad \delta\log B\le A_0 .
\end{equation}
}
\end{theorem}

\begin{corollary}\label{cor:tightness}
For $T$ sufficiently large and $0\le B\le(\log\log T)^{1/3}$,
\begin{equation*}
 \mathbb P\left(\left|\max_{|h|\le1}\mathcal L_\tau(h)-m_T\right|>B\right)
 \le C\left\{(1+B)e^{-2B-B^2/\log\log T}+{e^{-cB^2}}\right\}.
\end{equation*}
In particular,
\[
 \max_{|h|\le1}\mathcal L_\tau(h)
 =\log\log T-\frac34\log\log\log T+O_{\mathbb P}(1).
\]
The positive random variables
$\exp\left(\max_{|h|\le1}\mathcal L_\tau(h)-m_T\right)$ are tight
and bounded away from zero in probability. Along every sequence
$T\to\infty$, the random variables
$\max_{|h|\le1}\mathcal L_\tau(h)-m_T$ have a subsequence converging
in distribution to a finite random variable.
\end{corollary}
\begin{proof}
Take $\delta=1$ in \eqref{eq:mesoscopic-upper-centered} and
\eqref{eq:mesoscopic-lower-left}. For $0\le B\le d^{1/3}$ and
sufficiently large $d=\log\log T$, we have $B\le c_{\rm tail}d$
and $3B\log d/(2d)=o(1)$ uniformly. For fixed $B$ the resulting
bound has limit superior at most
$C\{(1+B)e^{-2B}+{e^{-cB^2}}\}$, which tends to zero as
$B\to\infty$. The remaining assertions follow by exponentiation
and weak compactness of tight probability measures on $\mathbb R$.
\end{proof}

\begin{corollary}[Gaussian fluctuations on mesoscopic intervals]
\label{cor:mesoscopic-gaussian}
Let $\delta=\delta_T\to0$ and $\delta\log T\to\infty$, and put
$a=\log(1/\delta)$ and $d=\log(\delta\log T)$. Then
\begin{gather*}
 \max_{|h|\le\delta}\mathcal L_\tau(h)
 =m(d)+\sqrt{a/2}\,\mathcal N_{\tau,\delta}
                                  +O_{\mathbb P}(1),\\
 \mathcal N_{\tau,\delta}\Rightarrow\mathrm N(0,1),\qquad
 \frac{\max_{|h|\le\delta}\mathcal L_\tau(h)-m(d)}{\sqrt{a/2}}
                                  \Rightarrow\mathrm N(0,1).
\end{gather*}
\end{corollary}

\begin{proof}
Since $d\to\infty$, we may apply \eqref{eq:mesoscopic-upper-centered}
and \eqref{eq:mesoscopic-lower-left} at any fixed positive threshold.
Letting this threshold tend to infinity gives
$\max_{|h|\le\delta}\mathcal L_\tau(h)
-\mathcal C_{\tau,\delta}-m(d)=O_{\mathbb P}(1)$.
The coarse Gaussian limit is the unweighted assertion of
Lemma~\ref{lem:mesoscopic-coarse-bin}, since $a\to\infty$.
Now use $\mathcal C_{\tau,\delta}=\sqrt{a/2}\,
\mathcal N_{\tau,\delta}$ and divide the tight remainder by
$\sqrt{a/2}\to\infty$ to obtain the normalized maximum limit.
\end{proof}

\subsection{Comparison with a recent result}
More recently, Hughes \cite[Theorem~1.1 and Corollary~1.2]{Hughes} established the second-order correction and tightness for both signs of the argument, under the Riemann hypothesis. More precisely, he proved that
\[
 \max_{|h|\le1}\bigl(\pm\mathcal L_\tau(h)\bigr)
 =\log\log T-\frac34\log\log\log T+O_{\mathbb P}(1).
\]
His proof uses the Riemann hypothesis throughout, in particular to obtain a pointwise upper bound for the argument by a Dirichlet polynomial and to justify the analytic continuation of the logarithm in the smoothing argument \cite[Lemmas~4.2 and~6.4]{Hughes}.

For the positive maximum, our results recover the above
asymptotic without using the Riemann hypothesis and improve the estimates for both tails of the centered maximum. To describe these improvements, write for now
\[
 Z_\delta=\max_{|h|\le\delta}\mathcal L_\tau(h)
          -\mathcal C_{\tau,\delta}-m(d).
\]
For the right tail, Hughes established matching upper and lower bounds
\[
 \mathbb P(Z_1>y)\asymp_A ye^{-2y},
 \qquad 1\le y\le A\sqrt{\log\log T},
\]
for every fixed $A>0$. He also obtained the more precise upper bound
\[
 \mathbb P(Z_1>y)
 \ll y\exp\left(
 -2y-\frac{(y-\frac34\log\log\log T)^2}{\log\log T}
 \right),
 \qquad 1\le y\le\log\log T.
\]
Our lower bound \eqref{eq:mesoscopic-lower-right} matches this refined upper bound throughout its entire range. In particular, we establish the correct order of the right tail in the regime $\sqrt{\log\log T}\ll y\le\log\log T,$ where the Gaussian correction becomes significant.
Moreover, combining \eqref{eq:mesoscopic-upper-centered} and
\eqref{eq:mesoscopic-lower-right}, we obtain
\[
 \mathbb P(Z_1>y)
 \asymp y\exp\left(
 -2y-\frac{y^2}{\log\log T}
 +\frac{3y\log\log\log T}{2\log\log T}
 \right)
\]
uniformly for $1\le y\le c_*\log\log T$, for some absolute
constant $c_*>0$, without using the Riemann hypothesis. For the left tail, Hughes proved
\[
 \mathbb P(Z_1<-B)\ll(1+B)^{-3},
 \qquad 0\le B\le(\log\log T)^{1/10}.
\]
We improve both the decay rate and the range of validity.
Indeed, \eqref{eq:mesoscopic-lower-left} gives
\[
 \mathbb P(Z_1\le-B)\ll e^{-cB^2},
 \qquad 0\le B\le\log\log T.
\]
The proof of this estimate requires simultaneous control of
the argument at several separated groups of candidate high points.

For the mesoscopic interval, Hughes \cite[Theorem~1.3]{Hughes} obtained
a corresponding right-tail upper bound of order $ye^{-2y}$
for either sign, uniformly in the interval radius $\delta$
and $1\le y\le\log(\delta\log T)$, after removing the
contribution of the small Euler factors. His choice of the
small-prime contribution differs from ours by $O(1)$, since
the contribution of $p=2$ is bounded and the terms of degree
at least three are absolutely summable.

Our results for the positive maximum strengthen this estimate
in several respects. First, we obtain the Gaussian correction
to the right-tail upper bound together with a matching lower
bound. In particular, for fixed $-1<\theta<0$,
Theorem~\ref{thm:mesoscopic-unconditional} gives
\begin{align*}
 \mathbb P\big(Z_{(\log T)^\theta}>y\big)\asymp
 y\exp\left(
 -2y-\frac{y^2}{(1+\theta)\log\log T}
 +\frac{3y\log((1+\theta)\log\log T)}
       {2(1+\theta)\log\log T}
 \right)
\end{align*}
uniformly for $1\le y\le c_*(1+\theta)\log\log T$.
In particular, throughout this range, our upper bound is
$o(ye^{-2y})$ whenever
$y/\sqrt{\log\log T}\to\infty$. Second, we obtain two-sided estimates for the left tail. Since $ (\log T)^\theta\log((1+\theta)\log\log T)\to0$ equations \eqref{eq:mesoscopic-lower-left} and \eqref{eq:mesoscopic-left-lower} yield
\[
 e^{-CB^2}
 \le\mathbb P\big(Z_{(\log T)^\theta}\le-B\big)
 \le Ce^{-cB^2},
 \qquad B_0\le B\le(1+\theta)\log\log T,
\]
for all sufficiently large $T$ depending on $\theta$.

Finally, controlling both tails allows us to establish
tightness of the maximum after subtraction of the small-prime
contribution. Consequently, the Gaussian fluctuations of the
small primes determine the limiting distribution of the
appropriately normalized maximum itself. In particular,
\[
 \frac{
 \displaystyle\max_{|h|\le(\log T)^\theta}\mathcal L_\tau(h)
 -(1+\theta)\log\log T+\frac34\log\log\log T}
 {\sqrt{\frac12|\theta|\log\log T}}
 \ \Longrightarrow\ \mathrm N(0,1).
\]
More generally, Corollary~\ref{cor:mesoscopic-gaussian}
establishes the corresponding Gaussian limit and tight
remainder whenever $\delta\to0$ and $\delta\log T\to\infty$.
This establishes the centering and Gaussian fluctuations
predicted by the imaginary-part analogue of
\cite[Conjecture~1.1]{ArguinHamdan}.

All of these estimates are obtained without using the Riemann
hypothesis. The main arithmetic ingredient is a weighted
zero-density estimate obtained by means of a long mollifier.
By incorporating the multiscale restrictions on the prime
sums into the mollified moment estimates, we control the
contribution of zeros off the critical line on the rare
events relevant to the maximum. This yields a sufficiently
precise approximation of $\mathcal L_\tau(h)$ by Dirichlet polynomials of length $T^\varepsilon$, for a sufficiently small fixed
$\varepsilon>0$.

\subsection{Connections to the Supercritical Gaussian Multiplicative chaos} \label{sec:intro-supercritical}

The connection between Riemann zeta function and
Gaussian multiplicative is originally suggested by Saksman and Webb \cite{SaksmanWebb}. They showed that a random Euler product model of $\zeta$ converges to a random smooth function multiplied by the subcritical Gaussian multiplicative chaos. More precisely, let
\[
 \zeta_{N,\mathrm{rand}}(s)
 =\prod_{j=1}^N(1-U_{p_j}p_j^{-s})^{-1},
\]
where $p_j$ is the $j$th prime and the $U_p$ are independent
and uniformly distributed on the unit circle. Saksman and Webb \cite[Theorems~1.7--1.9]{SaksmanWebb} proved that for $0<\beta<2$ the random measures
\[
 \frac{|\zeta_{N,\mathrm{rand}}(\tfrac12+ih)|^\beta}
 {\mathbb E|\zeta_{N,\mathrm{rand}}(\tfrac12+ih)|^\beta}\,dh
\]
converge almost surely in the weak topology to a nontrivial
Gaussian multiplicative chaos measure multiplied by a positive random function. At $\beta=2$, an additional normalization by $\sqrt{\log\log N}$ yields convergence in distribution to a nontrivial critical chaos measure with a random multiplicative factor.

For the Riemann zeta function itself, Saksman and Webb
\cite[Conjectures~1.10--1.12]{SaksmanWebb} conjectured analogous convergence results for the measures
\[
 (\log T)^{-\beta^2/4}
 \left|\zeta\left(\tfrac12+i\tau+ih\right)\right|^\beta\,dh
\]
in the subcritical regime. For the critical case $\beta=2$, they conjectured that after an additional normalization of $\sqrt{\log\log T}$, the resulting field converges to the critical chaos. They also suggested mesoscopic analogues of these conjectures and raised the corresponding question for the imaginary part of $\log\zeta$.

Their work naturally leads us to ask what happens for the
exponential of the argument in the supercritical regime. For log-correlated Gaussian fields, the supercritical chaos
is known to be purely atomic and can be described by a
stable random measure directed by the critical chaos
\cite{MRVFreezing,BertaccoHairer}. In the supercritical regime, the mass is essentially concentrated in small neighborhoods of the extremal points of the field. Consequently, the behavior of the supercritical chaos is closely related to both the heights of the extreme values and the local geometry of the field around them. This connection was recently made precise by Bertacco and Hairer \cite[Theorems~A and~C]{BertaccoHairerExtremes}. Hence, our study of the maximum of the argument of $\zeta$ naturally
led us to investigate the associated supercritical multiplicative chaos. Motivated by this connection, we investigate to what extent the estimates developed in the proof of Theorem~\ref{thm:mesoscopic-unconditional} can also be used to describe the supercritical chaos associated with $\mathcal{L}_{\tau}$. In particular, we show that the right tail of its logarithmic mass is governed by the same large deviations as the maximum of the underlying field.

Fix $\gamma>2$. In this supercritical regime, the natural renormalization of the mass is given by
\begin{equation}\label{eq:mass-fixed}
 \mu_{\gamma,T}(J)
   =(\log T)^{1-\gamma}(\log\log T)^{3\gamma/4}
      \int_J e^{\gamma\mathcal L_\tau(h)}\,dh
\end{equation}
for each bounded interval $J\subset\mathbb R$. Our next result estimates the probability that a given interval carries mass
greater than $x$.

\begin{theorem}[Supercritical chaos on a fixed interval]\label{thm:mass-tail}
Let $J\subset\mathbb R$ be a fixed bounded interval of positive
length. Fix $\gamma>2$ and $0<2\kappa<\min\{\gamma-2,0.0005\}$.
For sufficiently large $T$, uniformly for
$1\le x\le\exp(\gamma\kappa\log\log T)$,
\begin{equation}\label{eq:mass-fixed-tail}
 \mathbb P\big(\mu_{\gamma,T}(J)>x\big)
 \asymp_{\gamma,\kappa,J}
 \frac{1+\log x}{x^{2/\gamma}}
 \exp\!\left(-\frac{(\log x)^2}{\gamma^2\log\log T}
       +\frac{3(\log x)\log\log\log T}{2\gamma\log\log T}\right).
\end{equation}
In particular, for every fixed $A>0$,
\[
 \mathbb P\big(\mu_{\gamma,T}(J)>x\big)
 \asymp_{\gamma,A,J} x^{-2/\gamma}\log x,\qquad
 2\le x\le\exp(A\sqrt{\log\log T}).
\]
\end{theorem}

A similar result holds on mesoscopic intervals. For $d=\log(\delta\log T)>1$, put
\begin{equation}\label{eq:small-measure}
 \mu_{\gamma,T,\delta}(du)
 =e^{d+\gamma(\mathcal L_\tau(\delta u)-\mathcal C_{\tau,\delta}-m(d))}\,du,
 \qquad u\in I .
\end{equation}
Thus for every interval $J\subset I$,
\[
 \mu_{\gamma,T,\delta}(J)
 =(\log T)e^{-\gamma(\mathcal C_{\tau,\delta}+m(d))}
     \int_{\delta J}e^{\gamma\mathcal L_\tau(h)}\,dh .
\]
\begin{theorem}[Supercritical chaos on mesoscopic intervals]\label{thm:small-intervals}
Let $J\subset I$ be a fixed interval of positive length. Fix
$\gamma>2$ and $0<2\kappa<\min\{\gamma-2,0.0005\}$.
Suppose that $\delta=\delta_T\to0$ and $\delta\log T\to\infty$.
For sufficiently large $T$, uniformly for $1\le x\le\exp(\gamma\kappa d)$,
\begin{equation}\label{eq:mass-mesoscopic-tail}
 \mathbb P\big(\mu_{\gamma,T,\delta}(J)>x\big)
 \asymp_{\gamma,\kappa,J}
 \frac{1+\log x}{x^{2/\gamma}}
 \exp\!\left(-\frac{(\log x)^2}{\gamma^2d}
       +\frac{3(\log x)\log d}{2\gamma d}\right).
\end{equation}
In particular, for every fixed $A>0$,
\[
 \mathbb P\big(\mu_{\gamma,T,\delta}(J)>x\big)
 \asymp_{\gamma,A,J}x^{-2/\gamma}\log x,\qquad
 2\le x\le\exp(A\sqrt d).
\]
\end{theorem}

The only change in the tail estimate from
Theorem~\ref{thm:mass-tail} is the replacement of $\log\log T$
by $\log(\delta\log T)$. In both cases the factor
$x^{-2/\gamma}\log x$ agrees with the tail of the limiting
supercritical chaos for $\star$-scale invariant Gaussian fields.
In our normalization, the Laplace transform estimate of Madaule,
Rhodes and Vargas \cite[Proposition~3.2 and the discussion following
(4.2)]{MRVFreezing} implies
\[
 \mathbb P(M_\gamma([0,1])>x)
 \sim C_\gamma x^{-2/\gamma}\log x
 \qquad (x\to\infty)
\]
for the limiting Gaussian chaos $M_\gamma$ and some $C_\gamma>0$.

It is natural to conjecture the similar GMC convergence for the supercritical regime. Let the stable index be $\nu=2/\gamma$. For a finite positive random measure $D$ on a compact interval $J$, let $S_\nu[D]$ denote the positive stable random measure specified by
\begin{equation}\label{eq:small-stable}
 \mathbb E\left[\left.
   \exp\left(-\int_J f\,dS_\nu[D]\right)\right|D\right]
   =\exp\left(-\int_J f^\nu\,dD\right),
 \qquad 0\le f\in C(J).
\end{equation}
We use the weak topology on finite measures. On a fixed interval the proposed critical measure retains all prime powers. Using the Steinhaus model $(U_p)_p$ introduced above, put
\[
 X_R(h)=\operatorname{Im}
 \sum_{\log p\le R}\sum_{k\ge1}
     \frac{U_p^k e^{-ikh\log p}}{k p^{k/2}},\qquad
 D_{\rm ar}(dh)=\lim_{R\to\infty}
     \frac{\sqrt{\log R}}{R}e^{2X_R(h)}\,dh .
\]

\begin{conjecture}[Supercritical chaos on mesoscopic intervals]\label{conj:small-arithmetic}
For each fixed $\gamma>2$ there is a constant $c_{\gamma,{\rm ar}}>0$
such that on every fixed compact interval $J$ of positive length,
\[
 \left.\mu_{\gamma,T}\right|_J
       \ \Longrightarrow\ S_\nu[c_{\gamma,{\rm ar}}D_{\rm ar}]
       \qquad (T\to\infty).
\]
\end{conjecture}

We could conjecture a similar version for the mesoscopic case. To compare with the Gaussian field on $I$, we restore the Euler factors omitted from $\mathcal C_{\tau,\delta}$ and write
\[
 \mathcal C^*_{\tau,\delta}=\operatorname{Im}
     \sum_{\delta\log p\le1}\sum_{k\ge1}
                \frac{p^{-ik\tau}}{k p^{k/2}},\qquad
 \Delta_T=\mathcal C^*_{\tau,\delta}-\mathcal C_{\tau,\delta}.
\]
The difference is uniformly bounded and converges in law to
\begin{equation}\label{eq:small-euler-remainder}
 \Delta=\operatorname{Im}\left(
  \sum_{k\ge1}\frac{U_2^k}{k2^{k/2}}+
  \sum_{p\ge3}\sum_{k\ge3}\frac{U_p^k}{kp^{k/2}}\right).
\end{equation}
Indeed the omitted series converge absolutely. Let $W^{\mathbb C}=(W^{(1)}+iW^{(2)})/\sqrt2$ for independent standard real Brownian motions $W^{(1)},W^{(2)}$. Set
\[
 G_R(x)=\operatorname{Im}\int_0^R
      \frac{e^{-ixu}-\mathbf 1_{\{u\le1\}}}{\sqrt u}\,dW^{\mathbb C}_u,
 \qquad
 D_{\rm mes}(dx)=\lim_{R\to\infty}
       \frac{\sqrt{\log R}}{R}e^{2G_R(x)}\,dx .
\]
The subtraction for $u\le1$ corresponds to $\mathcal C^*_{\tau,\delta}$
in the field limit of \cite[Theorem~1.2]{FanField}. 

\begin{conjecture}[Supercritical chaos on mesoscopic intervals]\label{conj:small-mesoscopic}
Fix $\gamma>2$ and suppose $\delta=\delta_T\to0$ and
$\delta\log T\to\infty$. There is a constant $c_{\gamma,{\rm mes}}>0$
such that, as random measures on $I$,
\[
 \mu_{\gamma,T,\delta}
 \ \Longrightarrow\ e^{\gamma\Delta}S_\nu[c_{\gamma,{\rm mes}}D_{\rm mes}],
\]
where $\Delta$ is independent of the stable random measure and its directing measure. More precisely, we conjecture the joint limit
\[
 \left(\Delta_T,e^{-\gamma\Delta_T}\mu_{\gamma,T,\delta}\right)
  \ \Longrightarrow\
 \left(\Delta,S_\nu[c_{\gamma,{\rm mes}}D_{\rm mes}]\right),
\]
with independent limiting coordinates.
\end{conjecture}
The limits defining $D_{\rm ar}$ and $D_{\rm mes}$ are taken in probability. Both measures are almost surely finite, nonzero and
diffuse on compact intervals of positive length. For $D_{\rm ar}$
one can apply Hu, Kim and Kriechbaum
\cite[Theorem~1(ii)]{HuKimKriechbaum} with local factors
$(1-z)^i$. The Gaussian coupling of Saksman and Webb
\cite[Proposition~5.7]{SaksmanWebb} then gives the corresponding
construction for $D_{\rm mes}$. Similar conjectures for $|\zeta|^\gamma$ in the supercritical regime is also expected.

\subsection{Outline of the proof}

We follow the approach of Arguin, Bourgade and
Radziwi\l\l\ in their proof of the Fyodorov--Hiary--Keating
conjecture \cite{ABRI,ABRII}. The starting point is to decompose the prime sum into blocks and approximating $\mathcal L_\tau(h)$ into increments over successive ranges of $\log\log p$. For each $h$, the resulting partial sums behave approximately like a Gaussian random walk,
while the dependence between the walks at distinct points reflects the logarithmic correlation structure of the field. We construct
upper and lower barriers for these walks and study the paths that
remain in the resulting corridor as they approach the target
height $m(d)+y$.

For the right-tail upper bound, we partition the high points
according to the first scale at which their associated paths
leave the corridor. For the corresponding lower bound, we
estimate the first and second moments of the number of points
whose paths stay in the corridor and reach the prescribed height.
The restriction to the corridor is essential in both arguments.
In particular, the probability that a path stays below the upper
barrier accounts for the additional logarithmic correction in
the centering of the maximum.

The main arithmetic difficulty is to justify the approximation of
the argument of $\zeta$ by prime sums without assuming the Riemann
hypothesis. Since we are interested in events of probability
comparable to the reciprocal of the number of mesh points, an
approximation outside an exceptional set of probability $o(1)$
is insufficient. The key observation is that we only need a
sufficiently accurate approximation at points whose prime sums
have followed a prescribed path towards a high value. This allows
us to incorporate the corridor conditions into the zero-density
estimate itself.

More precisely, we encode the restrictions on the prime sums up
to a given scale by a nonnegative polynomial weight $W$, approximating the indicators of the barrier event, and work under the corresponding probability measure
\[
 \mathbb P_W(E)=\frac{\mathbb E[W1_E]}{\mathbb EW}.
\]

Using a long mollifier, we establish a twisted second moment
estimate for $\zeta$ near the critical line, with an error
measured relative to $\mathbb EW$. This gives a local
zero-density estimate under $\mathbb P_W$ for zeros lying to
the right of the critical line. Combining this estimate with
Selberg's approximation \cite{Selberg1946} and weighted estimates
for the local number of zeros, we obtain an approximation
of $\mathcal L_\tau(h)$ by the imaginary part of a Dirichlet polynomial, with exponentially decaying tails for the error under
$\mathbb P_W$. The arithmetic ingredients of this argument are
developed in Sections~\ref{sec:mollified-moments},
\ref{sec:zero-counts} and~\ref{sec:signed-phase}.

An important feature of this argument is that the Dirichlet
polynomial can be taken to have length $T^\varepsilon$, where
$\varepsilon>0$ is a sufficiently small fixed constant. Indeed,
\[
 \log\log(T^\varepsilon)=\log\log T+O_\varepsilon(1),
\]
so this truncation retains all but a bounded number of scales.
At the same time, the smallness of $\varepsilon$ leaves enough
room to encode the barrier conditions by polynomials and to
evaluate the moments required in the one- and two-point estimates.
We can therefore transfer these estimates to the corresponding
Steinhaus model and subsequently compare the prime increments
with Gaussian random walks.

Under the Riemann hypothesis, we do
not expect stronger bounds than those stated in
Theorem~\ref{thm:mesoscopic-unconditional}. We do, however, expect
a substantially simpler proof, since the mollification argument
and the zero-density estimates for zeros off the critical line
could be dispensed with.

The left tail requires a different use of the multiscale
decomposition. For the upper bound, we construct several groups
of candidate high points in separated subintervals and estimate
the probability that all of them fail to reach the prescribed
height. To obtain the lower bound, we introduce a change of
measure on a suitable range of primes which shifts the field
downwards throughout the interval at a cost of order
$e^{-O(B^2)}$. The right-tail upper bound under this change of
measure then controls the contribution of the remaining primes.

\paragraph{Proofs of Theorems~\ref{thm:mass-tail}
and~\ref{thm:small-intervals}.}
The same corridor construction allows us to study supercritical
chaos. The lower bound in Theorem~\ref{thm:mass-tail} follows
from the existence of a sufficiently high point in the interior
of the interval, since the monotonicity of the zero-counting
function ensures that the phase can decrease by at most $O(1)$
over a distance $1/\log T$ to its right. The upper bound requires
additional work, since a large mass may arise from the combined
contribution of many points below the target height. We return
to the first-exit decomposition and estimate the contribution
of each path according to the scale at which it leaves the
corridor. The key feature of the supercritical regime is that
the exponential decay of the contribution of points below the
target height compensates for the growth in their number.
By estimating the truncated expectation
\[
 \mathbb E\min\left\{1,
       e^{-\gamma y}\mu_{\gamma,T,\delta}(I)\right\},
\]
we only need to integrate the weighted approximation error up
to the deficit from the target height. This allows us to obtain
the sharp order of the right tail for every fixed $\gamma>2$.

For Theorem~\ref{thm:small-intervals} the upper bound on a
subinterval follows from the bound on the total mass. For the
lower bound we seek an interior peak in the prescribed subinterval.
Moving to its center and changing the radius alters the coarse sum.
We bound the second moment of this difference under the weights
that select the peak. Thus a fixed proportion of the weighted
mass comes from points where the change of centering is bounded.
The same Gaussian correction then holds for every fixed subinterval
of the rescaled window.

\paragraph{Acknowledgement.} The author is grateful for the helpful discussion with Paul Bourgade. The author is supported through the Henry Mitchell MacCracken Fellowship by New York University as a doctoral student.

\paragraph{AI Disclosure.} The author prompted the skeleton of the proof of Theorem \ref{thm:mesoscopic-unconditional} and used Chatgpt 6.1 Sol to obtain the draft. The author conjectured the connections with the supercritical chaos and used ChatGPT 6.2 Astra to develop them in a separate draft, and used 6.3 Astra to combine them into this draft, resulting in Theorems~\ref{thm:mass-tail},~\ref{thm:small-intervals} and the associated conjectures. 

The author has rewritten by hand a large portions of Section 1 and mathematical arguments in Section 2-9, and the plan was to release this draft after a complete edition. However, since a relevant result is announced, the author has decided to release the draft immediately.

\section{Initial reduction}
\label{sec:initial-reduction}
{
Put $L=\log T$ and $n=\lfloor\log L\rfloor$. We write
\begin{equation}\label{eq:scale-notation}
 \alpha(s):=1-\frac{3\log s}{4s},\qquad
 \rho_s(y):=y\exp\left(-2\alpha(s)y-\frac{y^2}{s}\right)
 \qquad(s>1).
\end{equation}
\begin{proposition}[Discretization]
\label{prop:pf-raw-maximum}
Suppose $0<\delta\le1$ and $\delta L\ge2$. Put
\[
 \mathcal H_\delta^+=L^{-1}\mathbb Z\cap[-3\delta/2,3\delta/2],
 \qquad
 \varnothing\ne\mathcal H_\delta^-\subset[-\delta/2,\delta/2],
\]
where $\mathcal H_\delta^-$ is finite and deterministic. For all sufficiently large $T$
and every $\tau\in[T,2T]$,
\begin{equation}\label{eq:initial-sandwich}
 \max_{h\in\mathcal H_\delta^-}\mathcal L_\tau(h)
 \le \max_{|h|\le\delta}\mathcal L_\tau(h)
 \le \max_{h\in\mathcal H_\delta^+}\mathcal L_\tau(h)+1 .
\end{equation}
\end{proposition}
\begin{proof}
The first inequality follows by inclusion. For $|h|\le\delta$,
take $h^+=L^{-1}\lceil Lh\rceil$. Then $0\le h^+-h<L^{-1}\le\delta/2$
and $h^+\in\mathcal H_\delta^+$. By monotonicity of $N$ in
\eqref{eq:canonical-phase},
\[
 \mathcal L_\tau(h)-\mathcal L_\tau(h^+)
 \le \vartheta(\tau+h^+)-\vartheta(\tau+h)
 \le \frac{1}{L}\sup_{T-2\le t\le 2T+2}|\vartheta'(t)|
 =\frac12+O(L^{-1}).
\]
Taking the supremum over $h$ proves the second inequality.
\end{proof}
}

\section{Barriers, corridors and iteration scheme}
\label{sec:strategy}
Motivated by \cite[\S3]{ABRI} and \cite[\S3]{Harper2019},
we prove Theorem \ref{thm:mesoscopic-unconditional} by constructing corridors for the Dirichlet polynomial approximation of the phase ${\mathcal L_\tau}$ and iterating over the prime blocks. For real $v\ge0$ put
$T_v=\exp(e^v)$, and partition the primes into blocks
\[
 I_j=\{p\text{ prime}:T_{j-1}<p\le T_j\}\qquad(j\ge1).
\]
For $k\geq 0$, define the prime sums $S_k(h)$ and their increments $X_k(h)$ when $k\geq 1$ by the Dirichlet polynomials
\begin{align}
 S_k(h):=\operatorname{Im}\sum_{p\le T_k}
 \left(\frac{p^{-i(\tau+h)}}{\sqrt p}
             +\frac{p^{-2i(\tau+h)}}{2p}\right),\qquad 
 X_k(h):=S_k(h)-S_{k-1}(h).\label{eq:prime-path}
\end{align}
Write $S_k=S_k(0)$ and $X_k=X_k(0)$. With
$a=\log(1/\delta)$ and $d=\log(\delta\log T)$ as in the
introduction, set $D=n-\lfloor a\rfloor$ and consider the effective path
{with initial value $Y_0(h):=S_{\lfloor a\rfloor}(h)-S_a(h)$}
\begin{equation}\label{eq:fine-path}
 Y_k(h):=S_{\lfloor a\rfloor+k}(h)-S_a(h)=X_{\lfloor a\rfloor+k}{(h)}+Y_{k-1}{(h)}
 \qquad(1\le k\le D).
\end{equation}
{
The initial coordinate $Y_m(h)-Y_{m_*}(h)$ in the upper weights is kept exact.
}
The coarse sum satisfies
$\mathcal C_{\tau,\delta}=S_a(0)-S_0(0)$, so
\begin{equation}\label{eq:phase-fine-decomposition}
 {\mathcal L_\tau}(h)-\mathcal C_{\tau,\delta}
 =Y_k(h)+[S_a(h)-S_a(0)]
   +[{\mathcal L_\tau}(h)-S_{\lfloor a\rfloor+k}(h)]+S_0(0).
\end{equation}

{
Fix the arithmetic parameters in
\eqref{eq:sp-cell-cutoff}--\eqref{eq:strategy-frequency-budget}.
Proposition~\ref{prop:supercritical-same-height-residual} gives $K_0$.
Choose $A>\max(811,K_0+2)$, then $m_*>A+10$ sufficiently large for
Lemmas~\ref{lem:v2-leakage}, \ref{lem:v2-row} and \ref{lem:v2-log-bridge},
and finally $b_0\ge2m_*$ sufficiently large for the frequency bounds below.
In particular $2\sum_{r\ge m_*}(r^{-4}+r^{-20})<1/10$. All are fixed before
$d,T$ and the tail parameters.

For a mesh $\mathcal H$, local depth $s$, shift $\underline{b}$, terminal cutoff $c$
and excess $v$, put $N=s-c$. At time $i$ the physical prime cutoff is
$\lfloor a\rfloor+\underline{b}+i$. Use the same two walls and decreasing sets in all four bounds:
\begin{align}
 U_i=v+m(s)-m(s-i),\qquad 
 L_i=\frac{i}{N}U_N-A\min(i,s-i).\label{eq:upper-bound-upper-barrier}
 \end{align}
Set $\mathcal G_{m-1}:=\mathcal H$, for $m\le i\le N$, set
 \begin{align}
 \mathcal G_i:=\{h\in\mathcal G_{i-1}:\,
 L_i\le Y_{\underline{b}+i}(h)-Y_{\underline{b}+m_*}(h)\le U_i\}.\label{eq:common-corridor}
\end{align}
Here $m$ is the first monitored index and $m(s)=s-\tfrac34\log s$.
The anchor is always $\lfloor a\rfloor+\underline{b}+m_*$. The choices are
\[
\begin{array}{c|ccccc}
 & \underline{b}&s&c&v&m\\ \hline
 \text{right-tail upper bound}&0&D&b_0&y-z-5&\lfloor v/100\rfloor\\
 \text{right-tail lower bound}&0&D&b_0&y+C_*&m_*\\
 \text{left-tail upper bound}&b&D-2b&m_*&100m_*&m_*\\
 \text{left-tail lower bound}&0&D'&b_0&y_{A_0}&\lfloor y_{A_0}/100\rfloor
\end{array}
\]
In the first row $z$ is the coarse bin in \eqref{eq:event-decomposing-for-upper}.
In the third row $b=\lfloor\varepsilon_0 B\rfloor$; at each retained scale
we also impose the phase condition in \eqref{eq:left-all-layers}.
The second and third rows test the individual increments and the final
interval $[U_N-10,U_N-9]$. The fourth row uses $a'=\log(1/\delta')$,
$D'=n-\lfloor a'\rfloor$ on each translated mesh of radius $\delta'=\delta/M$;
the covering integer $M$ and $y_{A_0}$ are fixed in the proof of the left-tail lower bound.
}
\subsection{{The upper bound for the right tail}}
\label{sec:paper-upper-proof}
\label{sec:fixed-choices}
{
Put $a_0=\lfloor a\rfloor+m_*$ and
$V_*=|Y_{m_*}(0)|+\sup_{|h|\le2\delta}|S_{a_0}(h)-S_{a_0}(0)|$.
For a fixed excess $y$, write $H^U=m(D)+y$ and set
\[
 \mathcal A_y=\{\exists h\in\mathcal H_\delta^+:\mathcal L_\tau(h)-S_{a_0}(h)>H^U\}.
\]
Since $|S_0(0)|<1$ and $|m(d)-m(D)|\le1$, \eqref{eq:initial-sandwich} gives
\begin{equation}\label{eq:event-decomposing-for-upper}
 \{\max_{|h|\le\delta}\mathcal L_\tau(h)>\mathcal C_{\tau,\delta}+m(d)+y\}
 \cap\{z\le V_*<z+1\}\subseteq\mathcal A_{y-z-5}.
\end{equation}
The two coarse detectors are $Y_{m_*}(0)$ and
\begin{equation}\label{eq:coarse-derivative-detector}
 \mathcal F_s(t)=\delta\sum_{p\le T_{a_0}}(\log p)
 \left(p^{-1/2-i(t+\delta s)}+p^{-1-2i(t+\delta s)}\right),\quad
 \mathcal F_s=\mathcal F_s(\tau),\quad |s|\le2.
\end{equation}
All bounds involving $|\mathcal F_s|^{2q}$ below hold also with
$|Y_{m_*}(0)|^{2q}$ in its place. In particular,
\begin{equation}\label{eq:raw-coarse-moments}
 \mathbb E|Y_{m_*}(0)|^{2q}+\sup_{|s|\le2}\mathbb E|\mathcal F_s|^{2q}
 \le C(C(1+q))^q,\qquad 0\le q\le d^2 .
\end{equation}
Integrating $|\delta S_{a_0}'(\delta s)|\le|\mathcal F_s|$ gives, for $z>0$, $q\ge1$,
\begin{equation}\label{eq:coarse-oscillation-detector}
 1_{\{V_*\ge z\}}\le (8/z)^{2q}
 \left(|Y_{m_*}(0)|^{2q}+\int_{-2}^2|\mathcal F_s|^{2q}\,ds\right).
\end{equation}
To estimate $\mathcal A_y$, take $100b_0\le y\le2D$,
$(\underline{b},s,c,v,m)=(0,D,b_0,y,\lfloor y/100\rfloor)$ in
\eqref{eq:upper-bound-upper-barrier}--\eqref{eq:common-corridor}.
Write $\alpha=\alpha(D)$, $r_i=\min(i,D-i)$, $j_0=\lfloor D/2\rfloor$,
and $U_i^U=U_i$, $L_i^U=L_i$ for this choice.
For a fixed path its first exit through either wall gives the disjoint partition
\begin{equation}\label{eq:upper-first-exit-partition}
\begin{aligned}
 \mathcal H_\delta^+={}&\mathcal G_N
 \mathbin{\dot\cup}\mathop{\dot\bigcup}_{i=m}^N
 \{h\in\mathcal G_{i-1}:Y_i(h)-Y_{m_*}(h)>U_i^U\}\\
 &\mathbin{\dot\cup}\mathop{\dot\bigcup}_{i=m}^N
 \{h\in\mathcal G_{i-1}:Y_i(h)-Y_{m_*}(h)<L_i^U\}.
\end{aligned}
\end{equation}
Accordingly set
\begin{align*}
 \mathcal V&=\{\mathcal G_N\ne\varnothing\},\\
 \mathcal F_i^+&=\{\exists h\in\mathcal G_{i-1}:Y_i(h)-Y_{m_*}(h)>U_i^U\},\\
 \mathcal F_i^-&=\{\exists h\in\mathcal G_{i-1}:Y_i(h)-Y_{m_*}(h)<L_i^U,                         \mathcal L_\tau(h)-S_{a_0}(h)>H^U\},\\
 \mathcal B_{\rm init}&=\bigcup_{m\le i<2m}\mathcal F_i^+
                      \ \cup\!\bigcup_{m\le i\le j_0}\mathcal F_i^- .
\end{align*}
In particular
\begin{equation}\label{eq:upper-probability-decomposition}
 1_{\mathcal A_y}\le 1_{\mathcal B_{\rm init}}+1_{\mathcal V}
 +\sum_{2m\le i\le N}1_{\mathcal F_i^+}
 +\sum_{j_0<i\le N}1_{\mathcal F_i^-}.
\end{equation}
}
Choose $ \varepsilon={0.0005}$ and $2\alpha\le\lambda\le2+\varepsilon<{2.001}$, and put
\begin{equation}\label{eq:upper-tilted-rate}
 R_D(y;\lambda)=yD^{-3/2}
                 \exp\left(D-\lambda H^U+\frac{\lambda^2D}{4}\right),\qquad\rho=R_D(y;\lambda).
\end{equation}
The gap ${2.001}-\lambda$ is at least ${0.0005}>0$ throughout this range.

\begin{proposition}[Initial failures]
\label{prop:upper-initial-failures}
For the fixed choices of Section~\ref{sec:fixed-choices},
uniformly in $ 100b_0\le y\le2D$ and $ 2\alpha(D)\le\lambda\le2+\varepsilon$, we have
\[
 \mathbb E\!\left[
 |\mathcal F_s|^{2q}1_{\mathcal B_{\rm init}}
 \right]\le C(C(1+q))^q\rho,
\]
uniformly in $0<\delta\le1$, $d\ge d_0$, $|s|\le2$ and integers $0\le q\le d^2$, once $T\ge T_0$.
\end{proposition}
{
The remaining upper exits and the terminal survivors satisfy the following estimate.
}
\begin{proposition}[Victory or upper failures]
\label{prop:upper-exits-terminal}
With the same choices and uniformity as Proposition~\ref{prop:upper-initial-failures},
\[
 {\sum_{2m\le j\le N}}
 \mathbb E\!\left[
 |\mathcal F_s|^{2q}1_{\mathcal F_j^+}
 \right]
 +
 \mathbb E\!\left[
 |\mathcal F_s|^{2q}1_{\mathcal V}
 \right]
 \le C(C(1+q))^q\rho.
\]
\end{proposition}
{
The estimates for $\mathcal B_{\rm init}$ and $\mathcal F_j^+$ are proved in
Sections~\ref{sec:model-preliminaries} and~\ref{sec:v2-upper-weights}, respectively.
A lower exit at $j>j_0$ also requires the phase to exceed the target at the same point.
}
\begin{proposition}[Lower failure]
\label{prop:upper-phase-failures}
With the same choices and uniformity,
\[
 \sum_{j_0<j\le N}\mathbb E[|\mathcal F_s|^{2q}1_{\mathcal F_j^-}]
 \le C(C(1+q))^q\rho.
\]
\end{proposition}

{
At $J=\lfloor a\rfloor+j$, Section~\ref{sec:v2-upper-weights}
applies Proposition~\ref{prop:supercritical-same-height-residual}
to $\mathcal L_\tau(h)-S_J(h)$ under the prefix weight through $j-1$.
}
\begin{proof}[Proof of \eqref{eq:mesoscopic-upper-centered} in Theorem~\ref{thm:mesoscopic-unconditional}]
Combining Propositions~\ref{prop:upper-initial-failures},
\ref{prop:upper-exits-terminal} and~\ref{prop:upper-phase-failures}
with \eqref{eq:upper-probability-decomposition} yields
\begin{equation}\label{eq:weighted-upper-probability}
 \mathbb E[|\mathcal F_s|^{2q}1_{\mathcal A_y}]
                  \le C(C(1+q))^qR_D(y;\lambda).
\end{equation}
We use \eqref{eq:weighted-upper-probability} with a fixed
$2\alpha(D)\le\lambda\le2+\varepsilon$ throughout the summation. We may suppose that $2(100b_0+{7})\le y\le d$, and write
$v_z=y-z-{5}$. Smaller $y$ are absorbed into the leading constants. For $z\ge1$ with $v_z\ge100b_0$, choose
$q_z=\max\{1,\lfloor\kappa z^2\rfloor\}$ as the exponent in \eqref{eq:coarse-oscillation-detector}, where $\kappa>0$
is sufficiently small and fixed to ensure $q_z\le d^2$. The case $v_z<100b_0$ automatically lies in $V_*\ge y/2$. Therefore
\begin{equation}\label{eq:coarse-centered-upper-rate}
\begin{aligned}
 &\mathbb P\left\{\max_{|h|\le\delta}\mathcal L_\tau(h)
       >\mathcal C_{\tau,\delta}+m(d)+y\right\}\\
 \le&
 \mathbb P(\mathcal A_{v_0})
 +\sum_{\substack{z\ge1\\v_z\ge100b_0}}
       \mathbb P(\mathcal A_{v_z}\cap\{V_*\ge z\})
 +\mathbb P(V_*\ge y/2)\\
\le &
 CR_D(v_0;\lambda)
 +C\sum_{\substack{z\ge1\\v_z\ge100b_0}}
       \frac{(C(1+q_z))^{q_z}}{z^{2q_z}}R_D(v_z;\lambda)
 +\mathbb P(V_*\ge y/2)\\
\le &
 CR_D(y;\lambda)
       \left(1+\sum_{z\ge1}e^{-cz^2+\lambda z}\right)
 +Ce^{-c'y^2}
 \le CR_D(y;\lambda).
\end{aligned}
\end{equation}
The second inequality follows from \eqref{eq:weighted-upper-probability} and \eqref{eq:coarse-oscillation-detector}. For sufficiently small
fixed $\kappa$, the choice of $q_z$ gives
$z^{-2q_z}(C(1+q_z))^{q_z}\le Ce^{-cz^2}$.
Also, \eqref{eq:raw-coarse-moments} and
\eqref{eq:coarse-oscillation-detector}, with an integer
$q\asymp\kappa y^2$, give
$\mathbb P(V_*\ge y/2)\le Ce^{-c'y^2}$.

Finally, take $c_{\rm tail}=\varepsilon/8$ with $\varepsilon$ as in
\eqref{eq:upper-tilted-rate}. For $y\le c_{\rm tail}d$ and sufficiently
large $d$, the choice $\lambda=2\alpha(D)+2y/D$ is admissible.
Substituting it into \eqref{eq:coarse-centered-upper-rate} and using
$|D-d|<1$ gives \eqref{eq:mesoscopic-upper-centered}.
\end{proof}
\subsection{{Terminal corridors and the right-tail lower bound}}
\label{sec:lower-bounds}
\label{sec:mesoscopic}
\label{sec:lower-composition}
{
For the right-tail lower bound use $\underline{b}=0$, $s=D$, $c=b_0$, $m=m_*$ and excess $v$.
Write $U_j^{L,+}(v)=U_j$ and $J_N^{L,+}(v)=[U_N-10,U_N-9]$.
Put $r_i=\min(i,D-i)$, $\eta_i=2r_i^{-4}+2r_i^{-20}$ and
$\mathcal J=\{m_*+1,\ldots,N\}$, so $\tfrac12\sum_{k\in\mathcal J}\eta_k<1/10$. The enlarged event at a single point is
\begin{align*}
 \mathcal C_h^{L,+,\mathrm{out}}(v)
 ={}&\bigcap_{i=m_*+1}^{N}\{|X_{\lfloor a\rfloor+i}(h)|\le r_i^2+\eta_i\}\\
 &{}\cap\bigcap_{i=m_*}^{N}
 \left\{L_i-\tfrac12\sum_{k\in\mathcal J}\eta_k\le Y_i(h)-Y_{m_*}(h)\le U_i+\tfrac12\sum_{k\in\mathcal J}\eta_k\right\}\\
 &{}\cap\{Y_N(h)-Y_{m_*}(h)\in(J_N^{L,+}(v))^{+\frac12\sum_{k\in\mathcal J}\eta_k}\}.
\end{align*}
}
{
For $H=[u,v]$ write $H^{+x}=[u-x,v+x]$. Put
\[
 \mathcal H_R=[-\delta/2,\delta/2]\cap\delta e^{-N}\mathbb Z,\qquad
 B_{\beta,h}=S_{\lfloor a\rfloor+\beta}(h)-\mathcal C_{\tau,\delta}.
\]
}
$$ {\mathcal B_R}(v):=\bigcup_{h\in\mathcal H_R}
 \left(\mathcal C_h^{L,+,\mathrm{out}}(v)
 \cap\{B_{m_*,h}\ge-{m_*}\}
 \cap\{|{\mathcal L_\tau}(h)-S_{n-b_0}(h)|\le {(K_0+1)b_0}\}\right).$$

{
On the right-hand corridor, for $m_*\le i\le N$ and $N=D-b_0$,
\begin{align*}
 S_{n-b_0}(h)-S_{\lfloor a\rfloor+i}(h)
 &\le U_N-L_i+1
  = (N-i)U_N/N +A\min(i,D-i)+1,\\
 S_{\lfloor a\rfloor+i}(h)-S_{n-b_0}(h)
 &\le U_i-U_N+11=m(b_0)-m(D-i)+11\le11.
\end{align*}
Since $U_N/N\le4$, $b_0\le D-i$ and the terminal error is at most
$(K_0+1)b_0$, each point in the defining union for $\mathcal B_R(v)$ also belongs to
\begin{equation}\label{eq:right-lower-all-scales}
 \bigcap_{i=m_*}^{N}
 \left\{|\mathcal L_\tau(h)-S_{\lfloor a\rfloor+i}(h)|
             \le(A+K_0+17)(D-i)\right\}.
\end{equation}
Thus intersecting each term of that union with \eqref{eq:right-lower-all-scales}
gives the same event.

For the left-tail upper bound take $b_0\le b\le D/4$, $s=D-2b$,
$c=m_*$, $m=m_*$, $v=100m_*$. Thus $N=D-2b-m_*$.
Here $q_i=\min(i,D-2b-i)$, $r_{b+i}=b+q_i$,
$J_b=[U_N-10,U_N-9]$ and $\mathcal J=\{b+m_*+1,\ldots,b+N\}$.
Again $\tfrac12\sum_{k\in\mathcal J}\eta_k<1/10$.
With this choice the event is
\begin{align*}
 \mathcal C_h^{L,-,\mathrm{out}}(b)
 ={}&\bigcap_{i=m_*+1}^{N}\{|X_{\lfloor a\rfloor+b+i}(h)|\le r_{b+i}^2+\eta_{b+i}\}\\
 &{}\cap\bigcap_{i=m_*}^{N}
\left\{L_i-\tfrac12\sum_{k\in\mathcal J}\eta_k\le Y_{b+i}(h)-Y_{b+m_*}(h)\le U_i+\tfrac12\sum_{k\in\mathcal J}\eta_k\right\}\\
 &{}\cap\{Y_{b+N}(h)-Y_{b+m_*}(h)\in J_b^{+\frac12\sum_{k\in\mathcal J}\eta_k}\}.
\end{align*}
}
Take $K=\lfloor e^{b/2}/4\rfloor$ and ${c_{\ell,b}}=-1/2+2\ell e^{-b/2}$, and let the successful mesh points be ${\mathcal H_{\ell,b}}={I_{\ell,b}}\cap\delta e^{-({D-b-m_*})}\mathbb Z$ for $0\le\ell<K$, where ${I_{\ell,b}}=\delta[{c_{\ell,b}},{c_{\ell,b}}+e^{-b}]$. These intervals lie in $[-\delta/2,\delta/2]$ and different intervals are separated by distance at least $\delta e^{-b/2}>\delta e^{-{(b+m_*)}/2}$. {
The grouped count on these meshes is used in
Section~\ref{sec:left-groups}. For the right-hand mesh we use the following retention estimate.
}
\begin{proposition}
\label{prop:raw-corridor-retention}
{
For $100b_0\le v\le1.01D$, the fixed cutoffs $m_*,b_0$ can be chosen so that
\[
  \mathbb P(\mathcal B_R(v))\ge c\rho_D(v).
\]
}
\end{proposition}

For real $s>1$ put
\begin{equation}\label{eq:tail-profile}
 f_s(v)=(1+v)\exp\left(-2\alpha(s)v-\frac{v^2}{s}\right)
 \qquad(v\ge0).
\end{equation}

\begin{proof}[Proof of \eqref{eq:mesoscopic-lower-right} from Proposition~\ref{prop:raw-corridor-retention}]
{A point witnessing} ${\mathcal B_R}(v)$ satisfies
\[
 S_{n-b_0}(h)-S_{\lfloor a\rfloor+m_*}(h)
 {\ge\inf J_N^{L,+}(v)-\tfrac12\sum_{k=m_*+1}^{D-b_0}\eta_k\ge\inf J_N^{L,+}(v)-1.}
\]
Together with the conditions $B_{m_*,h}\ge-{m_*}$ and $|{\mathcal L_\tau}(h)-S_{n-b_0}(h)|\le {(K_0+1)b_0}$, this gives
\begin{align*}
 \max_{|u|\le\delta}\mathcal L_\tau(u)-\mathcal C_{\tau,\delta}
 &\ge\inf J_N^{L,+}(v)-1-{m_*}-{(K_0+1)b_0}\ge m(d)+v-C_{\rm ret},
\end{align*}
for a fixed $C_{\rm ret}$, using $|m(D)-m(d)|\le1$.
Fix $C_*\ge\max\{100b_0,C_{\rm ret}+2\}$ and put $v=y+C_*$. Thus
\[
 {\mathcal B_R(y+C_*)}
 \subseteq\left\{\max_{|h|\le\delta}\mathcal L_\tau(h)
       >\mathcal C_{\tau,\delta}+m(d)+y\right\}.
\]
For $0\le y\le d$, increasing $d_0$ ensures $v\le1.01D$.
Moreover, uniformly in $0\le y\le d$ we have $ \rho_D(y+C_*)\asymp f_d(y)$. {Proposition~\ref{prop:raw-corridor-retention} gives}
\[
 \mathbb P\left(\max_{|h|\le\delta}\mathcal L_\tau(h)
       >\mathcal C_{\tau,\delta}+m(d)+y\right)
 {\ge c\rho_D(y+C_*)\ge c'f_d(y)},
\]
which is \eqref{eq:mesoscopic-lower-right}.
\end{proof}

{
\subsection{Separated groups of left-tail witnesses}\label{sec:left-groups}

Take $b=\lfloor\varepsilon_0B\rfloor$, where $0<\varepsilon_0\le1/16$ will be fixed below.
Increase the implied constant in \eqref{eq:mesoscopic-lower-left} for bounded $B$. We may then assume $b_0\le b\le D/4$. Write
\[
 j_0=\lfloor a\rfloor+b+m_*,\qquad J=n-b-m_*,\qquad
 H_J=e^J(b+m_*)^{500}.
\]
For $1\le i\le b$, group together the meshes $\mathcal H_{\ell,b}$ from
Section~\ref{sec:lower-bounds} by putting
\begin{equation}\label{eq:left-groups}
 \mathcal H_i=
 \bigcup_{\substack{0\le\ell<\lfloor e^{b/2}/4\rfloor\\
 \delta^{-1}I_{\ell,b}\subset
 [-3/8+(i-1/2)/(4b)-1/(32b),\,
  -3/8+(i-1/2)/(4b)+1/(32b)]}}
 \mathcal H_{\ell,b},\qquad
 Z_i=\sum_{h\in\mathcal H_i} W_h^{L,-},\quad \mu_i=\mathbb EZ_i.
\end{equation}
Each group contains $\asymp e^{b/2}/b$ windows and, for $i\ne i'$,
\[
 \min_{h\in\mathcal H_i,\;h'\in\mathcal H_{i'}}
 |h-h'|\gg \delta|i-i'|/b .
\]
We use $D_{j,h}$ and $H_j$ from Section~\ref{sec:broad-phase}.

\begin{proposition}[Mixed moment for separated groups]\label{prop:group-left}
Let $D_{J,h}$ be given by \eqref{eq:broad-D}, and set
\[
 \widetilde R_i=\left(1-\frac{Z_i}{\mu_i}\right)^2+
 \frac{2}{\mu_i}\sum_{h\in\mathcal H_i}W_h^{L,-}
             \left|\frac{8D_{J,h}}B\right|^{2b}.
\]
For every nonempty $A\subset\{1,\ldots,b\}$,
\begin{equation}\label{eq:left-group-moment}
 \mathbb E\prod_{i\in A}\widetilde R_i
 \le (Ce^{-cb})^{|A|}+O(e^{-10b^2}).
\end{equation}
\end{proposition}
The proof is given in Section~\ref{sec:group-moment-proof}.

\begin{lemma}\label{lem:left-coarse-groups}
There is an absolute choice of $\varepsilon_0>0$ such that
\begin{equation}\label{eq:left-coarse-groups}
 \mathbb P\!\left(
 \#\{1\le i\le b:\min_{h\in\mathcal H_i} B_{b+m_*,h}<-B/4\}
                 \ge\lceil b/2\rceil\right)\ll e^{-cB^2}.
\end{equation}
\end{lemma}
\begin{proof}
Fix $A\subset\{1,\ldots,b\}$ with $|A|=s=\lceil b/2\rceil$, and
$x_i\in\delta^{-1}\mathcal H_i$ for each $i\in A$.
Consider the prime coefficients of $s^{-1}\sum_{i\in A}B_{b+m_*,\delta x_i}$
in \eqref{eq:omitted-prefix-definition}. For $e<p\le T_a$, the
coefficient of the first harmonic is
$s^{-1}p^{-1/2}\sum_{i\in A}(e^{-i\delta x_i\log p}-1)$.
The squared coefficients sum to at most
$C\delta^2\sum_{p\le T_a}(\log p)^2/p\ll1$.
The prime $2$ contributes $O(1)$, since it is retained in $S_0(0)$.
The squared second-harmonic coefficients are $O(p^{-2})$ throughout.
For $p>T_a$ the first-harmonic coefficient is
$(s\sqrt p)^{-1}\sum_{i\in A}e^{-i\delta x_i\log p}$.
Its squared norm on $T_a<p\le T_{j_0}$ is
\[
 \frac1{s^2}\sum_{i,i'\in A}\sum_{T_a<p\le T_{j_0}}
        \frac{e^{-i\delta(x_i-x_{i'})\log p}}p .
\]
The diagonal contributes $O((1+b)/s)$. By partial summation with the
prime number theorem the inner sum for $i\ne i'$ is
\[
 \int_1^{\delta e^{j_0}}e^{-i(x_i-x_{i'})v}\frac{dv}{v}+O(1)
 \ll 1+\log^+(1/|x_i-x_{i'}|)
 \ll 1+\log(b/|i-i'|).
\]
The error is uniform since $|\delta(x_i-x_{i'})|\le1$; in logarithmic
coordinates its integral is bounded by $C\int_1^\infty (1+t)e^{-c\sqrt t}\,dt$.
As $\sum_{r=1}^b(1+\log(b/r))\ll b$, the entire squared coefficient sum
is $O(1)$. Hoeffding's inequality on the prime torus, integrated and
then transferred by \eqref{eq:rational-mean-value}, gives
\begin{equation}\label{eq:left-coarse-average}
 \left\|s^{-1}\sum_{i\in A} B_{b+m_*,\delta x_i}\right\|_{2q}
     \le C\sqrt q,\qquad 1\le q\le B^2,\quad q\in\mathbb Z .
\end{equation}
Indeed the transfer error is $O(T_{j_0}^{4q}/T)=O(T^{-1/2})$, since
$q\log T_{j_0}/L\le C d^2e^{m_*+b-d}$. The constants in
\eqref{eq:left-coarse-average} are uniform for
$0<\varepsilon_0\le1/16$. The same argument, using
$\sum_{p\le T_{j_0}}(\delta\log p)^{2l}/p\ll_{m_*} e^{2lb}$
for $l=1,2$, bounds the $2q$-norm of
$\partial_x^l B_{b+m_*,\delta x}$ by $Ce^{lb}\sqrt q$.
The fundamental theorem of calculus and Minkowski's inequality give
\[
 \left\|\sup_{|x|\le1/2}|\partial_x B_{b+m_*,\delta x}|\right\|_{2q}
 \le \left\|\left.\partial_x B_{b+m_*,\delta x}\right|_{x=0}\right\|_{2q}
 +\int_{-1/2}^{1/2}\|\partial_x^2B_{b+m_*,\delta x}\|_{2q}\,dx
 \ll e^{2b}\sqrt q.
\]

Take $q=\lfloor c_1B^2\rfloor$ with $c_1>0$ sufficiently small.
By Markov's inequality a fixed average in \eqref{eq:left-coarse-average}
falls below $-B/5$ with probability at most $e^{-c_2B^2}$.
The event that the derivative supremum exceeds $B^2e^{3b}$ also has
probability $O(e^{-cB^2})$. In each $\delta^{-1}\mathcal H_i$ take a
maximal $B^{-2}e^{-3b}$-separated subset. Outside the derivative
exceptional event, a value below $-B/4$ in each of the $s$ groups
implies an average below $-B/4+1\le -B/5$ on these nets.
The number of choices of groups and net points is at most
$2^b(CB^2e^{3b})^b$. Its logarithm is at most
$C_3\varepsilon_0^2B^2+O(\varepsilon_0 B\log(2+B))$.
Choose $C_3\varepsilon_0^2<c_2/4$ and sum over these choices.
This gives \eqref{eq:left-coarse-groups}.
\end{proof}

\begin{proof}[Proof of the left-tail upper bound in
Theorem~\ref{thm:mesoscopic-unconditional}]
For a fixed $h\in\bigcup_{i=1}^b\mathcal H_i$, the retained set of heights is
\begin{equation}\label{eq:left-all-layers}
 \mathcal C_h^{L,-,\mathrm{out}}(b)\ \cap \bigcap_{j=j_0}^J
 \left\{\left|(\kappa_{H_j}*\mathcal L_\tau)(h)-S_j(h)-D_{j,h}\right|
          \le C\big(1+\log(n-j)\big)\right\}.
\end{equation}

Equivalently, fix $\ell$ and use the third row of \eqref{eq:common-corridor},
with $N=D-2b-m_*$ and $\mathcal J=\{b+m_*+1,\ldots,b+N\}$.
For the buffered corridor, start on the chosen grid at
\[
 \mathcal G_{m_*}=
 \left\{h\in\mathcal H_{\ell,b}:
 \left|(\kappa_{H_{j_0}}*\mathcal L_\tau)(h)-S_{j_0}(h)-D_{j_0,h}\right|
 \le C(1+\log(n-j_0))\right\};
\]
the anchored path is zero there and $L_{m_*}\le0\le U_{m_*}$.
For $m_*<i\le N$ and $j=\lfloor a\rfloor+b+i$, take
\[
 \mathcal G_i=
 \left\{h\in\mathcal G_{i-1}: \begin{aligned}
  &|X_j(h)|\le r_{b+i}^{,2}+\eta_{b+i},\\
  &Y_{b+i}(h)-Y_{b+m_*}(h)\in
        [L_i,U_i]^{+\frac12\sum_{k\in\mathcal J}\eta_k},\\
  &|(\kappa_{H_j}*\mathcal L_\tau)(h)-S_j(h)-D_{j,h}|
       \le C(1+\log(n-j))
 \end{aligned}\right\}.
\]
For each $h\in\mathcal H_{\ell,b}$ the event in \eqref{eq:left-all-layers} is
\[
 \{h\in\mathcal G_N\}\cap
 \{S_J(h)-S_{j_0}(h)\in J_b^{+\frac12\sum_{k\in\mathcal J}\eta_k}\}.
\]
Write $E_h$ for its complement. At the same deterministic $h$,
Lemma~\ref{lem:v2-leakage} gives the second inequality in
\eqref{eq:pm-third-bound}. For each $j$ the full weight $W_h^{L,-}$
meets Condition~\ref{con:weight-condition} by
Proposition~\ref{prop:corridor-admissibility}, including when $j<J$.
Since the estimate \eqref{eq:broad-phase-log} permits its support to
extend above $T_j$, summation of the single-site estimates gives
\[
 \frac{\mathbb E[W_h^{L,-}1_{E_h}]}{\mathbb EW_h^{L,-}}
 \ll e^{-c(b+m_*)^{36}}+\sum_{j=j_0}^J e^{-c(n-j)^2}
 \ll e^{-c'B^2}.
\]
The sum is uniform in $d$ since $n-J=b+m_*$. Consequently,
\begin{equation}\label{eq:group-lost-weight}
 \mathbb P\!\left(\bigcup_{i=1}^b
      \left\{\sum_{h\in\mathcal H_i}W_h^{L,-}1_{E_h}>\mu_i/4\right\}\right)
 \le 4\sum_{i=1}^b\frac{1}{\mu_i}\sum_{h\in\mathcal H_i}
                  \mathbb E[W_h^{L,-}1_{E_h}]
 \ll b e^{-c'B^2}.
\end{equation}
Lemma~\ref{lem:smooth-localize} gives
\begin{equation}\label{eq:group-window-error}
 \mathbb P\!\left(
 \bigcup_{i=1}^b\bigcup_{h\in\mathcal H_i}\bigcup_{j=j_0}^J
 \left\{(\kappa_{H_j}*\mathcal L_\tau)(h)>
          \max_{|u|\le\delta}\mathcal L_\tau(u)+1\right\}\right)
 \ll e^{-cbd}.
\end{equation}

At the terminal index the common wall is
$100m_*+m(D-2b)-m(m_*)$. The terminal interval lies between $10$
and $9$ below this value; its outer enlargement is less than $1/10$.
Since $|D-d|<1$, $m(D-2b)\ge m(d)-2b-1$ for $b\ge1$,
and hence on $E_h^c$,
\[
 S_J(h)-S_{j_0}(h)\ge m(d)-2b-1.
\]
Off the event in \eqref{eq:group-window-error}, the phase condition
at $J$ gives also
\[
 \max_{|u|\le\delta}\mathcal L_\tau(u)
 \ge S_J(h)+D_{J,h}-C(1+\log(b+m_*))-1
 \ge S_J(h)+D_{J,h}-B/8
\]
for all sufficiently large $B$. If $\min_{h\in\mathcal H_i}B_{b+m_*,h}\ge-B/4$
and the centered maximum is at most $m(d)-B$, these two inequalities
imply $D_{J,h}\le-5B/8+2b+1\le-B/8$ for every $h\in\mathcal H_i$ with
$E_h^c$. If also $\sum_{h\in\mathcal H_i}W_h^{L,-}1_{E_h}\le\mu_i/4$, then
\[
 \widetilde R_i\ge
 (1-Z_i/\mu_i)^2+2\mu_i^{-1}
 \sum_{h\in\mathcal H_i}W_h^{L,-}(1-1_{E_h})
 \ge 1+(Z_i/\mu_i)^2-1/2\ge1/2.
\]
Outside the three events in \eqref{eq:left-coarse-groups},
\eqref{eq:group-lost-weight} and \eqref{eq:group-window-error}, we have
\[
 \left\{\max_{|u|\le\delta}\mathcal L_\tau(u)-\mathcal C_{\tau,\delta}
                     \le m(d)-B\right\}
 \subseteq
 \bigcup_{\substack{A\subseteq\{1,\ldots,b\}\\ |A|=s}}
            \bigcap_{i\in A}\{\widetilde R_i\ge\tfrac12\},
 \qquad s=\lceil b/2\rceil.
\]
On each intersection $1\le 2^s\prod_{i\in A}\widetilde R_i$. Proposition~\ref{prop:group-left} gives
\begin{align*}
 &\mathbb P\!\left(\max_{|h|\le\delta}\mathcal L_\tau(h)
                    -\mathcal C_{\tau,\delta}\le m(d)-B\right)\\
 &\quad\ll e^{-cB^2}+be^{-c'B^2}+e^{-cbd}
    + 2^s\sum_{|A|=s}\mathbb E\prod_{i\in A}\widetilde R_i\\
 &\quad\ll e^{-c''B^2}
     +2^s\binom bs\big((Ce^{-c_0b})^s+O(e^{-10b^2})\big)
 \ll e^{-c''' B^2}.
\end{align*}
Here $b=\lfloor\varepsilon_0 B\rfloor$ and $B\le d$.

\end{proof}
}

{
\subsection{The lower bound for the left tail}\label{sec:left-lower-tilt}

\begin{proof}[Proof of \eqref{eq:mesoscopic-left-lower}]
Fix $A_0>0$ and suppose that $B\le d$ and $\delta\log B\le A_0$.
Choose $R>2A_0+2$ and an integer $M>e^2(R+1)$, both depending only on
$A_0$. Set
\[
 \delta'=\delta/M,\qquad a'=a+\log M,\qquad D'=n-\lfloor a'\rfloor,
 \qquad h_\ell=-\delta+(2\ell-1)\delta'\quad(1\le\ell\le M).
\]
The intervals of radius $\delta'$ about the $h_\ell$ cover $[-\delta,\delta]$.
We use the following two events, with $y_{A_0}\ge100b_0$ fixed below:
\begin{align*}
 &\left\{\sup_{|h|\le3\delta/2}
     \big(S_{\lfloor a'\rfloor+m_*}(h)-\mathcal C_{\tau,\delta}\big)
                                               \le-2B\right\},\\
 &\bigcap_{\ell=1}^M
  \left\{\max_{h\in h_\ell+\mathcal H_{\delta'}^+}
     \big(\mathcal L_\tau(h)-S_{\lfloor a'\rfloor+m_*}(h)\big)
                                           \le m(D')+y_{A_0}\right\}.
\end{align*}
Each translated mesh lies in $[-3\delta/2,3\delta/2]$. We exhibit a
weight in \eqref{eq:weight-class} under which these events hold
simultaneously with probability at least $1/2$.

\emph{The coarse prime sum.}
Choose a real $\phi\in C_c^\infty((R,R+1))$ with
\begin{equation}\label{eq:left-lower-tilt-profile}
 \inf_{|x|\le3/2}\int_R^{R+1}\phi(v)\cos(xv)\,\frac{dv}{v}\ge2.
\end{equation}
Indeed, if an even finite signed measure on $[-3/2,3/2]$ annihilates
$\cos(vx)$ for $R<v<R+1$, its entire Fourier transform vanishes on
that interval, hence identically. The Hahn--Banach theorem and the
uniqueness of Fourier transforms give density of the real span of
these cosines in the even continuous functions. Approximate the
constant $3$ uniformly to within $1/4$ and replace each frequency by
a smooth bump of the same signed mass with respect to $dv/v$.
Uniform continuity gives \eqref{eq:left-lower-tilt-profile}.

On the prime torus put
\[
 \rho_p=2B\phi(\delta\log p)/\sqrt p,\qquad
 P(z)=\prod_{R<\delta\log p<R+1}(1+i z\rho_p U_p).
\]
The primes in $P$ lie above $T_a$ and below $T_{a'-2}$.
Under the density $|P(1)|^2/\mathbb E_{\mathbb T}|P(1)|^2$, write
$\mathbb E_*$ for expectation. The prime variables remain independent with
\[
 \mathbb E_* U_p=-i\rho_p/(1+\rho_p^2),\qquad \mathbb E_*U_p^2=0.
\]
On both the torus and the height interval write
$V(x)=S_{\lfloor a'\rfloor+m_*}(\delta x)-\mathcal C_{\tau,\delta}$,
and let $\mu(x)=\mathbb E_* V(x)$. Since $\delta\log B\le A_0$,
\[
 \max_p |\rho_p|\ll_{A_0} e^{-(R/2-A_0)/\delta}=o_{A_0}(1)
 \qquad (B\longrightarrow\infty).
\]
All harmonics outside the tilted band have mean zero. Partial summation
in the prime number theorem thus gives, uniformly for $|x|\le 3/2$,
\begin{align*}
 \mu(x)&=-2B\sum_p
 \frac{\phi(\delta\log p)\cos(x\delta\log p)}{p(1+\rho_p^2)}
 =-2B\int_R^{R+1}\phi(v)\cos(xv)\,\frac{dv}{v}+o_{A_0}(B).
\end{align*}
In this calculation the test functions and their first derivatives
in $v$ are bounded uniformly on $[R,R+1]$, and
$\delta\le A_0/\log B$. Consequently $\sup_{|x|\le3/2}\mu(x)\le-3B$
for $B$ sufficiently large. Differentiating the sum also gives
$|\mu(x)|+|\mu'(x)|\ll_{A_0}B$.

The squared coefficient sums of $V(x)$ and of its derivative are
$O_{A_0}(1)$ uniformly for $|x|\le3/2$, with $m_*$ already fixed.
For $e<p\le T_a$ the centered first harmonic contains
$e^{-ix\delta\log p}-1$, and
$\delta^2\sum_{p\le T_a}(\log p)^2/p\ll1$. For
$T_a<p\le T_{\lfloor a'\rfloor+m_*}$ one has
$\sum 1/p\ll1+\log M+m_*$ and $\delta\log p\le M e^{m_*}$.
The squared second-harmonic coefficients and their differentiated
counterparts are summable, and $p=2$ contributes $O(1)$.
Independence across primes, with both harmonics of each prime kept
together, gives
\[
 \sup_{|x|\le3/2}\mathbb E_*|\partial_x^j(V-\mu)(x)|^2\ll_{A_0}1
 \quad(j=0,1).
\]
Under the original torus law the fourth moment estimate for sums of
independent centered bounded variables, with the same coefficient
sums, gives
$\|\partial_x^j(V-\mu)(x)\|_{4,\mathbb T}\ll_{A_0}1+B$.

\emph{The weight at real heights.}
Let $P_N$ be the value at $z=1$ of the degree-$N$ Taylor polynomial
of $P(z)$, where $N=\lceil C_1(A_0)B^2\rceil$. This $N$ denotes the
degree of the tilt. The corridor on each subinterval ends at
$D'-b_0$. Set $W=|P_N|^2$ and evaluate $P_N$ at $U_p=p^{-i\tau}$
on the height interval. We have $\sum_p\rho_p^2\ll_{A_0} B^2$ and,
for $|z|=2$,
\[
 \mathbb E_{\mathbb T}|P(z)|^4
 =\prod_p(1+4|z\rho_p|^2+|z\rho_p|^4)\le e^{C(A_0)B^2}.
\]
Cauchy's coefficient formula gives
$\|P_N-P(1)\|_{4,\mathbb T}\le 2^{-N}e^{C(A_0)B^2}$.
Taking $C_1(A_0)$ large and applying H\"older gives
$\|W-|P(1)|^2\|_{2,\mathbb T}\le e^{-B^2}$.
The constant term of $P_N$ is one, so $\mathbb E_{\mathbb T}W\ge1$.
Applying Cauchy--Schwarz to the difference of the two weights against
$|\partial_x^j(V-\mu)|^2$ now preserves the preceding variance
bound with additive error $O_{A_0}((1+B)^2 e^{-B^2})$.

The logarithms of the largest reduced numerators and denominators of
$P_N$, $P_N^2$ and $P_N\partial_x^j(V-\mu)$ are at most
$(2N(R+1)+2Me^{m_*})/\delta$. Dividing by $L$ gives
$O_{A_0}((1+B^2)e^{-d})$. For $d\ge B\ge B_0(A_0)$,
\eqref{eq:rational-mean-value} therefore transfers their squared
norms with relative error $O(T^{-1/2})$. In particular,
\begin{equation}\label{eq:left-lower-tilt-cost}
 \frac{\mathbb EW^2}{(\mathbb EW)^2}\le e^{C_{A_0}B^2},
 \qquad
 \sup_{|x|\le3/2}\mathbb E_W|\partial_x^j(V-\mu)(x)|^2
 \ll_{A_0}1\quad(j=0,1).
\end{equation}
By the fundamental theorem of calculus,
$\sup_{|x|\le3/2}|V(x)-\mu(x)|$ is at most
$|V(0)-\mu(0)|+\int_{-3/2}^{3/2}|V'(x)-\mu'(x)|\,dx$.
Cauchy--Schwarz in this integral and \eqref{eq:left-lower-tilt-cost}
give
\[
 \mathbb P_W\!\left\{
  \sup_{|h|\le3\delta/2}
  (S_{\lfloor a'\rfloor+m_*}(h)-\mathcal C_{\tau,\delta})>-2B
 \right\}\ll_{A_0}B^{-2}.
\]

\emph{The fine prime sums and the phase.}
On each translated mesh use the right-tail upper corridor of
Section~\ref{sec:paper-upper-proof} with $a',D'$ in place of $a,D$,
starting at $\lfloor y/100\rfloor$, ending at $D'-b_0$, and applied
to $S_{\lfloor a'\rfloor+i}(h)-S_{\lfloor a'\rfloor+m_*}(h)$.
For $100b_0\le y\le2D'$ we claim that
\begin{equation}\label{eq:left-lower-tilt-fine}
 \mathbb P_W\!\left\{\max_{h\in h_\ell+\mathcal H_{\delta'}^+}
  \big(\mathcal L_\tau(h)-S_{\lfloor a'\rfloor+m_*}(h)\big)>m(D')+y\right\}
 \ll R_{D'}(y;2)=y e^{-2y}.
\end{equation}
To verify this, insert $|P_N(\tau)|^2$ in the proofs of
Propositions~\ref{prop:upper-initial-failures},
\ref{prop:upper-exits-terminal} and \ref{prop:upper-phase-failures}
with $q=0$. Each tested increment and each component of
$W^U_{k,u}$ uses primes above $T_{\lfloor a'\rfloor+m_*}$.
For a fine component $\mathcal D$ (including the power of the last
increment when present), let $R_{\mathcal D}$ bound its reduced
numerators and denominators. Disjointness gives
\[
 \mathbb E_{\mathbb T}\big[|P_N|^2|\mathcal D(U;h)|^2\big]
 =\mathbb E_{\mathbb T}|P_N|^2\,\|\mathcal D\|_{\mathbb T}^2 .
\]
Equations \eqref{eq:general-model-transfer} and
\eqref{eq:general-spatial-model-transfer}, keeping $P_N(\tau)$
unshifted, give respectively
\begin{align*}
 \mathbb E_W|\mathcal D(\tau+h)|^2&\ll\|\mathcal D\|_{\mathbb T}^2,\\
 \mathbb E_W\sup_{|h-h_\ell|\le2\delta'}|\mathcal D(\tau+h)|^2
 &\ll(1+2\delta'\log R_{\mathcal D})\|\mathcal D\|_{\mathbb T}^2 .
\end{align*}
The translate by $h_\ell$ rotates the coefficients of $\mathcal D$.
The additional log length is at most $N(R+1)/\delta$, hence at
most $O_{A_0}(B^2e^{-d})L$. Summing over components gives the
initial, upper-exit and terminal estimates with their $q=0$ bounds.

For a late lower exit at physical layer $j$, apply
Proposition~\ref{prop:supercritical-same-height-residual} at its threshold
$z$ to the product $W(\tau)W^U_{k,u}(\tau+h)$:
\[
 \mathbb E_W\!\left[W^U_{k,u}(\tau+h)
     1_{\{|\mathcal L_\tau(h)-S_j(h)|>z\}}\right]
 \ll e^{-2.001z}\mathbb E_W W^U_{k,u}(\tau+h)
 \ll e^{-2.001z}\mathbb E_{\mathbb T} W^U_{k,u}(U).
\]
Indeed, each physical block $I_i$ in the tilt lies below the fine
blocks and satisfies $n-i\ge d-O_{A_0}(1)$. Its degree is at most
$N\ll_{A_0}B^2\le C_{\rm deg}(n-i)^{800}$ for sufficiently large
$B$. The support lies below $T_j$ and $|h|\le3\delta/2\le3/2$.
Equations \eqref{eq:strategy-frequency-budget} and
\eqref{eq:pc-frequency-bound} leave a fixed positive margin in
normalized log length for the extra $O_{A_0}(B^2e^{-d})$.
The first-exit sum thus has its $q=0$ bound under $\mathbb P_W$.
Taking $\lambda=2$ in \eqref{eq:upper-tilted-rate} proves
\eqref{eq:left-lower-tilt-fine}.

Choose $y=y_{A_0}\ge100b_0$ so large that the sum of the $M$
bounds in \eqref{eq:left-lower-tilt-fine} is at most $1/4$, and
increase $B_0(A_0)$ so that $2D'\ge y_{A_0}$ and the coarse
exceptional probability is at most $1/4$. On the intersection of
the two events at the start of the proof, the translated upper
inequality of Proposition~\ref{prop:pf-raw-maximum} gives
\[
 \max_{|h|\le\delta}\mathcal L_\tau(h)
 \le\mathcal C_{\tau,\delta}-2B+m(D')+y_{A_0}+1
 \le\mathcal C_{\tau,\delta}+m(d)-B.
\]
Here $D'\le d-\log M+1<d$, $m$ is increasing at these depths,
and $B_0(A_0)\ge y_{A_0}+1$. Denote the event in \eqref{eq:mesoscopic-left-lower} by $E$. For
$B\ge B_0(A_0)$ the two estimates and Cauchy--Schwarz give
\[
 \tfrac12\le\mathbb P_W(E)
  =\frac{\mathbb E[W1_E]}{\mathbb EW}
  \le \frac{(\mathbb EW^2)^{1/2}}{\mathbb EW}\,\mathbb P(E)^{1/2},
 \qquad
 \mathbb P(E)\ge\frac{(\mathbb EW)^2}{4\mathbb EW^2}
                 \ge e^{-C_{A_0}B^2}
\]
by \eqref{eq:left-lower-tilt-cost}, enlarging $C_{A_0}$ if necessary.
\end{proof}
}

\section{Polynomial weights}
\label{sec:polynomial-weights}
\label{sec:weights}
\label{sec:approximate-indicator}
{
We construct the polynomial weights for the corridor events of
Section~\ref{sec:strategy}.
}

\subsection{The weight class and fixed parameters}
\label{subsec:introduction-of-weight}
Fix a sufficiently small $\theta>0$, a sufficiently large integer
$Y\ge1$, and a constant $C_{\rm deg}\ge1$, all independent of $T$.
The weights used below are finite sums of squares of Laurant polynomials in the reduced numerator and denominator form
\begin{equation}\label{eq:weight-components}
 \mathcal D_a(u)=
 \sum_{\substack{r,s\le T^\theta\\(r,s)=1}}
 d_a(r,s)(r/s)^{-iu},\qquad 1\le a\le A_W,
\end{equation}
where $A_W$ is any finite positive integer and $d_a(r,s)$ are 
deterministic complex coefficients satisfying the following conditions:
\begin{condition}\label{con:weight-condition}
Whenever $d_a(r,s)\ne0$,
we require
\[
 p\mid rs\ \Longrightarrow\ p\le T_{n-Y},\qquad
 \sum_{\substack{p\in I_j\\p\ge7}}|v_p(r)-v_p(s)|
       \le C_{\rm deg}(n-j)^{800}\quad(1\le j\le n-Y).
\]
\end{condition}
For components satisfying Condition~\ref{con:weight-condition}, define
\begin{equation}\label{eq:weight-class}
 W(u)=\sum_{a=1}^{A_W}|\mathcal D_a(u)|^2,\qquad
 \mathbb E_W V=\frac{\mathbb E[W(\tau)V]}{\mathbb E W(\tau)},
 \qquad \mathbb P_W(E)=\mathbb E_W1_E.
\end{equation}
We omit the identically zero weight. Unless stated otherwise,
weighted estimates are uniform in the number and coefficients of
the components. Deterministic translates of $W$ belong to the same
class and satisfy Condition~\ref{con:weight-condition}. Let
\begin{gather}
 N_0=\max_{a,r,s:\,d_a(r,s)\ne0}\max(r,s)\le T^\theta,\notag\\
 \nu_j=\max_{a,r,s:\,d_a(r,s)\ne0}
  \sum_{\substack{p\in I_j\\p\ge7}}|v_p(r)-v_p(s)|
  \le C_{\rm deg}(n-j)^{800}.\label{eq:zp-degree}
\end{gather}
The polynomial frequency bounds and mean-value estimates are collected
in Appendix~\ref{app:laurent-comparison}.

{Choose $C_{\rm deg}$ large enough for \eqref{eq:pc-weight-frequencies}
and the fixed products used in the comparisons. Let
$\theta_0,u_*,c_0>0$ be the constants in the weighted mollifier
estimate, Proposition~\ref{prop:long-detector}. Its decay rate is
$\lambda_*=1.00798101$. Fix
\begin{gather}
 \lambda_E=1.007,\qquad \lambda_c=1.005,\qquad\lambda_s=1.004.\label{eq:selberg-parameters}
\end{gather}
These numbers satisfy $ \lambda_E<\lambda_*$ and $ 0.999\lambda_E=1.005993>\lambda_c>\lambda_s>1.$ Choose the cell depth and then the weight and polynomial parameters:
\begin{equation}\label{eq:sp-cell-cutoff}
 c_E=\frac{1}{2}\min\left\{\frac{u_*}{4},
                       \frac{c_0}{4\lambda_*},\frac18\right\},
\end{equation}
\begin{equation}\label{eq:zp-density-budget}
 0<\theta\le\min\left\{\theta_0,\frac{c_E}{256},\frac{1}{16}\right\},\qquad  0<c_x\le\min\left\{\frac{1}{384},\frac{\lambda_E}{48},\frac{1}{{24000}}\right\},
 \qquad x=T^{c_x}.
\end{equation}
In particular the fixed high moment has a positive length margin:
\begin{equation}\label{eq:zp-primitive-length}
 2\theta+{3000}c_x\le\frac14<1.
\end{equation}
Next fix an integer
$Y\ge4$ large enough that
\begin{equation}\label{eq:strategy-frequency-budget}
 C\sum_{r\ge Y}r^{400}e^{-r}<\frac{\theta}{2}.
\end{equation}}
The constant $C$ is chosen for the frequency bound
\eqref{eq:pc-frequency-bound} and the fixed products in the
polynomial comparisons. We may further increase $Y$ for the
mollifier and phase estimates.
The strip and profile constants in
Section~\ref{sec:signed-phase}, and hence $K_0$, depend only on
these arithmetic and kernel choices. The corridor parameters are
then chosen in the order stated at the start of
Section~\ref{sec:strategy}, with
$b_0\ge Y$ and above the required phase and polynomial thresholds.
All choices precede $T$, the tail parameters and the weight coefficients.

\subsection{Polynomial approximations and corridor weights}
\label{sec:indicator-polynomials}
We use the following polynomial approximations.

\begin{lemma}[{\cite[Lemma~3]{ABRII}}]\label{lem:pc-abr-polynomial}
For sufficiently large $\Delta$, there are polynomials
$\mathcal D_{\Delta,{10}}^{\pm}$ of degree at most $\Delta^{{100}}$ such
that, for $|x|\le\Delta^{{60}}$ and $\epsilon=Ce^{-\Delta^{{9}}}$,
\begin{align*}
 1_{[0,\Delta^{-1}]}(x)&\le(1+\epsilon)|\mathcal D_{\Delta,{10}}^+(x)|^2,\\
 |\mathcal D_{\Delta,{10}}^+(x)|^2
   &\le1_{[-\Delta^{{-5}},\Delta^{-1}+\Delta^{{-5}}]}(x)+\epsilon,\\
 (1-\epsilon)1_{[\Delta^{{-5}},\Delta^{-1}-\Delta^{{-5}}]}(x)
   &\le|\mathcal D_{\Delta,{10}}^-(x)|^2,\\
 |\mathcal D_{\Delta,{10}}^-(x)|^2&\le1_{[0,\Delta^{-1}]}(x)+\epsilon.
\end{align*}
Both Taylor constructions satisfy
\begin{equation}\label{eq:pc-global-polynomial}
 |[x^\ell]\mathcal D_{\Delta,{10}}^{\pm}|
 \le\frac{2(2\pi)^\ell}{\ell!}\Delta^{{20(\ell+1)}},\qquad
 |\mathcal D_{\Delta,{10}}^{\pm}(x)|
 \le2\Delta^{{20}}e^{2\pi\Delta^{{20}}|x|}.
\end{equation}
\end{lemma}

\begin{proof}
Use the two Taylor polynomials in \cite[(18)--(20)]{ABRII}.
Its Lemma~3 gives both pairs of interval estimates, while Lemma~1
and (20) give the factorial coefficient bound. Summing that bound
proves \eqref{eq:pc-global-polynomial}.
\end{proof}

For the general polynomial weight approximants, we choose an integer ${m\ge m_*}$ for the effective initial time and an effective final time $N$ such that $m<N<D$. The coordinates used in the polynomial construction, indexed by $m\le i\le N$, are
\[
 \widetilde X_m(h)={Y_m(h)-Y_{m_*}(h)},\qquad
 \widetilde X_i(h)=X_{\lfloor a\rfloor+i}(h)\quad(m<i\le N).
\]
Following the choices of Section \ref{sec:strategy}, we put $r_m=m$, $r_i={\min\{i,D-i\}}$ for $m<i\le N$. For each time $i$, we set $ {\Delta_i=r_i^4}$ and partitions, up to the boundary, the real numbers into intervals $[u_i,u_i+{{\Delta^{-1}_i}}]$ where $u_i\in{{\Delta^{-1}_i}}\mathbb Z$. We approximate the indicator functions on those intervals by $\mathcal{D}_i^\pm(x-u_i)$ where $ \mathcal D_i^\pm :=\mathcal D_{{\Delta_i},10}^\pm$ up to the errors $ \varepsilon_i:=Ce^{-cr_i^{36}}$. We will then choose a constant $C_1\ge1$ depending on the corridors; in particular, we choose {$C_1=A$ for the right-tail upper and tilted left-tail lower prefixes, and $C_1=1$ for the right-tail lower and left-tail upper terminal weights}. Then, choose deterministic cutoff intervals $J_m\subset[-C_1m,C_1m]$ and $J_i\subset[-C_1r_i^2,C_1r_i^2]$ for $m<i\le N$, a set of prescribed time indices $\mathcal K\subset\{m,\ldots,N\}$, barriers
$-\infty\le L_j\le U_j\le\infty$ for $j\in\mathcal K$, and a
terminal interval $J\subset\mathbb R$. For each deterministic height $h$, the
corresponding corridor event is
\begin{align*}
& \mathcal C_h  :=\\
\bigcap_{i\in\mathcal J} & \left\{\widetilde X_i(h)\in J_i\right\}\cap\bigcap_{j\in\mathcal K}
 \left\{L_j\le\sigma{\widetilde X_m(h)}+\sum_{m<i\le j}\widetilde X_i(h)\le U_j\right\}\cap\left\{\sigma{\widetilde X_m(h)}+\sum_{m<i\le N}\widetilde X_i(h)\in J\right\},
\end{align*}
where $\sigma\in\{0,1\}$; $\mathcal J=\{m,\ldots,N\}$ when $\sigma=1$, and $\mathcal J=\{m+1,\ldots,N\}$ when $\sigma=0$. {The two prefix rows use $\sigma=1$. The two terminal rows use $\sigma=0$. In these rows the initial summand is omitted in $A_j$ and $E_j$ below.}

For each $i$, we further partition (up to the boundary) the corridor event over whether the intervals $[u_i,u_i+{{\Delta^{-1}_i}}]$ containing $\widetilde X_i(h)$ meet $J_i$. Put $A_j=\sigma u_m+\sum_{m<i\le j}u_i$ and $E_j=\sigma{{\Delta^{-1}_m}}+\sum_{m<i\le j}{{\Delta^{-1}_i}}$. Define
\[
 \mathcal I^+:=
 \left\{
 \mathbf u=(u_i)_{i\in\mathcal J}
 \in\prod_{i\in\mathcal J}{{\Delta^{-1}_i}}\mathbb Z:
 \begin{aligned}
 &[u_i,u_i+{{\Delta^{-1}_i}}]\cap J_i\ne\varnothing
       &&(i\in\mathcal J),\\
 &L_j-E_j\le A_j\le U_j
       &&(j\in\mathcal K),\\
 &\inf J-E_N\le A_N\le\sup J
 \end{aligned}
 \right\}.
\]
Since each $J_i$ is compact, the family $ \mathcal I^+$ is finite. The polynomial weight approximant for $\mathcal C_h$ will be 
\begin{equation}\label{eq:pc-weight}
 W^\pm_h=W^\pm(\tau+h)=c_{\mathcal J}
   \sum_{\mathbf u\in\mathcal I^+}
      \prod_{i\in\mathcal J}
      \left|\mathcal D_i^\pm\left(\widetilde X_i(h)-u_i\right)\right|^2,
 \qquad c_{\mathcal J}=\prod_{i\in\mathcal J}(1+\varepsilon_i).
\end{equation}
If $\mathcal C_h$ holds, choose for each $i$ an interval $[u_i,u_i+{{\Delta^{-1}_i}}]$ containing $\widetilde X_i(h)$. We immediately have $[u_i,u_i+{{\Delta^{-1}_i}}]\cap J_i{\ne}\emptyset$. Furthermore, at every index $j$,
\[
 A_j\le\sigma{\widetilde X_m(h)}+\sum_{m<i\le j}\widetilde X_i(h)\le A_j+E_j,
\]
which implies $L_j-E_j\le A_j\le U_j$. This also holds at the endpoint $N$, and thus we have $(u_i)_{i\in\mathcal J}\in \mathcal I^+$ Lemma~\ref{lem:pc-abr-polynomial} then gives $1_{\mathcal C_h}\le W^+_h$. In general, the approximant $W^\pm_h$ serves as a very precise approximation for $\mathcal C_h$. Put $r_{\mathrm{min}}=\min_{i\in\mathcal J}r_i$, we will require it to exceed a sufficiently large fixed constant depending on $C_1$. For an interval $H=[\ell,u]$, write its enlarged version by $H^{+r}=[\ell-r,u+r]$ and shrink version by $H^{-r}=[\ell+r,u-r]$; if $\ell+r>u-r$ we would require $H^{-r}$ to be empty. Put $B=E_N+\sum_i {{\Delta^{-5}_i}}$ and $\eta_i=2{{\Delta^{-1}_i}}+2{{\Delta^{-5}_i}}$.

We collect some general estimations for the weights that will be extremely helpful in the later proof.
\begin{lemma}\label{lem:v2-leakage}
Suppose $\sigma=0$ and let $\mathcal C_h^{\rm out}$ be the event $\mathcal C_h$ with $J_i$ replaced by $J_i^{+\eta_i}$, $[L_j,U_j]$ replaced by $[L_j,U_j]^{+B}$ and $J$ replaced by $J^{+B}$. Then
\begin{equation}\label{eq:model-localization}
 \mathbb E\left[W^\pm_h1_{(\mathcal C_h^{\rm out})^c}\right]
       \le Ce^{-cr_{\mathrm{min}}^{36}}\mathbb EW^\pm_h .
\end{equation}
\end{lemma}

Since for each $i$, The degree of $\mathcal D_i^\pm$ is at most $r_i^{400}$, {add degree constraint}
\begin{proposition}[{Decoupling at early branching scale}]
\label{prop:general-weight-pairs}
{
Let $W_h^\pm$ be any admissible weight
of \eqref{eq:pc-weight} satisfying
Condition~\ref{con:weight-condition}, with $\sigma=0$ and component
bound $R\le T^\theta$. Take $h,h'\in[-\delta/2,\delta/2]$.
If $m=b_f$, $N=D-b_f$, $r_i={\min(i,D-i)}$,
$J_i=[-{r_i}^2,{r_i}^2]$ and $|h-h'|>\delta e^{-b_f/2}$,
any common tuple constraints give
}
\begin{equation}\label{eq:general-raw-far}
 \mathbb E[W^{{\pm}}_hW^{{\pm}}_{h'}]
 \le(1+CT^{4\theta-1})(1+Ce^{-{b_f/4}})
                  \mathbb EW^{{\pm}}_h\,\mathbb EW^{{\pm}}_{h'}.
\end{equation}
{
All constants depend only on the fixed choices and are uniform
in the stated parameters.
}
\end{proposition}

\begin{proposition}[Splitting]
\label{prop:general-weight-auxiliary}
Let $W^\pm_h$ be any admissible weight of \eqref{eq:pc-weight}
satisfying Condition~\ref{con:weight-condition}, with
arbitrary prescribed barriers, cutoffs and terminal interval, and
component bound $R\le T^\theta$.
For the auxiliary estimates, $W^\pm_h$ may be any weight in
\eqref{eq:weight-class} satisfying Condition~\ref{con:weight-condition}. Let
\[
 \mathcal A(t)=c_{\mathcal A}+\sum_p\sum_{1\le|k|\le2}a_{p,k}p^{-ikt},
 \qquad
 \mathcal B(t)=c_{\mathcal B}+\sum_p\sum_{1\le|k|\le2}b_{p,k}p^{-ikt}
\]
be finite prime polynomials. Put
$V_{\mathcal A}=|c_{\mathcal A}|^2+\sum_{p,k}|a_{p,k}|^2$ and
$V_{\mathcal B}=|c_{\mathcal B}|^2+\sum_{p,k}|b_{p,k}|^2$. Their prime supports and that of $W$ must be
pairwise disjoint. For integers $q,Q\ge0$, put
$\Lambda=(C(1+q)V_{\mathcal A})^q(C(1+Q)V_{\mathcal B})^Q$,
taking a factor with exponent zero to be one. If
$RR_{\mathcal A}^qR_{\mathcal B}^Q\le T^{1/4}$, where
$R_{\mathcal A},R_{\mathcal B}$ are their component bounds, then
{
\[
 \begin{aligned}
 \mathbb E[|\mathcal A(\tau)|^{2q}|\mathcal B(\tau+h)|^{2Q}W^\pm_h]
 &\le C\Lambda\mathbb EW^\pm_h,\\
 \mathbb E\!\left[|\mathcal A(\tau)|^{2q}
       \sup_{|h|\le H}|\mathcal B(\tau+h)|^{2Q}W^\pm_h\right]
 &\le C(1+H\log(RR_{\mathcal B}^Q))\Lambda\mathbb EW^\pm_0
 \quad(0<H\le2).
 \end{aligned}
\]
}
\end{proposition}

\begin{proposition}[Phase approximation error]
\label{prop:supercritical-same-height-residual}
{Use the fixed choices of \S\ref{sec:fixed-choices}.} {There are an integer $b_{\min}\ge Y$ and constants $K_0\ge1$, $T_{\min}>0$ and $C>0$ for which}
\begin{equation}\label{eq:sp-supercritical}
 \mathbb E\!\left[W(\tau)
          1_{\{|{\mathcal L_\tau}(h)-S_j(h)|>z\}}\right]
                   \le {C} e^{-{2.001}z}\mathbb E W(\tau).
\end{equation}
The estimate holds for every $T\ge {T_{\min}}$, every integer $j$,
every real $z$, and every deterministic real $h$ satisfying
\[
0\le j\le n-{b_{\min}},\qquad r=n-j,
 \qquad K_0r\le z\le {4}r^2,\qquad |h|\le\frac{3}{2}.
\]
It is uniform over all nonzero weights in \eqref{eq:weight-class}
satisfying Condition~\ref{con:weight-condition}
whose components satisfy the additional support condition, for all
positive integers $r_1,s_1$, all $1\le a\le A_W$, and every prime $q$,
\[
 d_a(r_1,s_1)\ne0,\quad q\mid r_1s_1
       \quad\Longrightarrow\quad q\le T_j.
\]
We call this condition support at cutoff $j$. {The constant $K_0$ depends only on the fixed weight and {strip} parameters; no constant depends on the coefficients or number of components of $W$, or on $j,z,h$.}
\end{proposition}

{
\subsection{Right-tail upper bound weights and estimates}
\label{sec:v2-upper-weights}
A point $h\in\mathcal G_k$ satisfies $|Y_m(h)-Y_{m_*}(h)|\le Am$.
For $m\le i\le D/2$ use $y\le101i$ and $U_i^U\le y+i$;
for $D/2<i\le N$ use
\[
 U_i^U-L_i^U=Ar_i+\frac{N-i}{N}U_N^U+m(b_0)-m(D-i).
\]
Consequently $U_i^U-L_i^U\ll_A r_i$. Both walls have bounded one-step
increments, so $|X_{\lfloor a\rfloor+i}(h)|\ll_A r_i\le r_i^2$ after increasing $b_0$.
For $m<k\le N$, $u\in\mathbb R$, let
\[
 \mathcal E_{k,u}^U(h)=
 \left\{
 \begin{array}{l}
 |Y_m(h)-Y_{m_*}(h)|\le Am,\quad |X_{\lfloor a\rfloor+i}(h)|\le r_i^2\ (m<i\le k),\\
 Y_i(h)-Y_{m_*}(h)\le U_i^U\ (m\le i\le k),\quad
 Y_k(h)-Y_{m_*}(h)\in[u,u+1]
 \end{array}\right\}.
\]
Then
\begin{equation}\label{eq:upper-good-prefix-inclusion}
 \{h\in\mathcal G_k\}\cap\{Y_k(h)-Y_{m_*}(h)\in[u,u+1]\}
 \subseteq\mathcal E_{k,u}^U(h).
\end{equation}
}
{
For this prefix majorant take $\sigma=1$, $J_m=[-Am,Am]$,
$J_i=[-r_i^2,r_i^2]$ for $m<i\le k$, and terminal interval $[u,u+1]$.
In \eqref{eq:pc-weight} keep the ceilings $U_i^U$ and use the lower bound $-\infty$.
Inclusion \eqref{eq:upper-good-prefix-inclusion} allows this enlargement.
}
Then \[
W_{k,u}^{U}(\tau+h)
=
c_{\mathcal J}
\sum_{\mathbf u\in\mathcal I^+}
\left|\mathcal D_m^+\left(\widetilde X_m(h)-u_m\right)\right|^2
\prod_{i=m+1}^{k}
\left|
\mathcal D_i^+\left(\widetilde X_i(h)-u_i\right)
\right|^2,
\]
where $\mathcal J=\{m,\ldots,k\}$ and $\mathcal K=\{m,\ldots,k\}$. The following upper-corridor estimates follow from the model estimate \eqref{eq:model-upper-mass}, polynomial model transfer and Proposition~\ref{prop:general-weight-auxiliary}.
\begin{proposition}[Upper-corridor weight moments]
\label{prop:arithmetic-upper-weight}\label{prop:pc-upper-barrier}
Let $100b_0\le y\le2D$, $m=\lfloor y/100\rfloor$ and
${3m/2}\le k\le D-b_0$. The upper weights are admissible and satisfy Condition~\ref{con:weight-condition};
they use only primes
$T_{{a_0}}<p\le T_{\lfloor a\rfloor+k}$, and satisfy
\begin{equation}\label{eq:prefix-majorization}
 1_{\mathcal E_{k,u}^U(h)}\le W_{k,u}^U(\tau+h).
\end{equation}
Put $b_k^U(u)=1+(U_k^U-u)_+$. Uniformly for $2\alpha(D)\le\lambda\le2+\varepsilon$,
$|s|\le2$, $d\ge d_0$ and integers $0\le q\le d^2$,
\begin{equation}\label{eq:pc-upper-barrier-mass}
 \mathbb E[|\mathcal F_s|^{2q}W_{k,u}^U(\tau+h)]
 \le C(C(1+q))^q yb_k^U(u)k^{-3/2}
       e^{-\lambda u+\lambda^2k/4}.
\end{equation}
For $k=D-r$ and $u=H^U-z$, this gives
\begin{equation}\label{eq:arithmetic-upper-tilted-mass}
 e^D\mathbb E[|\mathcal F_s|^{2q}W_{k,u}^U(\tau+h)]
 \le C(C(1+q))^q\rho\,{(D/k)^{3/2}} b_k^U(u)e^{\lambda z-\lambda^2r/4}.
\end{equation}
These estimations holds uniformly for $h\in\mathbb{R}$. For $z>0$, integers $0\le Q\le(D-k)^4$ and
$J_k=\lfloor a\rfloor+k+1$,
\begin{equation}\label{eq:paper-upper-natural}
\begin{aligned}
 &\mathbb E\!\left[|\mathcal F_s|^{2q}
 \sup_{|h|\le2\delta}
 \left(\left|\frac{X_{J_k}(h)}z\right|^{2Q}W_{k,u}^U(\tau+h)\right)\right]\\
 &\quad\le C(C(1+q))^q e^k(D-k)^{{801}}
 \left(\frac{C\sqrt{1+Q}}z\right)^{2Q}
 yb_k^U(u)k^{-3/2}e^{-\lambda u+\lambda^2k/4}.
\end{aligned}
\end{equation}
\end{proposition}

Proposition~\ref{prop:arithmetic-upper-weight} is proved in
Section~\ref{sec:remaining-section-four-proofs}.
Lemma~\ref{lem:v2-leakage} is proved in
Section~\ref{sec:probability-comparison}.
Proposition~\ref{prop:supercritical-same-height-residual} is proved
in Section~\ref{sec:signed-phase}, using the rigidity and phase
approximation estimates.

\begin{proof}[Proof of
Proposition~\ref{prop:upper-exits-terminal}]

{
At each $2m\le j\le N$ put $r=D-j$ and
$p=\lceil C_0\log(2+r_j)\rceil$, with $C_0>401$. Increase $b_0$ so
that $p\le r_j/10$. Set $k=j-p$, so $k\ge3m/2$ and $k\asymp j$.
If the first upper exit occurs at $j$ before either wall was crossed,
partition $Y_k(h)-Y_{m_*}(h)$ into bins
$[U_k-z-1,U_k-z]$ with $0\le z\ll_A r_j$, $z$ integral. At that point
\[
 B(h)=Y_j(h)-Y_k(h)>w=U_j-U_k+z,\qquad w\asymp p+z .
\]
This block uses primes disjoint from the prefix and $\mathcal F_s$.
Take $\nu=\lambda+1/p$ and choose $2Q$ to be a nearest positive even
integer to $\nu w$. The prime-by-prime estimate \eqref{eq:pc-initial-mgf},
or the quotient of the two endpoint moment-generating functions by
independence, gives $\mathbb E_{\mathbb T}\cosh(\nu B)\ll e^{\nu^2p/4}$.
Positivity of its Taylor series and Stirling's formula give
\[
 \mathbb E_{\mathbb T}|B/w|^{2Q}
 \le (2Q)!(\nu w)^{-2Q}\mathbb E_{\mathbb T}\cosh(\nu B)
 \ll (1+w)^{1/2}e^{-\nu w+\nu^2p/4}.
\]

If $R_0$ bounds the reduced numerators and denominators of the
prefix components, their polynomial degrees give
$\delta\log R_0\ll e^k(1+r_k)^{400}\ll e^j$. The first inequality
follows by summing $e^i r_i^{400}$ backwards using
$r_i\le r_k+k-i$. The second follows from the choice of $p$.
Multiplication by $B^Q$ adds $O(Qe^j)$ to $\delta\log R_0$.
Including $\mathcal F_s$, the log of the component length divided
by $\log T$ is $O((1+Q)e^{-r}+d^2 e^{m_*-d})$, uniformly small since
$Q\ll_A r_j$. Thus Proposition~\ref{prop:polynomial-model-transfer} on $|h|\le2\delta$
costs $O(e^j(1+Q))$. Independence in its model expectation allows
multiplication of \eqref{eq:pc-upper-barrier-mass} by the block moment.

After division by $(C(1+q))^q\rho$, the exponential factor at $j,z$ is bounded by
\[
 C\exp\!\left(-\Big(1-\frac{\lambda}{2}\Big)^2r\right)
 r^{-3\lambda/4}e^{-z/p}.
\]
Indeed $H^U-U_j=m(r)$ and replacing the last $p$ steps' tilt $\lambda$
by $\nu$ adds
$(\nu-\lambda)[-(U_j-U_k)+(\nu+\lambda)p/4]=O(1)$.
The other factors are bounded by
$C(D/j)^{3/2}(1+z)(1+p+z)^{3/2}$.
Their $z$-sum with $e^{-z/p}$ costs $O((D/j)^{3/2}(1+p)^4)$.
Since $r^{3(2-\lambda)/4}=O(1)$ uniformly and
$D/(jr)=1/j+1/r$, the sum of the upper exits is controlled by
\[
 (C(1+q))^q\rho\sum_{j=2m}^N
       \frac{(1+\log(2+r_j))^4}{r_j^{3/2}}
 \ll (C(1+q))^q\rho .
\]

At $N$ the surviving bin meets $[U_N-Ab_0,U_N]$ with
$U_N=H^U-m(b_0)$. There are $O_{A,b_0}(1)$ bins and
$|\mathcal H_\delta^+|\ll e^D$. Equations~\eqref{eq:prefix-majorization}
and~\eqref{eq:arithmetic-upper-tilted-mass} at $k=N$ give
$\mathbb E[|\mathcal F_s|^{2q}1_{\mathcal V}]\ll(C(1+q))^q\rho$.
}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:upper-phase-failures}]
{
Fix $j_0<j\le N$, $r=D-j$, $k=j-1$, $J=\lfloor a\rfloor+j$. At a
point in $\mathcal F_j^-$ the remainder $\mathcal L_\tau(h)-S_J(h)$ exceeds
\[
 z_j=H^U-L_j^U=m(b_0)+(r-b_0)U_N/N+Ar.
\]
Here $K_0r\le z_j\le4r^2$, and $|L_{j-1}^U-L_j^U|\ll_A1$.
For each $u\in\mathbb Z\cap[L_k^U-1,U_k^U]$ apply
Proposition~\ref{prop:supercritical-same-height-residual} at $J$ to the
product weight $|\mathcal F_s|^{2q}W_{k,u}^U(\tau+h)$.
Its primes lie below $T_J$ and \eqref{eq:shifted-frequency-budget}
gives its degree and frequency bounds. Thus
\begin{equation}\label{eq:paper-upper-residual}
 \mathbb E[|\mathcal F_s|^{2q}W_{k,u}^U(\tau+h)
  1_{\{\mathcal L_\tau(h)-S_J(h)>z_j\}}]
 \ll e^{-2.001 z_j}\mathbb E[|\mathcal F_s|^{2q}W_{k,u}^U(\tau+h)].
\end{equation}
There are $O_A(1+r)$ bins, $b_k^U(u)\ll_A1+r$, and
$H^U-u\le z_j+O_A(1)$. Using \eqref{eq:upper-good-prefix-inclusion}
and \eqref{eq:arithmetic-upper-tilted-mass} and summing over the mesh gives
\[
 \mathbb E[|\mathcal F_s|^{2q}1_{\mathcal F_j^-}]
 \ll_A(C(1+q))^q\rho(1+r)^2
 e^{-(2.001-\lambda)z_j-\lambda^2(r+1)/4}.
\]
Summing over $r\ge b_0$ proves the assertion.
}
\end{proof}

\subsection{Right tail lower bound and left tail weights and estimates}
\label{sec:lower-weight-construction}
\label{sec:lower-weight-inputs}
\label{sec:lower-retention}
We will approximate the corridor events for right tail lower bound and left tail using similar weights in \eqref{eq:pc-weight}.
For the right tail lower bound, take effective initial time $m=m_*$ and final time $N=D-b_0$.
Define $W_h^{L,+}$ by \eqref{eq:pc-weight}, with $\sigma=0$,
the minus sign, coordinate cutoffs $J_i=[-{r_i}^2,{r_i}^2]$, upper
barrier $U_i^{L,+}$, {lower barrier $L_i$ from \eqref{eq:upper-bound-upper-barrier}}, and terminal interval
$J_N^{L,+}$, and summing the weight over the mesh points $h\in\mathcal H_R$. More precisely, we define
\[
 Z_R=Z_R(y)=\sum_{h\in\mathcal H_R}W_h^{L,+},\qquad  W_h^{L,+}(y):=c_{\mathcal J}
 \sum_{\mathbf u\in\mathcal I^+}
 \prod_{i=m_*+1}^{N}
 \left|\mathcal D_i^-\left(
 \widetilde X_i(h)-u_i\right)\right|^2.
\] Under this setting, $r_{\mathrm{min}}\ge m_*$ $\mathcal K=\{m,\ldots,N\}$, and $\mathcal J=\{m_*+1,\ldots,N\}$. 

For the left tail, define $W_h^{L,-}$ from \eqref{eq:pc-weight}, with effective
initial time ${b+m_*}$, final time ${D-b-m_*}$, $\sigma=0$, the minus sign, coordinate cutoffs $J_i=[-{r_i}^2,{r_i}^2]$, {the two walls $L_k,U_k$ of \eqref{eq:upper-bound-upper-barrier} at effective index $b+k$} and terminal interval $J_b$. We will also sum up the weights over mesh points $h\in \mathcal H_{\ell,b}$. Indeed,
\[
Z_L=\sum_{\ell<K}Z_\ell,\qquad  Z_\ell=\sum_{h\in{\mathcal H_{\ell,b}}}W_h^{L,-},\qquad W_h^{L,-}
 :=c_{\mathcal J}
 \sum_{\mathbf u\in\mathcal I^+}
 \prod_{i={b+m_*+1}}^{{D-b-m_*}}
 \left|\mathcal D_i^-\left(
 \widetilde X_i(h)-u_i\right)\right|^2.
\] In this case $r_{\mathrm{min}}={b+m_*}$, $\mathcal K=\{{b+m_*},\ldots,{D-b-m_*}\}$, and $\mathcal J=\{{b+m_*+1},\ldots,{D-b-m_*}\}$.

The weight $W_h^{L,+}$ only uses primes in $T_{\lfloor a\rfloor+m_*}<p \leq T_{n-b_0}$, while $W_h^{L,-}$ only uses primes in $T_{\lfloor a\rfloor+{b+m_*}}<p\le T_{{n-b-m_*}}$. Proposition~\ref{prop:corridor-admissibility} verifies both of the weights satisfy
Condition~\ref{con:weight-condition}. The following two propositions close the proof of Proposition~\ref{prop:raw-corridor-retention}.

\begin{proposition}[Lower-corridor moments]
\label{prop:lower-corridor-moments}\label{prop:torus-corridor-moments}
For the preceding weights and meshes, uniformly for
$100b_0\le y\le1.01D$,
\[
 c_R\rho_D(y)\le\mathbb E Z_R(y)\le C_R\rho_D(y),
 \qquad \mathbb E Z_R(y)^2\le C_R\rho_D(y).
\]
For $b_0\le b\le D/4$, put $\mu=\mathbb EZ_L>0$. Then
\[
 \frac{\mathbb E Z_L^2}{\mu^2}
 \le(1+CT^{-{1/4}})(1+Ce^{-{b/4}}).
\]
The constants depend only on the fixed choices, independently of
$T,\delta,y,b$.
\end{proposition}

\begin{proposition}[Retaining corridor points]
\label{prop:corridor-retention}
{The fixed cutoffs} $m_*,b_0$ may be increased so that the following holds for all sufficiently large $d,T$, uniformly in $\delta$. With $N=D-b_0$, for $100b_0\le v\le1.01D$,
\begin{equation}\label{eq:right-corridor-retention}
 \mathbb E\left[
 Z_R(v)1_{{\mathcal B_R(v)^c}}
 \right]
 \le{\frac18}\mathbb EZ_R(v).
\end{equation}
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:raw-corridor-retention}] This proposition follows from Proposition~\ref{prop:corridor-retention} directly. For the right tail lower bound, Cauchy--Schwarz, \eqref{eq:right-corridor-retention} and Proposition~\ref{prop:lower-corridor-moments} give
\[
 \mathbb P(\mathcal B_R(v))
 \ge\frac{\left(\mathbb E[Z_R(v)1_{\mathcal B_R(v)}]\right)^2}
          {\mathbb E[Z_R(v)^2]}
 \ge\frac{\left(7\mathbb EZ_R(v)/8\right)^2}{C\rho_D(v)}
 \ge c\rho_D(v).
\]
\end{proof}

{
We compute the first and second moments under the Steinhaus law
and transfer them back to the height average in Section~\ref{sec:remaining-section-four-proofs}.
}
\begin{proposition}[First moments]
\label{prop:general-weight-estimates}
{
Use the upper weights of Section~\ref{sec:v2-upper-weights} and the
lower weights of Section~\ref{sec:lower-weight-construction}, with
component bound $R\le T^\theta$ and
Condition~\ref{con:weight-condition}.
For the right lower family put $m=m_*$ and $N=D-b_0$;
for the left family use {local depth $D-2b$ and initial index $b+m_*$}.
For the upper weights take $100b_0\le y\le2D$,
$m=\lfloor y/100\rfloor$, ${3m/2}\le k\le D-b_0$ and $u\in\mathbb R$,
and put $b_k^U(u)=1+(U_k^U-u)_+$.
For $2\alpha(D)\le\lambda\le2+\varepsilon$, let
$\rho=R_D(y;\lambda)$ as in \eqref{eq:upper-tilted-rate}.
Uniformly for every deterministic $h\in\mathbb R$,
\begin{equation}\label{eq:general-raw-first}
 \begin{gathered}
 \mathbb EW_h^{L,+}(y)\asymp e^{-N}\rho_D(y)
 \qquad(100b_0\le y\le1.01D),\\
 \mathbb EW_h^{L,-}\asymp
 e^{-({D-2b-m_*})}\rho_{{D-2b}}(100m_*)\asymp e^{-({D-2b-m_*})}
 \qquad(b_0\le b\le D/4).
 \end{gathered}
\end{equation}
The two-sided lower-family estimates also hold with either fixed
choice of polynomial kernel sign. All constants depend only on
the fixed choices and are uniform in $T,\delta,y,b,k,u,h,\lambda$
in the stated ranges.
}
\end{proposition}

\begin{proposition}[{Second moment and Decoupling}]
\label{prop:chosen-weight-pairs}
{
Use the two terminal-weight rows of \eqref{eq:common-corridor}, with local
indices $m_*,\ldots,N$. Take $j_*=\lfloor\log(\delta/|h-h'|)\rfloor$,
with $j_*=+\infty$ when $h=h'$, and put
\[
 t=\min\{N,\max\{m_*,j_*-\underline{b}+\ell_0\}\},\quad
 k=t-m_*,\quad \ell=N-t,\quad p=e^{-N}\rho_s(v).
\]
The lag $\ell_0$ is that of Lemma~\ref{lem:v2-postbranch}.
For $W_h^{L,+}$ take $\underline{b}=0$, $s=D$, $c=b_0$ and $v=y$.
For $W_h^{L,-}$ take $s=D-2b$, $c=m_*$ and $v=100m_*$, and
take $h,h'$ in the same $I_{\ell',b}$. In either case, writing
$W_h$ for the indicated weight, we have
\begin{equation}\label{eq:general-raw-pair}
 \mathbb E(W_hW_{h'})\ll
 \begin{cases}
 p^2,&t=m_*,\\
 p e^{-\ell}\big((N-m_*)/(k\ell)\big)^{3/2},&m_*<t<N,\\
 p,&t=N .
 \end{cases}
\end{equation}
Either fixed kernel sign is permitted.
}
\end{proposition}
\begin{proposition}[Weighted omitted-prefix tails]
\label{prop:weighted-prefix-loss}
Let $W_h^\pm=W^\pm(\tau+h)$ be a weight in
\eqref{eq:weight-class} satisfying
Condition~\ref{con:weight-condition}, with component bound
$R\le T^\theta$. Fix an integer
$1\le\beta\le D/4+m_*$ and a deterministic
$|h|\le\delta/2$, and put
\begin{equation}
    \label{eq:omitted-prefix-definition}
     B_{\beta,h}
 :=S_{\lfloor a\rfloor+\beta}(h)-\mathcal C_{\tau,\delta}.
\end{equation}
Assume that every component of $W_h^\pm$ uses only primes
$p>T_{\lfloor a\rfloor+\beta}$. For every integer $Q\ge1$ satisfying $R T_{\lfloor a\rfloor+\beta}^{2Q}\le T^{1/4},$
and every $z>0$, we have
\begin{equation}\label{eq:raw-prefix-loss}
 \mathbb E\left[
 W_h^\pm1_{\{B_{\beta,h}<-z\}}
 \right]
 \le
 C\left(\frac{C\sqrt{Q(\beta+1)}}{z}\right)^{2Q}
 \mathbb EW_h^\pm.
\end{equation}
The constants depend only on the fixed choices and are uniform
in $T,\delta,\beta,h,Q,z$ and the weight coefficients.
\end{proposition}

\begin{proof}
We will apply Proposition~\ref{prop:general-weight-auxiliary}, with $\mathcal B(t):=B_{\beta,h}(t)$ and $\mathcal{A}=1$. Its squared coefficient sum, by Merten's theorem, satisfies $V_{\mathcal B}\le C(\beta+1)$. Since The prime support of $\mathcal B$ is contained in $p\le T_{\lfloor a\rfloor+\beta}$, so it is disjoint from
the prime support of every component of $W_h^\pm$. The bound for reduced numerators and denominators of $\mathcal B$ are at most $T_{\lfloor a\rfloor+\beta}^2$, and Proposition \ref{prop:corridor-admissibility} confirms that $RR_{\mathcal A}^qR_{\mathcal B}^Q\le T^{1/4}$. Proposition~\ref{prop:general-weight-auxiliary} then gives $\mathbb E\left[
 W_h^\pm|B_{\beta,h}|^{2Q}
 \right]
\le
 C\left(CQ(\beta+1)\right)^Q
 \mathbb EW_h^\pm.$ Since $W_h^\pm\ge0$, the pointwise inequality
\[
 W_h^\pm1_{\{B_{\beta,h}<-z\}}
 \le z^{-2Q}W_h^\pm|B_{\beta,h}|^{2Q}
\]
now gives \eqref{eq:raw-prefix-loss}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:lower-corridor-moments}]
First consider the right tail weights, with $m=m_*$, $N=D-b_0$ and $ |\mathcal H_R|=e^N+O(1)$. Equation~\eqref{eq:general-raw-first} gives, uniformly for $h\in\mathcal H_R$, we have $ \mathbb EW_h^{L,+}\asymp e^{-N}\rho_D(y)$. Hence,

\[
 \mathbb EZ_R(y)
 =\sum_{h\in\mathcal H_R}\mathbb EW_h^{L,+}
 \asymp |\mathcal H_R|e^{-N}\rho_D(y)\asymp\rho_D(y).
\]
{
Fix $h$ in either witness mesh and restrict $h'$ to the same interval.
A shell at $m_*<t<N$ contains $O(e^{N-t})$ points, since its
length is $O(\delta e^{-\underline{b}-t})$ and its spacing is $\delta e^{-\underline{b}-N}$.
There are $O(1)$ partners at $t=N$ and $O(e^N)$ at $t=m_*$.
By \eqref{eq:general-raw-pair} and $e^Np=\rho_s(v)\ll1$, the sum over $h'$
is bounded by
\[
 Cp\left(1+\sum_{k=1}^{N-m_*-1}
 \left(\frac{N-m_*}{k(N-m_*-k)}\right)^{3/2}\right)\ll p .
\]
The sum is bounded by splitting at $(N-m_*)/2$. Summing over $h$ gives
$\mathbb E Z_R(y)^2\ll\rho_D(y)$ on the right and
$\mathbb E Z_\ell^2\le E_0$ in each left interval.
}
It remains to control the cross terms. For $\ell\ne\ell'$, $h\in\mathcal H_{\ell,b}$ and $h'\in\mathcal H_{\ell',b}$, we have $ |h-h'|>>\delta e^{-{(b+m_*)}/2}$. Hence, we apply
\eqref{eq:general-raw-far} with $b_f={b+m_*}$. Summing it over $h\in\mathcal H_{\ell,b}$ and $h'\in\mathcal H_{\ell',b}$ gives
\[
 \mathbb E[Z_\ell Z_{\ell'}]
 \le(1+CT^{4\theta-1})(1+Ce^{-{(b+m_*)/4}})
       \mathbb EZ_\ell\mathbb EZ_{\ell'}.
\]
Equation \eqref{eq:general-raw-first} gives $ \mathbb EW_h^{L,-} \asymp e^{-({D-2b-m_*})}$. The last comparison is uniform in $b$, since ${D-2b}\ge D/2$ and $m_*$ is fixed. In particular,
\[
 {e_0}\le\mu_\ell:=\mathbb EZ_\ell
 =\sum_{h\in\mathcal H_{\ell,b}}\mathbb EW_h^{L,-}
 \le {E_0}.
\]
Since $\mu=\sum_{\ell<K}\mu_\ell\ge {e_0}K$, expanding $Z_L^2$ now yields
 \begin{align*}
 \frac{\mathbb EZ_L^2}{\mu^2}
 =
 \frac{
 \sum_{\ell<K}\mathbb EZ_\ell^2+
 \sum_{\substack{\ell\neq \ell'<K}}
       \mathbb E[Z_\ell Z_{\ell'}]
 }{\mu^2}&\le
 \frac{{E_0}K}{{e_0}^2K^2}
 +(1+CT^{4\theta-1})(1+Ce^{-{(b+m_*)/4}})
 \frac{
 \sum_{\substack{\ell\ne\ell'<K}}
       \mu_\ell\mu_{\ell'}
 }{\mu^2}\\
 &\le(1+CT^{-{1/4}})(1+Ce^{-{b/4}}).
 \end{align*}
Here we have used $K\asymp e^{b/2}$, ${b+m_*}\ge b$, and $T^{4\theta-1}\le T^{-3/4}$. This concludes the proof.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:corridor-retention}]
The prime supports for all $W_h^{L,+}(v)$ and $W_h^{L,-}$ are disjoint from those of
$B_{m_*,h}$ and $B_{b+m_*,h}$, respectively. {Proposition~\ref{prop:corridor-admissibility} verifies the condition needed for \eqref{eq:raw-prefix-loss} and Lemma~\ref{lem:v2-leakage}.} For the weights for the right tail lower bound, apply \eqref{eq:raw-prefix-loss} with $Q=1$ and $z=m_*$:
\begin{equation}\label{eq:plus-first-bound}
     \mathbb E\left[
 W_h^{L,+}(v)1_{\{B_{m_*,h}<-m_*\}}
 \right]
 \le \frac{C(m_*+1)}{m_*^2}\mathbb EW_h^{L,+}(v)
 \le \frac{C}{m_*}\mathbb EW_h^{L,+}(v).
\end{equation}
Since $r_{\mathrm{min}}\ge m_*$ for the right tail lower bound weights and $r_{\mathrm{min}}={b+m_*}$ for the left tail weights, Lemma~\ref{lem:v2-leakage} gives
\begin{equation}
     \mathbb E\left[
 W_h^{L,+}(v)
 1_{\left(\mathcal C_h^{L,+,\mathrm{out}}(v)\right)^c}
 \right]
 \le Ce^{-cm_*^{36}}\mathbb EW_h^{L,+}(v),\quad \mathbb E\left[
 W_h^{L,-}
 1_{\left(\mathcal C_h^{L,-,\mathrm{out}}(b)\right)^c}
 \right]
 \le Ce^{-c{(b+m_*)}^{36}}
       \mathbb EW_h^{L,-}.\label{eq:pm-third-bound}
\end{equation}
Increase $m_*$ necessarily so that $C/m_*\le 1/24$ and $Ce^{-cm_*^{36}}\le{1/{24}}$. {
Apply Proposition~\ref{prop:supercritical-same-height-residual}
with $j=n-b_0$, $r=b_0$ and $z=(K_0+1)b_0$. The support of
$W_h^{L,+}$ lies below $T_{n-b_0}$, and $z\le4b_0^2$. Thus
\begin{equation}\label{eq:pm-second-bound}
 \mathbb E\!\left[W_h^{L,+}(v)
    1_{\{|\mathcal L_\tau(h)-S_{n-b_0}(h)|>(K_0+1)b_0\}}\right]
 \le Ce^{-2.001(K_0+1)b_0}\mathbb EW_h^{L,+}(v).
\end{equation}
By the definition of $\mathcal B_R(v)$,
\begin{align*}
 Z_R(v)1_{\mathcal B_R(v)^c}
 &\le \sum_{h\in\mathcal H_R} W_h^{L,+}(v)\left(
 1_{(\mathcal C_h^{L,+,\mathrm{out}}(v))^c}
 +1_{\{B_{m_*,h}<-m_*\}}\right.\\
 &\hspace{37mm}\left.{}+
 1_{\{|\mathcal L_\tau(h)-S_{n-b_0}(h)|>(K_0+1)b_0\}}\right).
\end{align*}
Apply \eqref{eq:plus-first-bound}, \eqref{eq:pm-third-bound}
and \eqref{eq:pm-second-bound} to the sum over $h$ to obtain
\[
 \frac{\mathbb E[Z_R(v)1_{\mathcal B_R(v)^c}]}{\mathbb EZ_R(v)}
 \le C\big(m_*^{-1}+e^{-cm_*^{36}}+e^{-2.001(K_0+1)b_0}\big)\le\tfrac18.
\]
}
\end{proof}

\subsection{{Properties of Our Chosen Weights}}
\label{sec:chosen-weight-properties}

\begin{proposition}[{Auxiliary moments for the chosen weights}]
\label{prop:chosen-weight-auxiliary}
{
Use the three corridor families and parameter ranges of
Proposition~\ref{prop:general-weight-estimates}.
Let $\mathcal A,\mathcal B,q,Q,V_{\mathcal A},V_{\mathcal B},
\Lambda,R_{\mathcal A},R_{\mathcal B}$ be as in
Proposition~\ref{prop:general-weight-auxiliary}, with their prime
supports and that of $W_h^\pm$ pairwise disjoint. Assume
$RR_{\mathcal A}^qR_{\mathcal B}^Q\le T^{1/4}$ and $0<H\le2$.
Then, with $\rho=R_D(y;\lambda)$ for the upper weights,
\begin{equation}\label{eq:general-raw-auxiliary}
 \begin{aligned}
 &\max\left\{\mathbb E[|\mathcal A(\tau)|^{2q}|\mathcal B(\tau+h)|^{2Q}W_h^\pm],
 \frac{
 \mathbb E\left[|\mathcal A(\tau)|^{2q}
 \sup_{|h|\le H}|\mathcal B(\tau+h)|^{2Q}W_h^\pm\right]
 }{1+H\log(RR_{\mathcal B}^Q)}\right\}\\
 &\qquad\le C\Lambda
 \begin{cases}
 e^{-N}\rho_D(y),&W_h^\pm=W_h^{L,+}(y),\\
 e^{-({D-2b-m_*})}\rho_{{D-2b}}(100m_*),&W_h^\pm=W_h^{L,-},\\
 e^{-D}\rho\,{(D/k)^{3/2}}b_k^U(u)
 \exp\left(\lambda(H^U-u)-\frac{\lambda^2(D-k)}4\right),
 &W_h^\pm=W_{k,u}^U(\tau+h).
 \end{cases}
 \end{aligned}
\end{equation}
All constants depend only on the fixed choices and are uniform
in the stated parameters.
}
\end{proposition}

{
\subsection{The mixed moment for separated groups}\label{sec:group-moment-proof}
\begin{proof}[Proof of Proposition~\ref{prop:group-left}]
By the single-window first and second moments in the proof of
Proposition~\ref{prop:lower-corridor-moments},
$\mathbb EZ_\ell\asymp1$ and $\mathbb EZ_\ell^2\ll1$ for
$Z_\ell=\sum_{h\in\mathcal H_{\ell,b}}W_h^{L,-}$. If $\ell\ne\ell'$,
the distance between their windows exceeds $\delta e^{-(b+m_*)/2}$.
Here the effective initial and final indices of the weights are $b+m_*$
and $D-(b+m_*)$, so \eqref{eq:general-raw-far} applies with $b_f=b+m_*$.
For $N_i$ windows in group $i$ this gives
\[
 \operatorname{Var} Z_i\le
 \sum_{\ell:\,\mathcal H_{\ell,b}\subset\mathcal H_i}\mathbb EZ_\ell^2+
 C(e^{-(b+m_*)/4}+T^{4\theta-1})\mu_i^2
 \ll N_i+(e^{-b/4}+T^{-1/4})\mu_i^2 .
\]
Consequently
\begin{equation}\label{eq:left-group-variance}
 \mu_i\asymp N_i,\qquad
 \mathbb E\left(1-Z_i/\mu_i\right)^2
 \ll N_i^{-1}+e^{-b/4}+T^{-1/4}\ll e^{-c_0b}.
\end{equation}
The first powers in $D_{J,h}$ use only primes above $T_J$, disjoint from
$W_h^{L,-}$. Its variance on the prime torus is
\[
 \frac12\sum_{T_J<p\le\exp H_J}
     \frac{|\widehat\kappa(\log p/H_J)|^2}{p}
 \asymp\log(H_J/e^J)\asymp\log b .
\]
Indeed $\widehat\kappa$ has bounded variation, vanishes off $[-1,1]$,
and is bounded away from zero near zero. By independence over primes
and Hoeffding's inequality,
$\mathbb E_{\mathbb T}|D_{J,h}|^{2b}\le(Cb\log b)^b$.

We compare the joint increments and terminal sums with centered Gaussian
vectors having their exact Steinhaus covariances, independently in each
prime block, and denote expectation for these vectors by $\mathbb E_G$.
Expansion of \eqref{eq:pc-weight} in a term of
$\prod_{i\in A}\widetilde R_i$ selects at most two sites per group in
each block $j_0<j\le J$ and at most one in the block above $T_J$.
Each positive term, before the signs from expanding $(1-Z_i/\mu_i)^2$
are inserted, is a product of polynomial squares. For its polynomial
before squaring the degrees in these blocks are respectively at most
\[
 2b\,r_{j-\lfloor a\rfloor}^{400},\qquad b^2 .
\]
Put $u=e^{j-1}$, $s=j-j_0-1$. For two distinct sites in one
group use the coordinates
\[
 X_j(h),\qquad
 (X_j(h')-X_j(h))/\min(1,u|h'-h|).
\]
For coincident sites use only $X_j(h)$. The covariance on each group in
these coordinates has eigenvalues between two absolute positive constants.
Indeed, with $t=u(h'-h)$ the two first-harmonic variances of the sum
and the difference are comparable, respectively, to
\[
 \int_1^e (1+\cos(tv))\frac{dv}{v}\asymp1,\qquad
 \int_1^e (1-\cos(tv))\frac{dv}{v}\asymp\min(1,t^2).
\]
For $|t|\le1$, apply partial summation to
$(1-\cos(tv))/t^2$, bounded with bounded derivative. For $|t|>1$
the derivatives are $O(1+u)$, and the prime number theorem incurs an
error $O((1+u)^2e^{-c\sqrt u})$. The second-harmonic variances are
bounded in the same normalized coordinates. Write $X=X_j(h)$ and $X'=X_j(h')$. The two individual
variances are equal, whence
\[
 \det\operatorname{Cov}\!\left(X,\frac{X'-X}{\min(1,|t|)}\right)
   =\frac{\operatorname{Var}(X+X')\operatorname{Var}(X-X')}
          {4\min(1,t^2)}\gg1 .
\]
The trace in the same coordinates is $O(1)$.

Across distinct groups all the covariances in these coordinates are
\[
 O\bigl(b/(u\delta)+(1+u)^2e^{-c\sqrt u}\bigr)=O(be^{-b-s}).
\]
To see this for a normalized small difference, the additional factor
$(e^{itv}-1)/|t|$ and its first derivative are bounded. Expand each large
difference at its endpoints. Integration by parts against
$e^{iu(h-\widetilde h)v}$ now costs $O(1/(u|h-\widetilde h|))$,
where $|h-\widetilde h|\gg\delta/b$. Second harmonics contribute
$O(e^{-u})$. For the block above $T_J$ the first-harmonic covariance is
one half the real part of
\[
 \int_{e^J}^{H_J}e^{i(h-h')v}|\widehat\kappa(v/H_J)|^2\frac{dv}{v}
   +O(e^{-ce^{J/2}}).
\]
The error follows by partial summation, using bounded variation of the
multiplier and integrating $(1+v)^2e^{-c\sqrt v}$ above $e^J$.
After division by the variance, integration by parts bounds this
covariance by $O(be^{-(d-b-m_*)})$.

For a selected tuple, replace the covariance between any two different
groups by $z$ times that covariance, and denote the Gaussian expectations
computed by Wick's formula by $\mathbb E_z$. Thus $\mathbb E_1=\mathbb E_G$.
Whiten each group separately. Each resulting covariance matrix then
has the form $I+zE$, in dimension at most $2b$, with
\[
 \|E\|_{\rm op}\ll
 \begin{cases}b^2e^{-b-s},&j_0<j\le J,\\
 b^2e^{-(d-b-m_*)},&T_J<p\le e^{H_J}.
 \end{cases}
\]
For $|z|\le e^{b/8}$ set $v=e^{b/8}\|E\|_{\rm op}\le1/4$.
In dimension $l$ the absolute complex Gaussian density is at most
$e^{2lv}$ times the real density with covariance $(1+v)I$. This follows
by diagonalizing $E$, since $|1+z\lambda|\ge1-v$ and
$\operatorname{Re}(1+z\lambda)^{-1}\ge(1+v)^{-1}$.
The density represents the Wick polynomial by analytic continuation.
For a polynomial $P$ of degree $t$,
\[
 \|P(\sqrt{1+v}\,G)\|_2\le e^{Cltv}\|P(G)\|_2 .
\]
Indeed on degree at most $t$, $\|x\cdot\nabla\|\le 2lt$ in Gaussian
$L^2$ by the raising and lowering identities for Hermite polynomials.
Exponentiate this operator for time $\tfrac12\log(1+v)$.
Since $r_{j-\lfloor a\rfloor}\le b+m_*+1+s$, the logarithm of the
total comparison factor is bounded by
\[
 Cb^4 e^{-7b/8}\sum_{s\ge0}(1+b+m_*+s)^{400}e^{-s}
   +Cb^5 e^{b/8-(d-b-m_*)}=o(1).
\]
Consequently, for every positive tuple term its integral against the
absolute complex density is at most twice its expectation at $z=0$.

We also need a relative comparison between the Steinhaus and Gaussian
expectations at $z=1$. If $S=\sum_pV_p\in\mathbb R^l$ has independent
centered summands, $\operatorname{Cov}(S)=I$, $|V_p|\le\xi$ and
$\xi l^{3/2}\le c$, then for every polynomial $P$ of degree at most $t$,
\begin{equation}\label{eq:left-relative-hermite}
 \left|\mathbb E|P(S)|^2-\mathbb E|P(G)|^2\right|
 \le\xi\exp\{C(t+l)\log(t+l+2)\}\mathbb E|P(G)|^2.
\end{equation}
For complex $w$ with $|w_i|\le2$,
$\max_p|w\cdot V_p|\le 2\xi\sqrt l$ and
$\sum_p\mathbb E|w\cdot V_p|^2=\|w\|_2^2\le4l$.
Thus both the cubic Taylor remainders and the error in passing to
the logarithm are summable:
\[
 \sum_p\mathbb E|w\cdot V_p|^3\ll\xi l^{3/2},\qquad
 \sum_p(\mathbb E|w\cdot V_p|^2)^2\ll \xi^2 l^2.
\]
In particular $\log\mathbb Ee^{w\cdot S}
 =(w\cdot w)/2+O(\xi l^{3/2})$, with a bilinear dot product.
Apply this at $w=x+y$ on $|x_i|,|y_i|\le1$ to the product of two
Hermite generating functions
$\exp(x\cdot S-x\cdot x/2)\exp(y\cdot S-y\cdot y/2)$.
Its expectation differs from $\exp(x\cdot y)$ by
$O(e^l\xi l^{3/2})$. Cauchy's coefficient estimate bounds each entry
of the difference of the normalized Hermite Gram matrices by
$Ce^l\xi l^{3/2}t!$. There are $\binom{t+l}{l}$ rows and the Gaussian
Gram matrix is the identity. This proves \eqref{eq:left-relative-hermite}.

At $z=1$ the full covariance is uniformly elliptic in the coordinates
above. Whitening the entire tuple gives
$\xi\ll\sqrt b\exp(-e^{j-1}/2)$ in block $j$, and
$\xi\ll\sqrt b\exp(-e^J/2)$ in the terminal block. In the former case
the logarithm of the relative error in \eqref{eq:left-relative-hermite}
is at most
\[
 -ce^{a+b+s}+Cb(1+b+m_*+s)^{400}\log(b(b+m_*+s+2)).
\]
In the terminal block it is at most $-ce^J+Cb^2\log(b+2)$.
The sum of the relative errors is therefore $O(\exp(-c'e^b))$.
Independence over prime blocks yields the same relative comparison for
each positive tuple term, uniformly in its bin labels and sites.
For the height average, the logarithms of the largest reduced numerator
and denominator in a component, divided by $L$, are at most
\[
 \frac{Cb}{L}\left(\sum_{j_0<j\le J}r_{j-\lfloor a\rfloor}^{400}e^j+
 bH_J\right)
 \ll b\big((b+m_*)^{400}+b(b+m_*)^{500}\big)e^{-(b+m_*)}.
\]
Here $r_{J-s-\lfloor a\rfloor}\le b+m_*+s$. Thus
\eqref{eq:rational-mean-value} gives relative error $O(T^{-1/4})$ for
a component square, including products of the $\widetilde R_i$ by
their sum-of-squares representation.

In particular $\mathbb E_G Z_i/\mu_i=1+O(e^{-c'e^b}+T^{-1/4})$, and
comparison of $Z_i^2$ and \eqref{eq:left-group-variance} gives
$\mathbb E_G(1-Z_i/\mu_i)^2\ll e^{-c_1b}$.
By independence of the terminal block,
\[
 m_i:=\mathbb E_G\widetilde R_i
 \ll e^{-c_1b}+(Cb\log b/B^2)^b\ll e^{-c_2b}.
\]
Set $Q_i=\widetilde R_i-m_i$. In
$F_A(z)=\mathbb E_z\prod_{i\in A}Q_i$ every nonzero Wick term after
summing the internal contractions must touch every group by at least
one cross-group contraction. An untouched group contributes
$\mathbb E_G Q_i=0$. Thus $z^{\lceil|A|/2\rceil}$ divides $F_A(z)$.
Taking absolute values of the coefficients in the expansion of $Q_i$
into positive tuple terms gives a sum bounded by
\[
 1+m_i+2Z_i/\mu_i+Z_i^2/\mu_i^2+
 2\mu_i^{-1}\sum_{h\in\mathcal H_i}W_h^{L,-}|8D_{J,h}/B|^{2b}.
\]
Its one-group Gaussian expectation is $O(1)$. The absolute-density
comparison on $|z|=e^{b/8}$ and independence at $z=0$ therefore give
$\sup|F_A(z)|\le 2C^{|A|}$. The maximum principle yields
\[
 |F_A(1)|\le 2C^{|A|}e^{-(b/8)\lceil|A|/2\rceil}.
\]
Expanding $\prod_{i\in A}(m_i+Q_i)$ gives
$\mathbb E_G\prod_{i\in A}\widetilde R_i\le (Ce^{-cb})^{|A|}$.
At $z=1$ the same density comparison bounds the total Gaussian mass
of the absolute tuple terms by $O(C^{|A|})$. Hence the combined torus
and height comparison error is $O(C^{|A|}(e^{-c'e^b}+T^{-1/4}))$,
which is $O(e^{-10b^2})$ since $b\le n/4$. This proves
\eqref{eq:left-group-moment}.
\end{proof}
}

\section{Steinhaus models and Branching Random Walk}
\label{sec:model-preliminaries}
In this section, we will transfer the raw prime models introduced before into their \emph{Steinhaus models}. Let $(U_p)_{p\text{ prime}}$ be a sequence of independent random variables, each uniformly distributed on the unit circle. They are referred to as the \emph{Steinhaus} random variables. The joint probability measure associated with $(U_p)_{p\text{ prime}}$ will be denoted by $\mathbb{P}_{\mathbb{T}}$ and expectation taken under this measure will be denoted by $\mathbb{E}_{\mathbb{T}}$. For a positive
rational $q$ put $U(q)=\prod_pU_p^{v_p(q)}$. For a \emph{Laurant polynomial} $ F(\tau):=\sum_{q\in\mathbb Q_{>0}}c(q)q^{-i\tau}$ with coefficients $c(q)$ lies in a complex Hilbert space $\mathfrak H$, its \emph{Steinhaus model} is $F(U):=\sum_{q\in\mathbb Q_{>0}}c(q)U(q)$. We consider the Hilbert space
\[
 \left\{
 \sum_{q\in\mathbb Q_{>0}}c(q)U(q):
 c(q)\in\mathfrak H,
 \sum_{q\in\mathbb Q_{>0}}\|c(q)\|_{\mathfrak H}^2<\infty
 \right\}
\]
which is the completion of the space of Steinhaus models of Laurant polynomials with coefficients in $\mathfrak H$ under the \emph{Steinhaus norm}
\[
 \left\|\sum_{q\in\mathbb Q_{>0}}c(q)U(q)\right\|_{\mathbb T}
 :=
 \left(
 \mathbb E_{\mathbb T}
 \left\|\sum_{q\in\mathbb Q_{>0}}c(q)U(q)\right\|_{\mathfrak H}^2
 \right)^{1/2}
 =
 \left(
 \sum_{q\in\mathbb Q_{>0}}\|c(q)\|_{\mathfrak H}^2
 \right)^{1/2}
\] induced from the inner product $$\left\langle \sum_{q \in \mathbb{Q}_{>0}} c(q) U(q), \sum_{q \in \mathbb{Q}_{>0}} d(q) U(q)\right\rangle_{\mathbb{T}}:=\mathbb{E}_{\mathbb{T}}\left\langle \sum_{q \in \mathbb{Q}_{>0}} c(q) U(q), \sum_{q \in \mathbb{Q}_{>0}} d(q) U(q)\right\rangle_{\mathfrak{H}}=\sum_{q \in \mathbb{Q}_{>0}}\langle c(q), d(q)\rangle_{\mathfrak{H}}.$$
We take $\mathfrak H=\mathbb C$ unless specified otherwise. For the raw polynomial $\sum_{q\in\mathbb Q_{>0}}c(q)q^{-i\tau}$, we also write its Steinhaus norm as \[
  \left\|\sum_{q\in\mathbb Q_{>0}}c(q)q^{-i\tau}\right\|_{\mathbb T}:=\left\|\sum_{q\in\mathbb Q_{>0}}c(q)U(q)\right\|_{\mathbb T}.
\] The Steinhaus model corresponding to \eqref{eq:prime-path} are
\[
 \mathsf S_k(h)=\operatorname{Im}\sum_{p\le T_k}
 \left(\frac{U_pp^{-ih}}{\sqrt p}+\frac{U_p^2p^{-2ih}}{2p}\right)
 \quad(k\ge0),\qquad
 \mathsf X_j(h)=\mathsf S_j(h)-\mathsf S_{j-1}(h)\quad(j\ge1).
\]
We also write, for $k\ge{0}$, $ \mathsf Y_k(h)=\mathsf S_{\lfloor a\rfloor+k}(h)-\mathsf S_a(h)$. For any real number $p>1$ we also define the $p^{\mathrm{th}}$ Steinhaus norm $ \|F\|_{p,\mathbb T}:=(\mathbb E_{\mathbb T}|F|^p)^{1/p}$. Write $\xi=a-\lfloor a\rfloor\in[0,1)$.
Hoeffding's inequality \cite[(4.16)]{Hoeffding1963}, applied prime by prime, gives, for integers $q,j,m\ge1$,
\begin{equation}\label{eq:probability-subgaussian}
 \begin{aligned}
 \|\mathsf X_j(h)\|_{2q,\mathbb T}\le C\sqrt q,\qquad \|\mathsf Y_m(h)\|_{2q,\mathbb T}\le C\sqrt{qm}.
 \end{aligned}
\end{equation}
A simple moment computation, then using Mertens' estimate gives, uniformly in $a\ge0$, $j\ge1$, deterministic $h$, and real $s$ in a fixed bounded interval,
\begin{equation}\label{eq:pc-initial-mgf}
 \log\mathbb E_{\mathbb T}e^{s\mathsf Y_j(h)}
       =\frac{(j-\xi)s^2}{4}+O_s(1).
\end{equation}
The polynomial weights introduced in Section \ref{sec:weights} also have their corresponding Steinhaus model. A Laurent polynomial and its steinhaus model have the forms
\begin{equation}\label{eq:torus-polynomial}
 \mathcal D(u):=\sum_{\substack{r,s\le R\\(r,s)=1}}
 d(r,s)(r/s)^{-iu},\qquad
 \mathcal D(U):=\sum_{\substack{r,s\le R\\(r,s)=1}}d(r,s)U(r/s),
 \qquad
 \|\mathcal D\|_{\mathbb T}^2:=\sum_{r,s}|d(r,s)|^2 .
\end{equation}
The corresponding Steinhaus models for the weights introduced in Section \ref{subsec:introduction-of-weight} are
\begin{gather}
 \mathcal D_a(U;h):=\sum_{\substack{r,s\le T^\theta\\(r,s)=1}}
 d_a(r,s)(r/s)^{-ih}U(r/s),\qquad
 W(U;h):=\sum_{a=1}^{A_W}|\mathcal D_a(U;h)|^2
\end{gather}
with the convention that $W(U):=W(U;0)$. For $1\le p<\infty$, we use the normalized weighted norms
\begin{align}
 \|F\|_{p,W}=\left(\frac{\mathbb E[W(\tau)|F|^p]}
                                {\mathbb E W(\tau)}\right)^{1/p},\qquad 
 \|F\|_{p,W,\mathbb T}=\left(
        \frac{\mathbb E_{\mathbb T}[W(U)|F(U)|^p]}
             {\mathbb E_{\mathbb T}W(U)}\right)^{1/p}.\label{eq:weighted-norms}
\end{align}

\begin{proposition}[Raw-to-Steinhaus transfer for weights]
\label{prop:polynomial-model-transfer}
Let $W^\pm_h(\tau)=\sum_\alpha|\mathcal D_\alpha(\tau+h)|^2$,
where each component has reduced numerators and denominators at
most $R$, and put
$W^\pm_h(U)=\sum_\alpha|\mathcal D_\alpha(U;h)|^2$.
Let $G$ be a finite Laurent polynomial with reduced numerators and denominators bound $M$. For deterministic $h_1,\ldots,h_\ell$ and $\ell=1,2$,
\begin{equation}\label{eq:general-model-transfer}
\begin{aligned}
 \mathbb E\!\left[|G(\tau)|^2
             \prod_{\nu=1}^\ell W^\pm_{h_\nu}(\tau)\right]\le\left(1+C\frac{M^2R^{2\ell}}T\right)
 \mathbb E_{\mathbb T}\!\left[|G(U)|^2
             \prod_{\nu=1}^\ell W^\pm_{h_\nu}(U)\right].
\end{aligned}
\end{equation}
The left-hand side is also at least $1-CM^2R^{2\ell}/T$
times the same Steinhaus expectation. If further $G$ has prime support disjoint from every $\mathcal D_\alpha$, then, uniformly for $0<H\le2$,
\begin{equation}\label{eq:general-spatial-model-transfer}
\begin{aligned}
 \mathbb E\!\left[|G(\tau)|^2
       \sup_{|h|\le H}W^\pm_h(\tau)\right]\le C(1+H\log R)
       \left(1+\frac{(RM)^2}T\right)
       \|G\|_{\mathbb T}^2\mathbb E_{\mathbb T}W^\pm_0.
\end{aligned}
\end{equation}
All errors are uniform in the numbers and coefficients of components
and in the heights.
\end{proposition}

\begin{proof}
Expanding the product over $W_{h_\nu}^\pm$ by $W^\pm_h(\tau)=\sum_\alpha|\mathcal D_\alpha(\tau+h)|^2$. Each complete component has frequency bound $MR^\ell$.
Apply \eqref{eq:rational-mean-value} to each square and sum the relative errors. Equation \eqref{eq:general-spatial-model-transfer} follows from Lemma~\ref{lem:laurent-spatial-maximum}.
\end{proof}

\begin{proposition}[Splitting, Steinhaus version]
\label{prop:steinhaus-weight-auxiliary}
Use the hypotheses and notation of
Proposition~\ref{prop:steinhaus-weight-estimates}.
For the auxiliary estimate, $W^\pm_h(U)$ may be any finite sum of
squares. Let $\mathcal A,\mathcal B,q,Q,V_{\mathcal A},
V_{\mathcal B},\Lambda$ be as in
Proposition~\ref{prop:general-weight-auxiliary}, with the three
prime supports pairwise disjoint. Then
\[
 \mathbb E_{\mathbb T}
 [|\mathcal A(U)|^{2q}|\mathcal B(U;h)|^{2Q}W^\pm_h(U)]
 \le\Lambda\mathbb E_{\mathbb T}W^\pm_h(U)=\Lambda\mathbb E_{\mathbb T}W^\pm_0(U)
 \qquad(q,Q\in\mathbb Z_{\ge0}).
\]
\end{proposition}

\begin{proof}
For $q\ge1$, a direct moment computation gives $\|\mathcal A\|_{2q,\mathbb T}\le C\sqrt{(1+q)V_{\mathcal A}},$ and similarly for $\mathcal B$ when $Q\ge1$. Disjointness of the three prime supports yields the proposition.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:upper-initial-failures} and \eqref{eq:raw-coarse-moments}]
For the coarse polynomial in \eqref{eq:coarse-derivative-detector}, put
\begin{equation}\label{eq:model-coarse-moments}
 M_q=\mathbb E_{\mathbb T}|\mathcal F_s(U)|^{2q}
 \le(C(1+q))^q.
\end{equation}
{
Put $a_0=\lfloor a\rfloor+m_*$. Both detectors have coefficient square
sum $O_{m_*}(1)$ and numerator and denominator bound $T_{a_0}^{2q}$
after raising to the $q$th power. Thus \eqref{eq:model-coarse-moments}
holds for both by prime independence and the subgaussian moment bound;
$2q\log T_{a_0}/L\ll d^2 e^{m_*-d}$ permits height transfer.
For $m\le j<2m$ use $U_j^U\ge y$, $y/j\ge50$. For
$m\le j\le j_0$ use $L_j^U\le-(A-4)j$, since $U_N/N\le4$.
This gives the pointwise bound
\begin{equation}\label{eq:F-B-init-reduction-upper}
 1_{\mathcal B_{\rm init}}\le
 \sum_{m\le j<2m}1_{\{\sup_{|h|\le2\delta}|Y_j(h)-Y_{m_*}(h)|>y\}}
 +\sum_{m\le j\le j_0}1_{\{\sup_{|h|\le2\delta}|Y_j(h)-Y_{m_*}(h)|>(A-4)j\}} .
\end{equation}
Prime independence and \eqref{eq:pc-initial-mgf} give
$\log\mathbb E_{\mathbb T}e^{u(\mathsf Y_j-\mathsf Y_{m_*})}
 =(j-m_*)u^2/4+O_u(1)$. For $z/j$ in a fixed compact subset of $(0,\infty)$,
take $Q=\lfloor z^2/j\rfloor$. Positivity of the even terms of
$\cosh(2\sqrt{Q/j}(\mathsf Y_j-\mathsf Y_{m_*}))$ and Stirling give
\begin{equation}\label{eq:paper-initial-moment}
 z^{-2Q}\mathbb E_{\mathbb T}|\mathsf Y_j-\mathsf Y_{m_*}|^{2Q}
 \ll \sqrt{1+j}\, e^{-z^2/j}.
\end{equation}
For $j\le D/2$, the log length of the product with the coarse detector,
divided by $L$, is $O(De^{-D/2}+d^2 e^{m_*-d})$.
Proposition~\ref{prop:polynomial-model-transfer} and disjoint prime supports
therefore give
\begin{equation}\label{eq:paper-initial-natural}
 \mathbb E[|\mathcal F_s|^{2q}
 1_{\{\sup_{|h|\le2\delta}|Y_j(h)-Y_{m_*}(h)|>z\}}]
 \ll (C(1+q))^q e^j j^2 e^{-z^2/j}.
\end{equation}
Taking $z=y$ and $z=(A-4)j$ in the respective ranges gives
$O((C(1+q))^q e^{-10y})$. This is $O((C(1+q))^q\rho)$ since
$D(1-\lambda\alpha+\lambda^2/4)\ge D(1-\alpha^2)
=\tfrac32\log D+O(1)$.
}
\end{proof}

\subsection{Comparison with Gaussian branching Random Walk}
\label{sec:moment-transfer}
In the later sections, following \cite{ABRI,ABRII}, we will model $\mathsf S_j$ by Gaussian random walks. This is due to the fact that, the similar moment estimations of \eqref{eq:probability-subgaussian} hold when any subset of the prime summands is replaced by centered Gaussian vectors with matching covariances.

For a deterministic $x$ and a variance profile
${\boldsymbol{\sigma}}=({\sigma_i})_{m<i\le N}$ with ${\sigma_i}>0$, let
$\mathbb P_{x,{\boldsymbol{\sigma}}}$ denote the law of
\[
 G_m=x,\qquad G_j=x+\sum_{m<i\le j}g_i,\qquad
 g_i\sim N(0,{\sigma_i})\quad\hbox{independently}.
\]
Write $\mathbb E_{x,{\boldsymbol{\sigma}}}$ for the corresponding expectation and
$\mathbb P_{{\boldsymbol{\sigma}}}=\mathbb P_{0,{\boldsymbol{\sigma}}}$,
$\mathbb E_{{\boldsymbol{\sigma}}}=\mathbb E_{0,{\boldsymbol{\sigma}}}$.
For a walk started at another index, the same notation uses the
variance entries after that index. In particular, when $m=0$,
write $G_0=x_0$ and ${\Sigma_i}=\sum_{k=1}^i {\sigma_k}$.
The conditional law $\mathbb P_{x_0,{\boldsymbol{\sigma}}}(\,\cdot\mid G_t=x_t)$
is the Gaussian bridge from $x_0$ to $x_t$.
Put
 \begin{equation}\label{eq:covariance-s-rho}
 s_j^2:=\sum_{p\in I_j}\left(\frac1{2p}+\frac1{8p^2}\right),\quad
 \rho_j(h,h'):=\frac12\sum_{p\in I_j}\frac{\cos((h-h')\log p)}p
       +\frac18\sum_{p\in I_j}\frac{\cos(2(h-h')\log p)}{p^2}.
 \end{equation}
With the buffers $B,\eta_i$ defined after Lemma~\ref{lem:v2-leakage}, define
\begin{equation}\label{eq:general-gaussian-event}
\begin{aligned}
 \mathcal C_G^\pm
 := {}&
 \left(\bigcap_{i=m+1}^{N}
       \{g_i\in J_i^{\pm\eta_i}\}\right)
 \cap
 \left(\bigcap_{j\in\mathcal K}
       \{L_j\mp B\le G_j\le U_j\pm B\}\right)\\
 &\cap\{G_N\in J^{\pm B}\}
 \cap\{\sigma=0\ \text{or}\ G_m\in J_m^{\pm\eta_m}\}.
\end{aligned}
\end{equation}

Let $\mathsf g_j(h)$ be centered Gaussian fields, independent between prime blocks, with
\[
 \mathbb E\mathsf g_j(h)\mathsf g_j(h')=\rho_j(h,h').
\]
Thus $\mathsf g_j$ has the covariance of $\mathsf X_j$, and
$\mathbb E\mathsf g_j(h)^2=s_j^2$.
For the paths after time $m$, the matching Gaussian walk is
\[
 g_k=\mathsf g_{\lfloor a\rfloor+k}(h),\qquad
\sigma_k=s_{\lfloor a\rfloor+k}^2\qquad(k>m).
\]
The initial coordinate {$\widetilde{\mathsf X}_m=\mathsf Y_m-\mathsf Y_{m_*}$} is kept exact; only
the later complete prime blocks are compared with Gaussian
increments. We say that the variance class has a \emph{bounded clock error} if, for fixed positive constants $\sigma_0,C_1$,
\begin{equation}\label{eq:v2-clock-hypothesis}
 \sigma_0\le {\sigma_i}\le\sigma_0^{-1},\qquad
 \left|2\sum_{p<i\le q}{\sigma_i}-(q-p)\right|\le C_1
 \quad(p<q).
\end{equation}

\begin{proposition}[First moments of weights, Steinhaus version]
\label{prop:steinhaus-weight-estimates}\label{prop:model-corridor-estimates}
Let $W^\pm_h(U)=\sum_\alpha|\mathcal D_\alpha(U;h)|^2$ be the
Steinhaus realization of a weight \eqref{eq:pc-weight}. Assume the
radius hypotheses of Section~\ref{sec:indicator-polynomials};
no component-length restriction is imposed.
{Put $\mathbf s^2=(s_{\lfloor a\rfloor+i}^2)_{m<i\le N}$.}
For the fixed kernel sign defining $W^\pm_h$, put
\[
 p_{\mathbb T}^{\pm}({\boldsymbol{\sigma}}{,\sigma})=
 \begin{cases}
 \mathbb P_{0,{\boldsymbol{\sigma}}}(\mathcal C_G^\pm),&\sigma=0,\\
 \displaystyle\sum_{u_m\ \mathrm{retained}}
 \mathbb E_{\mathbb T}
 |\mathcal D_m^\pm({\widetilde{\mathsf X}_m(0)}-u_m)|^2
 \mathbb P_{u_m,{\boldsymbol{\sigma}}}(\mathcal C_G^\pm),&\sigma=1.
 \end{cases}
\]
Here $\mathcal C_G^\pm$ is defined in
\eqref{eq:general-gaussian-event}; the signs on
$p_{\mathbb T}^\pm{(\boldsymbol{\sigma},\sigma)}$ refer to these Gaussian events. Then
\[
 c\,p_{\mathbb T}^-(\mathbf s^2{,\sigma})
 \le\mathbb E_{\mathbb T}W^\pm_h
 \le C\,p_{\mathbb T}^+(\mathbf s^2{,\sigma}).
\]
The constants are uniform under the stated hypotheses.
\end{proposition}

\begin{proposition}[Decoupling at different branching scale, steinhaus version]
\label{prop:steinhaus-weight-pairs}
Use the hypotheses and notation of
Proposition~\ref{prop:steinhaus-weight-estimates}.
{
For either fixed kernel sign and $\sigma=0$, let
$h,h'\in[-\delta/2,\delta/2]$ and put
\[
 \begin{gathered}
 j_*=\left\lfloor\log\frac{\delta}{|h-h'|}\right\rfloor,
 \qquad t=\min\{N,\max(m,j_*+\ell_0)\},\\
\sigma_i=s_{\lfloor a\rfloor+i}^2+
 1_{\{i>t\}}|\rho_{\lfloor a\rfloor+i}(h,h')|,
 \end{gathered}
\]
where $\ell_0$ is sufficiently large and $j_*=+\infty$ when
$h=h'$. For the Gaussian walk started at $G_t=x$, define
\[
 Q_t(x):=\mathbb P_{x,{\boldsymbol{\sigma}}}\left(
 \left(\bigcap_{\substack{j\in\mathcal K\\t\le j\le N}}
 \{L_j-B\le G_j\le U_j+B\}\right)
 \cap\{G_N\in J^{+B}\}
 \right),
\]
where $G_j=x+\sum_{i=t+1}^jg_i$ and the independent increments
have variances ${\sigma_i}$. Thus the constraint at $t$ is included
when prescribed, and increment cutoffs are omitted. We have
}
\begin{equation}\label{eq:large-branching-scale-decoupling}
    \mathbb E_{\mathbb T}[W^{{\pm}}_hW^{{\pm}}_{h'}]
 \le\begin{cases}
 C p_{\mathbb T}^+({\boldsymbol{\sigma}}{,0})\sup_xQ_t(x),&t<N,\\
 C\mathbb E_{\mathbb T}W^{{\pm}}_h,&t=N.
 \end{cases}
\end{equation}
If $m=b_f$, $N=D-b_f$, $r_i=\min\{i,D-i\}$, $J_i=[-{r_i}^2,{r_i}^2]$ and $|h-h'|>\delta e^{-b_f/2}$, then, for any common tuple constraints,
\begin{equation}
    \label{eq:steinhaus-twisted-moment}
    \mathbb E_{\mathbb T}[W^{\pm}_hW^{\pm}_{h'}]
 \le(1+Ce^{-{b_f/4}})
       \mathbb E_{\mathbb T}W^{{\pm}}_h\,
       \mathbb E_{\mathbb T}W^{{\pm}}_{h'}.
\end{equation}
The constants are uniform under the stated hypotheses.
\end{proposition}

{The proofs of Propositions~\ref{prop:steinhaus-weight-estimates}
and~\ref{prop:steinhaus-weight-pairs}} are given in
Section~\ref{sec:polynomial-comparison}, using Gaussian approximations.

\subsection{Estimations on Gaussian branching random walk}
\label{sec:gaussian-estimations}

\begin{proposition}\label{prop:lp-right-first}
{
In either terminal row of \eqref{eq:common-corridor}, start the Gaussian
walk at $G_{m_*}=0$, with variance profile satisfying \eqref{eq:v2-clock-hypothesis}.
Take local depth $s$, terminal time $N=s-c$, terminal interval
$J=[U_N-10,U_N-9]$, and coordinate radii $\varrho_i\ge\min(i,s-i)$.
The one-point Gaussian masses of Proposition~\ref{prop:steinhaus-weight-estimates}
are
\[
 p_{\mathbb T}^{L,\pm}(\boldsymbol\sigma,0)
 =\mathbb P_{0,\boldsymbol\sigma}\left\{
 \begin{array}{l}
 |g_i|\le\varrho_i^2\pm\eta_i\quad(m_*<i\le N),\\
 L_i\mp B\le G_i\le U_i\pm B\quad(m_*\le i\le N),\\
 G_N\in J^{\pm B}
 \end{array}\right\}.
\]
For $c=b_0$, $100b_0\le v\le1.01s$, or $c=m_*$, $v=100m_*$,
\begin{equation}\label{eq:lp-right-first}
 p_{\mathbb T}^{L,\pm}(\boldsymbol\sigma,0)\asymp e^{-N}\rho_s(v).
\end{equation}
The constants are uniform in the specified variance class, $s,v$ and
the larger coordinate radii, with the buffers of \eqref{eq:general-gaussian-event}.
}
\end{proposition}

\begin{proposition}\label{prop:v2-right-continuation}
{
Use either of the terminal rows in Proposition~\ref{prop:lp-right-first}.
For $m_*<t<N$ put $k=t-m_*$, $\ell=N-t$ and $H=U_N-10$.
Let $P_t(w)$ denote the Gaussian endpoint density killed on crossing the
upper wall, and $Q_t(w)$ the continuation probability to the terminal
interval under the upper wall. Each wall and the terminal interval may
be enlarged by a fixed amount. The two portions may have different
variance profiles satisfying \eqref{eq:v2-clock-hypothesis}. Then
\begin{equation}\label{eq:v2-right-continuation}
 \int P_t(w)Q_t(w)^2\,dw
 \ll e^{-N}\rho_s(v)e^{-\ell}
 \left(\frac{N-m_*}{k\ell}\right)^{3/2}.
\end{equation}
}
\end{proposition}

\begin{proposition}[Upper-corridor mass]
\label{prop:upper-corridor-model-mass}
Let $100b_0\le y\le2D$, $m=\lfloor y/100\rfloor$,
${3m/2}\le k\le D-b_0$, and $u\in\mathbb R$.
Use the upper barrier $U_i^U$ of \eqref{eq:upper-bound-upper-barrier}
and the plus polynomial kernels. In the definition of
$p_{\mathbb T}^+$ in Proposition~\ref{prop:steinhaus-weight-estimates},
take $\sigma=1$, final time $k$, $\mathcal K=\{m,\ldots,k\}$,
and
\[
 J_m=[-Am,Am],\qquad J_i=[-r_i^2,r_i^2]\quad(m<i\le k),
 \qquad J=[u,u+1],\qquad L_i=-\infty\quad(m\le i\le k).
\]
Put $\mathbf s^2=(s_{\lfloor a\rfloor+i}^2)_{m<i\le k}$ and
$b_k^U(u)=1+(U_k^U-u)_+$. Denote the resulting upper-corridor mass by
$p_{\mathbb T}^{R,+}(\mathbf s^2,1)$. Uniformly for
$2\alpha(D)\le\lambda\le2+\varepsilon$, we have
\begin{equation}\label{eq:model-upper-mass}
 p_{\mathbb T}^{R,+}(\mathbf s^2,1)
 \le Cyb_k^U(u)k^{-3/2}e^{-\lambda u+\lambda^2k/4}.
\end{equation}
The constant depends only on the fixed choices.
\end{proposition}

{Propositions~\ref{prop:lp-right-first},
\ref{prop:v2-right-continuation} and~\ref{prop:upper-corridor-model-mass}
are proved in Appendix~\ref{app:ballot-theorem} using ballot estimates
similar to those in \cite[Appendix~B]{ABRI,ABRII}.}

\subsection{Proof of the rest propositions in Section~\texorpdfstring{\ref*{sec:polynomial-weights}}{4}}
\label{sec:remaining-section-four-proofs}

\begin{proof}[Proof of Proposition~\ref{prop:general-weight-estimates}]
Since the reduced denominator and numerator bound $R$ satisfies $R^2/T\le T^{2\theta-1}=o(1)$, Proposition~\ref{prop:polynomial-model-transfer}, with $G=1$, therefore gives $ \mathbb E W^\pm_{h}
 =\left(1+o(1)\right)\mathbb E_{\mathbb T} W^\pm_{h}.$
For either lower weight, take $\sigma=0$ in
Proposition~\ref{prop:steinhaus-weight-estimates}. The Gaussian
probabilities are $p_{\mathbb T}^{L,\pm}(\mathbf s^2,0)$ with the
corresponding corridor data. Lemma~\ref{lem:v2-covariance} verifies
the clock hypothesis for $\mathbf s^2$, so
\eqref{eq:lp-right-first} gives
$p_{\mathbb T}^{L,\pm}(\mathbf s^2,0)\asymp e^{-N}{\rho_s(v)}$
in the coordinates of Proposition~\ref{prop:lp-right-first}.
For $W_h^{L,+}$ use $m=m_*$ and $N=D-b_0$. For $W_h^{L,-}$ use
local depth $D-2b$, initial time $m_*$, final time $D-2b-m_*$
and excess $100m_*$. The coordinate radii there are $b+q_k\ge q_k$.
\end{proof}
\begin{proof}[Proof of Proposition \ref{prop:general-weight-pairs}]
    Since $R^4/T\le T^{4\theta-1}=o(1)$, we may apply Proposition~\ref{prop:polynomial-model-transfer} to transfer the twisted raw moment $ \mathbb E[W^{{\pm}}_hW^{{\pm}}_{h'}]$ into the Steinhaus moment and apply \eqref{eq:steinhaus-twisted-moment}, then apply Proposition~\ref{prop:polynomial-model-transfer} again to each first moment $ \mathbb E_{\mathbb T}W^{{\pm}}_{h'}$ to transfer back to $ \mathbb EW^{{\pm}}_{h'}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:chosen-weight-pairs}]
{
Apply Proposition~\ref{prop:polynomial-model-transfer} to the product.
For $m_*<t<N$ retain the prefix tuples $\mathbf u,\mathbf u'$ up
to $t$ in the expansion of Proposition~\ref{lem:v2-continuation-reduction}.
By Lemma~\ref{lem:v2-postbranch} the suffix is bounded by the product
of the two scalar continuation masses $F(\mathbf u)F(\mathbf u')$
with increased variances. Set $F=0$ for a prefix violating its
constraints. Write $K(\mathbf u,\mathbf u')$ for the product of
the prefix bin kernels and $\mu(\mathbf u)$ for the one-point
prefix mass. By Lemma~\ref{lem:v2-row} the row and column sums of
$K$ are at most $C\mu$. Hence $2xy\le x^2+y^2$ gives
\[
 \sum_{\mathbf u,\mathbf u'}K(\mathbf u,\mathbf u')
          F(\mathbf u)F(\mathbf u')
 \ll\sum_{\mathbf u}\mu(\mathbf u)F(\mathbf u)^2 .
\]
The scalar disjoint-bin comparison in Proposition~\ref{prop:v2-scalar-mass}
turns the right side into at most $C\int P_t(w)Q_t(w)^2\,dw$.
Indeed, within a prefix box the endpoint and its lower grid approximation
differ by at most $B<1/10$. Enlarging both continuation walls and the
terminal interval by another $B$, and discarding the lower wall and
the coordinate restrictions, bounds both suffix masses uniformly in
that box. The bin comparison factors have bounded product.
Lemma~\ref{lem:v2-covariance} verifies the bounded-clock condition
also for the increased suffix variances. Now apply
\eqref{eq:v2-right-continuation}. For $t=m_*$ the post-branch
comparison gives the square of the one-point upper bound with the
increased variances. At $t=N$ the prefix row bound gives the one-point
mass, including when $h=h'$. This proves \eqref{eq:general-raw-pair}.
}
\end{proof}

\begin{proof}[Proof of Propositions~\ref{prop:general-weight-auxiliary} and~\ref{prop:chosen-weight-auxiliary}]
Since $RR_{\mathcal A}^qR_{\mathcal B}^Q\le T^{1/4}$ we may again apply Proposition \ref{prop:polynomial-model-transfer}. Propositions~\ref{prop:general-weight-auxiliary} then follows from Proposition~\ref{prop:steinhaus-weight-auxiliary}. Proposition \ref{prop:chosen-weight-auxiliary} follows from Proposition~\ref{prop:steinhaus-weight-auxiliary}, Proposition~\ref{prop:general-weight-estimates} and \eqref{eq:arithmetic-upper-tilted-mass}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:arithmetic-upper-weight}]
The assertion \eqref{eq:prefix-majorization} follows from the definition of the weight. Proposition~\ref{prop:corridor-admissibility}
gives admissibility and shows that the weights satisfy
Condition~\ref{con:weight-condition}, since $m\le D/50$ and $k\le D-b_0$.
Write $W_{k,u}^{U}=\sum_\ell|\mathcal D_\ell|^2$, and let $R$ be the supremun of the reduced numerator and denominators of $\mathcal{D}_\ell$. For $\mathcal D=(X_{\lfloor a\rfloor+k+1}/z)^Q$, let
$M_{\mathcal D}$ bound its reduced numerators and denominators. Equation~\eqref{eq:pc-frequency-bound}
gives
\[
 \begin{aligned}
 \log R
 \le C e^{\lfloor a\rfloor}
       \left(m^{400}e^m+\sum_{m<i\le k}{r_i}^{400}e^i\right)
 \le Ce^{\lfloor a\rfloor+k}(D-k)^{400},\qquad
 \log M_{\mathcal D} \le CQe^{\lfloor a\rfloor+k+1}.
 \end{aligned}
\]
{
For $Q\le(D-k)^4$ and either coarse detector,
\[
 \frac{\log(RM_{\mathcal D}T_{a_0}^{2q})}{L}
 \ll (D-k)^{800}e^{-(D-k)}+d^2 e^{m_*-d}
 \ll b_0^{800}e^{-b_0}+d_0^2e^{m_*-d_0}.
\]
Increasing $b_0,d_0$ gives $(RM_{\mathcal D}T_{a_0}^{2q})^2/T\le T^{-1/2}$.
}
For \eqref{eq:arithmetic-upper-tilted-mass}, apply
Proposition~\ref{prop:polynomial-model-transfer} with $G=1$ and then
Proposition~\ref{prop:steinhaus-weight-estimates}. For $W_{k,u}^U$,
the resulting Gaussian factor is $p_{\mathbb T}^{R,+}(\mathbf s^2,1)$,
so \eqref{eq:model-upper-mass} gives
\[
 \begin{aligned}
 \mathbb EW_{k,u}^U(\tau+h)
 &\le C yb_k^U(u)k^{-3/2}e^{-\lambda u+\lambda^2k/4}\\
 &=C e^{-D}\rho\,b_k^U(u)
 \left(\frac Dk\right)^{3/2}
 \exp\left(\lambda(H^U-u)-\frac{\lambda^2(D-k)}4\right).
 \end{aligned}
\]
{
This gives \eqref{eq:arithmetic-upper-tilted-mass} with the displayed factor
$(D/k)^{3/2}$. For the two coarse detectors apply Proposition~\ref{prop:general-weight-auxiliary}
using disjoint prime supports and coefficient square sums $O_{m_*}(1)$.
The same calculation with $\mathcal B=X_{\lfloor a\rfloor+k+1}/z$
and the spatial mean-value estimate gives \eqref{eq:paper-upper-natural}:
$1+\delta\log(RM_{\mathcal D})\ll e^k(D-k)^{801}$.
}
\end{proof}

\section{Gaussian Approximations}
\label{sec:secondary-reduction}\label{sec:polynomial-comparison}
We prove Propositions~\ref{prop:steinhaus-weight-estimates}
{and~\ref{prop:steinhaus-weight-pairs}} and their applications.
All random variables in this section are evaluated
in the prime torus or the matching Gaussian model.

Use the coordinates of Section~\ref{sec:polynomial-weights} and their Steinhaus models, we define
\[
 \widetilde{\mathsf X}_m={\mathsf Y_m-\mathsf Y_{m_*}},\qquad
 \widetilde{\mathsf X}_i=\mathsf X_{\lfloor a\rfloor+i}={\mathsf Y_i-\mathsf Y_{i-1}}\quad(m<i\le N).
\]
The integer coordinate radii satisfy $r_i\le\lfloor a\rfloor+i$
for $i>m$, and each radius occurs at most twice. The optional initial
coordinate, present only when $\sigma=1$, is kept exact.
Fix $h$ and suppress it below. Put
\[
 Y_p=\operatorname{Im}\left(\frac{U_pp^{-ih}}{\sqrt p}
                  +\frac{U_p^2p^{-2ih}}{2p}\right),\qquad
 Z_p\sim N\left(0,\frac1{2p}+\frac1{8p^2}\right),
\]
where the $Z_p$ are mutually independent and independent of the $U_p$.
Put
\[
 \mathcal P_i=I_{\lfloor a\rfloor+i}\quad(i>m),\qquad
 \mathcal P_m=\{p:T_{{\lfloor a\rfloor+m_*}}<p\le T_{\lfloor a\rfloor+m}\},
\]
so that $\widetilde{\mathsf X}_i=\sum_{p\in\mathcal P_i}Y_p$.
For $u\in{{\Delta^{-1}_i}}\mathbb Z$ (or the chosen translate), the bin
$[u,u+{{\Delta^{-1}_i}}]$ has left endpoint $u$ and width ${{\Delta^{-1}_i}}$.
For $i\in\mathcal J$ define the two polynomial kernels and their means by
\[
 f^\pm_{i,u}(x)=|\mathcal D_i^\pm(x-u)|^2,\qquad
 m_i^\pm(u)=\mathbb E_{\mathbb T}f^\pm_{i,u}(\widetilde{\mathsf X}_i).
\]
For $i>m$ and $v\asymp1$, let {$N(0,v)$} be a {centered} Gaussian with variance $v$ and density $\phi_v(x)$ and put
\[
 m_i^{\pm,v}(u)=\mathbb E f^\pm_{i,u}(N(0,v)),\qquad
 p_i^v(u)=\mathbb P\{N(0,v)\in[u,u+{{\Delta^{-1}_i}}]\}.
\]

\subsection{Proof of Lemma~\ref{lem:v2-leakage} and Proposition~\ref{prop:steinhaus-weight-estimates}}
\label{sec:probability-comparison}
In order to prove Lemma~\ref{lem:v2-leakage}, and Proposition~\ref{prop:steinhaus-weight-estimates}, we preform a swapping argument, replacing $\widetilde{\mathsf X}_i$ by a standard Gaussian random variable with variance $s_{\lfloor a\rfloor+i}^2$ each time.
\begin{proposition}\label{prop:v2-scalar-mass}\label{prop:arithmetic-majorant-mass}
{Let $\sigma\in\{0,1\}$ and let}
$W^\pm_h$ have the form \eqref{eq:pc-weight}.
Use either fixed sign in its kernels and the Gaussian events
$\mathcal C_G^\pm$ of \eqref{eq:general-gaussian-event}.
{Use $p_{\mathbb T}^\pm(\boldsymbol{\sigma},\sigma)$ as defined in
Proposition~\ref{prop:steinhaus-weight-estimates}.}
For {$A\subseteq\{m+1,\ldots,N\}$}, take a variance
profile ${\boldsymbol{\sigma}}
=({\sigma_i})_{m<i\le N}$ satisfying
${\sigma_i}\asymp1$ on $A$ and
${\sigma_i}=s_{\lfloor a\rfloor+i}^2$
for $i\in\{m+1,\ldots,N\}\setminus A$. Put \[
 M_A^\pm({\boldsymbol{\sigma}},\sigma)
 :=c_{\mathcal J}
 \sum_{\mathbf u\in\mathcal I^+} \mathbb E_{\mathbb T}
 |\mathcal D_m^\pm({\widetilde{\mathsf X}_m(0)}-u_m)|^{2\sigma}
 \prod_{i\in A}m_i^{\pm,{\sigma_i}}(u_i)
 {\prod_{\substack{m<i\le N\\i\notin A}}}m_i^\pm(u_i).
\] {For $\sigma=0$, the initial factor in this definition is defined to be $1$.}
In particular, $\mathbb E_{\mathbb T}W_h^\pm(U)
=M_{\varnothing}^\pm(\boldsymbol{\sigma},\sigma)$. Then
\[
 c{p_{\mathbb T}^-(\boldsymbol{\sigma}{,\sigma})}
 \le M_A^\pm({\boldsymbol{\sigma}},\sigma)
 \le C{p_{\mathbb T}^+(\boldsymbol{\sigma}{,\sigma})}.
\]
\end{proposition}

\begin{lemma}[Exponential moments of mixed coordinates]
\label{lem:mixed-exponential-moments}
For $i\in\mathcal J$, and any $A\subseteq\mathcal P_i$, define
\[
 V_{i,A}=\sum_{p\in\mathcal P_i\setminus A}Y_p+\sum_{p\in A}Z_p.
\]
For every fixed $K>0$, uniformly over $A$ and
$|u|\le C_1r_i^2+{{\Delta^{-1}_i}}$ (and $|u|\le C_1m+{{\Delta^{-1}_m}}$ initially), we have
\[
 \mathbb E\exp\left(Kr_i^{80}(| V_{i,A}|+|u|+1)\right)
 \le e^{C_{K,C_1}r_i^{161}}.
\]
\end{lemma}
\begin{proof}
Put $b_i=m$ if $i=m$ and $b_i=1$ otherwise, and write $ B_{i,A}:=\sum_{p\in\mathcal P_i\setminus A}Y_p$ and $ G_{i,A}:=\sum_{p\in A}Z_p$. Let $\mathcal F_A=\sigma(U_p:p\in\mathcal P_i\setminus A)$. Independence and centering give $B_A=\mathbb E[\widetilde{\mathsf X}_i\mid\mathcal F_A]$. Hence conditional Jensen and
\eqref{eq:probability-subgaussian} imply $ \|B_A\|_{2k}\le C\sqrt{b_i k}$, uniformly in $k\ge 1$. Moreover, $G_A$ is centered Gaussian with variance bounded by $Cb_i$, therefore the Gaussian moment formula gives $\|G_A\|_{2k}\le C\sqrt{b_i k}$. By Minkowski,
\[
 \|V_{i,A}\|_{2k}\le\|B_{i,A}\|_{2k}+\|G_{i,A}\|_{2k}
 \le C\sqrt{b_i k},
\]
uniformly over $A$. For $t\ge0$, expansion of $\cosh$ and monotone convergence give
\[
 \begin{aligned}
 \mathbb Ee^{t|V_{i,A}|}\le2\mathbb E\cosh(tV_{i,A})=2\left(1+\sum_{k\ge1}
       \frac{t^{2k}\mathbb E|V_{i,A}|^{2k}}{(2k)!}\right)\le2\left(1+\sum_{k\ge1}
       \frac{(Cb_it^2)^k k^k}{(2k)!}\right)
 \le2e^{Cb_it^2},
 \end{aligned}
\]
where the last inequality we have used $(2k)!\ge k!\,k^k$. Taking $t=Kr_i^{80}$, and using
$b_i\le r_i$, ${{\Delta^{-1}_i}}\le1$ and $|u|\le C_1r_i^2+1$, yields
\[
 \begin{aligned}
 \mathbb Ee^{Kr_i^{80}(|V_{i,A}|+|u|+1)}\le2\exp\left(
 Kr_i^{80}(|u|+1)+CK^2b_ir_i^{160}\right)\le e^{C_{K,C_1}r_i^{161}}.
 \end{aligned}
\]
\end{proof}
\begin{lemma}\label{lem:v2-local-polynomials}
Under the setting of Lemma \ref{lem:mixed-exponential-moments}, uniformly over $A$ and
$|u|\le C_1r_i^2+{{\Delta^{-1}_i}}$ (and $|u|\le C_1m+{{\Delta^{-1}_m}}$ initially), fixed positive integers $q$ satisfy
\begin{equation}\label{eq:pc-fixed-moments}
 \mathbb E[f^\pm_{i,u}(V_{i,A})^q]\le e^{C_{C_1,q}r_i^{161}}.
\end{equation}
In particular, $V_{i,\varnothing}=\widetilde{\mathsf X}_i$, while
$V_{i,\mathcal P_i}$ is Gaussian with the same variance. For $i>m$,
\begin{equation}\label{eq:v2-scalar-kernels}
 \begin{aligned}
 m_i^{\pm,v}(u)&=(1+O(r_i^{-16}))p_i^v(u),\\
 m_i^{\pm}(u)&=m_i^{\pm,s_{\lfloor a\rfloor+i}^2}(u)
          +O\left(e^{Cr_i^{161}-ce^{\lfloor a\rfloor+i-1}}\right).
 \end{aligned}
\end{equation}
For $i>m$, $m_i^{\pm}(u),m_i^{\pm,v}(u),p_i^v(u)\ge e^{-Cr_i^4}$.
\end{lemma}
\begin{proof}
Take $r_{\mathrm{min}}$ sufficiently large
in terms of $C_1$ and the fixed $q$. By \eqref{eq:pc-global-polynomial} we have $$f_{i, u}^{ \pm}(V)^q=\left|\mathcal{D}_{{\Delta_i}, 10}^{ \pm}(V-u)\right|^{2 q} \le \left(2 {r_i}^{80}\right)^{2 q} e^{4 \pi q {r_i}^{80}|u|} e^{4 \pi q {r_i}^{80}|V|} . $$ The estimation \eqref{eq:pc-fixed-moments} is then proven using Lemma \ref{lem:mixed-exponential-moments}. For $i>m$, set $ B:=[u,u+{{\Delta^{-1}_i}}]$. Let $B^+:=[u-{{\Delta^{-5}_i}},u+{{\Delta^{-1}_i}}+{{\Delta^{-5}_i}}]$ which expands $B$ by ${{\Delta^{-5}_i}}$ at both ends, and $ B^-:=[u+{{\Delta^{-5}_i}},u+{{\Delta^{-1}_i}}-{{\Delta^{-5}_i}}]$ which contracts $B$ the same amount instead. For $x\in B^+$,
\[
 |\log\phi_v(x)-\log\phi_v(u)|
 \le C(|u|+{{\Delta^{-1}_i}}+{{\Delta^{-5}_i}})({{\Delta^{-1}_i}}+{{\Delta^{-5}_i}})\le Cr_i^{-2}.
\]
Consequently the Gaussian masses of $B^+\setminus B$ and
$B\setminus B^-$ are at most $C({{\Delta^{-4}_i}})p_i^v(u)$, with
${{\Delta^{-4}_i}}=r_i^{-16}$. On $|x-u|\le {{\Delta_i}^{60}}$, compare $f^+_{i,u}$ with the indicators of $B,B^+$ and $f^-_{i,u}$ with the indicators of $B^-,B$ using Lemma~\ref{lem:pc-abr-polynomial}, gives comparison error {$O(\varepsilon_i)$} and hence
\begin{align*}
     |m_i^{\pm,v}(u)-p_i^v(u)|= & \int_{\mathbb{R}}\left(f_{i, u}^{ \pm}(x)-1_B(x)\right) \phi_v(x) d x\\
 \le &\int_{B^{+} \backslash B^{-}} \phi_v(x) d x+C \varepsilon_i+\mathbb{E}\left[{f^\pm_{i,u}(N(0,v))} 1_{\left\{|{N(0,v)}-u|>{{\Delta_i}^{60}}\right\}}\right]\\
 \le & Cr_i^{-16}p_i^v(u)+C\varepsilon_i+Ce^{-cr_i^{240}}.
\end{align*}
Since $p_i^v(u)\ge c{{\Delta^{-1}_i}} e^{-Cr_i^4}$, the last two errors are absorbed into the first term for sufficiently large $r_{\mathrm{min}}$. This proves the first assertion of \eqref{eq:v2-scalar-kernels}.

To prove the second assertion of \eqref{eq:v2-scalar-kernels},
replace the $Y_p$ in $\widetilde{\mathsf X}_i$ by $Z_p$ one at a time and sum
the resulting expectation differences. At one step, with
$A\subseteq\mathcal P_i$ already replaced and $p\in\mathcal P_i\setminus A$, put
$H_{i,A,p}=V_{i,A}-Y_p$, Taylor's formula gives
 \begin{align*}
 f^\pm_{i,u}(H_{i,A,p}+z)=f^\pm_{i,u}(H_{i,A,p})+z(f^\pm_{i,u})'(H_{i,A,p})+\tfrac12z^2(f^\pm_{i,u})''(H_{i,A,p})
                 +\mathcal R(H_{i,A,p},z)
 \end{align*}
where the reminder satisfies, according to \eqref{eq:pc-global-polynomial}, that $$ |\mathcal R(H_{i,A,p},z)|\le C|z|^3e^{Cr_i^{80}(|H_{i,A,p}|+|u|+|z|+1)}.$$
On one hand, $\mathbb EY_p=\mathbb EZ_p=0$, $\mathbb EY_p^2=\mathbb EZ_p^2$ and $H_{i,A,p}$ is independent of $Y_p,Z_p$, the first three terms have equal conditional expectations given $H_{i,A,p}$. Also $r_i\le\lfloor a\rfloor+i$ and $p>T_{\lfloor a\rfloor+i-1}$ imply $r_i^{80}/\sqrt p\ll1$
for sufficiently large $r_{\mathrm{min}}$. On the other hand, a standard moment computation therefore gives $\mathbb E[|W|^3e^{Cr_i^{80}|W|}]\le Cp^{-3/2}$ for $W=Y_p,Z_p$. Thus, the one step replacement satisfies
\begin{align*}
&\left|
 \mathbb E f^\pm_{i,u}(V_{i,A})
 -\mathbb E f^\pm_{i,u}(V_{i,A\cup\{p\}})
 \right|\\
=&\left|\mathbb E\left[
 (f^\pm_{i,u})'(H_{i,A,p})
{(\mathbb EY_p-\mathbb EZ_p)}
 +\tfrac12(f^\pm_{i,u})''(H_{i,A,p})
{(\mathbb EY_p^2-\mathbb EZ_p^2)}
 +\mathcal R(H_{i,A,p},Y_p)
 -\mathcal R(H_{i,A,p},Z_p)
 \right]\right|\\
\le & C\mathbb E\left[
 e^{Cr_i^{80}(|H_{i,A,p}|+|u|+1)}
 \left(
 |Y_p|^3e^{Cr_i^{80}|Y_p|}
 +|Z_p|^3e^{Cr_i^{80}|Z_p|}
 \right)\right]\\
= & C \mathbb Ee^{Cr_i^{80}(|H_{i,A,p}|+|u|+1)}
 \left(
 \mathbb E|Y_p|^3e^{Cr_i^{80}|Y_p|}
 +\mathbb E|Z_p|^3e^{Cr_i^{80}|Z_p|}
 \right)\\
\le & Ce^{Cr_i^{161}}p^{-3/2}.
\end{align*}
In the last inequality we have used Lemma \ref{lem:mixed-exponential-moments}. After all primes are replaced, $V_{i,\mathcal P_i}\sim N\left(0,s_{\lfloor a\rfloor+i}^2\right)$. Telescope-summing the expectation differences yields
\[
\left|m_i^{\pm}(u)-m_i^{\pm,s_{\lfloor a\rfloor+i}^2}(u)\right|
 \le Ce^{Cr_i^{161}}\sum_{p\in\mathcal P_i}p^{-3/2}
 \le Ce^{Cr_i^{161}-ce^{\lfloor a\rfloor+i-1}},
\]
which proves the second assertion. Since $r_i\le\lfloor a\rfloor+i$, this error
is smaller than half the Gaussian mass for sufficiently large
$r_{\mathrm{min}}$. The stated lower bounds follow, absorbing the factor
${{\Delta^{-1}_i}}$ into $e^{-Cr_i^4}$.
\end{proof}

\begin{proof}[Proof of Proposition \ref{prop:v2-scalar-mass}]
{First suppose $\sigma=0$.} Suppose $A\neq\varnothing$. Let $k_i=m_i^{\pm,{\sigma_i}}$ for $i\in A$ and $k_i=m_i^\pm$ otherwise.
Lemma~\ref{lem:v2-local-polynomials} gives, uniformly in retained $u$,
\[
 \left|\frac{k_i(u)}{p_i^{{\sigma_i}}(u)}-1\right|\le d_i,
 \qquad
 d_i=C r_i^{-16}+C e^{Cr_i^{161}+Cr_i^4-ce^{\lfloor a\rfloor+i-1}}.
\]
Since $r_i\le\lfloor a\rfloor+i$ and each radius occurs at most twice, for all $r_{\mathrm{min}}$ sufficiently large, we have $\sum_i d_i\ll r^{-15}_{\rm{min}}$ and $ \prod_i(1\pm d_i)\asymp c_{\mathcal J}\asymp1$. Put $ Q_{\mathbf u}:=\prod_{i\in\mathcal J}[u_i,u_i+{{\Delta^{-1}_i}})$ and $ Q:=\bigcup_{\mathbf u\in\mathcal I^+}Q_{\mathbf u}$. Disjointness between $Q_{\mathbf u}$ gives
\[
 M_A^\pm({\boldsymbol{\sigma}}{,0})
 \asymp\sum_{\mathbf u\in\mathcal I^+}\prod_i p_i^{{\sigma_i}}(u_i)
 =\mathbb P_{{\boldsymbol{\sigma}}}\{(g_i)_{i\in\mathcal{J}}\in Q\}.
\]
For each $\mathbf u\in\mathcal I^+$ and $(g_i)_i\in Q_{\mathbf u}$, the constraints on $\mathbf{u}$ imply the event $ \{(g_i)_{i\in\mathcal{J}}\in Q_{\mathbf u}\}$ is contained in
\[
\begin{aligned}
\bigcap_{i=m+1}^{N}
       \{g_i\in J_i^{+{{\Delta^{-1}_i}}}\}
 \cap \bigcap_{j=m}^{N}
       \{A_j\le G_j\le A_j+E_j\}\cap\bigcap_{j\in\mathcal K}
       \{L_j-E_j\le G_j\le U_j+E_j\}
 \cap\{G_N\in J^{+E_N}\}.
\end{aligned}
\] Taking unions over $\mathcal I^+$, using the disjointness between different $ Q_{\mathbf u}$ and the fact that $E_j\le B$ and ${{\Delta^{-1}_i}}\le\eta_i$, we have $\{(g_i)_i\in Q\}\subseteq\mathcal C_G^+$. The containment $\mathcal C_G^-\subseteq\{(g_i)_i\in Q\}$ follows similarly. These two containments prove the bounds for $M_A^\pm({\boldsymbol{\sigma}}{,0})$. The case where $\sigma=1$ follows similarly.
\end{proof}

\begin{proof}[Proof of Lemma \ref{lem:v2-leakage}]
Put $q_i=\lfloor {{\Delta_i}^{60}}\rfloor$. The interval approximation $f_{i, u}^{ \pm}(x) \leq 1_{\left[u-{{\Delta^{-5}_i}}, u+{{\Delta^{-1}_i}}+{{\Delta^{-5}_i}}\right]}(x)+\varepsilon_i $ gives the
following pointwise inequality on $\mathbb{R}$, obtained by splitting into the regions $|x-u|\le {{\Delta_i}^{60}}$ and $|x-u|> {{\Delta_i}^{60}}$:
\begin{equation}\label{eq:approximation-of-f-pm-times-indicator}
     f^\pm_{i,u}(x)1_{\{x\notin[u-{{\Delta^{-5}_i}},u+{{\Delta^{-1}_i}}+{{\Delta^{-5}_i}}]\}}
 \le\varepsilon_i+
          \frac{|x-u|^{2q_i}}{{{\Delta_i}^{120q_i}}}f^\pm_{i,u}(x).
\end{equation}
Here $\sigma=0$, so $\mathcal J=\{m+1,\ldots,N\}$.
The tuple constraints and $B=E_N+\sum_{i\in\mathcal J}{{\Delta^{-5}_i}}$ give
\[
 \bigcap_{i\in\mathcal J}
 \left\{\widetilde X_i(h)\in
 [u_i-{{\Delta^{-5}_i}},u_i+{{\Delta^{-1}_i}}+{{\Delta^{-5}_i}}]\right\}
 \subseteq\mathcal C_h^{\rm out}
 \qquad(\mathbf u\in\mathcal I^+).
\]
Consequently, the pointwise inequality gives
$W^\pm_h1_{(\mathcal C_h^{\rm out})^c}\le\mathcal R_h$, where
\[
 \mathcal R_h(\tau)
 :=c_{\mathcal J}
 \sum_{\mathbf u\in\mathcal I^+}\sum_{i\in\mathcal J}
 \left[
 \varepsilon_i
 \prod_{\ell\in\mathcal J\setminus\{i\}}
 f^\pm_{\ell,u_\ell}(\widetilde X_\ell(h))+\frac{|\widetilde X_i(h)-u_i|^{2q_i}}{{{\Delta^{120q_i}_i}}}
 \prod_{\ell\in\mathcal J}
 f^\pm_{\ell,u_\ell}(\widetilde X_\ell(h))
 \right].
\] Proposition~\ref{prop:polynomial-model-transfer}, applied with $G=1$ and $\ell=1$, gives $\mathbb E\mathcal R_h\ll\mathbb E_{\mathbb T}\mathcal R_h$ and $\mathbb E_{\mathbb T}W^\pm_h\ll\mathbb EW^\pm_h$, so we could transfer the estimates on Steinhaus models. By independence between prime blocks, we have $$E_{\mathbb T}\mathcal R_h=c_{\mathcal J}
 \sum_{\mathbf u\in\mathcal I^+}\sum_{i\in\mathcal J} \left(\prod_{\ell\in\mathcal J\setminus\{i\}}m_\ell^\pm(u_\ell)\right)\left( \varepsilon_i+\frac{\mathbb{E}_{\mathbb{T}}\left[|\widetilde {\mathsf {X}}_i(h)-u_i|^{2q_i} f^\pm_{i,u_i}(\widetilde {\mathsf {X}}_{{i}}(h))\right]}{{{\Delta_i}^{120q_i}}}
\right).$$ For each retained $u$, Cauchy--Schwarz,
\eqref{eq:pc-fixed-moments} with fixed exponent $2$, and
\eqref{eq:probability-subgaussian} give
\[
 \begin{aligned}
 \frac{\mathbb E_{\mathbb T}\left[
 |\widetilde{\mathsf X}_i(h)-u|^{2q_i}
 f^\pm_{i,u}(\widetilde{\mathsf X}_i(h))\right]}
 {{{\Delta_i}^{120q_i}}}\le
 \left\|f^\pm_{i,u}(\widetilde{\mathsf X}_i(h))
 \right\|_{{\mathbb{T}}}
 \left(
 \frac{\|\widetilde{\mathsf X}_i(h)-u\|_{4q_i,\mathbb T}}
 {{{\Delta_i}^{60}}}
 \right)^{2q_i}\le e^{-cr_i^{240}\log r_i}.
 \end{aligned}
\]
Here we used ${{\Delta_i}^{60}}=r_i^{240}$,
$q_i\asymp r_i^{240}$ and $|u|\le C_1r_i^2+{{\Delta^{-1}_i}}$.
The scalar lower bound in Lemma~\ref{lem:v2-local-polynomials} therefore yields
\[
\frac{\varepsilon_i+e^{-cr_i^{240}\log r_i}}
 {m_i^\pm(u)}
 \le Ce^{-cr_i^{36}+Cr_i^4}
      +e^{-cr_i^{240}\log r_i+Cr_i^4}
 \le Ce^{-c'r_i^{36}}.
\]
Hence, we have
\[
 \begin{aligned}
 \mathbb E_{\mathbb T}\mathcal R_h\le
 Cc_{\mathcal J}
 \sum_{\mathbf u\in\mathcal I^+}
 \sum_{i\in\mathcal J}e^{-c'r_i^{36}}
 \prod_{\ell\in\mathcal J}m_\ell^\pm(u_\ell)=C\left(\sum_{i\in\mathcal J}e^{-c'r_i^{36}}\right)
 \mathbb E_{\mathbb T}W^\pm_h
 \le Ce^{-c''r_{\mathrm{min}}^{36}}
       \mathbb E_{\mathbb T}W^\pm_h,
 \end{aligned}
\] which concludes Lemma \ref{lem:v2-leakage}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:steinhaus-weight-estimates}]
This is just Proposition~\ref{prop:v2-scalar-mass} with $A=\varnothing$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:steinhaus-weight-pairs}}

{
For the remaining pair estimates fix either kernel sign. On the grids
of Section~\ref{sec:indicator-polynomials}, put
\[
 F_i^\pm(y)=
 \sum_{\substack{u\in{{\Delta^{-1}_i}}\mathbb Z\\
 [u,u+{{\Delta^{-1}_i}}]\cap J_i\ne\varnothing}}f^\pm_{i,u}(y),
\]
using the chosen fixed translate of the grid when applicable.
\begin{lemma}\label{lem:v2-row}

For $\sigma=0$, any two heights, including equal heights, and any
retained $u$,
\begin{equation}\label{eq:v2-row}
 \mathbb E_{\mathbb T}
 f^\pm_{i,u}(\widetilde{\mathsf X}_i(h))
 F_i^\pm(\widetilde{\mathsf X}_i(h'))
 \le(1+\gamma_i^\pm)m_i^\pm(u),
 \qquad
 \gamma_i^-=Ce^{-cr_i^{36}},\quad \gamma_i^+=Cr_i^{-16}.
\end{equation}
Both products $\prod_i(1+\gamma_i^\pm)$ are bounded uniformly.
\end{lemma}
}
\begin{proof}
{First take the minus sign.}

There are at most $Cr_i^6$ retained bins $ [u,u+{{\Delta^{-1}_i}}]$, so the interval bounds in Lemma \ref{lem:pc-abr-polynomial} gives $ \sup_{|y|\le {{\Delta_i}^{60}}/2}F_i^{{-}}(y)\le1+Cr_i^6\varepsilon_i$. Using \eqref{eq:pc-fixed-moments} with fixed exponent $4$, Minkowski, H\"older and \eqref{eq:probability-subgaussian}, we obtain
\[
 \begin{aligned}
 \mathbb E_{\mathbb T}\left[
 f^-_{i,u}(\widetilde{\mathsf X}_i(h))
 F_i^{{-}}(\widetilde{\mathsf X}_i(h'))\right]&\le(1+Cr_i^6\varepsilon_i)m_i^-(u)+Cr_i^6e^{Cr_i^{161}}
 \mathbb P_{\mathbb T}\left(
 |\widetilde{\mathsf X}_i(h')|>{{\Delta_i}^{60}}/2
 \right)^{1/2}\\
 &\le(1+Cr_i^6\varepsilon_i)m_i^-(u)
       +Cr_i^6e^{Cr_i^{161}-c{{\Delta_i}^{120}}}\\
 &\le\left(1+Ce^{-cr_i^{36}}\right)m_i^-(u).
 \end{aligned}
\]
The last inequality uses ${{\Delta_i}^{60}}=r_i^{240}$,
$\varepsilon_i=Ce^{-cr_i^{36}}$ and
$m_i^-(u)\ge e^{-Cr_i^4}$. The product bound follows from
\[
 \prod_{i\in\mathcal J}(1+\gamma_i^{{-}})
 \le\exp\left(C\sum_{i\in\mathcal J}e^{-cr_i^{36}}\right)
 \le\exp\left(2C\sum_{r\ge r_{\mathrm{min}}}e^{-cr^{36}}\right)
 \le C.
\]
{
For the plus sign, let $(X,Y)$ be the centered Gaussian pair with
the covariance of
$(\widetilde{\mathsf X}_i(h),\widetilde{\mathsf X}_i(h'))$.
Thus both variances are $s_{\lfloor a\rfloor+i}^2\asymp1$.
Write $Y=\beta X+\sqrt{s_{\lfloor a\rfloor+i}^2(1-\beta^2)}\,Z$,
where $Z$ is independent standard Gaussian and
$\beta=\rho_{\lfloor a\rfloor+i}(h,h')/s_{\lfloor a\rfloor+i}^2\in[-1,1]$.
Let $I_u^+=[u-{{\Delta^{-5}_i}},u+{{\Delta^{-1}_i}}+{{\Delta^{-5}_i}}]$ and put
\[
 \mathcal E_i^{\mathrm{grid}}
 :=\bigcup_{v\in{{\Delta^{-1}_i}}\mathbb Z}[v-{{\Delta^{-5}_i}},v+{{\Delta^{-5}_i}}],
\]
using the same fixed translate as the chosen grid when applicable.
We first claim
\[
 \mathbb P(X\in I_u^+,\ Y\in\mathcal E_i^{\mathrm{grid}})
 \le C{{\Delta^{-4}_i}}p_i^{s_{\lfloor a\rfloor+i}^2}(u).
\]
If $|\beta|\le1/2$, the conditional variance of $Y$ given $X$
is bounded below; summing its Gaussian density over the grid
gives $\mathbb P(Y\in\mathcal E_i^{\mathrm{grid}}\mid X)\le C{{\Delta^{-4}_i}}$.
If $|\beta|>1/2$, condition on $Z$. As $X$ ranges over $I_u^+$,
$Y$ crosses only a bounded number of grid endpoints.
The corresponding subset of $I_u^+$ has length at most $C{{\Delta^{-5}_i}}$.
The Gaussian density of $X$ on $I_u^+$ is at most
$Cp_i^{s_{\lfloor a\rfloor+i}^2}(u)/{{\Delta^{-1}_i}}$, proving the claim
also when $|\beta|=1$.

On $|y|\le {{\Delta_i}^{60}}/2$, the interval majorants give
$F_i^+(y)\le1+1_{\mathcal E_i^{\mathrm{grid}}}(y)+Cr_i^6\varepsilon_i$ and
$f^+_{i,u}(y)\le1_{I_u^+}(y)+\varepsilon_i$.
The claim, the Gaussian tail estimate used above, and
Lemma~\ref{lem:v2-local-polynomials} therefore give
\[
\begin{aligned}
 \mathbb E\left[f^+_{i,u}(X)F_i^+(Y)\right]
 &\le m_i^{+,s_{\lfloor a\rfloor+i}^2}(u)
 +\mathbb P(X\in I_u^+,\ Y\in\mathcal E_i^{\mathrm{grid}})
 +Ce^{-cr_i^{36}}\\
 &\le(1+Cr_i^{-16})m_i^{+,s_{\lfloor a\rfloor+i}^2}(u)
       +Ce^{-cr_i^{36}}.
\end{aligned}
\]
The two-variable Taylor replacement in the proof of
Lemma~\ref{lem:v2-postbranch}, applied to
$f^+_{i,u}(x)F_i^+(y)$, has absolute error at most
$Ce^{Cr_i^{161}-ce^{\lfloor a\rfloor+i-1}}$; the at most
$Cr_i^6$ retained bins are absorbed into the constant in the
exponent. This argument uses matching covariances and remains
valid for a singular Gaussian pair. Applying
\eqref{eq:v2-scalar-kernels} and dividing the errors by
$m_i^+(u)\ge e^{-Cr_i^4}$ proves the plus estimate.
Finally,
\[
 \prod_{i\in\mathcal J}(1+\gamma_i^+)
 \le\exp\left(2C\sum_{r\ge r_{\mathrm{min}}}r^{-16}\right)
 \le C.
\]
}
\end{proof}
For distinct $h=\delta x,h'=\delta x'$ in
$[-\delta/2,\delta/2]$, put
$j_*=\lfloor\log|x-x'|^{-1}\rfloor$; at equal heights put
$j_*=+\infty$. The physical branch index satisfies $ \left\lfloor\log|h-h'|^{-1}\right\rfloor
  \in\{\lfloor a\rfloor+j_*,\lfloor a\rfloor+j_*+1\}$. Choose a sufficiently large fixed integer $\ell_0$ and set $t=\min\{N,\max(m,j_*+{\ell_0})\}$. Recall $s_j$ and $\rho_j$ from \eqref{eq:covariance-s-rho}.
\begin{lemma}\label{lem:v2-covariance}
At all sufficiently large retained indices $i>j_*$, we have
\begin{align*}
 s_{\lfloor a\rfloor+i}^2
 =\tfrac12+O\left(e^{-ce^{(\lfloor a\rfloor+i)/2}}\right),\qquad 
 |\rho_{\lfloor a\rfloor+i}(h,h')|
 \le Ce^{j_*-i}.
\end{align*}
For $i>t$, put $ {\sigma_i}^\pm:=s_{\lfloor a\rfloor+i}^2
           \pm|\rho_{\lfloor a\rfloor+i}(h,h')|$. Then ${\sigma_i}^->0$ and
\[
 \prod_{i>t}\sqrt{\frac{{\sigma_i}^+}{{\sigma_i}^-}}\le C.
\]
The variance class with variance ${\sigma_i}^+$ for $i>t$ and
$s_{\lfloor a\rfloor+i}^2$ elsewhere satisfies the bounded clock error condition \eqref{eq:v2-clock-hypothesis} uniformly.
\end{lemma}
\begin{proof}
The prime number theorem and partial summation give the first two assertions as in \cite[Appendix~A, (74)]{ABRI} and \cite[(50)]{ABRII}. For ${\ell_0}$ chosen sufficiently large, the first two assertions imply the logarithm of ${\sigma_i}^+/{\sigma_i}^-$ is then at most $C|\rho_{\lfloor a\rfloor+i}(h,h')|$, hence $$\log \prod_{i=t+1}^N \sqrt{\frac{{\sigma_i}^{+}}{ {\sigma_i}^{-}}} 
\leq C \sum_{i=t+1}^N\left|\rho_{{\lfloor a\rfloor}+i}\left(h, h^{\prime}\right)\right| \leq C \sum_{i=t+1}^N e^{j_*-i} \leq \frac{C e^{j_*-t}}{e-1} \leq C e^{-{\ell_0}} .$$ For the condition \eqref{eq:v2-clock-hypothesis}, the first assertion follows from the bound of $\rho_{\lfloor a\rfloor+i}$ and $s^2_{\lfloor a\rfloor+i}\sim 1/2$; the second assertion follows from 
$$\left|2 \sum_{i=p+1}^q {\sigma_i}-(q-p)\right| \leq 2 \sum_{i=p+1}^q\left|s_{\lfloor a\rfloor+i}^2-\frac{1}{2}\right|+2 \sum_{i=t+1}^N\left|\rho_{\lfloor a\rfloor+i}\left(h, h^{\prime}\right)\right|\leq C \sum_{i=1}^{\infty} e^{-c e^{i / 2}}+C e^{-{\ell_0}} \leq C .$$

\end{proof}

\begin{lemma}\label{lem:v2-postbranch}
{For either fixed kernel sign,} for $i>t$ and ${\sigma_i}^\pm$ as above,
\begin{gather*}
 \mathbb E_{\mathbb T}
 f^{{\pm}}_{i,u}(\widetilde{\mathsf X}_i(h))
 f^{{\pm}}_{i,v}(\widetilde{\mathsf X}_i(h'))
 \le\left(1+e^{Cr_i^{161}-ce^{\lfloor a\rfloor+i-1}}\right)\sqrt{\frac{{\sigma_i}^+}{{\sigma_i}^-}}\,
              m_i^{{\pm},{\sigma_i}^+}(u)m_i^{{\pm},{\sigma_i}^+}(v).
\end{gather*}
\end{lemma}
\begin{proof}
The proof is similar to replacement argument of Lemma \ref{lem:v2-local-polynomials}. Put $F(x,y)=f^{{\pm}}_{i,u}(x)f^{{\pm}}_{i,v}(y)$ and $$ K_i(u,v):=\mathbb E_{\mathbb T}
   F(\widetilde{\mathsf X}_i(h),\widetilde{\mathsf X}_i(h')),\qquad 
 K_i^G(u,v):=\mathbb E
   F(\mathsf g_{\lfloor a\rfloor+i}(h),
     \mathsf g_{\lfloor a\rfloor+i}(h')).$$
Put $\mathbf Y_p=(Y_p(h),Y_p(h'))$, we are going to replace, one prime at a time, by mutually independent Gaussian $\mathbf Z_p\sim N(0,\mathbb E\mathbf Y_p\mathbf Y_p^{\mathsf T})$, also independent of the prime variables. If $A\subseteq\mathcal P_i$ has already been replaced, the independent remainder at step $p\in\mathcal P_i\setminus A$ is
\[
 \mathbf H_{i,A,p}=\sum_{\ell\in A}\mathbf Z_\ell
       +\sum_{\ell\in\mathcal P_i\setminus(A\cup\{p\})}\mathbf Y_\ell.
\]
Arguing similarly as in the proof of \eqref{eq:v2-scalar-kernels}, in the two-variable second-order Taylor formula for $K_i(u,v)- K_i^G(u,v)$, the terms of
degree at most two cancel conditionally on $ \mathbf H_{i,A,p}$, since the means and covariance matrices match. Hence, only the third-order reminder term left. For nonnegative integers $r,s$ with $r+s\le3$, \eqref{eq:pc-global-polynomial} gives $ |\partial_x^r\partial_y^sF(x,y)|\le e^{Cr_i^{80}(|x|+|y|+|u|+|v|+1)}.$ Hence a similar argument using Lemma \ref{lem:mixed-exponential-moments}, and telescope-summing gives
\begin{equation}\label{eq:v2-pair-replacement}
 \begin{aligned}
 |K_i(u,v)-K_i^G(u,v)|
 \le Ce^{Cr_i^{161}}\sum_{p\in\mathcal P_i}p^{-3/2}\le {Ce^{Cr_i^{161}-ce^{\lfloor a\rfloor+i-1}}}.
 \end{aligned}
\end{equation}
Writing $\rho=\rho_{\lfloor a\rfloor+i}(h,h')$, the Gaussian covariance matrix for $(\mathsf g_{\lfloor a\rfloor+i}(h),
     \mathsf g_{\lfloor a\rfloor+i}(h'))$ is
\[
{\Sigma_i^{\mathsf{g}}}:= \begin{pmatrix}
 s_{\lfloor a\rfloor+i}^2&\rho_{\lfloor a\rfloor+i}(h,h')\\
 \rho_{\lfloor a\rfloor+i}(h,h')&s_{\lfloor a\rfloor+i}^2
 \end{pmatrix}.
\]
Apply \cite[Lemma~7]{ABRII} by integrating against $F\ge0$, we have
\[
 K_i^G(u,v)\le\sqrt{\frac{{\sigma_i}^+}{{\sigma_i}^-}}
                   m_i^{{\pm},{\sigma_i}^+}(u)m_i^{{\pm},{\sigma_i}^+}(v).
\] Using the fact that ${\sigma_i}^+/{{\sigma_i}^-}\ge 1$ and $ m_i^{{\pm},{\sigma_i}^+}(u)m_i^{{\pm},{\sigma_i}^+}(v)\ge e^{-Cr_i^4}$ given by Lemma~\ref{lem:v2-local-polynomials}, absorbing the error in \eqref{eq:v2-pair-replacement} into the product then gives the lemma.
\end{proof}

\begin{proposition}\label{prop:v2-far}
Let $b_f$ be a sufficiently large integer with $b_f<D/2$.
{For either fixed kernel sign in \eqref{eq:pc-weight}, with any common tuple set $\mathcal I^+$, take}
$m=b_f$, $N=D-b_f$, $\sigma=0$, radii $r_i={\min(i,D-i)}$ and
cutoffs $[-{r_i}^2,{r_i}^2]$. Uniformly for $h,h'\in[-\delta/2,\delta/2]$ with
$|h-h'|>\delta e^{-b_f/2}$,
\[
 \mathbb E_{\mathbb T}W^{{\pm}}_hW^{{\pm}}_{h'}
 \le(1+Ce^{-{b_f/4}})(\mathbb E_{\mathbb T}W^{{\pm}}_h)^2.
\]
\end{proposition}

\begin{proof}
The separation gives $j_*<b_f/2$, hence $t=m=b_f$
for sufficiently large $b_f$. By independence between blocks and Lemma~\ref{lem:v2-postbranch},
 \begin{equation}\label{eq:first-display-prop-v2}\begin{aligned}
 \mathbb E_{\mathbb T}W^{{\pm}}_hW^{{\pm}}_{h'}
 =&c_{\mathcal J}^2
 \sum_{\mathbf u,\mathbf v\in\mathcal I^+}
 \prod_{i=m+1}^{N}K_i(u_i,v_i)\\
 \le & c_{\mathcal J}^2
 \prod_{i=m+1}^{N}
 \left[
 \left(1+e^{Cr_i^{161}-ce^{\lfloor a\rfloor+i-1}}\right)
 \sqrt{\frac{{\sigma_i}^+}{{\sigma_i}^-}}
 \right]\times
 \left(
 \sum_{\mathbf u\in\mathcal I^+}
 \prod_{i=m+1}^{N}m_i^{{\pm},{\sigma_i}^+}(u_i)
 \right)^2.
 \end{aligned}\end{equation}
Recall that ${{\Delta_i}^{60}}=r^{240}_i$ Now, by the definition of $m_i^{{\pm},{\sigma_i}^+}(u)$, we have 
\begin{equation}\label{eq:m-i-minus-expansion}
m_i^{{\pm},{\sigma_i}^+}(u)=\int_{|x|\le {{\Delta_i}^{60}}/2}
f^{{\pm}}_{i,u}(x)
\frac{\phi_{{\sigma_i}^+}(x)}
     {\phi_{s_{\lfloor a\rfloor+i}^2}(x)}
\phi_{s_{\lfloor a\rfloor+i}^2}(x)\,dx+
\int_{|x|>{{\Delta_i}^{60}}/2}f^{{\pm}}_{i,u}(x)\phi_{{\sigma_i}^+}(x)\,dx
\end{equation}
Using the fact that \[
\begin{aligned}
\frac{\phi_{{\sigma_i}^+}(x)}
     {\phi_{s_{\lfloor a\rfloor+i}^2}(x)}=
\sqrt{\frac{s_{\lfloor a\rfloor+i}^2}{{\sigma_i}^+}}
\exp\left[
\frac{x^2}{2}
\left(\frac{1}{s_{\lfloor a\rfloor+i}^2}
      -\frac{1}{{\sigma_i}^+}\right)
\right]=
\sqrt{\frac{s_{\lfloor a\rfloor+i}^2}{{\sigma_i}^+}}
\exp\left(
\frac{|\rho_{\lfloor a\rfloor+i}(h,h')|x^2}
{2s_{\lfloor a\rfloor+i}^2{\sigma_i}^+}
\right),
\end{aligned}
\]
the first term of the right hand side of \eqref{eq:m-i-minus-expansion} is bounded by $$e^{C|\rho_{\lfloor a\rfloor+i}(h,h')|{{\Delta_i}^{120}}}
\int_{\mathbb R}
f^{{\pm}}_{i,u}(x)\phi_{s_{\lfloor a\rfloor+i}^2}(x)\,dx=e^{C|\rho_{\lfloor a\rfloor+i}(h,h')|{{\Delta_i}^{120}}}m_i^{{\pm},s_{\lfloor a\rfloor+i}^2}(u).
$$
By Holder's inequality and \eqref{eq:pc-fixed-moments}, the second term of the right hand side of \eqref{eq:m-i-minus-expansion} is bounded by \[
\begin{aligned}
\left(\int_{\mathbb R}
[f^{{\pm}}_{i,u}(x)]^2\phi_{{\sigma_i}^+}(x)\,dx\right)^{1/2}
\left(\int_{|x|>{{\Delta_i}^{60}}/2}
\phi_{{\sigma_i}^+}(x)\,dx\right)^{1/2}
\le e^{Cr_i^{161}-c{{\Delta_i}^{120}}}
\le e^{-cr_i^{240}}.
\end{aligned}
\]
Equation \eqref{eq:m-i-minus-expansion} and \eqref{eq:v2-scalar-kernels} therefore gives
\[
 \begin{aligned}
 m_i^{{\pm},{\sigma_i}^+}(u)
 &\le
 e^{C|\rho_{\lfloor a\rfloor+i}(h,h')|{{\Delta_i}^{120}}}
 m_i^{{\pm},s_{\lfloor a\rfloor+i}^2}(u)
 +e^{-cr_i^{240}}\\
 &\le
 e^{C|\rho_{\lfloor a\rfloor+i}(h,h')|r_i^{480}}
 \left(m_i^{{\pm}}(u)+Ce^{Cr_i^{161}-ce^{\lfloor a\rfloor+i-1}}\right)
 +e^{-cr_i^{240}}.
 \end{aligned}
\]
Using $m_i^{{\pm}}(u)\ge e^{-Cr_i^4}$ from Lemma~\ref{lem:v2-local-polynomials} to absorb the error $e^{-cr_i^{240}}$ into the product, \eqref{eq:first-display-prop-v2} and independence between blocks yields
\[
 \mathbb E_{\mathbb T}W^{{\pm}}_hW^{{\pm}}_{h'}
 \le
 e^{\sum_{i=m+1}^{N}\omega_i}
 c_{\mathcal J}^2
 \left(
 \sum_{\mathbf u\in\mathcal I^+}
 \prod_{i=m+1}^{N}m_i^{{\pm}}(u_i)
 \right)^2= e^{\sum_{i=m+1}^{N}\omega_i}\left(\mathbb E_{\mathbb T}W^{{\pm}}_h\right)^2
\]
where, after enlarging the fixed constants,
\[
 \omega_i
 =C|\rho_{\lfloor a\rfloor+i}(h,h')|r_i^{480}
 +Ce^{Cr_i^{161}-ce^{\lfloor a\rfloor+i-1}}
 +Ce^{-cr_i^{240}+Cr_i^4}.
\]
Here we also used $\log({\sigma_i}^+/{\sigma_i}^-)\le
C|\rho_{\lfloor a\rfloor+i}(h,h')|$. It then suffices to bound $\sum_{i=m+1}^{N}\omega_i$.  Lemma~\ref{lem:v2-covariance} gives uniform variance bounds
and $|\rho_{\lfloor a\rfloor+i}(h,h')|\le Ce^{b_f/2-i}$. Together with $b_f\le r_i\le i$, we have
\[
 \begin{aligned}
 \sum_{i=m+1}^{N}\omega_i\le Ce^{b_f/2}\sum_{i>b_f}i^{480}e^{-i}
      +Ce^{-ce^{b_f}}
      +C\sum_{r\ge b_f}e^{-cr^{240}}\le Ce^{-{b_f/4}}.
 \end{aligned}
\]
{
Here
$e^{b_f/2}\sum_{i>b_f}i^{480}e^{-i}
\le Cb_f^{480}e^{-b_f/2}\le Ce^{-b_f/4}$,
and the other two terms satisfy the same bound for sufficiently
large $b_f$.
}
The proposition is concluded from $e^{Ce^{-{b_f/4}}}\le 1+Ce^{-{b_f/4}}$ for all $b_f$ sufficiently large.
\end{proof}

\begin{proposition}\label{lem:v2-continuation-reduction}
Let $W_h^\pm$ be a weight of \eqref{eq:pc-weight} with $\sigma=0$,
and let $h,h'\in[-\delta/2,\delta/2]$. Fix either kernel sign and
the sufficiently large absolute lag ${\ell_0}$ of
Lemma~\ref{lem:v2-postbranch} and put
\[
 t=\min\{N,\max(m,j_*+{\ell_0})\},\qquad A=\{t+1,\ldots,N\},\qquad
 {\sigma_i}=s_{\lfloor a\rfloor+i}^2+
       1_{\{i>t\}}|\rho_{\lfloor a\rfloor+i}(h,h')|.
\]
Use $Q_t$ from {Proposition~\ref{prop:steinhaus-weight-pairs}} and
$M_A^\pm{(\boldsymbol{\sigma},0)}$ from Proposition~\ref{prop:v2-scalar-mass}.
If $t<N$, then
\[
\begin{aligned}
 \mathbb E_{\mathbb T}W_h^\pm W_{h'}^\pm
 &\le C M_A^\pm({\boldsymbol{\sigma}}{,0})\sup_{x\in\mathbb R}Q_t(x)\le C{p_{\mathbb T}^+}({\boldsymbol{\sigma}}{,0})\sup_{x\in\mathbb R}Q_t(x).
\end{aligned}
\]
If $t=N$, including equal heights, the bound is
$C\mathbb E_{\mathbb T}W_h^\pm$.
\end{proposition}
\begin{proof}
{Use $K_i$ from the proof of Lemma~\ref{lem:v2-postbranch} for the fixed kernel sign.} Expanding \eqref{eq:pc-weight} and using block independence gives
\[
 \mathbb E_{\mathbb T}W_h^{\pm}W_{h'}^{\pm}
 =c_{\mathcal J}^2
   \sum_{\mathbf u,\mathbf u'\in\mathcal I^+}
      \prod_{i=m+1}^N K_i(u_i,u_i').
\]
Summing over all retained prefix bins, Lemma~\ref{lem:v2-row} gives
\[
 \sum_{\mathbf u'_{\le t}}\prod_{m<i\le t}K_i(u_i,u_i')
 =\prod_{m<i\le t}\sum_{u_i'\ \mathrm{retained}}K_i(u_i,u_i')
 \le C\prod_{m<i\le t}m_i^{{\pm}}(u_i).
\]
For $t=N$, drop the second tuple's path constraints and use
$c_{\mathcal J}\asymp1$ to obtain $\mathbb E_{\mathbb T}W_h^{\pm}W_{h'}^{\pm}\le C\mathbb E_{\mathbb T}W_h^\pm$. Suppose $t<N$. Put $A=\{t+1,\ldots,N\}$, with $\sigma_i={\sigma_i}^+$ on $A$ and ${\sigma_i}=s_{\lfloor a\rfloor+i}^2$ otherwise. Lemmas~\ref{lem:v2-covariance} and \ref{lem:v2-postbranch} give
\[
 \prod_{i>t}K_i(u_i,u_i')
 \le C\prod_{i>t}m_i^{\pm,\sigma_i}(u_i)m_i^{\pm,\sigma_i}(u_i').
\]
For a fixed prefix $\mathbf u'_{\le t}$ having an extension in $\mathcal I^+$, put $x=\sum_{m<i\le t}u_i'$. The disjoint-bin comparison from the proof of Proposition~\ref{prop:v2-scalar-mass} gives
\[
 \sum_{\substack{\mathbf u'_{>t}\\
          (\mathbf u'_{\le t},\mathbf u'_{>t})\in\mathcal I^+}}
       \prod_{i>t}m_i^{{\pm},{\sigma_i}}(u_i')
 \le CQ_t(x)\le C\sup_{{x\in\mathbb R}}Q_t(x).
\]
Taking this supremum and then applying the prefix bound yields
\[
 \mathbb E_{\mathbb T}W_h^{{\pm}}W_{h'}^{{\pm}}
 \le C\left(\sup_{{x\in\mathbb R}}Q_t(x)\right)M_A^{{\pm}}({\boldsymbol{\sigma}}{,0}),
\]
where $M_A^{{\pm}}{(\boldsymbol{\sigma},0)}$ is the finite sum defined in
Proposition~\ref{prop:v2-scalar-mass}. 
{
Proposition~\ref{prop:v2-scalar-mass} now gives the general bound.
}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:steinhaus-weight-pairs}]
{For either fixed kernel sign, use the fixed lag $\ell_0$ from Lemma~\ref{lem:v2-postbranch}.} Expand both tuple sums;
apply Lemma~\ref{lem:v2-row} up to $t$ and
Lemma~\ref{lem:v2-postbranch} after $t$.
The tuple calculation in the proof of
Proposition~\ref{lem:v2-continuation-reduction} gives
\[
 \mathbb E_{\mathbb T}W^{{\pm}}_hW^{{\pm}}_{h'}
 \le C\sup_x Q_t(x)\,M_{\{t+1,\ldots,N\}}^{{\pm}}({\boldsymbol{\sigma}}{,0})
 \le C\sup_x Q_t(x)\,{p_{\mathbb T}^+}({\boldsymbol{\sigma}}{,0}).
\]
Here the second inequality is Proposition~\ref{prop:v2-scalar-mass};
$M_A^{{\pm}}{(\boldsymbol{\sigma},0)}$ is its finite mixed-kernel sum. If $t=N$, the row bound
gives $C\mathbb E_{\mathbb T}W^{{\pm}}_h$ directly.
Proposition~\ref{prop:v2-far} gives the far-pair assertion for
arbitrary common tuple constraints.
\end{proof}

\section{Mollification}
\label{sec:model}
\label{sec:mollified-moments}

We prove Proposition~\ref{prop:long-detector} using the twisted
second moment of \cite{PR} at one fixed $O(1/L)$ shift, analytic
interpolation for the Dirichlet-series remainder, and coefficient
norm estimates for the finite polynomial part. All bounds are
relative to the norm of each weight component and can be summed over $W$.

\subsection{The Selberg mollifier}
\label{sec:global-model}

Fix $0<\kappa_0<1$ and $0<c_1<c_2$. Choose
\[
 \varrho(y)=
 \frac{\mathbf1_{(c_1,c_2)}(y)
  \exp\{-1/(y-c_1)-1/(c_2-y)\}}
 {\displaystyle\int_{c_1}^{c_2}
  \exp\{-1/(x-c_1)-1/(c_2-x)\}\,dx},\qquad  \phi(x):=\int_x^\infty\varrho(y)\,dy.
\]
Put $H:=T^{c_2}$, For $\sigma>1/2$, let $J_{2\sigma}(m):=m^{2\sigma}
                \prod_{p\mid m}(1-p^{-2\sigma})$. Writing $\mu$ for the M\"obius function, define the mollifier as
\begin{align}
\mathcal M_{\sigma}(s):=\sum_{m\le H}\ell_m(\sigma)m^{-s},\qquad \ell_m(\sigma):=\frac{\mu(m)m^{2\sigma}}{\zeta(2\sigma)J_{2\sigma}(m)}
 \sum_{(q,m)=1}\frac{\mu^2(q)}{J_{2\sigma}(q)}
             \phi\left(\frac{\log(mq)}L\right).
 \label{eq:model-selberg-coefficients}
\end{align}
These are smoothed Selberg coefficients
\cite[\S3, (3.1)--(3.3), collected-papers pp.~226--227]{Selberg1946}.
The cutoff ensures $mq<H$ whenever a summand is nonzero. Moreover, the trivial bound $|\phi|\le 1$ implies $|\ell_m(\sigma)|\le1$.

\subsection{The weighted mollifier estimate}
\label{sec:upper-long-arithmetic}

Fix
\[
 c_1=0.505,\quad c_2=0.510,\quad \kappa_0=0.999,\qquad
 \theta_0=10^{-4},\quad u_*=\frac1{200},\quad c_0=0.002.
\]
We use
\cite[Theorem~1.1, first case]{PR} only at the fixed real shift
${1.998}/L$, within its stated range.

\begin{proposition}[Weighted mollifier estimate]\label{prop:long-detector}
Let $\mathcal D$ be a nonzero polynomial of
\eqref{eq:weight-components}, with arbitrary complex coefficients
satisfying its prime-support and degree conditions. Write
\[
 \mathcal D(\tau)=
 \sum_{\substack{r,s\le N\\(r,s)=1}}d(r,s)(r/s)^{-i\tau},
 \qquad N\le T^\theta,\qquad 0<\theta\le\theta_0,
\]
and fix $Y,C_{\rm deg}$. For $v\ge {2}$, use the mollifier
\eqref{eq:model-selberg-coefficients} designed at
\[
 \sigma_{\rm m}=\frac12+\frac{{0.999}v}{L}.
\]
With these same coefficients at every evaluation point,
\begin{align}
 \mathbb E\left[|\mathcal D(\tau)|^2
       |(\zeta\mathcal M_{\sigma_{\rm m}}-1)(\sigma+i(\tau+\omega))|^2\right]\ll e^{-\lambda_*v} \mathbb E|\mathcal D(\tau)|^2,
 \qquad
 \sigma_{\rm m}\le\sigma\le\frac12+u_*,\quad |\omega|\le\frac T4,\label{eq:single-long-detector}
\end{align}
where $\lambda_*=2\times 0.999\kappa_0c_1=1.00798101$.
The constants are independent of the coefficients of $\mathcal D$. In particular, for $W=\sum_{j=1}^{A_W}|\mathcal D_j|^2$ of \eqref{eq:weight-class}, sum \eqref{eq:single-long-detector} over its components, we obtain
\begin{equation}\label{eq:upper-long-detector}
 \mathbb E_W|(\zeta\mathcal M_{\sigma_{\rm m}}-1)(\sigma+i(\tau+\omega))|^2
 \ll e^{-\lambda_*v},
 \qquad
 \sigma_{\rm m}\le\sigma\le\frac12+u_*,\quad |\omega|\le\frac T4.
\end{equation}
\end{proposition}

\begin{proof}
\smallskip\noindent\textit{The twisted moment.}
Let $ c_{\sigma_{\rm m}}(1):=\ell_1({\sigma_{\rm m}})-1$ and $c_{{\sigma_{\rm m}}}(n):=\sum_{m\mid n}\ell_m(\sigma_{\rm m})$ for $n>1$. Put
\begin{gather*}
\mathcal P_{\sigma_{\rm m}}(s)=\sum_{n\le H}c_{\sigma_{\rm m}}(n)n^{-s},\qquad 
 \mathcal R_{\sigma_{\rm m}}(s)=\zeta(s)\mathcal M_{\sigma_{\rm m}}(s)-1-\mathcal P_{\sigma_{\rm m}}(s).
\end{gather*}
Here $\ell_m(\sigma_{\rm m})=0$ for $m>H$. Thus, for $\Re s>1$, we have $ \mathcal R_{\sigma_{\rm m}}(s)=\sum_{n>H}c_{\sigma_{\rm m}}(n)n^{-s}$ and the coefficient bound $ |c_{\sigma_{\rm m}}(n)|\le n$, for $n>H$. We write
\[
 \mathcal D_\omega(U)=
 \sum_{\substack{r,s\le N\\(r,s)=1}}
 d(r,s)(r/s)^{i\omega}U(r/s),\qquad
 \mathcal P_{\sigma_{\rm m}}(\sigma;U)=\sum_{n\le H}c_{\sigma_{\rm m}}(n)n^{-\sigma}U(n).
\]
We will prove the fixed-line bound at the left endpoint $ {\sigma_*}=1/2+{1.998}/{L}$:
\begin{equation}\label{eq:mollifier-remainder-left}
 \mathbb E\left[|\mathcal D(\tau)|^2
 |\mathcal R_{\sigma_{\rm m}}({\sigma_*}+i(\tau+\omega))|^2\right]
 \ll\|\mathcal D\|_{\mathbb{T}}^2,\qquad |\omega|\le T/2
\end{equation} and the uniform bound \begin{align}
 \mathbb E\left[|\mathcal D(\tau)|^2
 |\mathcal P_{\sigma_{\rm m}}(\sigma+i(\tau+\omega))|^2\right]
 \ll e^{-\lambda_*v/2}\|\mathcal D\|_{\mathbb{T}}
 \label{eq:mollifier-polynomial-uniform-moment}
\end{align} on $ \sigma_{\rm m}\le\sigma\le1/2+u_*$. It suffices to bound the two terms in
\begin{align*}
 \mathbb E\left[|\mathcal D(\tau)|^2
 |\mathcal R_{\sigma_{\rm m}}({\sigma_*}+i(\tau+\omega))|^2\right]&\le2\mathbb E\left[|\mathcal D(\tau)|^2
 |(\zeta\mathcal M_{\sigma_{\rm m}})({\sigma_*}+i(\tau+\omega))|^2\right]\\
&+2\mathbb E\left[|\mathcal D(\tau)|^2
 |1+\mathcal P_{\sigma_{\rm m}}({\sigma_*}+i(\tau+\omega))|^2\right].
\end{align*}
Before estimating these terms, we explain how
\eqref{eq:mollifier-remainder-left} and \eqref{eq:mollifier-polynomial-uniform-moment} gives the required decay in \eqref{eq:single-long-detector}.
Fix $\sigma_{\rm m}\le\sigma\le\frac12+u_*$, $|\omega|\le T/4$, and $B=200$. Then, $\mathcal R_{\sigma_{\rm m}}$ is a well-defined series converges absolutely and $|\mathcal R_{\sigma_{\rm m}}(B+it)|\ll H^{2-B}$ uniformly for $t\in\mathbb{R}$. For ${\sigma_*}\le\Re z\le B$, consider the
$L^2([T,2T],d\tau/T)$-valued holomorphic function
\[
 \mathcal G_\tau(z)=e^{(z-\sigma)^2}
 \frac{z+i(\tau+\omega)-1}{z+i(\tau+\omega)+1}
 \mathcal D(\tau)\mathcal R_{\sigma_{\rm m}}(z+i(\tau+\omega)).
\]
The quotient cancels the possible pole of $\zeta$ and has modulus
at most one in this strip, which makes $ \mathcal G_\tau(z)$ holomorphic on $\Re z>1/2$. For $|\eta|\le T/8$, apply
\eqref{eq:mollifier-remainder-left} with shift
$\omega+\eta$. For $|\eta|>T/8$, the bound
$|\mathcal D(\tau)|\le N\|\mathcal D\|_{\mathbb{T}}$, polynomial growth of the zeta function, and $|\ell_m(\sigma_{\rm m})|\le1$ give
\[
 \mathbb E|\mathcal G_\tau({\sigma_*}+i\eta)|^2
 \ll N^2T^C(1+|\eta|)^C e^{-2\eta^2}\|\mathcal D\|_{\mathbb{T}}^2
 \ll\|\mathcal D\|_{\mathbb{T}}^2.
\]
Consequently, also using \eqref{eq:rational-mean-value} on the right boundary at $B+i\eta$,
\[
 \sup_{\eta\in\mathbb R}\mathbb E
 |\mathcal G_\tau({\sigma_*}+i\eta)|^2\ll\|\mathcal D\|_{\mathbb{T}}^2,
 \qquad
 \sup_{\eta\in\mathbb R}\mathbb E
 |\mathcal G_\tau(B+i\eta)|^2\ll_B H^{4-2B}\|\mathcal D\|_{\mathbb{T}}^2.
\]
Apply Hadamard's convexity theorem
\cite[\S1, (1.4)]{Corso2026} to $\mathbb E[\mathcal G_\tau(z)\overline{g(\tau)}]$ for every
$g\in L^2([T,2T],d\tau/T)$ of norm one, and take the supremum
over $g$. We obtain, using the fact that at $z=\sigma$ the, modulus of the quotient term in $\mathcal G_\tau$ is
bounded below by $1/2$, and also numerical estimates $(\sigma-{\sigma_*})L\ge{0.999}(v-{2})$ and $ 2c_2\times 0.999{(B-2)}/{(B-{\sigma_*})}>1.0113>\lambda_*$ for $B=200$,
\begin{align}
 \mathbb E\left[|\mathcal D(\tau)|^2
 |\mathcal R_{\sigma_{\rm m}}(\sigma+i(\tau+\omega))|^2\right]\leq 2 \mathbb{E}\left|\mathcal{G}_\tau(\sigma)\right|^2\ll_B
 H^{-2(B-2)\frac{\sigma-{\sigma_*}}{B-{\sigma_*}}}\|\mathcal D\|_{\mathbb{T}}^2
 \ll e^{-\lambda_*v}\|\mathcal D\|_{\mathbb{T}}^2.
 \label{eq:mollifier-remainder-decay}
\end{align}
Combine \eqref{eq:mollifier-remainder-decay} and \eqref{eq:mollifier-polynomial-uniform-moment} using $\zeta\mathcal M_{\sigma_{\rm m}}-1=\mathcal P_{\sigma_{\rm m}}+\mathcal R_{\sigma_{\rm m}}$ and triangle inequality, then use the fact that $\|\mathcal D\|_{\mathbb{T}}^2\asymp\mathbb E|\mathcal D(\tau)|^2$ obtained from \eqref{eq:rational-mean-value}, we conclude \eqref{eq:single-long-detector}. We now establish \eqref{eq:mollifier-remainder-left} via \cite[Theorem~1.1]{PR}. For the first term, fix a nonnegative $\Psi\in C_c^\infty((1/4,3))$ equal to one on
$[1/2,5/2]$. Non-negativity implies $$\mathbb E\left[|\mathcal D(\tau)|^2
 |(\zeta\mathcal M_{\sigma_{\rm m}})({\sigma_*}+i(\tau+\omega))|^2\right]\le \frac{1}{T} \int_{\mathbb{R}} \Psi\left(\frac{t}{T}\right)|\mathcal{D}(t-\omega)|^2\left|\left(\zeta \mathcal{M}_{\sigma_{\mathrm{m}}}\right)\left({\sigma_*}+i t\right)\right|^2 d t.$$ Expand, and polarize, we have \begin{align*}
     |\mathcal D(t-\omega)\mathcal M_{\sigma_{\rm m}}({\sigma_*}+it)|^2
  = \frac{1}{4}\sum^3_{\ell=0}i^\ell \sum_{s_1, s_2 \leq N}\left|\mathcal B_{\ell,s_1,s_2}(\tfrac{1}{2}+it)\right|^2
 \end{align*} where
\begin{gather*}
\mathcal B_{\ell,s_1,s_2}(z)
 :=\sum_{n\le HN}\frac{\sqrt{s_2 n}\left[d_{s_1}(n)+i^{\ell} d_{s_2}\left(\frac{s_2 n}{s_1}\right)\right]}{(s_2n)^{z}},\quad d_s(n):=\sum_{\substack{rm=n\\r\le N,\ m\le H\\(r,s)=1}}
 d(r,s)(r/s)^{i\omega}\ell_m(\sigma_{\rm m})m^{-{\sigma_*}}.
\end{gather*}
These polynomials have length at most $HN^2$. We check the condition of \cite[Theorem~1.1]{PR}. The first coefficient term $\sqrt{s_2n}\,d_{s_1}(n)$ and is at most $C_{s_1,s_2}(s_2n)^\varepsilon$ in modulus, where Cauchy--Schwarz and the divisor bound give
\begin{equation}
    \label{eq:mollification-coefficient-error}
    C_{s_1,s_2}\ll_\varepsilon\sqrt{s_2N}
 \left(\sum_{\substack{r\le N\\(r,s_1)=1}}|d(r,s_1)|^2\right)^{1/2},
 \qquad
 \sum_{s_1,s_2\le N}\left(C_{s_1,s_2}+C_{s_2,s_1}\right)^2
 \ll_\varepsilon N^3\|\mathcal D\|_{\mathbb{T}}^2.
\end{equation}
Apply \cite[Theorem~1.1, first case]{PR} with $\alpha=\beta={\sigma_*}-\frac12$, $A=\mathcal B_{\ell,s_1,s_2}/\left(C_{s_1,s_2}+C_{s_2,s_1}\right)$ and a fixed partition of unity adapts the support of $\Psi$ to their setting, which requires containing in $(1,2)$. After division by $T$, the total error is, by \eqref{eq:mollification-coefficient-error}, at most
\[
 C_\varepsilon T^\varepsilon N^3
 \left\{T^{-17/20}(HN^2)^{33/20}
                   +T^{-1/2}(HN^2)^{1/2}\right\}\|\mathcal D\|_{\mathbb{T}}^2
 \ll T^{-c_0}\|\mathcal D\|_{\mathbb{T}}^2
\]
In fact $c_2+2\theta\le0.5102<17/33$, and the two total exponents of $T$ are at most $\varepsilon-0.00787$ and $\varepsilon-0.2446$. The first main term is
\[
 \left(\int\Psi\right)
 \left\|\mathcal D_\omega(U)
 \left(1+\sum_{n\ge1}c_{\sigma_{\rm m}}(n)n^{-{\sigma_*}}U(n)\right)\right\|_{\mathbb{T}}^2.
\]
This follows from the diagonal identity
\[
 \sum_{\substack{j,k\ge1\\r_1s_2mj=s_1r_2nk}}(jk)^{-{\sigma_*}}
 =\zeta(2{\sigma_*})
 \left(\frac{(r_1s_2m,s_1r_2n)^2}
 {r_1s_1r_2s_2mn}\right)^{{\sigma_*}}.
\]
The second main term is negligible since it is nonpositive: $\zeta(2-2{\sigma_*})<0$, and the remaining quadratic form has the positive semidefinite kernel

\[
 \left(\frac{(r_1s_2m,s_1r_2n)^2}
 {r_1s_1r_2s_2mn}\right)^{1-{\sigma_*}}.
\]
This positivity follows from \cite[Lemma~1, (23)]{ABS2015}. Since
$[T+\omega,2T+\omega]\subset[T/2,5T/2]$, we conclude that
\begin{align*}
 \mathbb E\left[|\mathcal D(\tau)|^2
 |(\zeta\mathcal M_{\sigma_{\rm m}})({\sigma_*}+i(\tau+\omega))|^2\right]\ll
 \left\|\mathcal D_\omega(U)
 \left(1+\sum_{n\ge1}c_{\sigma_{\rm m}}(n)n^{-{\sigma_*}}U(n)\right)\right\|_{\mathbb{T}}^2
 +T^{-c_0}\|\mathcal D\|_{\mathbb{T}}^2.
\end{align*}
For the second term, the finite polynomial
$\mathcal D(\tau)(1+\mathcal P_{\sigma_{\rm m}}({\sigma_*}+i(\tau+\omega)))$
has reduced numerators at most $NH$ and denominators at most $N$.
Lemma~\ref{lem:rational-mean-value} therefore gives
\begin{align*}
 \mathbb E\left[|\mathcal D(\tau)|^2
 |1+\mathcal P_{\sigma_{\rm m}}({\sigma_*}+i(\tau+\omega))|^2\right]=\left(1+O\left(\frac{N^2H}{T}\right)\right)
 \left\|\mathcal D_\omega(U)(1+\mathcal P_{\sigma_{\rm m}}({\sigma_*};U))\right\|_{\mathbb{T}}^2.
\end{align*}
We next bound both coefficient norms uniformly and obtain the
stronger centered bound needed for $\mathcal P_{\sigma_{\rm m}}$.

\smallskip\noindent\textit{The coefficient estimates.}
Put $u=\sigma_{\rm m}-\frac12$, $w=uL={0.999}v\ge1$, and
\[
 H_L(z)=\int_{c_1}^{c_2}\varrho(y)e^{Lzy}\,dy,\qquad
 A_p=1-p^{-2\sigma_{\rm m}}+p^{-2\sigma_{\rm m}-z},\qquad
 C_p=(1-p^{-2\sigma_{\rm m}})(1-p^{-z}).
\]
For $\sigma\ge{\sigma_*}$ and $\Re z=1/L$, set
\[
 \mathcal F_{\sigma,z}(U)
 =\prod_p\left(A_p+C_p\sum_{k\ge1}p^{-k\sigma}U_p^k\right).
\]
The design point $\sigma_{\rm m}$ remains fixed; the subscript $\sigma$ is the
evaluation real part. Mellin inversion, substituted into
\eqref{eq:model-selberg-coefficients}, gives coefficientwise
\begin{equation}\label{eq:mollifier-mellin}
 1+\sum_{n\ge1}c_{\sigma_{\rm m}}(n)n^{-\sigma}U(n)
 =\frac1{2\pi i}\int_{\Re z=1/L}
                 \frac{H_L(z)}z\mathcal F_{\sigma,z}(U)\,dz.
\end{equation}
For a Steinhaus series $F=\sum a(r,s)U(r/s)$, we write $F^\sharp:=\sum |a(r,s)|U(r/s)$ for the series of absolute values of the coefficients of $F$. In particular, we have $\|F^\sharp\|_{\mathbb{T}}=\|F\|_{\mathbb{T}}$. Then, we have \begin{equation}\label{eq:bound-transfer-to-complex}
     \left\|\mathcal D_\omega(U)
 \left(1+\sum_{n\ge1}c_{\sigma_{\rm m}}(n)n^{-{\sigma_*}}U(n)\right)\right\|_{\mathbb{T}}\ll \int_{\Re z=1 / L} \frac{\left|H_L(z)\right|}{|z|}\left\|\mathcal{D}_\omega^{\sharp} \mathcal{F}_{{\sigma_*}, z}^{\sharp}\right\|_{\mathbb{T}}|d z| .
\end{equation}
Next, we will bound $\|\mathcal{D}_\omega^{\sharp} \mathcal{F}_{{\sigma_*}, z}^{\sharp}\|_{\mathbb{T}}$. Let ${P_{\mathcal{D}}}$ be the prime support of $\mathcal{D}$, i.e. ${P_{\mathcal{D}}}:=\{p:p\ge 7, \exists r,s\le N, \gcd(r,s)=1, d(r,s)\neq 0, p|rs\}$. Then, due to the independence between Steinhaus random variables, we have 
\begin{align*}
    \left\|\mathcal{D}_\omega^{\sharp} \mathcal{F}_{{\sigma_*}, z}^{\sharp}\right\|^2_{\mathbb{T}}=&\left\|\mathcal{D}_\omega^{\sharp} \prod_{p \in P_{\mathcal{D}} \cup\{2,3,5\}}\left(\left|A_p\right|+\left|C_p\right| \sum_{k \geq 1} p^{-k {\sigma_*}} U_p^k\right)\right\|^2_{\mathbb{T}}\left\| \prod_{\substack{p\ge 7\\p \notin {P_{\mathcal{D}}}}}\left(\left|A_p\right|+\left|C_p\right| \sum_{k \geq 1} p^{-k {\sigma_*}} U_p^k\right)\right\|^2_{\mathbb{T}}\\
    \le& \left\|\mathcal{D}_\omega^{\sharp} \prod_{p \in P_{\mathcal{D}}}\left(\left|A_p\right|+\left|C_p\right| \sum_{k \geq 1} p^{-k {\sigma_*}} U_p^k\right)\right\|^2_{\mathbb{T}}\times\prod_{\substack{p\ge 7\\p \notin {P_{\mathcal{D}}}}}\left(\left|A_p\right|^2+\frac{\left|C_p\right|^2 p^{-2{\sigma_*}}}{1-p^{-2{\sigma_*}}}\right).
\end{align*}
For the first term of the product, let $\preccurlyeq$ denotes coefficient-wise domination, i.e. $F\preccurlyeq G$ if the coefficients of $F$ at each $U_p^k$ are dominated by the coefficients of $G$ at each $U_p^k$. Restrict the product on $I_j$, and using $1+F\preccurlyeq e^{F}$, we have \begin{align*}
    \prod_{p \in I_j\cap {P_{\mathcal{D}}}}\left(\left|A_p\right|+\left|C_p\right| \sum_{k \geq 1} p^{-k {\sigma_*}} U_p^k\right)=&\left(\prod_{p \in I_j\cap {P_{\mathcal{D}}}}\left|A_p\right|\right)\times \prod_{p \in I_j\cap {P_{\mathcal{D}}}}\left(1+\frac{\left|C_p\right|}{\left|A_p\right|} \sum_{k \geq 1} p^{-k {\sigma_*}} U_p^k\right)\\
    \preccurlyeq& \left(\prod_{p \in I_j\cap {P_{\mathcal{D}}}}\left|A_p\right|\right)\exp\left(\sum_{p \in I_j\cap {P_{\mathcal{D}}}}\sum_{k \geq 1}\frac{\left|C_p\right|}{\left|A_p\right|}  p^{-k {\sigma_*}} U_p^k \right).
\end{align*} Write \begin{align*}
    \mathcal{A}_{j}:&=\sum_{p \in I_j \cap {P_{\mathcal{D}}}} \frac{\left|C_p\right| p^{-{\sigma_*}}}{\left|A_p\right|} U_p, \qquad \mathcal{B}_{j}:=\sum_{p \in I_j \cap {P_{\mathcal{D}}}} \frac{\left|C_p\right|}{\left|A_p\right|} \sum_{k \geq 2} p^{-k {\sigma_*}} U_p^k, \\
  \beta_j^2:&= \sum_{p \in I_j \cap {P_{\mathcal{D}}}}\left(\frac{\left|C_p\right| p^{-{\sigma_*}}}{\left|A_p\right|}\right)^2,\qquad \gamma_j:=\sum_{p \in I_j \cap {P_{\mathcal{D}}}} \frac{\left|C_p\right|}{\left|A_p\right|} \sum_{k \geq 2} p^{-k {\sigma_*}}.
\end{align*}
 For the first power of prime term, we have \begin{equation}
     \label{eq:decomposition-of-AD}\mathcal{A}_{j}\mathcal{D}_\omega^{\sharp}=\sum_{\substack{r, s \leq N \\
(r, s)=1}} \sum_{\substack{p \nmid s\\ p \in I_j \cap P_{\mathcal{D}}}}\frac{\left|C_p\right| p^{-{\sigma_*}}}{\left|A_p\right|}|d(r, s)| U\left(\frac{p r}{s}\right)+\sum_{\substack{r, s \leq N \\
(r, s)=1}} \sum_{\substack{p \mid s\\ p \in I_j \cap P_{\mathcal{D}}}} \frac{\left|C_p\right| p^{-{\sigma_*}}}{\left|A_p\right|}|d(r, s)| U\left(\frac{r} {s / p}\right) .
 \end{equation} The first term satisfies \begin{align*}
    &\left\|\sum_{\substack{r, s \leq N \\
(r, s)=1}} \sum_{\substack{p \nmid s\\ p\in I_j\cap P_{\mathcal{D}}}}\frac{\left|C_p\right| p^{-{\sigma_*}}}{\left|A_p\right|}|d(r, s)| U\left(\frac{p r}{s}\right)\right\|_{\mathbb{T}}^2=\sum_{\substack{r^{\prime}, s^{\prime} \geq 1 \\\left(r^{\prime}, s^{\prime}\right)=1}}\left|\sum_{\substack{p \mid r^{\prime}\\ p\in I_j\cap {P_{\mathcal{D}}}}} \frac{\left|C_p\right| p^{-{\sigma_*}}}{\left|A_p\right|}\left| d\left(\frac{r^{\prime}}{p}, s^{\prime}\right)\right|\right|^2\\
\le& (\nu_j+1)\sum_{\substack{r^{\prime}, s^{\prime} \geq 1 \\\left(r^{\prime}, s^{\prime}\right)=1}}\sum_{p \mid r^{\prime}} \left(\frac{\left|C_p\right| p^{-{\sigma_*}}}{\left|A_p\right|}\right)^2\left| d\left(\frac{r^{\prime}}{p}, s^{\prime}\right)\right|^2\\
\le& \left(\nu_j+1\right)\left(\sum_{p\in I_j\cap {P_{\mathcal{D}}}}\left(\frac{\left|C_p\right| p^{-{\sigma_*}}}{\left|A_p\right|}\right)^2\right) \sum_{\substack{r, s \leq N \\(r, s)=1}}|d(r, s)|^2\\
= & (\nu_j+1) \beta_j^2\left\|\mathcal{D}\right\|_{\mathbb{T}}^2
\end{align*} whereas in the first inequality we used the fact that $\sum_{p \in I_j \cap {P_{\mathcal{D}}}}\left(v_p(r)+v_p(s)\right) \leq \nu_j$, due to Condition \ref{con:weight-condition} and the fact that $(r,s)=1$ implies $\left|v_p(r)-v_p(s)\right|=v_p(r)+v_p(s)$. In the last equality we have used $\left\|\mathcal{D}\right\|_{\mathbb{T}}=\left\|\mathcal{D}_\omega^{\sharp}\right\|_{\mathbb{T}}$. The second term satisfies 
\begin{align*}
&\left\|
\sum_{\substack{r,s\le N\\(r,s)=1}}
\sum_{\substack{p\in I_j\cap {P_{\mathcal{D}}}\\p\mid s}}
\frac{\left|C_p\right| p^{-{\sigma_*}}}{\left|A_p\right|}|d(r,s)| U\left(\frac{r} {s / p}\right)
\right\|_{\mathbb{T}}^2=
\sum_{\substack{r',s'\ge1\\(r',s')=1}}
\left|
\sum_{\substack{p\in I_j\cap {P_{\mathcal{D}}}\\p\nmid r'}}
\frac{\left|C_p\right| p^{-{\sigma_*}}}{\left|A_p\right|}|d(r',ps')|
\right|^2\\
\le&
\left(\sum_{p\in I_j\cap {P_{\mathcal{D}}}}\left(\frac{\left|C_p\right| p^{-{\sigma_*}}}{\left|A_p\right|}\right)^2\right)
\sum_{\substack{r',s'\ge1\\(r',s')=1}}
\sum_{\substack{p\in I_j\cap {P_{\mathcal{D}}}\\p\nmid r'}}
|d(r',ps')|^2
=
\beta_j^2
\sum_{\substack{r,s\le N\\(r,s)=1}}
|d(r,s)|^2
\sum_{\substack{p\in I_j\cap {P_{\mathcal{D}}}\\p\mid s}}1\\
\le&
\nu_j\beta_j^2
\|\mathcal D\|_{\mathbb{T}}^2
\end{align*}
where in the last inequality we have used the fact that $\sum_{{p\in I_j\cap {P_{\mathcal{D}}}, p\mid s}}1\le \sum_{p \in I_j \cap {P_{\mathcal{D}}}} v_p(s)\le \nu_j$, again by Condition \ref{con:weight-condition}. Subsitute back to \eqref{eq:decomposition-of-AD} we have $$\left\|\mathcal{A}_{j}\mathcal{D}_\omega^{\sharp}\right\|_{\mathbb{T}}\le 2\beta_j\sqrt{\nu_j+1}\left\|\mathcal{D}\right\|_{\mathbb{T}}.$$
Multiply by another $\mathcal{A}_{j}$ will only increase the degree of primes by at most $1$, so inductively we have $$\left\|\mathcal{A}^{k+1}_{j}\mathcal{D}_\omega^{\sharp}\right\|_{\mathbb{T}}\le 2\beta_j\sqrt{\nu_j+k+1}\left\|\mathcal{A}^{k}_{j}\mathcal{D}_\omega^{\sharp}\right\|_{\mathbb{T}}\le\cdots\le\left(2 \beta_j\right)^{k+1} \sqrt{\frac{\left(\nu_j+k+1\right)!}{\nu_{j}!}}\left\|\mathcal{D}\right\|_{\mathbb{T}} .$$ Expanding the exponential, we obtain $$\begin{aligned}
\left\|e^{\mathcal{A}_j} \mathcal{D}_\omega^{\sharp}\right\|_{\mathbb{T}} & \leq \sum_{k \geq 0} \frac{1}{k!}\left\|\mathcal{A}_j^k \mathcal{D}_\omega^{\sharp}\right\|_{\mathbb{T}}  \leq\left(\sum_{k \geq 0} \frac{\left(2 \beta_j\right)^k}{k!} \sqrt{\frac{\left(\nu_j+k\right)!}{\nu_{j}!}}\right)\left\|\mathcal{D}_\omega^{\sharp}\right\|_{\mathbb{T}}\le e^{2\left(\sqrt{\nu_j+1} \beta_j+\beta_j^2\right)}\left\|\mathcal{D}\right\|_{\mathbb{T}}.
\end{aligned}$$ On the other hand, the series $\mathcal{B}_{j}$ converges absolutely and its absolute series is bounded by $\gamma_j$. Hence, we have $\left|e^{\mathcal{B}_j(U)}\right|^2=e^{2 \operatorname{Re} \mathcal{B}_j(U)} \leq e^{2 \gamma_j} $ and $$\begin{aligned}
\left\|e^{\mathcal{A}_j+\mathcal{B}_j} \mathcal{D}_\omega^{\sharp}\right\|_{\mathbb{T}}^2 & =\mathbb{E}_{\mathbb{T}}\left[e^{2 \operatorname{Re} \mathcal{B}_j}\left|e^{\mathcal{A}_j} \mathcal{D}_\omega^{\sharp}\right|^2\right] \leq e^{2 \gamma_j}\left\|e^{\mathcal{A}_j} \mathcal{D}_\omega^{\sharp}\right\|_{\mathbb{T}}^2\le e^{4 \beta_j \sqrt{\nu_j+1}+4 \beta_j^2+2\gamma_j}\left\|\mathcal{D}\right\|^2_{\mathbb{T}} .
\end{aligned}$$
Hence, we have $$\begin{aligned}
\left\|\mathcal{D}_\omega^{\sharp} \prod_{p \in P_{\mathcal{D}}}\left(\left|A_p\right|+\left|C_p\right| \sum_{k \geq 1} p^{-k {\sigma_*}} U_p^k\right)\right\|_{\mathbb{T}}^2\leq&\left(\prod_{p \in {P_{\mathcal{D}}}}\left|A_p\right|^2\right)\left\|\mathcal{D}_\omega^{\sharp} \prod_{j=1}^{n-Y} e^{\mathcal{A}_j+\mathcal{B}_j}\right\|_{\mathbb{T}}^2 \\
\leq & \left(\prod_{p \in P_{\mathcal{D}}}\left|A_p\right|^2\right)e^{ \sum_{j=1}^{n-Y}4 \beta_j \sqrt{\nu_j+1}+4 \beta_j^2+2 \gamma_j}\left\|\mathcal{D}\right\|_{\mathbb{T}}^2 .
\end{aligned}$$
Next, we estimate the coefficients $\beta_j,\gamma_j$ and $\sqrt{\nu_j+1}$. The bound $\sqrt{\nu_j+1}\le C(1+(n-j)^{400})$ follows from Condition \ref{con:weight-condition} directly. With $M_z=1+L|z|$, the estimates
\begin{align*}
 \frac{|C_p|p^{-\sigma}}{|A_p|}\ll p^{-1/2}\min\left\{1,\frac{M_z\log p}{L}\right\},
\qquad \frac{|C_p|p^{-2\sigma}}{|A_p|(1-p^{-\sigma})}\ll p^{-1}\min\left\{1,\frac{M_z\log p}{L}\right\}
\end{align*}
hold on $\Re z=1/L$ for $\sigma\ge{\sigma_*}$, and throughout $-\kappa_0u\le\Re z\le1/L$ for $\sigma\ge \sigma_{\rm m}$. Since $\sum_{p\in I_j}p^{-1}\ll1$ and $\log p\le e^j$, we have $\beta_j+\gamma_j\ll\min\{1,M_ze^{j-n}\}$. This implies $$ \sum_{j=1}^{n-Y}4 \beta_j \sqrt{\nu_j+1}+4 \beta_j^2+2 \gamma_j\leq C \sum_{r \geq Y}\left(1+r^{400}\right) \min \left\{1, M_z e^{-r}\right\} \leq C_Y\left[\log \left(2+M_z\right)\right]^{401} .$$ On the other hand, the product over $|A_p|$ satisfies, on $-\kappa_0 u \leq \Re z \leq 1 / L$, we have $$\begin{aligned}
\prod_{p \in P_{\mathcal{D}}}\left|A_p\right|^2 & \leq \prod_p \frac{1-p^{-1-2 u}}{1-p^{-1-2\left(1-\kappa_0\right) u}}=\frac{\zeta\left(1+2\left(1-\kappa_0\right) u\right)}{\zeta(1+2 u)} \ll \frac{1}{1-\kappa_0}\ll_{\kappa_0} 1 .
\end{aligned}$$ In the second inequality we have used $$\left|A_p\right|^2\le 1-p^{-1-2 u}+p^{-1-2\left(1-\kappa_0\right) u}\le \frac{1-p^{-1-2 u}}{1-p^{-1-2\left(1-\kappa_0\right) u}}.$$
Hence, we have $$\left\|\mathcal{D}_\omega^{\sharp} \prod_{p \in P_{\mathcal{D}}}\left(\left|A_p\right|+\left|C_p\right| \sum_{k \geq 1} p^{-k {\sigma_*}} U_p^k\right)\right\|_{\mathbb{T}}^2 \le C_{\kappa_0}e^{C_Y(\log(2+L|z|))^{401}}\|\mathcal D\|^2_{\mathbb{T}}.$$
This holds on $\Re z=1/L$ for $\sigma\ge{\sigma_*}$, and on the
full strip for $\sigma\ge \sigma_{\rm m}$. On the other hand, using $$\left|A_p\right|^2+\frac{\left|C_p\right|^2 p^{-2 {\sigma_*}}}{1-p^{-2 {\sigma_*}}} \leq 1+C p^{-2 {\sigma_*}} \min \left\{1, \frac{M_z \log p}{L}\right\}^2 ,$$ we have $$\begin{aligned}
\prod_{\substack{p \geq 7 \\
p \notin P_{\mathcal{D}}}}\left(\left|A_p\right|^2+\frac{\left|C_p\right|^2 p^{-2 {\sigma_*}}}{1-p^{-2 {\sigma_*}}}\right) \leq \exp \left(C \sum_{\substack{p \geq 7 \\
p \notin P_{\mathcal{D}}}} p^{-2 {\sigma_*}} \min \left\{1, \frac{M_z \log p}{L}\right\}^2\right)\le CM_z^{C}
\end{aligned}$$ where the last inequality is obtained from $$\sum_{\substack{p \geq 7 \\
p \notin P_{\mathcal{D}}}} p^{-2 {\sigma_*}} \min \left\{1, \frac{M_z \log p}{L}\right\}^2\ll 1+\int_0^{\infty} e^{-{3.996} x} \min \left\{1, M_z x\right\}^2 \frac{d x}{x}\leq C\left(1+\log M_z\right).$$ Above all, we have \begin{equation}\label{eq:final-bound-on-DF}
    \left\|\mathcal{D}_\omega^{\sharp} \mathcal{F}_{{\sigma_*}, z}^{\sharp}\right\|_{\mathbb{T}}\leq Ce^{C_Y(\log(2+L|z|))^{401}}\|\mathcal D\|_{\mathbb{T}}
\end{equation}
{uniformly on $\Re z=1/L$}. Integration by parts and use the estimates $ \|\varrho^{(k)}\|_1\le C^{k+1}(k!)^2$ from \cite[Appendix A, Lemmas A.1 and A.3]{MarcoSauzin2003} gives $ \left|H_L\left((1+i\xi)/L\right)\right|
 \le Ce^{-c\sqrt{1+|\xi|}}.$ Substitute this bound and \eqref{eq:final-bound-on-DF} into \eqref{eq:bound-transfer-to-complex} gives
\begin{align*}
 \left\|\mathcal D_\omega
 \left(1+\sum_{n\ge1}c_{\sigma_{\rm m}}(n)n^{-{\sigma_*}}U(n)\right)\right\|_{\mathbb{T}}\ll&\|\mathcal D\|_{\mathbb{T}}
 \int_{\mathbb R}
 \frac{\exp\{-c\sqrt{1+|\xi|}
                    +C_Y[\log(3+|\xi|)]^{401}\}}
      {\sqrt{1+\xi^2}}\,d\xi
 \ll\|\mathcal D\|_{\mathbb{T}}.
\end{align*}
 This argument also bounds $\|\mathcal D_\omega(1+\mathcal P_{\sigma_{\rm m}}({\sigma_*};U))\|_{\mathbb{T}}\ll\|\mathcal D\|_{\mathbb{T}}$, since $\mathcal P_{\sigma_{\rm m}}({\sigma_*};U))$ is a truncated version of $\sum_{n\ge1}c_{\sigma_{\rm m}}(n)n^{-\sigma}U(n)$. Thus, the bound \eqref{eq:mollifier-remainder-left} is concluded.

Finally, we establish \eqref{eq:mollifier-polynomial-uniform-moment}, where we take take $\sigma\ge \sigma_{\rm m}$. Since $H_L(0)=1$ and $\mathcal F_{\sigma,0}=1$, another Mellin inversion and residual calculus gives
\[
 \sum_{n\ge1}c_{\sigma_{\rm m}}(n)n^{-\sigma}U(n)
 =\frac1{2\pi i}\int_{\Re z=-\kappa_0u}
                 \frac{H_L(z)}z\mathcal F_{\sigma,z}(U)\,dz.
\] On $z=-\kappa_0u+i\xi/L$, the same integration by parts gives $ |H_L(z)|\le Ce^{-\kappa_0c_1w
                         -c\sqrt{|{-\kappa_0w+i\xi}|}}$. On the full closed strip the bound $|H_L(z)|\le Ce^{c_2}e^{-c\sqrt{|Lz|}}$, together with
\eqref{eq:final-bound-on-DF}, justify shifting the contour
in \eqref{eq:mollifier-mellin} to $\Re z=-\kappa_0u$, and imply
\begin{align*}
 \|\mathcal D_\omega\mathcal P_{\sigma_{\rm m}}(\sigma;U)\|_{\mathbb{T}}
 \ll e^{-\kappa_0c_1w}\|\mathcal D\|_{\mathbb{T}} \ll e^{-\lambda_*v/2}\|\mathcal D\|_{\mathbb{T}}.
\end{align*}
Finally Lemma~\ref{lem:rational-mean-value}, again with numerator bound $NH$ and denominator bound $N$, gives
\begin{align}
 \mathbb E\left[|\mathcal D(\tau)|^2
 |\mathcal P_{\sigma_{\rm m}}(\sigma+i(\tau+\omega))|^2\right]=\{1+O(N^2H/T)\}
       \|\mathcal D_\omega\mathcal P_{\sigma_{\rm m}}(\sigma;U)\|_{\mathbb{T}}^2
 \ll e^{-\lambda_*v}\|\mathcal D\|^2_{\mathbb{T}}
\end{align}
which concludes \eqref{eq:mollifier-polynomial-uniform-moment}.
\end{proof}

\section{Rigidity estimates}
\label{sec:zero-counts}

We introduce Selberg's finite polynomial and the weighted zero
estimates used in Proposition~\ref{prop:supercritical-same-height-residual}.
Write $\Lambda(m)=\log p$ if $m=p^a$, where $p$ is a
prime and $a\ge1$ is an integer, and $\Lambda(m)=0$ otherwise.
For integers $m\ge2$, Selberg's coefficients
\cite[Lemma~10, collected-papers p.~233]{Selberg1946} are
\begin{equation}\label{eq:zp-smoothed-von-mangoldt}
 \Lambda_x(m)=\Lambda(m)
 \begin{cases}
 1,&2\le m\le x,\\
 \frac{\log^2(x^3/m)-2\log^2(x^2/m)}{2\log^2x},
                          &x<m\le x^2,\\
 \frac{\log^2(x^3/m)}{2\log^2x},&x^2<m\le x^3,\\
 0,&m>x^3.
 \end{cases}
\end{equation}
They satisfy $0\le\Lambda_x\le\Lambda$ and agree with $\Lambda$
on $[2,x]$. For a nontrivial zero $\rho=\beta+i\gamma$, with
multiplicity, Selberg's zero-distance parameter is
\begin{equation}\label{eq:zp-delta}
 \delta_x(u)=2\max\left(\left\{\frac2{\log x}\right\}
 \cup\left\{|\beta-\frac{1}{2}|:
       |u-\gamma|\le\frac{x^{3|\beta-\frac{1}{2}|}}{\log x}\right\}\right).
\end{equation}
The baseline remains present when the zero set is empty. This is
$\sigma_{x,u}-\frac12$ in
\cite[(4.1)--(4.2), collected-papers p.~235]{Selberg1946}; symmetry
of the zeros makes the maximum over $\beta-\frac12$ there equal to
the maximum of $|\beta-\frac12|$ above. Define
\begin{equation}\label{eq:zp-dirichlet-polynomial}
 D_x(v,u)=\sum_{2\le m<x^3}\frac{\Lambda_x(m)m^{-iu}}{m^{1/2+v}}
 \quad(v\ge0),\qquad
 D_*(u)=\sup_{v\ge0}|D_x(v,u)|.
\end{equation}
The finite polynomial $D_x$ is distinct from the weight components
$\mathcal D_a$ in \eqref{eq:weight-components}. Using the odd extension of the phase to $\mathbb{R}$, put
\begin{equation}\label{eq:zp-primitive-notation}
 \mathcal S_1(u)=\frac1\pi\int_0^u\mathcal L_v\,dv,
 \qquad C_\infty=\int_{\frac{1}{2}}^\infty\log|\zeta(\sigma)|\,d\sigma,
\end{equation}
where the singularity at $\sigma=1$ is integrable. For more fundamental properties about $\mathcal{S}_1$, please refer to Selberg's work \cite{Selberg1946}. The primitive polynomial and remainder are
\begin{align}
 P_x(u)=\operatorname{Re}\sum_{2\le m<x^3}
       \frac{\Lambda_x(m)}{\sqrt m\log^2m}m^{-iu},\qquad 
 R_x(u)=\pi\mathcal S_1(u)+C_\infty-P_x(u).\label{eq:zp-centering}
\end{align}
 Where $P_x(u)$ is the primitive in the sense that
\begin{equation*}
 Q_x(u)=P_x'(u)=\operatorname{Im}\sum_{2\le m<x^3}
       \frac{\Lambda_x(m)}{\sqrt m\log m}m^{-iu},
\end{equation*}
and we may view $ R_x(u)$ as a primitive for the sum over large primes in $\mathcal{L}_v/\pi$. Moreover, we have $Q_x'(u)=-\operatorname{Re}D_x(0,u)$. Thus $R_x$ is locally absolutely continuous and
\begin{equation}\label{eq:zp-derivative}
 \mathcal L_u=Q_x(u)+R_x'(u)\quad\text{for almost every }u\in\mathbb R.
\end{equation}
Fix a nonzero weight of \eqref{eq:weight-class} satisfying
Condition~\ref{con:weight-condition} and the parameters of Section~\ref{sec:fixed-choices}; the weight remains $W(\tau)$. We will prove the following rigidity estimate:

\subsection{A weighted rigidity estimate}

Use $\delta_x$ from \eqref{eq:zp-delta}, with $x=T^{c_x}$ as in
\eqref{eq:zp-density-budget}.

\begin{proposition}[Weighted zero-distance estimates]
\label{prop:zp-zero-moments}
For every fixed $\nu>0$, uniformly in the admissible nonzero
weights satisfying Condition~\ref{con:weight-condition} and deterministic $|h|\le3T/16$,
\begin{equation}\label{eq:zp-delta-moment}
 \mathbb E_W\delta_x(\tau+h)^\nu\ll_\nu L^{-\nu}.
\end{equation}
Moreover,
\begin{equation}\label{eq:zp-delta-tail}
 \mathbb P_W\!\left\{\delta_x(\tau+h)\ge\frac{2d}{L}\right\}
 \ll
 \begin{cases}
 e^{-(\lambda_E-6c_x)d}+{T^{-c_E/8}},
       &4/c_x\le d\le c_E L,\\
 e^{-d/8},&c_E L<d\le L/2.
 \end{cases}
\end{equation}
\end{proposition}
We would need the following lemma, follows from the mollification argument.
\begin{lemma}\label{lem:zero-existence}
Uniformly for deterministic $u,H$ satisfying
\[
 {2}\le u\le c_E L,\qquad |H|+u_*\le \frac{T}{4},
\]
we have
\begin{equation}\label{eq:zero-existence}
 \mathbb P_W\left(\exists\rho:\ u\le L\left|\beta_\rho-\frac{1}{2}\right|\le2u,
             \ |L(\gamma_\rho-\tau-H)|\le u\right)
 \ll e^{-\lambda_Eu}.
\end{equation}
Here $\rho=\beta_\rho+i\gamma_\rho$ ranges over the nontrivial
zeros of $\zeta$.
\end{lemma}

\begin{proof}
Use the mollifier in Proposition~\ref{prop:long-detector}, designed at
\[
 \sigma_{\rm m}=\frac{1}{2}+\frac{{0.999}u}{L}.
\]
Its coefficients stay fixed throughout the argument. Since the zeros are symmetric about the critical line, it suffices
to bound the probability $ \mathbb P_W(\exists\rho:\rho-i\tau\in\mathcal C)$, where
\[
 \mathcal C=
 \left[\frac{1}{2}+\frac{u}{L},\frac{1}{2}+\frac{2u}{L}\right]+i\left[H-\frac{u}{L},H+\frac{u}{L}\right].
\]
Choose the grid
\[
 z_{j,k}=\frac{1}{2}+\frac uL\left(1+\frac j{{32000}}\right)
       +i\left(H+\frac uL\left(\frac{k}{{16000}}-1\right)\right),
 \qquad 0\le j,k\le{32000}.
\]
Every point of $\mathcal C$ lies within
$\frac{u}{{16000}L}$ of a grid point.
On each disk $|z-z_{j,k}|<\frac{u}{{4000}L}$, the choice $c_E\le u_*/8$ gives
$\sigma_{\rm m}\le\Re z\le\frac12+u_*$ and $|\Im z|\le T/4$.
The function $z\mapsto(\zeta\mathcal M_{\sigma_{\rm m}}-1)(z+i\tau)$ is holomorphic
there. If a zero occurs in $\mathcal C+i\tau$, its radius-$\frac{u}{{8000}L}$ disk
lies in one of these radius-$\frac{u}{{4000}L}$ disks, and
$(\zeta\mathcal M_{\sigma_{\rm m}}-1)(\rho)=-1$. Thus the submean inequality,
Fubini and \eqref{eq:upper-long-detector}, with planar measure
$dA(z)=d(\Re z)\,d(\Im z)$, give
\begin{align*}
 \mathbb P_W(\exists\rho:\rho-i\tau\in\mathcal C)
 \le\frac{({8000}L)^2}{\pi u^2}
       \sum_{j,k=0}^{{32000}}
       \int_{|z-z_{j,k}|<\frac{u}{{4000}L}}
       \mathbb E_W|(\zeta\mathcal M_{\sigma_{\rm m}}-1)(z+i\tau)|^2\,dA(z)
 \ll e^{-\lambda_Eu}.
 \end{align*}
The last step uses $c_E\le c_0/(8\lambda_*)$ and $\lambda_E<\lambda_*$.
\end{proof}

\begin{proof}[Proof of Proposition \ref{prop:zp-zero-moments}]
By symmetry of zeros, it suffices to consider $\beta\geq \frac{1}{2}$. For ${2}\le v\le L/2$, put $B(v)=c_x^{-1}e^{6c_xv}$ and let
\[
 N_v(t)=\#\left\{\rho=\beta+i\gamma:
     v\le L\left(\beta-\frac{1}{2}\right)\le2v,\quad |L(\gamma-t)|\le B(v)\right\},
\]
with multiplicity. Every zero in this horizontal layer contributing
to \eqref{eq:zp-delta} lies in the displayed ordinate window.
Cover $[-B(v),B(v)]$ by $O(1+B(v)/v)$ intervals of radius $v$
centered in that interval.
Since $B(v)/L+u_*=o(T)$, we may apply
Lemma~\ref{lem:zero-existence} for $|h|\le3T/16$.
For ${2}\le v\le c_EL$, \eqref{eq:zero-existence} gives
\[
 \mathbb P_W\{N_v(\tau+h)>0\}
 \ll\left(1+\frac{B(v)}{v}\right)e^{-\lambda_Ev}
 \ll_{c_x}e^{-(\lambda_E-6c_x)v}\ll e^{-v/8}.
\]
For $c_EL\le v\le L/2$, use Selberg's scalar zero-density
estimate \cite[Theorem~1, collected-papers p.~232]{Selberg1946}, in the form
\begin{equation}\label{eq:zp-selberg-density}
 N\left(\frac{1}{2}+\frac{v}{L},3T\right)\ll TL e^{-v/4}.
\end{equation}
Here $N(\sigma,H)$ counts zeros with $\beta\ge\sigma$ and
$0<\gamma\le H$, including multiplicity. Every contributing zero
has $0<\gamma<3T$ and occupies an interval of sampled heights
of length at most $2B(v)/L$. Thus \eqref{eq:weight-supremum} gives
\[
 \mathbb P_W\{N_v(\tau+h)>0\}\le\mathbb E_WN_v(\tau+h)
 \ll T^{2\theta}\frac{B(v)}{TL}N\left(\frac{1}{2}+\frac{v}{L},3T\right)\ll e^{-v/8},
\]
where the last step uses \eqref{eq:zp-density-budget}. For $d\ge4/c_x$ the deterministic
term in \eqref{eq:zp-delta} is smaller than $2d/L$. Consequently,
\[
 \{\delta_x(t)\ge2d/L\}
 \subset\bigcup_{\substack{\ell\ge0\\2^\ell d\le L/2}}
                 \{N_{2^\ell d}(t)>0\}.
\]
Summing the first bound for $2^\ell d\le c_E L$ and the second
for $2^\ell d>c_E L$ proves \eqref{eq:zp-delta-tail}.
Since $\delta_x\le1$ for sufficiently large $T$, integration of
these tails gives
\[
 L^\nu\mathbb E_W\delta_x(\tau+h)^\nu
 \ll_\nu1+\int_{4/c_x}^{c_E L}
 u^{\nu-1}\{e^{-(\lambda_E-6c_x)u}+T^{-c_E/8}\}\,du
 +\int_{c_E L}^{L/2}u^{\nu-1}e^{-u/8}\,du\ll_\nu1.
\]
This proves \eqref{eq:zp-delta-moment}.
\end{proof}

\subsection{Weighted primitive moment bound}

Use $D_x,D_*$ from \eqref{eq:zp-dirichlet-polynomial} and
the fixed order ${1000}$.

\begin{lemma}[Weighted moments of the derivative polynomial]
\label{lem:zp-dsup}
Under the fixed length condition \eqref{eq:zp-primitive-length},
uniformly in every deterministic real shift $h$,
\begin{equation}\label{eq:zp-dsup}
 \|D_*(\tau+h)\|_{{2000},W}\ll L.
\end{equation}
\end{lemma}

\begin{proof}
Prime powers of exponent at least two contribute $O(\log x)$
pointwise, and the primes $2,3,5$ contribute $O(1)$. For
$1\le j\le n-Y$, let
\begin{align*}
 \boldsymbol{a}_j(v)=\left(\Lambda_x(p)p^{-1/2-v}\right)_
                 {p\in I_j,\ 7\le p<x^3},\qquad \boldsymbol{a}_{>}(v)=\left(\Lambda_x(p)p^{-1/2-v}\right)_{T_{n-Y}<p<x^3}.
 \end{align*}
These are vectors indexed by the indicated primes; we use the Euclidean norm $\|\cdot\|_2$ for these vectors. Apply \eqref{eq:sp-created-moment} for $q={1000}$ to each block and its $v$-derivative, and \eqref{eq:pf-haar-moment}
to the independent tail. These complex polynomials have
$(R_+,R_-)=(x^3,1)$, so \eqref{eq:weighted-moment-transfer}
has relative error $ O\left(N_0^2x^{{3000}}/T\right)=o(1)$
by \eqref{eq:zp-primitive-length}, uniformly in $v,h$.
The fundamental theorem of calculus and Minkowski's inequality
therefore give
\begin{align}
 \|D_*(\tau+h)\|_{{2000},W}
 \ll{}&\log x+1+
 \sum_{j=1}^{n-Y}\sqrt{\nu_j+{1000}}
 \left(\|\boldsymbol{a}_j(0)\|_2+\int_0^\infty\|\boldsymbol{a}_j'(v)\|_2\,dv\right)\notag\\
 &+{10\sqrt{10}}
 \left(\|\boldsymbol{a}_{>}(0)\|_2+
                    \int_0^\infty\|\boldsymbol{a}_{>}'(v)\|_2\,dv\right).\label{eq:raw-bound-on-D_*}
\end{align}
Partial summation yields
\[
 \|\boldsymbol{a}_j(0)\|_2+\int_0^\infty\|\boldsymbol{a}_j'(v)\|_2\,dv\ll e^j,
 \qquad
 \|\boldsymbol{a}_{>}(0)\|_2+\int_0^\infty\|\boldsymbol{a}_{>}'(v)\|_2\,dv\ll\log x.
\]
For the second bound one may use
$\|\boldsymbol{a}_{>}'(v)\|_2\ll\min\{(\log x)^2,v^{-2}\}$ for $v>0$.
Since Condition~\ref{con:weight-condition} gives $\nu_j\ll(n-j)^{800}$
and $c_x$ {is} fixed, the
right-hand side of \eqref{eq:raw-bound-on-D_*} is $O(L)$.
\end{proof}

\subsection{A weighted local zero sum}

\begin{proposition}[A tested zero-count estimate]\label{prop:fast-cells}
{For all sufficiently large $T$},
uniformly for $4/{c_x}\le v\le {8}n^2$, $0\le\omega\le c_x$
and $|h|\le2$, we have
\[
 \mathbb E_W\sum_{L|\beta_\rho-\frac{1}{2}|>v}
 \frac{\left(1+\frac{L|\beta_\rho-\frac{1}{2}|}{v}\right)^4
       e^{\omega(L|\beta_\rho-\frac{1}{2}|-v)}}
      {1+\left(\frac{L(\tau+h-\gamma_\rho)}{v}\right)^2}
 {\ll} e^{-\lambda_s v}.
\]
The sum runs over all nontrivial zeros with multiplicity and with
both signs of the ordinate.
\end{proposition}

\begin{proof}
We split the sum into 3 different regions: \begin{align*}
    R^{\rho}_1:=&\left\{\rho: \frac{v}{L}<\left|\beta_\rho-\frac{1}{2}\right|\le c_E,
                   |\gamma_\rho-\tau-h|\le \frac{T}{8}\right\};\\
                   R^{\rho}_2:=&\left\{\rho: \left|\beta_\rho-\frac{1}{2}\right|>c_E,
                   |\gamma_\rho-\tau-h|\le \frac{T}{8}\right\};\\
                   R^{\rho}_3:=&\left\{\rho: \left|\beta_\rho-\frac{1}{2}\right|>\frac{v}{L},
                   |\gamma_\rho-\tau-h|> \frac{T}{8}\right\}.
\end{align*} For $v\le d\le c_E L$ and $t\in\mathbb{R}$, put
\[
 p_d=\sup_{|H|\le3T/16}
       \mathbb P_W\{\delta_x(\tau+H)\ge2d/L\},\qquad M_d(t):=\#\left\{\rho: L\left|\beta_\rho-\frac{1}{2}\right| \geq d, \quad\left|\gamma_\rho-t\right| \leq \frac{v}{2L}\right\}.
\]
 On $R^\rho_1$, we partition further according to the horizontal distance $v+j \leq L|\beta_\rho-\frac{1}{2}|<v+j+1$ and vertical distance $\left(k-\frac{1}{2}\right) \frac{v}{L} \leq \gamma_\rho-\tau-h<\left(k+\frac{1}{2}\right) \frac{v}{L}$, so 
 \begin{equation}\label{eq:zero-sum-in-first-region}
     \mathbb E_W\sum_{\rho\in     R^{\rho}_1}
  \frac{\left(1+\frac{L|\beta_\rho-\frac{1}{2}|}{v}\right)^4
       e^{\omega(L|\beta_\rho-\frac{1}{2}|-v)}}
      {1+\left(\frac{L(\tau+h-\gamma_\rho)}{v}\right)^2}\ll \sum_{\substack{k \in \mathbb{Z},j\ge 0 \\|k|\leq \frac{LT}{8v}+\frac{1}{2}\\j\le c_EL-v}} \frac{\left(2+\frac{j+1}{v}\right)^4 e^{\omega(j+1)}}{1+k^2} \mathbb{E}_W M_{v+j}\left(\tau+h+\frac{k v}{L}\right)
 \end{equation}
For every $\rho$ contributing to $M_d(t)$, we have $\delta_x(t)/2\ge L|\beta_\rho-\frac{1}{2}| \geq v+j$ and \[
 |t-\gamma_\rho|\le\frac{v}{2L}
 \le\frac{e^{3c_xd}}{c_xL}
 \le\frac{x^{3|\beta_\rho-1/2|}}{\log x},
\] where we have used $\log x=c_x L$. By the definition of $\delta_x(t)$, we have $$\begin{aligned}
\left|\sigma_{x, t}+i t-\rho\right|^2 \leq\left(\delta_x(t)+\left|\beta_\rho-\frac{1}{2}\right|\right)^2+\left(t-\gamma_\rho\right)^2  \leq\left(\frac{3}{2} \delta_x(t)\right)^2+\left(\frac{1}{4} \delta_x(t)\right)^2<3 \delta_x(t)^2,
\end{aligned}$$ where $\sigma_{x,t}=\tfrac12+\delta_x(t)$. Summing up over contributing $\rho$ gives us
$$M_{v+j}(t) \ll \delta_x(t)^2\left(\sum_\rho \frac{1}{\left|\sigma_{x, t}+i t-\rho\right|^2}\right) 1_{\left\{\delta_x(t) \geq 2(v+j) / L\right\}}\ll \delta_x(t)(D_*(t)+L) 1_{\left\{\delta_x(t) \geq 2(v+j) / L\right\}} $$
where in the second inequality we have used Selberg's estimate $\sum_\rho |\sigma_{x,t}+it-\rho|^{-2}
 \ll(|D_x(\delta_x(t),t)|+L)/\delta_x(t)$, see \cite[(4.8)]{Selberg1946}.
By H\"older's inequality with exponents $2000,2000,1000/999$,
\eqref{eq:zp-delta-moment}, and Lemma~\ref{lem:zp-dsup},
uniformly for deterministic $|h+k v/L|\le3T/16$ we obtain
\begin{align*}
    \mathbb{E}_W M_{v+j}\left(\tau+h+\frac{k v}{L}\right)
& \ll \left\|\delta_x\left(\tau+H+\frac{k v}{L}\right)\right\|_{2000,W}
     \left\|D_*\left(\tau+H+\frac{k v}{L}\right)+L\right\|_{2000,W}\,p_d^{0.999}\\
    &  \ll p_d^{0.999}.
\end{align*}
Substituting back to \eqref{eq:zero-sum-in-first-region} gives
 \begin{align*}
    & \mathbb E_W\sum_{\rho\in     R^{\rho}_1}
  \frac{\left(1+\frac{L|\beta_\rho-\frac{1}{2}|}{v}\right)^4
       e^{\omega(L|\beta_\rho-\frac{1}{2}|-v)}}
      {1+\left(\frac{L(\tau+h-\gamma_\rho)}{v}\right)^2}\ll \sum_{\substack{j \geq 0 \\ v+j \leq c_E L}}\left(2+\frac{j+1}{v}\right)^4 e^{\omega(j+1)} p_{v+j}^{0.999}\\
     \overset{\eqref{eq:zp-delta-tail}}{\ll} &\sum_{\substack{j \geq 0 \\ v+j \leq c_E L}}\left(2+\frac{j+1}{v}\right)^4 e^{\omega(j+1)}\left(e^{-0.999(\lambda_E-6c_x)(v+q)}
                   +T^{-{0.999}c_E/8}\right)\\
                \ll & e^{-\lambda_c v}+T^{-c_E/10}.
 \end{align*}
    the last inequality thanks to our choices $0.999(\lambda_E-6c_x)>\lambda_c>\lambda_s$ and ${0.999}/8-c_x>1/10$. On $R^{\rho}_2$, symmetry of zero about the critical line, \eqref{eq:zp-selberg-density} and \eqref{eq:weight-supremum} give
\begin{align*}
 \mathbb E_W\sum_{\substack{L|\beta_\rho-\frac{1}{2}|\ge d\\
                   |\gamma_\rho-\tau-h|\le T/8}}
       \frac1{1+\left(\frac{L(\tau+h-\gamma_\rho)}v\right)^2}\ll T^{2\theta}\frac{v}{TL}
       N\!\left(\frac{1}{2}+\frac dL,3T\right)
       \ll T^{2\theta}v e^{-d/4}.
 \end{align*}
Summing over the layers $d=c_E L+q$, $q=0,1,\ldots$, and using
$\theta\le c_E/256$ and $\omega\le c_x\le1/{24000}$ gives
\[
 \mathbb E_W\sum_{\rho\in R^{\rho}_2}
  \frac{\left(1+\frac{L|\beta_\rho-\frac{1}{2}|}{v}\right)^4
       e^{\omega(L|\beta_\rho-\frac{1}{2}|-v)}}
      {1+\left(\frac{L(\tau+h-\gamma_\rho)}{v}\right)^2}
 \ll T^{-c_E/5}.
\]
Finally, the classical local zero count \cite[Theorem~9.2, (9.2.1)]{Titchmarsh} and
$|\beta_\rho-\frac12|<\frac12$ give, pointwise,
\begin{align*}
 \sum_{\rho\in R^{\rho}_3}
  \frac{\left(1+\frac{L|\beta_\rho-\frac{1}{2}|}{v}\right)^4
       e^{\omega(L|\beta_\rho-\frac{1}{2}|-v)}}
      {1+\left(\frac{L(\tau+h-\gamma_\rho)}{v}\right)^2}\ll &\sum_{|\gamma_\rho-\tau-h|>T/8}
       \frac{\left(1+\frac L{2v}\right)^4e^{\omega L/2}}{1+\left(\frac{L(\tau+h-\gamma_\rho)}v\right)^2}
       \ll\frac{L^3T^{c_x/2}}{v^2T}\ll T^{-3/4}.
\end{align*}
Summing up the three ranges, together with $\lambda_c>\lambda_s$, give the claim.
\end{proof}

\section{Phase approximation}
\label{sec:Phase-Approximation}

\subsection{Signed phase approximation}
\label{sec:signed-phase}

We prove Proposition~\ref{prop:supercritical-same-height-residual}.
A strip majorant and minorant give a two-sided approximation to
{the phase $\mathcal L_\tau(h)$};
Proposition~\ref{prop:fast-cells} controls the zero remainders,
and a comparison of prime coefficients gives the exponential error
estimate.

Let $W$ be a nonzero admissible weight of \eqref{eq:weight-class}
satisfying Condition~\ref{con:weight-condition}.
We use the parameters \eqref{eq:selberg-parameters}, the cutoff
\eqref{eq:sp-cell-cutoff}, and the budget
\eqref{eq:zp-density-budget}; in particular
$1<\lambda_s<\lambda_c$ and $\theta\le\min(1/16,c_E/256)$.
The prime paths and normalized weighted norms are those of
\eqref{eq:prime-path} and \eqref{eq:weighted-norms}. Every
observation shift uses the same weight $W(\tau)$.

\subsubsection{Band-limited approximations to the counting step function}

{Write $\mathcal H(x)=\mathbf 1_{x>0}+\tfrac12\mathbf 1_{x=0}$.
We approximate $\mathcal H$ from both sides by entire functions
$F_v^\pm$ of exponential type.}
Fix $\varepsilon_s=10^{-3}$ and, for $v>0$, set
\begin{equation}
 B_- =\frac vL,\qquad B=\frac{v}{(1-\varepsilon_s)L},\qquad
 \Lambda_v=\frac{C_{\rm band}L}{v}.
\end{equation}
Here $C_{\rm band}\ge4$ is a fixed integer chosen below. Let
$\chi$ be real, even and smooth, with $0\le\chi\le1$, equal to one
on $[-1/2,1/2]$ and zero outside $[-1,1]$. For $[x]_+=\max\{x,0\}$,
put
\[
 \widehat A_B(\xi)=
 \frac{(1-B|\xi|/2)_+(1+e^{-i\pi B\xi/2})}
      {2\cosh(B_-\xi)},\qquad
 \varepsilon_{\rm bal}=C_{\varepsilon_s}
                  e^{-\varepsilon_sB\Lambda_v/4},
\]
where $C_{\varepsilon_s}$ is a sufficiently large fixed constant.
For $\xi\in\mathbb R$ and $z\in\mathbb C$, define
\begin{equation}\label{eq:sp-multiplier}
 m_v^\pm(\xi)
 =\chi(\pm\xi/\Lambda_v)(1\pm iB\xi)\operatorname{sech}(\pm B\xi)
    \pm\varepsilon_{\rm bal}B i\xi\widehat A_B(\pm\xi)
\end{equation}
and
\begin{equation}\label{eq:sp-fourier-definition}
 F_v^\pm(z)=\frac12+\frac1{2\pi}
 \int_{-\Lambda_v}^{\Lambda_v}
 \frac{m_v^\pm(\xi)e^{iz\xi}-1}{i\xi}\,d\xi.
\end{equation}

\begin{lemma}[Band-limited approximation of the counting step]
\label{lem:sp-strip-approximation}
For sufficiently large choices of $C_{\varepsilon_s}$ and
$C_{\rm band}$, there exists $v_{\min}>0$ such that, for every
$v\ge v_{\min}$, the following assertions hold.
\begin{enumerate}
    \item The multipliers $m_v^\pm$ are continuous and piecewise
    smooth, with finite second distributional derivatives.
    They satisfy $m_v^\pm(0)=1$, are supported in
    $[-\Lambda_v,\Lambda_v]$, and obey
    \begin{equation}\label{eq:sp-global-multiplier-raw}
    \begin{aligned}
     |m_v^\pm(\xi)|
     &\le \sqrt{1+B^2\xi^2}\operatorname{sech}(B\xi)
       +\varepsilon_{\rm bal}B|\xi|
          \mathbf 1_{\{B|\xi|\le2\}}\\
     &\le 3,\qquad \xi\in\mathbb R.
    \end{aligned}
    \end{equation}

    \item The functions $F_v^\pm$ are entire of exponential type
    at most $\Lambda_v$ and real-valued on $\mathbb R$. Moreover,
    \[
     \widehat{(F_v^\pm)'}(\xi)=m_v^\pm(\xi),
     \qquad F_v^-(z)=1-F_v^+(-z).
    \]

    \item For every $x\in\mathbb R$ and $|b|\le B_-$, we have
    \begin{equation}\label{eq:sp-averaged-majorant-properties}
    \begin{gathered}
     \operatorname{Re}F_v^-(x+ib)
     \le\mathcal H(x)
     \le\operatorname{Re}F_v^+(x+ib),\\
     \int_{\mathbb R}
       \big(F_v^\pm(x)-\mathcal H(x)\big)\,dx
       =\pm B(1+\varepsilon_{\rm bal}).
    \end{gathered}
    \end{equation}

    \item On the real axis, uniformly in $x\in\mathbb R$,
    \begin{equation}\label{eq:sp-real-axis-decay}
     0\le\pm\big(F_v^\pm(x)-\mathcal H(x)\big)
       \le\frac{C}{1+(x/B)^2}.
    \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We first construct a majorant of $\mathcal H$ in the strip
$|\operatorname{Im}z|<B$ without imposing a frequency cutoff.
We then truncate its Fourier transform and introduce a
band-limited correction to compensate for the truncation error.

\medskip
\noindent\emph{The majorant before truncation.}
Consider the functions
\[
 K_B(z)=\frac1{2B}\operatorname{sech}\frac{\pi z}{2B},
 \qquad
 F_+(z)=\frac12+\int_0^z K_B(w)\,dw+BK_B(z).
\]
Both functions are analytic in the strip
$|\operatorname{Im}z|<B$, and direct integration gives
\[
 F_+(z)=\frac2\pi\arctan\left(e^{\pi z/(2B)}\right)
       +\frac12\operatorname{sech}\frac{\pi z}{2B}.
\]
We claim that
\begin{equation}\label{eq:sp-uncut-majorant}
 \operatorname{Re}F_+(x+ib)\ge\mathcal H(x),
 \qquad x\in\mathbb R,\quad |b|<B.
\end{equation}
To see this, put
\[
 u=\frac{\pi x}{2B},\qquad
 \theta=\frac{\pi b}{2B}.
\]
Since $|\theta|<\pi/2$, we have
\[
 \operatorname{Re}F_+(x+ib)
 =\frac12+\frac1\pi
       \arctan\left(\frac{\sinh u}{\cos\theta}\right)
 +\frac12\frac{\cosh u\cos\theta}
                 {\sinh^2u+\cos^2\theta}.
\]
The assertion is immediate for $x\le0$. For $x>0$, let
\[
 \psi=\arctan\left(\frac{\cos\theta}{\sinh u}\right)
 \in(0,\pi/2).
\]
Using $\cosh^2u\ge\sinh^2u+\cos^2\theta$, we obtain
\begin{align*}
 \operatorname{Re}F_+(x+ib)
 &=1-\frac{\psi}{\pi}
   +\frac12\frac{\cosh u\cos\theta}
                   {\sinh^2u+\cos^2\theta}\\
 &\ge 1-\frac{\psi}{\pi}+\frac12\sin\psi
 \ge1,
\end{align*}
where the last inequality follows from
$\sin\psi\ge2\psi/\pi$. This proves
\eqref{eq:sp-uncut-majorant}.

Since $K_B$ is an even probability density on $\mathbb R$,
the function
\[
 \frac12+\int_0^xK_B(w)\,dw-\mathcal H(x)
\]
is odd and integrable. Consequently,
\begin{equation}\label{eq:sp-uncut-mass}
 \int_{\mathbb R}\big(F_+(x)-\mathcal H(x)\big)\,dx=B.
\end{equation}
Moreover, the Fourier transform of the hyperbolic secant gives
\[
 \widehat K_B(\xi)=\operatorname{sech}(B\xi),
 \qquad
 \widehat{F_+'}(\xi)
 =(1+iB\xi)\operatorname{sech}(B\xi).
\]
The explicit formula for $F_+$ also gives
\begin{equation}\label{eq:sp-uncut-decay}
 0\le F_+(x)-\mathcal H(x)
 \ll e^{-\pi|x|/(2B)}.
\end{equation}

\medskip
\noindent\emph{The frequency truncation.}
Let $A_B$ denote the inverse Fourier transform of
$\widehat A_B$ and write
\[
 E_v(z)=F_v^+(z)-F_+(z)
             -\varepsilon_{\rm bal}BA_B(z).
\]
By Fourier inversion and \eqref{eq:sp-fourier-definition},
\[
 E_v(z)=\frac1{2\pi}\int_{\mathbb R}
 \frac{\chi(\xi/\Lambda_v)-1}{i\xi}
 (1+iB\xi)\operatorname{sech}(B\xi)e^{iz\xi}\,d\xi.
\]
The integrand vanishes for $|\xi|\le\Lambda_v/2$.
Furthermore, for $|b|\le B_-=(1-\varepsilon_s)B$,
\[
 \operatorname{sech}(B\xi)e^{-b\xi}
 \ll e^{-\varepsilon_sB|\xi|}.
\]
After the change of variables $\eta=B\xi$, estimating the
integral directly and integrating by parts twice give
\begin{equation}\label{eq:sp-cutoff-error}
 \sup_{|b|\le B_-}|E_v(x+ib)|
 \ll_{\varepsilon_s}
 e^{-\varepsilon_sB\Lambda_v/4}
 \left(1+\left(\frac{x}{B}\right)^2\right)^{-1}.
\end{equation}
Indeed, the $L^1$ norms of the rescaled Fourier integrand and
its first two derivatives, after removing the oscillatory
factor $e^{ix\eta/B}$, are
$O_{\varepsilon_s}(e^{-\varepsilon_sB\Lambda_v/4})$,
uniformly in $|b|\le B_-$.
Since the Fourier transform of $E_v$ vanishes in a
neighborhood of the origin, we also have
\begin{equation}\label{eq:sp-cutoff-zero-mass}
 \int_{\mathbb R}E_v(x)\,dx=0.
\end{equation}

\medskip
\noindent\emph{The correction term.}
It remains to show that the correction
$\varepsilon_{\rm bal}BA_B$ dominates the truncation error
throughout the strip. Define
\[
 k_0(x)=\frac1{2\pi}\left\{
       \left(\frac{\sin x}{x}\right)^2+
       \left(\frac{\sin(x-\pi/2)}{x-\pi/2}\right)^2
                        \right\},
 \qquad
 k_{0,B}(x)=\frac1B k_0\left(\frac{x}{B}\right).
\]
The two summands in $k_0$ have no common zeros. Using
$\sin^2x+\cos^2x=1$, we obtain
\[
 k_0(x)\asymp\frac1{1+x^2},
 \qquad
 \int_{\mathbb R}k_0(x)\,dx=1.
\]
A direct Fourier transform computation gives
\[
 \widehat{k}_{0,B}(\xi)
 =\frac12(1-B|\xi|/2)_+
       (1+e^{-i\pi B\xi/2}),
\]
and hence
\[
 \widehat A_B(\xi)
 =\frac{\widehat{k}_{0,B}(\xi)}{\cosh(B_-\xi)}.
\]

By the Poisson formula for a strip
\cite[Appendix~B, Theorem~B.1 and Lemma~B.2]{Corso2026},
for every $|b|\le B_-$ we have
\[
 \operatorname{Re}A_B(x+ib)
 =(k_{0,B}*\nu_b)(x),
 \qquad
 \widehat\nu_b(\xi)
 =\frac{\cosh(b\xi)}{\cosh(B_-\xi)},
\]
where $\nu_b$ is a probability measure on $\mathbb R$.
Differentiating its Fourier transform at the origin yields
\[
 \int_{\mathbb R}y^2\,d\nu_b(y)=B_-^2-b^2.
\]
In particular, Chebyshev's inequality gives
\[
 \nu_b([-2B_-,2B_-])\ge\frac34.
\]
It follows that
\begin{align*}
 \operatorname{Re}A_B(x+ib)
 &\ge\int_{|y|\le2B_-}k_{0,B}(x-y)\,d\nu_b(y)\\
 &\gg\frac1B
       \left(1+\left(\frac{x}{B}\right)^2\right)^{-1},
\end{align*}
uniformly for $|b|\le B_-$. On the real axis, the corresponding
upper bound follows from
\[
 1+(x/B)^2
 \le 2\big(1+((x-y)/B)^2\big)\big(1+(y/B)^2\big)
\]
and the second moment bound for $\nu_0$. Thus
\begin{equation}\label{eq:sp-correction-decay}
 A_B(x)\asymp\frac1B
       \left(1+\left(\frac{x}{B}\right)^2\right)^{-1},
 \qquad
 \int_{\mathbb R}A_B(x)\,dx=1.
\end{equation}

Recall that
\[
 \varepsilon_{\rm bal}
 =C_{\varepsilon_s}e^{-\varepsilon_sB\Lambda_v/4}.
\]
Taking $C_{\varepsilon_s}$ sufficiently large, the preceding
lower bound and \eqref{eq:sp-cutoff-error} imply that
\[
 \varepsilon_{\rm bal}B
       \operatorname{Re}A_B(x+ib)
 \ge |E_v(x+ib)|
\]
throughout $|b|\le B_-$. Combining this with
\eqref{eq:sp-uncut-majorant} gives
\[
 \operatorname{Re}F_v^+(x+ib)
 \ge\operatorname{Re}F_+(x+ib)
 \ge\mathcal H(x).
\]
Moreover, by \eqref{eq:sp-uncut-mass},
\eqref{eq:sp-cutoff-zero-mass} and
\eqref{eq:sp-correction-decay},
\[
 \int_{\mathbb R}\big(F_v^+(x)-\mathcal H(x)\big)\,dx
 =B+\varepsilon_{\rm bal}B.
\]
The real-axis decay \eqref{eq:sp-real-axis-decay} for $F_v^+$
follows from \eqref{eq:sp-uncut-decay},
\eqref{eq:sp-cutoff-error} and \eqref{eq:sp-correction-decay}.

\medskip
\noindent\emph{The multipliers and the choice of parameters.}
Since $\widehat A_B$ is continuous, piecewise smooth and
supported in $[-2/B,2/B]$, the same regularity holds for
$m_v^\pm$, and their second distributional derivatives are
finite measures. Since
\[
 B\Lambda_v=\frac{C_{\rm band}}{1-\varepsilon_s}\ge4,
\]
both multipliers are supported in $[-\Lambda_v,\Lambda_v]$.
Furthermore, $A_B$ is a probability density by
\eqref{eq:sp-correction-decay}, so that
$|\widehat A_B(\xi)|\le1$. It follows from
\eqref{eq:sp-multiplier} that $m_v^\pm(0)=1$ and
\[
 |m_v^\pm(\xi)|
 \le\sqrt{1+B^2\xi^2}\operatorname{sech}(B\xi)
       +\varepsilon_{\rm bal}B|\xi|
          \mathbf 1_{\{B|\xi|\le2\}}.
\]
Using $\sqrt{1+t^2}\le\cosh t$, we obtain
\eqref{eq:sp-global-multiplier-raw} as soon as
$\varepsilon_{\rm bal}\le1$.

The quotient in \eqref{eq:sp-fourier-definition} is defined
at the origin by continuity. The compact support and conjugate
symmetry of $m_v^\pm$ imply that $F_v^\pm$ are entire of
exponential type at most $\Lambda_v$ and real-valued on
$\mathbb R$. Differentiating under the integral gives
\[
 \widehat{(F_v^\pm)'}(\xi)=m_v^\pm(\xi).
\]
Finally, since $m_v^-(\xi)=m_v^+(-\xi)$, a change of variables
in \eqref{eq:sp-fourier-definition} gives
\[
 F_v^-(z)=1-F_v^+(-z).
\]
The assertions for the minorant now follow from those for
the majorant and the identity
$\mathcal H(-x)=1-\mathcal H(x)$.

Having fixed $C_{\varepsilon_s}$, choose $C_{\rm band}$
sufficiently large that
\[
 \varepsilon_{\rm bal}
 \le\frac{\lambda_s(1-\varepsilon_s)-1}{2}.
\]
This is possible since $\lambda_s(1-\varepsilon_s)>1$
and $B\Lambda_v=C_{\rm band}/(1-\varepsilon_s)$.
In particular, with
\begin{equation}\label{eq:sp-strict-margin}
 \beta_s=\frac{1+\varepsilon_{\rm bal}}{2(1-\varepsilon_s)},
 \qquad 2\beta_s<\lambda_s.
\end{equation}
Finally, choose
\[
 v_{\min}\ge
 \max\left\{4,\,8C_{\rm band},\,
             \frac{C_{\rm band}}{c_x},\,\frac4{c_x}\right\}.
\]
Then $\Lambda_v\le L/8$ and $\Lambda_v\le c_xL$ for every
$v\ge v_{\min}$. This completes the proof.
\end{proof}

\subsubsection{\texorpdfstring{{The phase identity}}{The phase identity}}

Since $\Lambda_v\le\log x$, every frequency below $e^{\Lambda_v}$ has $\Lambda_x(m)=\Lambda(m)$. Define $$ {P_v^\pm}(u)
 :=(({F_v^\pm})^\prime*Q_x)(u)=\operatorname{Im}\sum_{2\le m\le e^{\Lambda_v}}
   \frac{\Lambda(m)}{\sqrt m\log m}\,
        {m_v^\pm}(-\log m)m^{-iu}.$$
For a zero $\rho=\beta_\rho+i\gamma_\rho$, write $b_\rho=\beta_\rho-\frac{1}{2}$. All zero sums below run over the nontrivial zeros, with multiplicity and with both signs of the ordinate.

\begin{lemma}[{An identity for the phase}]
\label{lem:signed-phase-identity}
{Uniformly for} $v_{\min}\le v\le {8}n^2$ and $u\in[T/2,5T/2]$,
\begin{align}
 {\mathcal L_u}={P_v^\pm}(u)
 -&\pi\sum_\rho\left(
      \operatorname{Re}{F_v^\pm}(u-\gamma_\rho+ib_\rho)
                       -{\mathcal H}(u-\gamma_\rho)\right)\notag\\            
 +&(({F_v^\pm}-{\mathcal H})*\vartheta')(u)
 +{o}(1).
 \label{eq:sp-averaged-identity}
\end{align}
The zero sum is absolutely convergent. The error is deterministic
and uniform in the stated ranges.
\end{lemma}

\begin{proof}
Put $F={F_v^\pm}$ and
$\kappa(z)=F'(-z)$. The function $\kappa$ is entire and real on
$\mathbb R$. Two integrations by parts in Fourier inversion,
using \eqref{eq:sp-multiplier}, give,
for $x\in\mathbb R$,
\[
 \sup_{|y|\le3/2}|\kappa(x+iy)|
 \ll\frac{L^4e^{3\Lambda_v/2}}{1+x^2}.
\]
At the finitely many corners of the multiplier, its second
distributional derivative is a finite measure, and the same bound
follows from its total variation. Thus, we may apply Selberg's convolution
formula \cite[Lemma~3, (10)]{Dobner2024} on the critical
line with kernel $\kappa$ at $\sigma=\tfrac12$, and take the imaginary part. Its error term is ${o}(1)$ since $\Lambda_v\le L/8$ and $1/(1+u^2)\ll T^{-2}$. Since $ \widehat\kappa(\log m)
 ={m_v^\pm}(-\log m)$, the imaginary part of the prime sum is ${P_v^\pm}(u)$. This yields
\begin{align}
    (F'*\mathcal L)(u)
& ={P_v^\pm}(u)
 +2\pi\operatorname{Im}\sum_{b_\rho>0}
       \int_0^{b_\rho}F'(u-\gamma_\rho+i\alpha)\,d\alpha
 +{o}(1)\notag\\
 & ={P_v^\pm}(u)
 -\pi\sum_\rho\left(\operatorname{Re}F(u-\gamma_\rho+ib_\rho)
                                      -F(u-\gamma_\rho)\right)
 +{o}(1).
 \label{eq:explicit-formula-in-F'}
\end{align}
{Since $\mathcal H'=\delta_0$, integration by parts against
$d\mathcal L=\pi\sum_\rho\delta_{\gamma_\rho}-\vartheta'(t)\,dt-2\pi\delta_0$
gives the following identity off the zero ordinates. At a zero ordinate
it follows by taking the arithmetic mean of the two lateral limits
on both sides, as in \eqref{eq:canonical-phase}.}
\begin{align*}
 (F'*\mathcal L)(u)
       -{\mathcal L_u}
 =\pi\sum_\rho(F-{\mathcal H})(u-\gamma_\rho)
 -((F-{\mathcal H})*\vartheta')(u)
                  -2\pi(F-{\mathcal H})(u).
 \end{align*}
By \eqref{eq:sp-real-axis-decay},
$|(F-{\mathcal H})(u)|\ll B^2/T^2={o}(1)$.
Substituting back into \eqref{eq:explicit-formula-in-F'} proves \eqref{eq:sp-averaged-identity}. All zero
summands are $O_{v,T}((1+|u-\gamma_\rho|^2)^{-1})$, so the
classical local zero count proves absolute convergence.
\end{proof}

\subsubsection{The two-sided comparison}

Define $$ {\mathcal R_v^{\pm}}(u)=\pi\sum_{|b_\rho|>v/L}
 \left[\pm{\mathcal H}(u-\gamma_\rho)
       \mp\operatorname{Re}{F_v^\pm}(u-\gamma_\rho+ib_\rho)\right]_+.$$
These remainders are nonnegative. Each sum is absolutely convergent
by Lemma~\ref{lem:signed-phase-identity}.

\begin{proposition}[{Comparison with the phase}]

{Uniformly for}
$v_{\min}\le v\le {8}n^2$ and deterministic $|h|\le3/2$,
\begin{align}
 {P_v^-}(\tau+h)-\beta_sv
       -{\mathcal R_v^-}(\tau+h)-{o}(1)
 &\le{\mathcal L_\tau}(h)\notag\\
 &\le {P_v^+}(\tau+h)+\beta_sv
       +{\mathcal R_v^+}(\tau+h)+{o}(1).\label{eq:sp-smoothed-capture}
\end{align}
Both inequalities hold for every $\tau\in[T,2T]$, and there is a constant
${C^\prime}>0$ depending only on the fixed choices such that
\begin{equation}\label{eq:sp-smoothed-remainder-bound}
 \mathbb E\!\left[W(\tau)
       {\mathcal R_v^\pm}(\tau+h)\right]
 \le {C^\prime} e^{-\lambda_sv}\mathbb EW(\tau).
\end{equation}
\end{proposition}

\begin{proof}
By \eqref{eq:sp-real-axis-decay}, for either sign,
\[
 \int_{|x|\le T/4}|x|
       |{F_v^\pm}(x)-{\mathcal H}(x)|\,dx
       \ll B^2\log\left(2+\frac{T}{B}\right).
\]
The masses in \eqref{eq:sp-averaged-majorant-properties} and
Stirling's formula therefore imply, uniformly for
$u\in[T/2,5T/2]$,
\begin{align*}
 (({F_v^\pm}-{\mathcal H})*\vartheta')(u)
 =\pm\frac L2 B(1+\varepsilon_{\rm bal})
   +O\left(B+\frac{B^2\log(2+T/B)}T\right)=\pm\beta_sv+{o}(1).
\end{align*}
In \eqref{eq:sp-averaged-identity}, the zeros with
$|b_\rho|\le v/L$ have a nonpositive contribution for the
majorant and a nonnegative contribution for the minorant.
Keeping the adverse contributions outside the strip gives
\eqref{eq:sp-smoothed-capture}. For $|t|\ge B_-=v/L$, real symmetry
and the majorant give
\[
 [\mathcal H(x)-\operatorname{Re}F_v^+(x+it)]_+
 \le
 \left|\operatorname{Re}
 \left(F_v^+(x+it)-F_v^+(x+iB_-)\right)\right|\ll \left|\int_{\mathbb R}e^{ix\xi}g_t(\xi)\,d\xi\right|
\]
where
\[
 g_t(\xi)=\frac{\cosh(t\xi)-\cosh(B_-\xi)}{i\xi}m_v^+(\xi).
\]
To make the bound uniform, write $b=B_-$ and
$c=\Lambda_vb=C_{\rm band}$. The multiplier has the form
$m_v^+(\xi)=M(b\xi)$, where $M$ is supported on $[-c,c]$,
is continuous and piecewise smooth, and has a finite second
distributional derivative. For $\ell=|t|/b\ge1$,
\[
 g_t(\xi)=bH_\ell(b\xi),\qquad
 H_\ell(s)=-iM(s)\int_1^\ell\sinh(us)\,du.
\]
Differentiating the integral up to twice on $[-c,c]$ gives $ \|H_\ell\|_1+\|D^2H_\ell\|_{\rm TV}
 \le C(1+\ell)^3e^{c(\ell-1)}$. Fourier inversion and two integrations by parts, with the second derivative interpreted as a measure, therefore give
\begin{equation}\label{eq:sp-envelope}
 [\mathcal H(x)-\operatorname{Re}F_v^+(x+it)]_+
 \ll
 \frac{(1+|t|/B_-)^4e^{\Lambda_v(|t|-B_-)}}
      {1+(x/B_-)^2}.
\end{equation}
For the minorant, the exact reflection identity gives $[\operatorname{Re}F_v^-(x+it)-\mathcal H(x)]_+
 =[\mathcal H(-x)-\operatorname{Re}F_v^+(-x-it)]_+$. {Thus \eqref{eq:sp-envelope} gives, for either sign,}
\[
 {\mathcal R_v^\pm}(u)
 \le {C}\sum_{L|b_\rho|>v}
 \frac{\left(1+\frac{L|b_\rho|}{v}\right)^4
                   e^{\frac{\Lambda_v}{L}(L|b_\rho|-v)}}
              {1+\left(\frac{L(u-\gamma_\rho)}{v}\right)^2}.
\]
As $v\ge4/c_x$ and $\Lambda_v/L=C_{\rm band}/v\le c_x$,
Proposition~\ref{prop:fast-cells} gives
\eqref{eq:sp-smoothed-remainder-bound} with the original weight
$W(\tau)$. 
\end{proof}

\subsubsection{Comparison with the prime path}

\begin{proposition}[Comparison of prime coefficients]
{There are constants $r_0^\prime\ge Y$, $T^\prime_{\min}>0$,
and $C>0$, depending only on the fixed choices, with the following property.
Suppose $T\ge T^\prime_{\min}$ and}
\[
 j=n-r\ge0,\qquad r_0^\prime\le r\le n,\qquad
 v_{\min}\le v\le {8}r^2,\qquad
 1\le q\le\frac{v}{16C_{\rm band}},
\]
where $j,r,q$ are integers and $W$ satisfies Condition~\ref{con:weight-condition}
and is supported at cutoff $j$.
Then, uniformly in deterministic real $h$,
\begin{align}
 \|{P_v^\pm}(\tau+h)-S_j(h)\|_{2q,W}
 \le C\left\{1+\sqrt{q(1+r)}
       +v\sum_{s\ge r}(1+s^{400}+\sqrt q)e^{-s}\right\}.\label{eq:sp-common-profile}
\end{align}
\end{proposition}

\begin{proof}
For either sign, \eqref{eq:sp-global-multiplier-raw} bounds
the multiplier $m_v^\pm$ by $3$. For $p\le T_j$,
$B\log p\le ve^{-r}/(1-\varepsilon_s)$. Increase $r_0^\prime$
so that these frequencies, and twice these frequencies, lie in
the flat part of the cutoff and $T_j^2\le e^{\Lambda_v}$.
{From \eqref{eq:sp-multiplier} and $|\widehat A_B|\le1$ we have}
\begin{equation}
 |{m_v^\pm}(-\log p)-1|
 +|{m_v^\pm}(-2\log p)-1|
 \ll B\log p.
\end{equation}
For $p\le e^{\Lambda_v}$, put
\[
 a_p=\frac{{m_v^\pm}(-\log p)
                     -1_{p\le T_j}}{\sqrt p}.
\]
The linear prime correction is
$\operatorname{Im}\sum_pa_pp^{-i(\tau+h)}$.
For $1\le i\le j$, put $s=n-i\ge r$. Partial summation gives
\[
 \sum_{\substack{p\in I_i\\p\ge7}}|a_p|^2
 \ll (Be^i)^2\ll v^2e^{-2s}.
\]
Above $T_j$, the explicit multiplier in \eqref{eq:sp-multiplier} gives
\begin{align}
 \sum_{p>T_j}|a_p|^2
 \ll\sum_{i>j}\left\{(1+Be^i)^2e^{-2Be^{i-1}}
       +\varepsilon_{\rm bal}^2(Be^i)^2 1_{Be^{i-1}\le2}\right\}\ll1+(r-\log v)_+\ll1+r.
\end{align}
Use \eqref{eq:sp-created-moment} on each retained block,
with degree at most $C_{\rm deg}s^{800}$ by Condition~\ref{con:weight-condition}, and use
\eqref{eq:pf-haar-moment} on the primes above $T_j$, which are
absent from $W$. Minkowski's inequality gives
\[
 \left\|\operatorname{Im}\sum_pa_pp^{-ih}U_p
             \right\|_{2q,W,\mathbb T}
 \le C\left\{1+\sqrt{q(1+r)}
       +v\sum_{s\ge r}(1+s^{400}+\sqrt q)e^{-s}\right\}.
\]
The square correction on retained primes is bounded pointwise by
\[
 \frac12\sum_{p\le T_j}
 \frac{|{m_v^\pm}(-2\log p)-1|}{p}
 \le CB\sum_{p\le T_j}\frac{\log p}{p}
 \le Cve^{-r}.
\]
For omitted primes, write their square contribution as
$\operatorname{Im}\sum_pc_pp^{-2ih}U_p^2/p$, where $|c_p|\le3/2$.
These variables are absent from $W$. Applying
\eqref{eq:pf-haar-moment} with $d_p=2$ gives
\[
 \left\|\operatorname{Im}\sum_{p>T_j}
             \frac{c_pp^{-2ih}U_p^2}{p}\right\|_{2q,W,\mathbb T}
 \le C\sqrt q\left(\sum_{p>T_j}\frac1{p^2}\right)^{1/2}
 \le C\sqrt q.
\]
All higher prime powers are bounded pointwise by
\[
 3\sum_p\sum_{a\ge3}\frac1{a p^{a/2}}<\infty.
\]
Apply \eqref{eq:weighted-moment-transfer} to the entire linear
and square correction. Every monomial has numerator and denominator
at most $e^{\Lambda_v}$, since $T_j^2\le e^{\Lambda_v}$, and
\[
 2\theta+\frac{2q\Lambda_v}{L}
 \le2\theta+\frac18<1.
\]
Thus the relative transfer error is $O(T^{-c})$, uniformly for all
admissible $q$, including $q={O}(n^2)$. Taking the $2q$-th root
and adding the pointwise higher-power bound proves
\eqref{eq:sp-common-profile}.
\end{proof}

\begin{corollary}[An exponential estimate]
\label{prop:upper-fixed-profile}
{After increasing the fixed cutoff $r_0^\prime$ from the
preceding proposition if necessary, the following holds.}
For every $\varepsilon_1,R>0$ there is $K_{\rm prof}\ge1$ such that if
$T\ge T^\prime_{\min}$ and
\[
 j=n-r\ge0,\qquad r_0^\prime\le r\le n,\qquad
 K_{\rm prof}r\le v\le {8}r^2,
\]
then weights satisfying Condition~\ref{con:weight-condition} and supported
at cutoff $j$ satisfy, for either sign,
\begin{equation}\label{eq:sp-profile-tail}
 \mathbb E\!\left[W(\tau)
  1_{\{|{P_v^\pm}(\tau+h)-S_j(h)|>\varepsilon_1v\}}\right]
 \le e^{-Rv}\mathbb EW(\tau).
\end{equation}
The shift $h$ is any deterministic real number.
\end{corollary}

\begin{proof}
Put $q_v=\lfloor v/(16C_{\rm band})\rfloor$. Since $v\ge K_{\rm prof}r\ge r$,
we may increase $r_0^\prime$ so that $v\ge v_{\min}$ and
\[
 \frac{v}{32C_{\rm band}}\le q_v\le\frac{v}{16C_{\rm band}}.
\]
Since $v\le {8}r^2$, the term
$v\sum_{s\ge r}(1+s^{400}+\sqrt{q_v})e^{-s}$ in
\eqref{eq:sp-common-profile} is bounded by $1$ after increasing
$r_0^\prime$ further. Consequently
\[
 \frac{\|{P_v^\pm}(\tau+h)-S_j(h)\|_{2q_v,W}}
        {\varepsilon_1v}
 \le\frac{C}{\varepsilon_1}
       \left(\frac1{K_{\rm prof}}
              +\frac1{\sqrt{C_{\rm band}K_{\rm prof}}}\right).
\]
Choose $K_{\rm prof}$ so that the right side is at most
$e^{-16C_{\rm band}(R+1)}$. Markov's inequality and
$2q_v\ge v/(16C_{\rm band})$ give \eqref{eq:sp-profile-tail}.
\end{proof}

\subsubsection{The exponential phase error}

\begin{proof}[Proof of Proposition~\ref{prop:supercritical-same-height-residual}]
{The numerical choices in \eqref{eq:selberg-parameters} and \eqref{eq:sp-strict-margin} allow us to choose}
$0<\varepsilon_2<1/2$ and $R$ such that
\[
 2<{2.001}<\frac{\lambda_s(1-2\varepsilon_2)}{\beta_s},
 \qquad R>\lambda_s.
\]
Apply Corollary~\ref{prop:upper-fixed-profile} with
\[
 \varepsilon_1=\frac{\varepsilon_2\beta_s}{1-2\varepsilon_2},
 \qquad v=\frac{1-2\varepsilon_2}{\beta_s}z.
\]
Choose
$K_0\ge\max\{1,K_{\rm prof}\beta_s/(1-2\varepsilon_2)\}$.
{Since $\beta_s\ge1/[2(1-\varepsilon_s)]$, the bound
$z\le4r^2$ gives $v<8r^2\le8n^2$. Choose $b_{\min}\ge r_0^\prime$ so that
$(1-2\varepsilon_2)K_0b_{\min}/\beta_s\ge v_{\min}$. Then
$r\ge b_{\min}$ and $z\ge K_0r$ give $v\ge\max\{v_{\min},K_{\rm prof}r\}$.
Choose $T_{\min}\ge T^\prime_{\min}$ large enough that the uniform error in
\eqref{eq:sp-smoothed-capture} is at most $\varepsilon_2z/2$.}
The two comparisons then imply the event inclusion
\begin{align*}
 \{|{\mathcal L_\tau}(h)-S_j(h)|>z\}
 \subset\bigcup_{\pm}
       \{|{P_v^\pm}(\tau+h)-S_j(h)|>\varepsilon_2z\}\cup\bigcup_{\pm}
       \{{\mathcal R_v^\pm}(\tau+h)>\varepsilon_2z/2\}.
 \end{align*}
Multiply the indicators by $W(\tau)$ and take expectations.
Corollary~\ref{prop:upper-fixed-profile}, Markov's inequality and
\eqref{eq:sp-smoothed-remainder-bound} give
\begin{align*}
 \mathbb E\!\left[W(\tau)
       1_{\{|{\mathcal L_\tau}(h)-S_j(h)|>z\}}\right]\le
 \left(2e^{-Rv}+\frac{4{C^\prime}}{\varepsilon_2z}
                         e^{-\lambda_sv}\right)\mathbb EW(\tau)
 \le {C}e^{-{2.001}z}\mathbb EW(\tau).
 \end{align*}
\end{proof}

\begingroup
\subsection{The band-limited average at a left-tail candidate}
\label{sec:broad-phase}
Normalize the even nonnegative kernel
\[
 \kappa(u)=c_\kappa\left(\frac{\sin(u/4)}{u/4}\right)^4,
 \qquad \int_{\mathbb R}\kappa(u)\,du=1,\qquad
 \kappa_H(u)=H\kappa(Hu).
\]
We use $\widehat\kappa(\xi)=\int_{\mathbb R}\kappa(u)e^{-iu\xi}\,du$,
so $\widehat\kappa$ is real, is supported in $[-1,1]$ and satisfies
$|1-\widehat\kappa(\xi)|\ll|\xi|$. For an integer $j$ put
$r=n-j$, $H_j=e^j r^{500}$, and retain the first powers above $T_j$ with their sign:
\begin{equation}\label{eq:broad-D}
 D_{j,h}=\operatorname{Im}\sum_{T_j<p\le e^{H_j}}
 \widehat\kappa\!\left(\frac{\log p}{H_j}\right)
 \frac{p^{-i(\tau+h)}}{\sqrt p}.
\end{equation}

\begin{proposition}[Weighted approximation after convolution]
\label{prop:broad-phase}\label{prop:smoothed-phase}
Take $W$ as in \eqref{eq:weight-class}, satisfying
Condition~\ref{con:weight-condition}, and a deterministic $|h|\le3/2$.
For every integer $0\le j\le n-b_{\min}$, uniformly in $W,h,j$,
\begin{align}
 \mathbb P_W\!\left\{
 \left|\int_{\mathbb R}\kappa_{H_j}(v)\mathcal L_\tau(h+v)\,dv
          - S_j(h)-D_{j,h}\right|>z\right\}
 &\ll e^{-c z^2}
 &&\bigl(K_0 r\le z\le4r^2\bigr),\label{eq:broad-phase-gauss}\\
 \mathbb P_W\!\left\{
 \left|\int_{\mathbb R}\kappa_{H_j}(v)\mathcal L_\tau(h+v)\,dv
          - S_j(h)-D_{j,h}\right|>C(1+\log r)\right\}
 &\ll e^{-c r^2}.&&\label{eq:broad-phase-log}
\end{align}
Here $b_{\min}$ and $K_0$ may be increased by fixed amounts.
The prime support of a component of $W$ may extend beyond $T_j$.
\end{proposition}

\begin{proof}
Write $\|V\|_{q,W}=(\mathbb E_W|V|^q)^{1/q}$.
We first give a variable-order version of the zero count used in
Proposition~\ref{prop:fast-cells}. Let $1\le q\le\lceil16 n^4\rceil$ be an integer,
$s=\tau+h_0$ with deterministic $|h_0|\le3T/16$, and put $x_0=T^{c_x}$,
$x=T^{c_x/(100q)}$. By \eqref{eq:zp-delta-tail},
\[
 \mathbb P_W\{L\delta_{x_0}(s)>u\}\ll e^{-c_1u}\qquad(u\ge0).
\]
Indeed on $u\le2c_E L$ the extra term $T^{-c_E/8}$ is at most
$e^{-u/16}$, and $L\delta_{x_0}\le L$ for large $T$.
When $y=L|\beta-1/2|\ge Cq$ the inequality
$100q\exp(3c_xy/(100q))\le\exp(3c_xy)$ places the
$x$-window of this zero inside its $x_0$-window in \eqref{eq:zp-delta}.
The other zeros and $4/\log x$ give
\[
 L\delta_x(s)\le Cq+L\delta_{x_0}(s),\qquad
 \|L\delta_x(s)\|_{u,W}\ll q+u \quad(u\ge1).
\]
Use $D_*$ of \eqref{eq:zp-dirichlet-polynomial} with the new $x$.
The proof of Lemma~\ref{lem:zp-dsup}, at order $4q$, gives
\[
 \|D_*(s)\|_{4q,W}
 \ll (1+\sqrt q)(1+\log x)+
       \sum_{i\le n-Y} e^i\big((n-i)^{400}+\sqrt q\big)
 \ll L(1+\sqrt q).
\]
Equation~\eqref{eq:sp-created-moment} contributes $2\sqrt{\nu_i+2q}$
on $I_i$, and \eqref{eq:pf-haar-moment} contributes $O(\sqrt q)$ above
$T_{n-Y}$. The vector and its integrated derivative have norm bounds
$O(e^i)$ and $O(\log x)$, respectively on each block and on the independent
tail, as in \eqref{eq:raw-bound-on-D_*}. Use the complex one-sided polynomial before taking its real or imaginary
part. Its frequencies are at most $x^3$, so at order $4q$ the relative
transfer error in \eqref{eq:weighted-moment-transfer} is
\[
 O(N_0^2(x^3)^{2q}/T)=O(T^{2\theta+6c_x/100-1})=O(T^{-1/2})
\]
by \eqref{eq:zp-density-budget}.

Let $N_1(s)$ count the zeros with $|L(\gamma-s)|\le1$ and let
$A_1(s)$ be the largest $L|\beta-1/2|$ there, with value zero in
an empty cell. With $\Delta=\delta_x(s)$ the inverse-square
estimate of Selberg \cite[(4.8)]{Selberg1946} at
$1/2+\Delta+is$ gives
\[
 N_1(s)\ll \Delta\big(L+D_*(s)\big).
\]
Indeed the cell zeros have $|1/2+\Delta+is-\rho|\le2\Delta$,
and the sum of the inverse squares is $\ll (L+D_*(s))/\Delta$.
Indeed, Selberg's estimate for $\zeta'/\zeta$ at $1/2+\Delta+is$ and the
partial fraction expansion (in the notation of \eqref{eq:zp-dirichlet-polynomial}) give
\[
 \sum_\rho \Re\frac{1}{1/2+\Delta+is-\rho}
 =\Re\frac{\zeta'}{\zeta}(1/2+\Delta+is)+\tfrac12\log(s/2\pi)+O(1)
 \ll D_*(s)+L .
\]
Pair zeros with real parts
$1/2\pm a$. The ratio of their paired real logarithmic-derivative
kernel to their paired inverse-square kernel is
$\Delta(\Delta^2+(s-\gamma)^2-a^2)/(\Delta^2+(s-\gamma)^2+a^2)$.
This is at least $3\Delta/5$ if $a\le\Delta/2$. In the remaining case
\eqref{eq:zp-delta} gives $|s-\gamma|>x^{3a}/\log x\ge2a$,
with the same bound. Consequently
\[
 \|N_1(s)\|_{2q,W}\ll q^{3/2},\qquad
 A_1(s)\le L\delta_{x_0}(s)/2.
\]
H\"older's inequality and the exponential tail just proved imply,
for any $w>0$ with $8qw\le c_1$,
\begin{equation}\label{eq:broad-cell}
 \big\|N_1(s)(1+A_1(s))^2e^{wA_1(s)}\big\|_{q,W}
 \ll q^{7/2}.
\end{equation}

For the moment take a general $H\ge1$ and $w=H/L$ satisfying the
preceding restriction. The proof of Lemma~\ref{lem:signed-phase-identity}
applies Selberg's convolution formula \cite[Lemma~3, (10)]{Dobner2024}.
With $t=\tau+h$, it gives in the present case
\begin{align*}
 \int_{\mathbb R}\kappa_H(v)\mathcal L_{t+v}\,dv
  &=\operatorname{Im}\sum_{2\le m\le e^H}
       \frac{\Lambda(m)\widehat\kappa(\log m/H)}
            {\sqrt m\log m}\,m^{-it}\\
 &\quad+2\pi\operatorname{Im}\sum_{\beta>1/2}
        \int_0^{\beta-1/2}\kappa_H(\gamma-t-iy)\,dy+O(T^{-2}).
\end{align*}
The sinc formula gives
$|\kappa_H^{(l)}(u+iy)|\ll H^{1+l}(1+H|u|)^{-4}e^{H|y|}$
for $l=0,1$. Its pole contribution is
$O(H(1+Ht)^{-4}e^{3H/2})$.
Since $\kappa_H$ is real on the line, the absolute contribution of the cell
$|L(\gamma-t)-k|\le1/2$ to the zero term is at most
\[
 C w^2(1+w|k|)^{-4}
 N_1(t+k/L)(1+A_1(t+k/L))^2 e^{wA_1(t+k/L)} .
\]
Here integration of the first derivative gives a factor
$H^2(\beta-1/2)^2$. For $|\gamma-t|\le T/10$ we can use
\eqref{eq:broad-cell}, also when $|t-\tau|\le T/16+2$.
For the remaining zeros the inverse-square bound from the same
kernel estimate and the Riemann--von Mangoldt count give
$O(e^{H/2}L/T)=O(T^{-1/2})$. Thus, writing the prime sum on the
first line as a whole, we have
\begin{equation}\label{eq:broad-zero}
 \left\|\int_{\mathbb R}\kappa_H(v)\mathcal L_{t+v}\,dv-
 \operatorname{Im}\sum_{2\le m\le e^H}
       \frac{\Lambda(m)\widehat\kappa(\log m/H)}
            {\sqrt m\log m}\,m^{-it}\right\|_{q,W}
   \ll q^{7/2}H/L+T^{-1/2}.
\end{equation}

Now $H=H_j$ and $1\le q\le\lceil16r^4\rceil$. We have
$H/L\le r^{500}e^{-r}$ and $qw\le c_1/8$ for large $b_{\min}$.
In \eqref{eq:broad-zero} subtract $S_j(h)$ and \eqref{eq:broad-D}.
For squares at $p\le T_j$ the change of multiplier costs
$O(H^{-1}\sum_{p\le T_j}(\log p)/p)=O(e^j/H)$.
For larger squares the absolute sum is
$O(1+\log(H/e^j))=O(1+\log r)$ by partial summation, and higher
prime powers are absolutely summable. The remaining first powers
have block coefficient norm $\ll e^i/H$ on $I_i$, $i\le j$.
By \eqref{eq:sp-created-moment} and \eqref{eq:weighted-moment-transfer},
their sum has $2q$-norm at most
\[
 \frac C H\left(1+\sum_{i=1}^j e^i
             ((n-i)^{400}+\sqrt q)\right)
 \ll r^{-500}\big((1+r)^{400}+\sqrt q\big).
\]
The relative error is $O(N_0^2T_j^q/T)=O(T^{-1/2})$.
This block inequality allows the components of $W$ to use primes on
both sides of $T_j$. Increase $b_{\min}$ so that
\[
  Cq^{7/2}r^{500}e^{-r}+T^{-1/2}\le\tfrac14,\qquad
  Cr^{-500}\big((1+r)^{400}+\sqrt q\big)\le\tfrac14
  \qquad(1\le q\le\lceil16r^4\rceil).
\]
Markov's inequality at threshold one for each random error yields
\[
 \mathbb P_W\!\left\{
 \left|(\kappa_{H_j}*\mathcal L_\tau)(h)-S_j(h)-D_{j,h}\right|
       >C(1+\log r)+2\right\}\le 4^{-q}+4^{-2q}.
\]
For \eqref{eq:broad-phase-log} take $q=r^2$ and absorb $2$ into $C$.
For \eqref{eq:broad-phase-gauss} take $q=\lceil z^2\rceil$ and use
$C(1+\log r)+2\le K_0r\le z\le4r^2$.
\end{proof}

\begin{lemma}[Localization on the inner grids]
\label{cor:broad-window}\label{lem:smooth-localize}
Let $b=\lfloor\varepsilon_0 B\rfloor$ be sufficiently large,
$0\le B\le d$, with $0<\varepsilon_0\le1/16$ fixed. At the
deterministic left-tail grid points $h\in\bigcup_\ell\mathcal H_{\ell,b}$
one has
\begin{equation}\label{eq:broad-window}
 \mathbb P\!\left\{
 \max_{\substack{h\in\bigcup_\ell\mathcal H_{\ell,b}\\
              \lfloor a\rfloor+b+m_*\le j\le n-b-m_*,\ j\in\mathbb Z}}
 \int_{\mathbb R}\kappa_{H_j}(v)\mathcal L_\tau(h+v)\,dv
   >\max_{|u|\le\delta}\mathcal L_\tau(u)+1\right\}
 \ll e^{-cbd}.
\end{equation}
\end{lemma}
\begin{proof}
We use the following unweighted increment estimate. Uniformly for
$|h|\le1$, $|v|\le T/32$ and integers $1\le q\le n$,
\begin{equation}\label{eq:broad-increment}
 \|\mathcal L_\tau(h+v)-\mathcal L_\tau(h)\|_q
 \ll q^{5/2}+\sqrt{q\log(2+L|v|)} .
\end{equation}
To prove it take $H=L/(Cq)$ with $C$ sufficiently large. For
$t=\tau+h$ or $\tau+h+v$ and $|u|\le T/16$, \eqref{eq:canonical-phase}
bounds $|\mathcal L_{t+u}-\mathcal L_t|$ by a constant times
$1+L|u|$ plus the number of zeros between the two ordinates, including
their endpoints. Cover this interval by $O(1+L|u|)$ cells. The bound
for $N_1$ above gives $\|\mathcal L_{t+u}-\mathcal L_t\|_q
\ll q^{3/2}(1+L|u|)$. Integrating against $\kappa_H(u)$ gives
$O(q^{3/2}(1+L/H))=O(q^{5/2})$; for $|u|>T/16$ the bound
$|\mathcal L_{t+u}|+|\mathcal L_t|\ll\log(2+T+|u|)$ suffices.
Equation~\eqref{eq:broad-zero} at both ordinates costs $O(q^{5/2})$.
For the difference of the first-power prime sums, the squared coefficient
norm is
\[
 \ll\sum_{p\le e^H}\frac{\min(1,|v|\log p)^2}{p}
 \ll 1+\log(2+L|v|),
\]
by partial summation at $\log p=1/|v|$ for $v\ne0$.
The squared norm of the square-prime coefficients is $O(\sum_p p^{-2})$,
and the variables $U_p^2$ are again independent and uniform on the circle.
For the first and second powers separately apply \eqref{eq:pf-haar-moment}
and \eqref{eq:weighted-moment-transfer} with $W=1$ at order $2q$.
The length error is $O(e^{qH}/T)$, and powers of exponent at least
three cost $O(1)$ absolutely. This proves \eqref{eq:broad-increment}.

All the grid points have $|h|\le\delta/2$. Positivity and unit mass give
\[
 \int_{\mathbb R}\kappa_{H_j}(v)\mathcal L_\tau(h+v)\,dv
 -\max_{|u|\le\delta}\mathcal L_\tau(u)
 \le\int_{|v|>\delta/2}\kappa_{H_j}(v)
              |\mathcal L_\tau(h+v)-\mathcal L_\tau(h)|\,dv.
\]
Apply \eqref{eq:broad-increment} with $q=r=n-j$ up to $T/32$, and
use the pointwise logarithmic bound beyond $T/32$. Integrating
$v^{-4}$ on $2^{k-1}\delta<|v|\le2^k\delta$ gives for the $r$-norm
of the last integral
\[
 \ll (r^{5/2}+\sqrt{r(1+d)})(H_j\delta)^{-3}+O(T^{-1}).
\]
Indeed $H_j\delta\ge e^{d-r-1}r^{500}$, $\min(r,d-r)\ge b-O(1)$,
and $r^{5/2}+\sqrt{r(1+d)}\ll r^3(1+d-r)$. Markov's inequality at
threshold one and the sum over the inner grids give
\begin{align*}
 &\sum_{j=\lfloor a\rfloor+b+m_*}^{n-b-m_*}
   \sum_{h\in\bigcup_\ell\mathcal H_{\ell,b}}
   \mathbb P\!\left\{(\kappa_{H_j}*\mathcal L_\tau)(h)>
              \max_{|u|\le\delta}\mathcal L_\tau(u)+1\right\}\\
 &\hspace{10mm}\ll (1+d)e^d\max_{r}e^{-c r(d-r)}
 \ll e^{-c'bd},
\end{align*}
since $r(d-r)\ge (d/2)\min(r,d-r)\gg bd$.
\end{proof}
\endgroup

\section{Interval masses of the supercritical chaos}
\label{sec:mass-proof}

We first prove a tail estimate uniform in the center and radius.
For $J=[b-\delta,b+\delta]$, $0<\delta\le1$ and
$d=\log(\delta\log T)>1$, set
\begin{equation}\label{eq:mass-mesoscopic}
 \mathcal Z_{\gamma,T}(J)
 =(\log T)\int_J
   \exp\!\left(\gamma\big(\mathcal L_\tau(h)
                -\mathcal C_{\tau+b,\delta}-m(d)\big)\right)\,dh .
\end{equation}
At $b=0$ this is $\mathcal Z_{\gamma,T,\delta}
=\mu_{\gamma,T,\delta}(I)$. For arbitrary $b$ we have
\begin{equation}\label{eq:mass-change-center}
 \mu_{\gamma,T}(J)
 =e^{\gamma(\mathcal C_{\tau+b,\delta}+m(d)-m_T)}
    \mathcal Z_{\gamma,T}(J).
\end{equation}
Fix $\gamma>2$, $0<2\kappa<\min\{\gamma-2,0.0005\}$ and $B>0$.
We claim that for sufficiently large $T,d$, uniformly for $|b|\le B$
and $0\le y\le\kappa d$,
\begin{equation}\label{eq:mass-tail}
 \mathbb P\big(\mathcal Z_{\gamma,T}(J)>e^{\gamma y}\big)
 \asymp_{\gamma,\kappa}
 (1+y)\exp\!\left(-2y-\frac{y^2}{d}
                       +\frac{3y\log d}{2d}\right).
\end{equation}
The lower bound holds throughout $0\le y\le d$. In this larger
range the probability is at most $C_\gamma(1+y)e^{-2y}$.
For a fixed interval the factor in \eqref{eq:mass-change-center}
is bounded above and below by positive constants, which will give
Theorem~\ref{thm:mass-tail} after partitioning longer intervals.
In Section~\ref{sec:small-intervals} we use the same estimate
to prove Theorem~\ref{thm:small-intervals}.

The lower bound comes from a single interior peak. For the upper
bound, replacing the integrand by its maximum would lose a factor
of order $\delta\log T$. We return to the first-exit partition
\eqref{eq:upper-first-exit-partition} and sum over the paths
leaving through the lower wall.

\subsection{Translation and discretization}

Writing $L=\log T$ and changing variables $h=b+v$ gives
\[
 \mathcal Z_{\gamma,T}(J)=
 L\int_{-\delta}^{\delta}
 e^{\gamma(\mathcal L_{\tau+b}(v)-\mathcal C_{\tau+b,\delta}-m(d))}\,dv .
\]
The laws of $\tau+b$ and $\tau$ differ in total variation by at
most $|b|/T$. Thus for every threshold $w$,
\begin{equation}\label{eq:mass-translation}
 \left|\mathbb P\big(\mathcal Z_{\gamma,T}(J)>w\big)
       -\mathbb P\big(\mathcal Z_{\gamma,T,\delta}>w\big)\right|
 \le |b|/T .
\end{equation}
Throughout $0\le y\le d$ the function $f_d$ of
\eqref{eq:tail-profile} satisfies
$f_d(y)\ge e^{-3d}\ge(\log T)^{-3}$. Hence the translation error
is negligible uniformly for bounded $b$. We can now work at the
original random height $\tau$ for all the weighted estimates.

Put $X(h)=\mathcal L_\tau(h)-\mathcal C_{\tau,\delta}-m(d)$.
The proof of Proposition~\ref{prop:pf-raw-maximum} gives
\begin{equation}\label{eq:mass-persistence}
 X(h+t)\ge X(h)-1,\qquad |h|\le\delta,\quad 0\le t\le L^{-1}.
\end{equation}
By Proposition~\ref{prop:raw-corridor-retention} and the choice of
$C_*$ in the proof of \eqref{eq:mesoscopic-lower-right}, the event
$\mathcal B_R(y+C_*)$ has probability $\gg f_d(y)$ for $0\le y\le d$.
On this event there is an $h\in\mathcal H_R\subset[-\delta/2,\delta/2]$ with
$X(h)\ge y+2$. Since $[h,h+L^{-1}]\subset[-\delta,\delta]$,
\[
 \mathcal Z_{\gamma,T,\delta}
 \ge L\int_h^{h+L^{-1}}e^{\gamma X(u)}\,du
 \ge e^{\gamma(y+1)}.
\]
This proves the lower bound. For the upper bound, round each
$h\in[-\delta,\delta]$ to $L^{-1}\lceil Lh\rceil$.
Each mesh point accounts for an interval of length at most $L^{-1}$,
so \eqref{eq:mass-persistence} gives
\begin{equation}\label{eq:mass-discretization}
 \mathcal Z_{\gamma,T,\delta}
 \le e^\gamma\sum_{h\in\mathcal H_\delta^+} e^{\gamma X(h)}.
\end{equation}

\subsection{The contribution of paths leaving through the lower wall}

We use the upper corridor of Section~\ref{sec:paper-upper-proof}
with excess $v$ in place of $y$. Recall that
$a=\log(1/\delta)$, $D=\lfloor\log\log T\rfloor-\lfloor a\rfloor$
and $a_0=\lfloor a\rfloor+m_*$. Put
\[
 H=m(D)+v,\qquad P(h)=\mathcal L_\tau(h)-S_{a_0}(h),\qquad
 P_i(h)=Y_i(h)-Y_{m_*}(h).
\]
For this application choose fixed numbers $\Lambda,s$ such that
\begin{equation}\label{eq:mass-rates}
 2+2\kappa<\Lambda<\min\{\gamma,2.0005\},
 \qquad \Lambda<s<\min\{\gamma,2.001\}.
\end{equation}
After fixing $K_0$ in Proposition~\ref{prop:supercritical-same-height-residual},
choose the slope $A$ of the lower wall so that
\begin{equation}\label{eq:mass-wall}
 A>\max\{811,K_0+2\},\qquad (s-\Lambda)A>sK_0+1 .
\end{equation}
We then choose $m_*,b_0$ as in Section~\ref{sec:strategy}.
These choices are made only for the upper bound in this section.
All implicit constants may depend on $\gamma,\kappa$.

Let $G$ denote either $Y_{m_*}(0)$ or $\mathcal F_\xi$ from
\eqref{eq:coarse-derivative-detector}, $|\xi|\le2$. We claim that for
$100b_0\le v\le2D$, $2\alpha(D)\le\lambda\le\Lambda$ and integers
$0\le q\le d^2$,
\begin{equation}\label{eq:mass-capped}
 \mathbb E\left[|G|^{2q}
 \min\left\{1,\sum_{h\in\mathcal H_\delta^+} e^{\gamma(P(h)-H)}\right\}\right]
 \ll (C(1+q))^q R_D(v;\lambda),
\end{equation}
where $R_D$ is given by \eqref{eq:upper-tilted-rate}.
This is the analogue of \eqref{eq:weighted-upper-probability} for
the exponential sum.

\begin{proof}[Proof of \eqref{eq:mass-capped}]
Take $i_0=\lfloor v/100\rfloor$, $N=D-b_0$ and the walls
\[
 U_i=H-m(D-i),\qquad
 L_i=\frac{i}{N}U_N-A\min(i,D-i),\qquad i_0\le i\le N.
\]
Let $E$ be the event that some path $P_i(h)$ exits above, stays in
the corridor through $N$, or first exits below at $j\le\lfloor D/2\rfloor$.
We impose no condition on the phase at an early lower exit.
Indeed $L_j\le-(A-4)j$ in this range, so the second sum in
\eqref{eq:F-B-init-reduction-upper} already covers all such exits.
Applying \eqref{eq:paper-initial-natural} with threshold $(A-4)j$
and summing gives a bound $\ll(C(1+q))^q e^{-10v}$ for their weighted
probability. The first sum in \eqref{eq:F-B-init-reduction-upper}
handles the initial upper exits. Proposition~\ref{prop:upper-exits-terminal}
handles the other upper exits and the surviving paths. Hence
\[
 \mathbb E[|G|^{2q}1_E]\ll (C(1+q))^q R_D(v;\lambda).
\]
The minimum in \eqref{eq:mass-capped} is at most one on $E$.

On $E^c$ every mesh point has a first lower exit at some $j>D/2$.
Since $\min(1,\sum_h a_h)\le\sum_h\min(1,a_h)$ for $a_h\ge0$,
we may now estimate each such point separately. Fix $j$ and put
\[
 r=D-j,\qquad k=j-1,\qquad \ell_j=\lfloor a\rfloor+j,\qquad
 z_j=H-L_j=m(b_0)+(r-b_0)U_N/N+Ar.
\]
We have $K_0r\le Ar\le z_j\le(A+5)r\le4r^2$ on increasing $b_0$.
Write $R(h)=\mathcal L_\tau(h)-S_{\ell_j}(h)$. At a lower exit,
$P(h)=P_j(h)+R(h)<L_j+R(h)$. Since $s<\gamma$,
\begin{equation}\label{eq:mass-cell-cap}
 \min\{1,e^{\gamma(P(h)-H)}\}
 \le \min\{1,e^{\gamma(R(h)-z_j)}\}
 \le e^{-s z_j}\exp\!\big(s\min\{R(h),z_j\}\big).
\end{equation}

Partition $P_k(h)$ into unit intervals $[u,u+1]$ meeting $[L_k,U_k]$,
with $u\in\mathbb Z$. By \eqref{eq:upper-good-prefix-inclusion} and
\eqref{eq:prefix-majorization}, the indicator of a surviving prefix
in this bin is bounded by $W_{k,u}^U(\tau+h)$. Put
$W=|G|^{2q}W_{k,u}^U(\tau+h)$ and omit identically zero weights.
As in \eqref{eq:paper-upper-residual}, this product satisfies
Condition~\ref{con:weight-condition} and is supported at cutoff $\ell_j$.
Proposition~\ref{prop:supercritical-same-height-residual} thus gives
$\mathbb P_W(R(h)>t)\ll e^{-2.001t}$ for $K_0r\le t\le z_j$.
Integrating only over this range yields
\begin{align}
 \mathbb E_W\exp\!\big(s\min\{R(h),z_j\}\big)
 &\le e^{sK_0r}+s\int_{K_0r}^{z_j}e^{st}\mathbb P_W(R(h)>t)\,dt
 \ll_s e^{sK_0r}.\label{eq:mass-capped-residual}
\end{align}
The truncation at $z_j$ is what allows the argument to cover every
$\gamma>2$, including $\gamma\ge2.001$.

Since $k\asymp D$, \eqref{eq:arithmetic-upper-tilted-mass} gives
\[
 e^D\mathbb E W
 \ll (C(1+q))^q R_D(v;\lambda)\, b_k^U(u)
      \exp\left(\lambda(H-u)-\frac{\lambda^2(r+1)}4\right).
\]
Here $H-u\le z_j+O_A(1)$ by the bounded increments of the lower wall.
There are $O_A(1+r)$ bins, $b_k^U(u)\ll_A1+r$ and
$|\mathcal H_\delta^+|\ll e^D$. By \eqref{eq:mass-cell-cap} and
\eqref{eq:mass-capped-residual}, the contribution of all late lower
exits, divided by $(C(1+q))^qR_D(v;\lambda)$, is bounded by a constant
times
\[
 \sum_{D/2<j\le N}(1+r)^2
 \exp\left(-(s-\lambda)z_j+sK_0r-\frac{\lambda^2(r+1)}4\right)
 \ll\sum_{r\ge b_0}(1+r)^2 e^{-r}\ll1,
\]
where we used \eqref{eq:mass-wall} and $z_j\ge Ar$.
This proves \eqref{eq:mass-capped}.
\end{proof}

\subsection{Restoring the coarse sum}

\begin{proof}[Completion of the proof of \eqref{eq:mass-tail}]
Recall $V_*$ from Section~\ref{sec:paper-upper-proof}. On
$z\le V_*<z+1$, $z\in\mathbb Z_{\ge0}$, we have
$|S_{a_0}(h)-\mathcal C_{\tau,\delta}|\le z+2$ throughout the mesh.
Since $|m(D)-m(d)|\le1$, \eqref{eq:mass-discretization} gives
\[
 e^{-\gamma y}\mathcal Z_{\gamma,T,\delta}
 \le\sum_{h\in\mathcal H_\delta^+}
   \exp\!\left(\gamma(P(h)-m(D)-v_z)\right),
 \qquad v_z=y-z-5 .
\]
We take the minimum of each side with one and sum the expectations
over the bins. Suppose $2(100b_0+7)\le y\le d$ and keep $\lambda$
fixed throughout the sum.
For $v_z\ge100b_0$ and $z\ge1$, apply
\eqref{eq:coarse-oscillation-detector} and \eqref{eq:mass-capped}
with $q=\max\{1,\lfloor c_0 z^2\rfloor\}$ for a sufficiently small
fixed $c_0>0$. Use $q=0$ at $z=0$. Since
$R_D(v_z;\lambda)\le e^{\lambda(z+5)}R_D(y;\lambda)$, these bins
contribute at most
\[
 C R_D(y;\lambda)\sum_{z\ge0}e^{-c z^2+\lambda(z+5)}
 \ll R_D(y;\lambda).
\]
The remaining bins require $V_*\ge y/2$. Their probability is
$O(e^{-c'y^2})$ by \eqref{eq:raw-coarse-moments} and
\eqref{eq:coarse-oscillation-detector}. As in
\eqref{eq:coarse-centered-upper-rate}, we obtain
\[
 \mathbb P(\mathcal Z_{\gamma,T,\delta}>e^{\gamma y})
 \le\mathbb E\min\{1,e^{-\gamma y}\mathcal Z_{\gamma,T,\delta}\}
 \ll R_D(y;\lambda).
\]
The choice $\lambda=2$ gives $R_D(y;2)=ye^{-2y}$. For this bound we
may fix $\kappa=\frac14\min\{\gamma-2,0.0005\}$, so the implied
constant depends only on $\gamma$. For
$y\le\kappa d$, the choice $\lambda=2\alpha(D)+2y/D$ is admissible
by \eqref{eq:mass-rates} for sufficiently large $d$. Then
\[
 R_D(y;\lambda)=y\exp\left(-2\alpha(D)y-\frac{y^2}{D}
                         -\frac{9(\log D)^2}{16D}\right)
 \asymp f_d(y),
\]
since $|D-d|<1$. Bounded $y$ are covered by increasing the upper
constants. This proves the estimates for
$\mathcal Z_{\gamma,T,\delta}$. Equation~\eqref{eq:mass-translation}
gives \eqref{eq:mass-tail} and the stated bounds through $y=d$.
\end{proof}

\subsection{Fixed intervals}

\begin{proof}[Proof of Theorem~\ref{thm:mass-tail}]
Partition $J$ into $N=\lceil |J|/2\rceil$ intervals
$J_i$ of equal radius $\delta=|J|/(2N)\le1$ with disjoint interiors.
Write $D_T=\log\log T$, so that $d=D_T+\log\delta=D_T+O_J(1)$.
Each coarse sum involves a fixed finite set of primes and
$|m(d)-m_T|\ll_J1$. By \eqref{eq:mass-change-center}, for a
constant $K\ge1$ depending only on $\gamma,J$,
\[
 K^{-1}\mathcal Z_{\gamma,T}(J_i)\le\mu_{\gamma,T}(J_i)
 \le K\mathcal Z_{\gamma,T}(J_i)
 \qquad(1\le i\le N).
\]
Since the measure has a density, additivity and the union bound give
\begin{equation*}
 \mathbb P\big(\mathcal Z_{\gamma,T}(J_1)>Kx\big)
 \le \mathbb P\big(\mu_{\gamma,T}(J)>x\big)
 \le \sum_{i=1}^N
       \mathbb P\big(\mathcal Z_{\gamma,T}(J_i)>x/(NK)\big).
\end{equation*}
Put $y=(\log x)/\gamma$, $v_+=(\log K)/\gamma$ and
$v_-=(\log(NK))/\gamma$. Choose $\kappa'>\kappa$ with
$2\kappa'<\min\{\gamma-2,0.0005\}$. For sufficiently large $T$
we have $y+v_+\le\kappa'd$ throughout $0\le y\le\kappa D_T$.
Moreover,
\[
 f_d(y+v_+)\asymp_{\gamma,\kappa,J} f_{D_T}(y),\qquad
 f_d(y-v_-)\asymp_{\gamma,\kappa,J} f_{D_T}(y)\quad(y\ge v_-).
\]
Indeed, both partial derivatives of
$\log f_s(v)=\log(1+v)-2v-v^2/s+3v\log s/(2s)$ are bounded
for $s\ge2$ and $0\le v\le s$. The shifts in $s$ and $v$ are
bounded in terms of $\gamma,J$. Apply \eqref{eq:mass-tail} with
$\kappa'$ to the two probability bounds above. For $y<v_-$ the
upper bound follows from
$f_{D_T}(y)\gg_{\gamma,J}1$. Substitution of $y=(\log x)/\gamma$
now gives \eqref{eq:mass-fixed-tail}. For
$2\le x\le\exp(A\sqrt{\log\log T})$ its exponential correction is
bounded above and below by positive constants depending only on
$\gamma,A$.
\end{proof}

\section{Supercritical chaos on mesoscopic intervals}\label{sec:small-intervals}

\subsection{Mass on a fixed subinterval of the rescaled window}

For the whole interval $I$, the change of variables $h=\delta u$
identifies $\mu_{\gamma,T,\delta}(I)$ with the mass estimated in
\eqref{eq:mass-tail}. For a subinterval of $I$, the coarse sum in
\eqref{eq:small-measure} is still evaluated at the center of the
original window. The difference between the two centerings is
bounded in probability, but the event that the mass exceeds $x$
can have probability tending to zero. We control the difference
under the same weights that select a high point.

\begin{proof}[Proof of Theorem~\ref{thm:small-intervals}]
Put $y=(\log x)/\gamma$. For $0\le y\le\kappa d$,
positivity and \eqref{eq:mass-tail} give
\[
 \mathbb P\big(\mu_{\gamma,T,\delta}(J)>e^{\gamma y}\big)
 \le\mathbb P\big(\mathcal Z_{\gamma,T,\delta}>e^{\gamma y}\big)
 \ll_{\gamma,\kappa} f_d(y),
\]
where $f_d$ is defined in \eqref{eq:tail-profile}.

For the lower bound write $J=[u_0-\ell,u_0+\ell]$ with
$0<\ell\le1$. The choice of endpoints is immaterial since the
measure has a density. Put
\[
 b=\delta u_0,\qquad \delta'=\ell\delta,\qquad
 d'=\log(\delta'\log T)=d+\log\ell.
\]
The change in the coarse sum is
\[
 U(t)=\mathcal C_{t,\delta'}-\mathcal C_{t-b,\delta}.
\]
Writing $\mathcal Z_{\gamma,T,\delta'}(t)$ for the mass at
height $t$, a change of variables gives
\begin{equation}\label{eq:meso-subinterval-mass}
 \mu_{\gamma,T,\delta}(J)
 =e^{\gamma(U(\tau+b)+m(d')-m(d))}
       \mathcal Z_{\gamma,T,\delta'}(\tau+b).
\end{equation}
We work first at a uniform height $t\in[T,2T]$ and account for
the translation by $b$ at the end of the proof.

At radius $\delta'$ use the event $\mathcal B_R(v)$ from
Section~\ref{sec:lower-bounds} and the weighted count $Z_R(v)$
from Section~\ref{sec:lower-weight-construction}, both evaluated
at height $t$. Write $a'=\log(1/\delta')$ and
$D'=n-\lfloor a'\rfloor$. We claim that
\begin{equation}\label{eq:meso-subinterval-weight}
 \mathbb E\!\left[|U(t)|^2 Z_R(v)\right]
 \ll_J\mathbb E Z_R(v),\qquad 100b_0\le v\le1.01D'.
\end{equation}
Indeed, for $\log p\le1/\delta$ the change of phase in the
$k$th prime power, $k=1,2$, costs at most $k|b|\log p$.
The squared coefficient sum of $U$ is therefore
\[
 \ll \delta^2\sum_{\log p\le1/\delta}\frac{(\log p)^2}{p}
       +\sum_{1/\delta<\log p\le1/\delta'}\frac1p
 \ll 1+\log(1/\ell)
\]
by the prime number theorem. The primes in $U$ are at most
$\exp(1/\delta')$, whereas the weights $W_h^{L,+}(v)$ use only
primes above $T_{\lfloor a'\rfloor+m_*}$. The component bound
for $U$ is at most $\exp(2/\delta')=T^{2e^{-d'}}$, so its
product with the component bound $T^\theta$ of each weight
is at most $T^{1/4}$ for large $d'$ by \eqref{eq:zp-density-budget}.
Apply
Proposition~\ref{prop:general-weight-auxiliary} with
$\mathcal A=U$, $q=1$ and $Q=0$, and sum over $h$ to obtain
\eqref{eq:meso-subinterval-weight}.

Choose $K=K(J)$ so large that
$\mathbb E[Z_R(v)1_{\{|U(t)|>K\}}]\le\frac18\mathbb E Z_R(v)$.
Together with \eqref{eq:right-corridor-retention}, this gives
\[
 \mathbb E\!\left[Z_R(v)1_{\mathcal B_R(v)\cap\{|U(t)|\le K\}}\right]
 \ge\tfrac34\mathbb E Z_R(v).
\]
By Cauchy--Schwarz and Proposition~\ref{prop:lower-corridor-moments},
\[
 \mathbb P\big(\mathcal B_R(v)\cap\{|U(t)|\le K\}\big)
 \gg_J \rho_{D'}(v).
\]
Take $w=y+K+m(d)-m(d')$ and $v=w+C_*$, with $C_*$ as in
the proof of \eqref{eq:mesoscopic-lower-right}. Since $w=y+O_J(1)$
and $d'=d+O_J(1)$, we have $0\le w\le d'$ and
$100b_0\le v\le1.01D'$ for all large $d$ throughout
$0\le y\le\kappa d$. The interior peak argument
following \eqref{eq:mass-persistence} gives
$\mathcal Z_{\gamma,T,\delta'}(t)\ge e^{\gamma(w+1)}$ on
$\mathcal B_R(v)$. Hence on the intersection above,
\[
 e^{\gamma(U(t)+m(d')-m(d))}
       \mathcal Z_{\gamma,T,\delta'}(t)>e^{\gamma y}.
\]
As in the proof of Theorem~\ref{thm:mass-tail},
$\rho_{D'}(v)\asymp f_{d'}(w)\asymp_J f_d(y)$.
The translation from $t$ to $\tau+b$ costs at most $|b|/T$ in
probability, which is $o(f_d(y))$ since $f_d(y)\ge e^{-3d}$.
Equation~\eqref{eq:meso-subinterval-mass} now gives the lower bound.
Substituting $y=(\log x)/\gamma$ proves \eqref{eq:mass-mesoscopic-tail}.
For $2\le x\le\exp(A\sqrt d)$ the exponential correction is
bounded above and below by positive constants depending only
on $\gamma$ and $A$.
\end{proof}

\subsection{The lower tail of the total mass}

Write $R_{\tau,\delta}=\gamma^{-1}\log\mu_{\gamma,T,\delta}(I)
=\gamma^{-1}\log\mathcal Z_{\gamma,T,\delta}$.
We claim that, uniformly for large $d$ and $0\le y\le d$,
\begin{equation}\label{eq:small-both}
 \mathbb P(R_{\tau,\delta}>y)\ll_\gamma(1+y)e^{-2y},\qquad
 \mathbb P(R_{\tau,\delta}\le-y)\ll_\gamma e^{-cy^2}.
\end{equation}
The first estimate is the upper bound following \eqref{eq:mass-tail}.
For the second,
\eqref{eq:mass-persistence} gives
\[
 R_{\tau,\delta}\ge
 \max_{|h|\le\delta/2}\mathcal L_\tau(h)
       -\mathcal C_{\tau,\delta}-m(d)-1,
\]
since $[h,h+1/\log T]\subset[-\delta,\delta]$ on this smaller
interval. The difference $U=\mathcal C_{\tau,\delta/2}
-\mathcal C_{\tau,\delta}$ has squared coefficient sum
$\ll\sum_{1/\delta<\log p\le2/\delta}1/p\ll1$.
As in \eqref{eq:probability-subgaussian}, Hoeffding's inequality
gives $\|U\|_{2q,\mathbb T}\ll\sqrt q$. For integers
$1\le q\le d^2$, the numerators and denominators in $U^q$
are at most $\exp(4q/\delta)=T^{4qe^{-d}}$, so
\eqref{eq:rational-mean-value} gives the same bound for
$\|U\|_{2q}$. Markov's inequality now gives
\[
 \mathbb P\big(|\mathcal C_{\tau,\delta/2}
            -\mathcal C_{\tau,\delta}|>y/4\big)\ll e^{-cy^2}.
\]
Here we take $q=\lfloor c_0y^2\rfloor$ with a sufficiently
small absolute $c_0>0$ for large $y$, and enlarge the implied constant
for bounded $y$. Outside this exceptional event, $R_{\tau,\delta}\le-y$
forces the centered maximum at radius $\delta/2$ to be at most $-y/2$
for large $y$, since $m(d)-m(d-\log 2)\le\log 2$. Apply
\eqref{eq:mesoscopic-lower-left} at depth $d-\log 2$ to obtain
\eqref{eq:small-both}.

On shrinking intervals the Gaussian upper bound in
\eqref{eq:small-both} has the correct order in the exponent. We
use the tilt from Section~\ref{sec:left-lower-tilt} to control
the sum of the contributions from all mesh points.

\begin{proposition}\label{prop:small-mass-lower}
Fix $\gamma>2$ and $A_0>0$. There are $B_0,C>0$ depending only on
$\gamma,A_0$ such that for sufficiently large $T$,
\[
 \mathbb P\big(\mu_{\gamma,T,\delta}(I)\le e^{-\gamma B}\big)
 \ge e^{-CB^2},\qquad B_0\le B\le d,\quad \delta\log B\le A_0 .
\]
\end{proposition}

\begin{proof}
Choose the corridor parameters as in Section~\ref{sec:mass-proof}.
Use $M$, $\delta'=\delta/M$, $a'=\log(1/\delta')$,
$D'=\lfloor\log\log T\rfloor-\lfloor a'\rfloor$ and the centers
$h_\ell$ of Section~\ref{sec:left-lower-tilt}. Put
$b=\lfloor a'\rfloor+m_*$ and $\mathcal H_\ell=h_\ell+\mathcal H_{\delta'}^+$.
For the weight $W=|P_N|^2$ constructed there,
\eqref{eq:left-lower-tilt-cost} and the bound following it give
\[
 \frac{\mathbb EW^2}{(\mathbb EW)^2}\le e^{CB^2},\qquad
 \mathbb P_W\left(\sup_{|h|\le3\delta/2}
       (S_b(h)-\mathcal C_{\tau,\delta})>-2B\right)\ll_{\gamma,A_0} B^{-2}.
\]
For $100b_0\le v\le2D'$ we have
\begin{equation}\label{eq:small-tilted-sum}
 \mathbb P_W\left(
 \sum_{h\in\mathcal H_\ell}
 e^{\gamma(\mathcal L_\tau(h)-S_b(h)-m(D'))}>e^{\gamma v}
 \right)\ll_{\gamma,A_0}v e^{-2v}.
\end{equation}

Indeed, insert $W/\mathbb EW$ in the proof of \eqref{eq:mass-capped}
with $q=0$ and $\lambda=2$. For the early exits, upper exits and
surviving paths, the estimates are precisely those in the proof of
\eqref{eq:left-lower-tilt-fine}. The fine prime blocks are disjoint
from the support of $P_N$, so the Steinhaus expectation factors
even with the translate $h_\ell$ in the fine sums. For a late lower
exit the weight in \eqref{eq:mass-capped-residual} is now
$W(\tau)W_{k,u}^U(\tau+h)$. The extra degree is $O_{A_0}(B^2)$
in blocks of remaining depth at least $d-O_{A_0}(1)$, and the
extra log length divided by $\log T$ is $O_{A_0}(B^2e^{-d})$.
Thus the same verification of Condition~\ref{con:weight-condition}
as in \eqref{eq:left-lower-tilt-fine} applies. The cutoff is
unchanged throughout $K_0r\le t\le z_j$, so
\eqref{eq:mass-capped-residual} holds for the product weight.
Summing as in \eqref{eq:mass-capped} bounds the expectation under
$\mathbb P_W$ of the sum in \eqref{eq:small-tilted-sum}, divided
by $e^{\gamma v}$ and capped at one, by $O_{\gamma,A_0}(v e^{-2v})$.
This proves \eqref{eq:small-tilted-sum}.

Fix $v$ so large that the $M$ exceptional probabilities sum to
at most $1/4$, then take $B_0$ large enough that $v\le2D'$ and
the coarse exceptional probability is at most $1/4$. With
$\mathbb P_W$-probability at least $1/2$, rounding to the right
on each of the $M$ intervals as in \eqref{eq:mass-discretization}
therefore gives
\[
 \mu_{\gamma,T,\delta}(I)=\mathcal Z_{\gamma,T,\delta}\le
 M e^{\gamma(1-2B+v+m(D')-m(d))}\le e^{-\gamma B}.
\]
Here $D'<d$ and we increase $B_0$ once more if necessary.
Cauchy--Schwarz gives the asserted lower bound, since an event of
$\mathbb P_W$-probability at least $1/2$ has probability at least
$(\mathbb EW)^2/(4\mathbb EW^2)$.
\end{proof}

\subsection{Subsequential limits of the measures}

Recall the measure $\mu_{\gamma,T,\delta}$ on $I=[-1,1]$ from
\eqref{eq:small-measure}. Its total mass is $\mathcal Z_{\gamma,T,\delta}$.

\begin{proposition}\label{prop:small-atoms}
Fix $\gamma>2$. As $d\to\infty$, the laws of
$\mu_{\gamma,T,\delta}$ are tight for weak convergence of finite
measures on $I$. Every subsequential limit $\mu$ is almost surely
purely atomic with full support and satisfies
\[
 \sum_{x\in I}\mu(\{x\})^p<\infty\qquad(p>2/\gamma).
\]
Write $Z=\mu(I)$ and $J_*=\sup_{x\in I}\mu(\{x\})$. Then
\begin{equation}\label{eq:small-atom-tail}
 \mathbb P(J_*>x)\asymp_\gamma\mathbb P(Z>x)
      \asymp_\gamma (1+\log x)x^{-2/\gamma},\qquad x\ge1 .
\end{equation}
If also $\delta\to0$ along the subsequence, then for large $B$,
\[
 e^{-C_\gamma B^2}\le\mathbb P(Z<e^{-\gamma B})
       \le C_\gamma e^{-c_\gamma B^2}.
\]
\end{proposition}

\begin{proof}
Tightness follows from \eqref{eq:mass-tail} and compactness of $I$. To prove atomicity, for $\beta>2$ put
\[
 Q_\beta=\sum_{h\in\mathcal H_\delta^+}
       e^{\beta(\mathcal L_\tau(h)-\mathcal C_{\tau,\delta}-m(d))}.
\]
The upper bound of Section~\ref{sec:mass-proof} applies to this
sum. Indeed, on $z\le V_*<z+1$ we have
\[
 e^{-\beta y}Q_\beta\le
 \sum_{h\in\mathcal H_\delta^+}e^{\beta(P(h)-m(D)-v_z)},
 \qquad v_z=y-z-5,
\]
with the notation of that section. Applying \eqref{eq:mass-capped}
with $\gamma=\beta$ and $\lambda=2$ and summing the same bins gives
$\mathbb P(Q_\beta>e^{\beta y})\ll_\beta(1+y)e^{-2y}$ for $0\le y\le d$.

Take $2/\gamma<p<1$. Let $w_i$ be the masses of the cells of
the rounding map $h\mapsto\lceil h\log T\rceil/\log T$ in the
coordinate $x=h/\delta$. By \eqref{eq:mass-persistence},
\[
 \sum_i w_i^p\le e^{p\gamma} Q_{p\gamma}.
\]
This is tight since $p\gamma>2$. Move each cell's mass to a point
of its closure in $I$. The integral of any $1$-Lipschitz function
changes by at most $e^{-d}\mathcal Z_{\gamma,T,\delta}=o_{\mathbb P}(1)$.
The set of atomic measures $\sum_i b_i\delta_{x_i}$ with
$\sum_i b_i^p\le K$ is compact. Indeed, in decreasing order
$b_i\le(K/i)^{1/p}$, so the tails are uniformly summable. Extract
a diagonal subsequence of masses and locations and merge coincident
atoms, which can only decrease the sum of the $p$th powers.
The closed-set inequality followed by $K\to\infty$ proves the claim
for this $p$. Take a countable sequence $p\downarrow2/\gamma$ to
obtain the simultaneous assertion.

For full support fix a closed interval $I'=[u_0-\ell,u_0+\ell]
\subset I$ of positive length. As in \eqref{eq:meso-subinterval-mass},
the difference $U(\tau+b)$ of the two coarse sums has second
moment $O_{I'}(1)$ by \eqref{eq:rational-mean-value} and the
coefficient estimate above. Since $m(d+\log\ell)-m(d)=O_{I'}(1)$
and translating the height costs $O(1/T)$ in total variation,
\eqref{eq:small-both} shows that $\mu_{\gamma,T,\delta}(I')$
is bounded away from zero in probability. The set of measures
assigning mass less than $\varepsilon$ to $I'$ is open. The
open-set inequality and then $\varepsilon\downarrow0$ give
$\mathbb P(\mu(I')=0)=0$. Use intervals with rational endpoints
to conclude.

The upper bound for $Z$ in \eqref{eq:small-atom-tail} follows by
applying the open-set inequality and \eqref{eq:mass-tail} at fixed
$y=(\log x)/\gamma$, then letting $d\to\infty$. For the lower bound
take $y=\log(2x)/\gamma$ in the interior peak argument following
\eqref{eq:mass-persistence}. With probability
$\gg_\gamma(1+\log x)x^{-2/\gamma}$ for all sufficiently large $d$
depending on $x$, a closed interval of length $e^{-d}$ carries mass
at least $2x$. For any $\eta>0$ the set of measures placing at least
$2x$ on some closed interval of length at most $\eta$ is closed.
To see this, pass to a convergent subsequence of endpoints and
enlarge the limiting interval by an arbitrarily small amount.
Pass to the limit for fixed $\eta$, then let $\eta\downarrow0$.
Compactness of $I$ gives the stated lower bound for $J_*$, and $J_*\le Z$.

Finally, \eqref{eq:small-both} gives the upper bound for
$\mathbb P(Z<e^{-\gamma B})$. For the lower bound use the closed
event $Z\le e^{-\gamma(B+1)}$ and Proposition~\ref{prop:small-mass-lower}
with $A_0=1$. For fixed $B$ its hypotheses hold eventually when
$\delta\to0$.
\end{proof}

\subsection{The tail constant under the conjectured laws}\label{sec:small-tail-constant}

We explain how the stable law in \eqref{eq:small-stable} would
account for the logarithmic factor in \eqref{eq:small-atom-tail}.
Write $\nu=2/\gamma$. For the supercritical chaos in
Conjecture~\ref{conj:small-arithmetic}, take a fixed compact interval
$J$ of positive length and put $D=D_{\rm ar}$ and $c=c_{\gamma,{\rm ar}}$.
For the mesoscopic chaos in
Conjecture~\ref{conj:small-mesoscopic}, take a fixed interval
$J\subset I$ of positive length and put $D=D_{\rm mes}$ and
$c=c_{\gamma,{\rm mes}}$. Put $Z_*=S_\nu[cD](J)$ and suppose
that $\mathbb P(D(J)>x)\sim b_J/x$ for some $b_J>0$, as in the
Gaussian setting of \cite[Theorem~1.2]{WongCritical}. Then
\[
 \mathbb P(Z_*>x)\sim
 \frac{cb_J\nu}{\Gamma(1-\nu)}\,x^{-\nu}\log x
 \qquad(x\to\infty).
\]
Indeed, with $s=ct^\nu$, \eqref{eq:small-stable} gives
\[
 1-\mathbb E e^{-tZ_*}
 =s\int_0^\infty e^{-sv}\mathbb P(D(J)>v)\,dv
 \sim b_J s\log(1/s)
 \sim cb_J\nu\,t^\nu\log(1/t).
\]
The claim follows from Karamata's Tauberian theorem for monotone
tails. For the mesoscopic mass with the original centering we
would multiply the leading constant by $\mathbb E e^{2\Delta}$,
since the proposed mass is $e^{\gamma\Delta}Z_*$ and $\Delta$
is bounded and independent of $Z_*$. This calculation concerns
the limiting laws and gives no uniform equivalent for growing
thresholds in Theorems~\ref{thm:mass-tail} and~\ref{thm:small-intervals}.

\appendix
\section{Comparison of Laurent polynomials and their Steinhaus models}
\label{app:laurent-comparison}
We use the realizations and norms of \eqref{eq:torus-polynomial} and
\eqref{eq:weighted-norms}. All constants below are independent of the
number and coefficients of the polynomial components.

\begin{lemma}[Mean values]\label{lem:rational-mean-value}
Let $\mathcal D$ be a finite Laurent polynomial with reduced
numerators at most $R_+\ge1$ and denominators at most $R_-\ge1$.
Uniformly in real $h$,
\begin{equation}\label{eq:rational-mean-value}
 \left|\mathbb E|\mathcal D(\tau+h)|^2-
              \|\mathcal D\|_{\mathbb T}^2\right|
 \ll\frac{R_+R_-}{T}\|\mathcal D\|_{\mathbb T}^2.
\end{equation}
For a fixed $\Psi\in C_c^1(\mathbb R)$, one also has
\begin{align}\label{eq:rational-smoothed-mean-value}
 \frac1T\int_{\mathbb R}\Psi(u/T)|\mathcal D(u+h)|^2\,du
 =\left(\int_{\mathbb R}\Psi(s)\,ds\right)
                                  \|\mathcal D\|_{\mathbb T}^2+O_\Psi\left(\frac{R_+R_-}{T}
                                  \|\mathcal D\|_{\mathbb T}^2\right).
\end{align}
\end{lemma}
\begin{proof}
Distinct reduced frequencies have logarithms separated by
$\gg(R_+R_-)^{-1}$. Apply the mean-value theorem
\cite[Corollary~2, (1.8)]{MV}; translation rotates the coefficients
and preserves their squared norm. Partial summation gives the
version with $\Psi$.
\end{proof}

\begin{lemma}[Weight means]\label{lem:weight-mean-value}
Let $W=\sum_a|\mathcal D_a|^2\ne0$, where the components are finite
Laurent polynomials with reduced numerators and denominators at
most $N_0$. Then
\begin{align}\label{eq:weight-mean-value}
 \mathbb EW(\tau)
 =\left\{1+O\left(\frac{N_0^2}{T}\right)\right\}
                                      \mathbb E_{\mathbb T}W(U)=\left\{1+O\left(\frac{N_0^2}{T}\right)\right\}
                              \sum_a\|\mathcal D_a\|_{\mathbb T}^2.
\end{align}
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:rational-mean-value} to each component and sum.
The torus identity follows from orthogonality of distinct monomials.
\end{proof}

\begin{appendixcorollary}[Weighted moments]
\label{cor:weighted-moment-transfer}
Let $W,N_0$ be as in Lemma~\ref{lem:weight-mean-value}, with
$N_0^2/T=o(1)$. Let $F$ be a finite Laurent polynomial with reduced
numerators at most $R_+$ and denominators at most $R_-$, and let
$F(U;h)$ be the Steinhaus realization of $F(\cdot+h)$.
For every integer $q\ge1$, uniformly in real $h$,
\begin{equation}\label{eq:weighted-moment-transfer}
 \mathbb E_W|F(\tau+h)|^{2q}
 =\left\{1+O\left(\frac{N_0^2(R_+R_-)^q}{T}\right)\right\}
                  \|F(U;h)\|_{2q,W,\mathbb T}^{2q}.
\end{equation}
If the prime support of $F$ is disjoint from that of every
$\mathcal D_a$, the torus norm on the right is the unweighted norm.
\end{appendixcorollary}
\begin{proof}
The product $\mathcal D_a(\cdot)F(\cdot+h)^q$ has reduced numerators
and denominators at most $N_0R_+^q$ and $N_0R_-^q$.
Apply Lemma~\ref{lem:rational-mean-value}, sum over $a$, and divide
by \eqref{eq:weight-mean-value}. Disjoint prime supports give the
last assertion by independence.
\end{proof}
\begin{lemma}[Weighted prime sums]
Let $P$ be a finite set of primes, let $(a_p)_{p\in P}$ be
complex coefficients, and put
\[
 \mathcal A=\sum_{p\in P}a_pp^{-ih}U_p,\qquad
 \beta^2=\sum_{p\in P}|a_p|^2.
\]
Suppose $W=\sum_{a=1}^{A_W}|\mathcal D_a|^2\ne0$ and, for some
integer $\nu\ge0$, every component satisfies
\[
 \sum_{p\in P}|v_p(r)-v_p(s)|\le\nu
 \qquad\text{whenever }d_a(r,s)\ne0.
\]
Then, for every integer $q\ge1$, uniformly in real $h$,
\begin{equation}\label{eq:sp-created-moment}
 \|\mathcal A\|_{2q,W,\mathbb T}
 \le2\sqrt{\nu+q}\,\beta.
\end{equation}
\end{lemma}

\begin{proof}
The two Cauchy--Schwarz estimates following
\eqref{eq:decomposition-of-AD} in the proof of
Proposition~\ref{prop:long-detector} apply to any finite prime set.
They also hold for Hilbert-valued coefficients, with scalar
absolute values replaced by Hilbert norms; the other prime
variables may therefore be included in the coefficient Hilbert
space. For a polynomial of degree at most $\nu$ in $P$, they give
\[
 \|\mathcal A\mathcal D\|_{{\mathbb{T}}}
 \le\left(\sqrt{\nu+1}+\sqrt\nu\right)\beta\|\mathcal D\|_{{\mathbb{T}}}
 \le2\sqrt{\nu+1}\,\beta\|\mathcal D\|_{{\mathbb{T}}}.
\]
Each multiplication increases this degree by at most one.
Iteration consequently gives
\[
 \|\mathcal A^q\mathcal D_a\|_{{\mathbb{T}}}^2
 \le(2\beta)^{2q}\frac{(\nu+q)!}{\nu!}
       \|\mathcal D_a\|_{{\mathbb{T}}}^2.
\]
Summing over the components yields
\[
 \begin{aligned}
 \|\mathcal A\|_{2q,W,\mathbb T}^{2q}=
 \frac{\sum_{a=1}^{A_W}\|\mathcal A^q\mathcal D_a\|_{{\mathbb{T}}}^2}
      {\sum_{a=1}^{A_W}\|\mathcal D_a\|_{{\mathbb{T}}}^2}\le(2\beta)^{2q}\frac{(\nu+q)!}{\nu!}
 \le\left(2\beta\sqrt{\nu+q}\right)^{2q}.
 \end{aligned}
\]
Taking the $2q$th root proves the assertion.
\end{proof}

\begin{lemma}[Independent prime sums]
For every finite set $P$ of primes, complex coefficients
$(a_p)_{p\in P}$, positive integers $(d_p)_{p\in P}$ and integer
$q\ge1$, uniformly in real $h$,
\begin{equation}\label{eq:pf-haar-moment}
 \mathbb E_{\mathbb T}
 \left|\sum_{p\in P}a_pp^{-id_ph}U_p^{d_p}\right|^{2q}
 \le q!\left(\sum_{p\in P}|a_p|^2\right)^q.
\end{equation}
If $P$ is absent from the prime support of a nonzero weight $W$,
then
\[
 \left\|\sum_{p\in P}a_pp^{-id_ph}U_p^{d_p}
       \right\|_{2q,W,\mathbb T}
 \le\sqrt q\left(\sum_{p\in P}|a_p|^2\right)^{1/2}.
\]
These estimates also control real and imaginary parts.
\end{lemma}

\begin{proof}
The variables $(U_p^{d_p})_{p\in P}$ are independent and uniform
on the unit circle. In the moment expansion, orthogonality forces
each prime to have the same multiplicity in the two conjugate
factors. The multinomial theorem then gives
\eqref{eq:pf-haar-moment}.
If $P$ is absent from $W$, independence gives
\[
 \frac{\mathbb E_{\mathbb T}\left[
 W\left|\sum_{p\in P}a_pp^{-id_ph}U_p^{d_p}\right|^{2q}
 \right]}{\mathbb E_{\mathbb T}W}
 =
 \mathbb E_{\mathbb T}
 \left|\sum_{p\in P}a_pp^{-id_ph}U_p^{d_p}\right|^{2q}.
\]
Take the $2q$th root and use $(q!)^{1/(2q)}\le\sqrt q$.
\end{proof}
\begin{appendixcorollary}[A uniform bound on the weight]
\label{cor:weight-supremum}
Under the assumptions of Lemma~\ref{lem:weight-mean-value}, if
$N_0^2/T=o(1)$, then
\begin{equation}\label{eq:weight-supremum}
 \sup_{u\in\mathbb R}W(u)
 \le N_0^2\mathbb E_{\mathbb T}W(U)
 \ll N_0^2\mathbb EW(\tau).
\end{equation}
In particular, the weights of \eqref{eq:weight-class}
satisfying Condition~\ref{con:weight-condition} obey
$\sup W\ll T^{2\theta}\mathbb EW(\tau)$.
\end{appendixcorollary}
\begin{proof}
Each component has at most $N_0^2$ monomials. Apply Cauchy--Schwarz
to its coefficient sum, sum over the components, and use
Lemma~\ref{lem:weight-mean-value}.
\end{proof}

\begin{proposition}[Admissibility and relative mean values]
\label{prop:corridor-admissibility}
For each included coordinate $i\in\mathcal J$, let $\mathcal P_i$
be its prime support and let $P_i\ge2$ bound its primes.
Suppose each coordinate is a real linear combination of the first
and second prime harmonics. The weight \eqref{eq:pc-weight} is a
finite sum of squares with the same deterministic components at
every height. Their reduced numerators and denominators are at
most $R$, where
\begin{equation}\label{eq:pc-frequency-bound}
 \frac{\log R}{L}
 \le\frac{2}{L}\sum_{i\in\mathcal J}
                (\deg\mathcal D_i^\pm)\log P_i.
\end{equation}
The components belong to \eqref{eq:weight-components}--\eqref{eq:weight-class}
and satisfy Condition~\ref{con:weight-condition} provided this bound is at most $\theta$, their prime support is at
most $T_{n-Y}$, and, for every physical block $I_j$,
\[
 2\sum_{\substack{i\in\mathcal J\\\mathcal P_i\cap I_j\ne\varnothing}}
       \deg\mathcal D_i^\pm\le C_{\rm deg}(n-j)^{800}.
\]
For any such finite sum of squares, any deterministic finite set
of heights and $Z=\sum_hW^\pm_h$, we have
\begin{equation}\label{eq:v2-soft-transfer}
 \mathbb EZ=(1+O(T^{-c}))\mathbb E_{\mathbb T}Z,\qquad
 \mathbb EZ^2=(1+O(T^{-c}))\mathbb E_{\mathbb T}Z^2,
\end{equation}
whenever $R^4/T\ll T^{-c}$. The relative errors are uniform in the
numbers of heights, components and bin tuples.
The same frequency calculation applies to the polynomial correction
squares of Lemma~\ref{lem:v2-leakage}, with their additional degrees
included in \eqref{eq:pc-frequency-bound}.
\end{proposition}
\label{sec:arithmetic-factorization}
\begin{proof}
A monomial from coordinate $i$ has total absolute prime exponent
at most two and uses only primes in $\mathcal P_i$. Its bin
polynomial therefore has reduced numerator and denominator at
most $P_i^{2\deg\mathcal D_i^\pm}$. Multiplying these bounds gives
\eqref{eq:pc-frequency-bound}; counting only coordinates meeting
$I_j$ gives the stated physical block-degree bound. The support
condition and these two bounds give membership in the arithmetic
weight class and show that Condition~\ref{con:weight-condition} holds.

For the coordinates of Section~\ref{sec:polynomial-weights}, every product
of unsquared bin polynomials has frequencies in
\begin{equation}\label{eq:pc-weight-frequencies}
 \mathcal B=\left\{\prod_{T_{{\lfloor a\rfloor+m_*}}<p\le T_{\lfloor a\rfloor+N}}p^{\nu_p}:
 \sum_{T_{{\lfloor a\rfloor+m_*}}<p\le T_{\lfloor a\rfloor+m}}|\nu_p|\le2\sigma m^{400},\quad
 \sum_{p\in I_{\lfloor a\rfloor+i}}|\nu_p|\le2r_i^{400}\ (m<i\le N)\right\}.
\end{equation}
The factor two includes the second harmonic. Expanding a product
in these frequencies gives
\[
 \prod_{i\in\mathcal J}\mathcal D_i^\pm(\widetilde X_i(h)-u_i)
 =\sum_{q\in\mathcal B}b_{\mathbf u}(q)q^{-i(\tau+h)}.
\]
Thus one deterministic component for each retained tuple is
\begin{equation}\label{eq:pc-weight-components}
 \mathcal D_{\mathbf u}(v)=c_{\mathcal J}^{1/2}
       \sum_{q\in\mathcal B}b_{\mathbf u}(q)q^{-iv},
 \qquad W^\pm_h=\sum_{\mathbf u\in\mathcal I^+}
                 |\mathcal D_{\mathbf u}(\tau+h)|^2.
\end{equation}
For $r_i={\min(i,D-i)}$, $m\le D/2$ and $N\le D-b_0$, the physical
cutoffs satisfy $\log T_{\lfloor a\rfloor+i}/L\le e^{i-D}$. Consequently,
\begin{equation}\label{eq:shifted-frequency-budget}
 \frac{\log R}{L}
 \le C\sigma m^{400}e^{m-D}
       +C\sum_{m<i\le N}{r_i}^{400}e^{-(D-i)}
 \le CD^{400}e^{-D/2}+C\sum_{r\ge b_0}r^{400}e^{-r}.
\end{equation}
At a later physical block $\lfloor a\rfloor+i$, the degree is at most
$2{r_i}^{400}\le2(D-i)^{400}$. In an initial block meeting
${Y_m-Y_{m_*}}$ it is at most $2m^{400}$, while $n-j\ge D-m\ge D/2$.
These inequalities give the block-degree bounds in
Condition~\ref{con:weight-condition}. For the
left family the effective initial and final indices are
${b+m_*}$ and ${D-b-m_*}$, and its radius is exactly
${r_{b+k}}=b+\min(k,D-2b-k)$, so the same estimate applies.
Fixed products and the localization corrections change only the
constant $C$ in \eqref{eq:shifted-frequency-budget}.

The upper proof also uses $\mathcal F_s^q$ from
\eqref{eq:coarse-derivative-detector}, with $0\le q\le d^2$.
{
The same calculation applies to $Y_{m_*}(0)$. Both detectors are
supported on $p\le T_{a_0}$, disjoint from the anchored fine coordinates.
Their $q$th powers add at most $2q\log T_{a_0}\ll d^2 e^{m_*-d}L$
to component log length, and at most $2d^2$ to the degree of any
initial block, whose remaining depth is at least $D-m_*$. Hence,
with $b_0,d_0$ sufficiently large, the product weights satisfy
Condition~\ref{con:weight-condition}. Their squared torus means
factor by disjoint prime supports.
}
Finally, the prefix polynomial
$B_{\beta,h}=S_{\lfloor a\rfloor+\beta}(h)-\mathcal C_{\tau,\delta}$ uses only primes
$p\le T_{\lfloor a\rfloor+\beta}$, disjoint from those in the
corresponding lower weight. Its $q$th power adds at most
$Cqe^{\beta-D}L$ to the logarithmic component bound and at most
$2q$ to each affected physical block degree. For
$\beta\le D/4+m_*$ and $q=O(\beta)$ these products have the same
uniform length and degree margins, after increasing the fixed
lower threshold for $d$. These are the prefix products used in
Proposition~\ref{prop:corridor-retention}.

For a finite sum $Z=\sum_hW^\pm_h$, apply
Lemma~\ref{lem:rational-mean-value} to each translated component
and to each product of two components. Their reduced numerators
and denominators are at most $R$ and $R^2$, respectively. Since
\[
 Z^2=\sum_{h,h'}\sum_{a,b}
       |\mathcal D_a(\tau+h)\mathcal D_b(\tau+h')|^2,
\]
positivity gives the relative bounds
\[
 |\mathbb EZ-\mathbb E_{\mathbb T}Z|
 \ll\frac{R^2}{T}\mathbb E_{\mathbb T}Z,\qquad
 |\mathbb EZ^2-\mathbb E_{\mathbb T}Z^2|
 \ll\frac{R^4}{T}\mathbb E_{\mathbb T}Z^2.
\]
This proves \eqref{eq:v2-soft-transfer}. Include the additional
degrees in the same frequency bound for the correction squares
of Lemma~\ref{lem:v2-leakage}.
\end{proof}

\begin{lemma}[Spatial mean-value estimate]
\label{lem:laurent-spatial-maximum}
Let $(\mathcal D_a)_a$ and $G$ be finite Laurent polynomials whose
reduced numerators and denominators are bounded by $R\ge1$ and
$M\ge1$, respectively. Suppose the prime support of $G$ is disjoint
from that of every $\mathcal D_a$. Then, uniformly for $0<H\le2$,
\begin{equation}\label{eq:laurent-spatial-maximum}
 \mathbb E\left[|G(\tau)|^2
       \sup_{|h|\le H}\sum_a|\mathcal D_a(\tau+h)|^2\right]
 \ll(1+H\log R)\left(1+\frac{(RM)^2}{T}\right)
       \|G\|_{\mathbb T}^2\sum_a\|\mathcal D_a\|_{\mathbb T}^2.
\end{equation}
The implicit constant is absolute.
\end{lemma}
\begin{proof}
We use the sampling argument of
\cite[Appendix C, Lemmas 25 and 27]{ABRI}. Put $B=1+\log R$.
Choose a Schwartz function $\phi$ with $\widehat\phi=1$ on $[-1,1]$,
and put $\phi_B(x)=B\phi(Bx)$. Then
$\mathcal D_a=\mathcal D_a*\phi_B$, so Cauchy--Schwarz gives
\[
 |\mathcal D_a(t)|^2\le C\int_{\mathbb R}
 B(1+B|x|)^{-4}|\mathcal D_a(t-x)|^2\,dx.
\]
Taking the supremum over $|h|\le H$ replaces this kernel by
$CB(1+B\operatorname{dist}(x,[-H,H]))^{-4}$, whose integral is
$O(1+H\log R)$. For each real $x$, the product
$G(\tau)\mathcal D_a(\tau-x)$ has component bound $RM$.
Disjoint prime supports and \eqref{eq:rational-mean-value} give
\[
 \mathbb E|G(\tau)\mathcal D_a(\tau-x)|^2
 \ll\left(1+\frac{(RM)^2}{T}\right)
       \|G\|_{\mathbb T}^2\|\mathcal D_a\|_{\mathbb T}^2.
\]
Multiply the kernel bound by $|G(\tau)|^2$, sum over $a$, and integrate.
\end{proof}

\section{{Transfer to coarse bins}}
\begin{lemma}[Transfer to coarse bins]\label{lem:mesoscopic-coarse-bin}
Use $\mathcal N_{\tau,\delta}$ from the introduction. Fix $0<\vartheta<1/2$. For every
$\varepsilon>0$ there are $d_\varepsilon,T_\varepsilon$ such that
the following holds whenever $a\ge0$,
$d=\log(\delta\log T)\ge d_\varepsilon$,
$\delta=e^{-a}$ and $T\ge T_\varepsilon$.
Let $W$ be a nonzero finite sum of polynomial squares whose components
have reduced numerators and denominators at most $T^\vartheta$.
Suppose that no component uses a prime in
\[
 \mathcal S_a=\left\{p:3\le p\le T_a\right\}.
\]
Then, uniformly in the number and coefficients of the components,
\begin{equation}\label{eq:mesoscopic-coarse-cdf}
 \sup_{x\in\mathbb R}
 \left|\mathbb P_W(\mathcal N_{\tau,\delta}\le x)-\mathbb P(\mathcal N_{\tau,\delta}\le x)\right|
 \le\varepsilon.
\end{equation}
Consequently, for every interval $I\subseteq\mathbb R$, with arbitrary
choices of its endpoints,
\begin{equation}\label{eq:mesoscopic-coarse-bin}
 \left|\mathbb P_W(\mathcal N_{\tau,\delta}\in I)-\mathbb P(\mathcal N_{\tau,\delta}\in I)\right|
 \le2\varepsilon.
\end{equation}
If $a,d\to\infty$, the unweighted variable satisfies
$\mathcal N_{\tau,\delta}\Rightarrow\mathrm N(0,1)$.
\end{lemma}

\begin{proof}
The torus realization is
\[
 \mathsf N_\delta=\sqrt{2/a}\operatorname{Im}
  \sum_{3\le p\le T_a}
  \left(\frac{U_p}{\sqrt p}+\frac{U_p^2}{2p}\right)
 \quad(a>0),\qquad \mathsf N_1=0.
\]
On the prime torus $W(U)$ and $\mathsf N_\delta$ have disjoint
prime supports. If
$\mathcal S_a$ is empty, $\mathcal N_{\tau,\delta}$ is identically zero under both height
laws, and the assertions are exact. Otherwise
$a\ge\log\log3>0$. The prime moment estimate
\eqref{eq:pf-haar-moment}, applied separately to the two harmonics,
and $\sum_{3\le p\le T_a}p^{-1}\ll a$ give
\begin{equation}\label{eq:mesoscopic-coarse-moments}
 \sup_{a:\mathcal S_a\ne\varnothing}
          \mathbb E_{\mathbb T}|\mathsf N_\delta|^{2k}\le C_k
 \qquad(k\ge1).
\end{equation}
Fix $k$ before increasing $T,d$.

Each monomial of $\mathcal N_{\tau,\delta}^j$ has numerator and denominator
at most $T_a^{2j}$. Since $\log T_a=e^{-d}L$, multiplication by a
fixed power adds at most $2j e^{-d}$ to the logarithmic component
length. There is therefore a positive length margin, depending only
on $\vartheta$, for all sufficiently large $d$ depending on $j$.
Apply Lemma~\ref{lem:weight-mean-value} and
Corollary~\ref{cor:weighted-moment-transfer} with component bound
$T^\vartheta$.
Torus factorization and \eqref{eq:mesoscopic-coarse-moments} give
\begin{equation}\label{eq:mesoscopic-weighted-coarse-moments}
 \mathbb E_W \mathcal N_{\tau,\delta}^j
       =\mathbb E_{\mathbb T}\mathsf N_\delta^j
                    +O_j\left(T^{-c_\vartheta}\right)
 \qquad(j\ge0),
\end{equation}
uniformly in $a,W$, for some $c_\vartheta>0$.
For odd $j=2r+1$, use the identity
\begin{align*}
 \mathcal N_{\tau,\delta}^{2r+1}
 =\frac14\left(\mathcal N_{\tau,\delta}^{r+1}
                              +\mathcal N_{\tau,\delta}^r\right)^2-\frac14\left(\mathcal N_{\tau,\delta}^{r+1}
                              -\mathcal N_{\tau,\delta}^r\right)^2.
\end{align*}
The two quadratic means transfer separately and have bounded torus
means by \eqref{eq:mesoscopic-coarse-moments}, giving the same error.
Taking $W=1$ gives the ordinary height moments.

If \eqref{eq:mesoscopic-coarse-cdf} failed, there would be a sequence
$d,T\to\infty$, parameters $a\ge0$, and weights $W$ for which its
left side stays above a fixed positive number. Pass to a subsequence
on which either $a\to\infty$ or $a$ is bounded. In the first case,
the variance of $\mathsf N_\delta$ is
$1+O(1/a)$, its largest prime coefficient is $O(a^{-1/2})$, and
the bounded-prime expansion used in \eqref{eq:pc-initial-mgf} gives
\[
 \log\mathbb E_{\mathbb T}e^{z\mathsf N_\delta}
       =\frac{z^2}{2}+O_z(a^{-1})
\]
for each fixed real $z$. Thus $\mathsf N_\delta\Rightarrow\mathrm N(0,1)$ on the torus.
The next higher even moment in
\eqref{eq:mesoscopic-coarse-moments} gives uniform integrability,
so every fixed moment converges to its Gaussian value.
Equation~\eqref{eq:mesoscopic-weighted-coarse-moments} and Gaussian
moment determinacy give the same weak limit under $\mathbb P_W$
and $\mathbb P$. In particular, the latter proves the asserted
unweighted Gaussian limit whenever $a,d\to\infty$.

In the bounded case, pass further so that $a$ converges and the finite
prime set $\mathcal S_a$ is constant. The empty-set case was already
disposed of. Otherwise $\sqrt{a/2}$ is bounded away from zero, and
$\mathsf N_\delta$ converges to a fixed normalized finite prime polynomial.
Its law has compact support and is determined by its moments. It
also has no atoms: after conditioning on all but one prime in
$\mathcal S_a$, that prime contributes a nonconstant real
trigonometric polynomial of its Haar phase, whose level sets have
Lebesgue measure zero. The moment comparison gives this same
limiting law under both height measures. In either case the limiting
distribution function is continuous, so both distribution functions
converge uniformly, a contradiction. Differences of distribution
functions, or their left limits, give
\eqref{eq:mesoscopic-coarse-bin}, including all endpoint conventions.
\end{proof}

\section{Ballot theorem}
\label{app:ballot-theorem}

\begin{lemma}\label{lem:lp-ballot}
{
Let $(G_i)_{i=0}^t$ be the Gaussian walk of
Section~\ref{sec:model-preliminaries}, with $t\ge1$, $G_0=a$
and $\sigma_0\le {\sigma_i}\le\sigma_0^{-1}$.
}

For any $a,b\ge0$, its bridge from $a$ to $b$ satisfies
\begin{equation}\label{eq:lp-ballot-upper}
 \mathbb P_{{a,{\boldsymbol{\sigma}}}}\bigl(G_i\ge0\ (1\le i\le t)\mid G_t=b\bigr)
 \le C\min\{1,(a+1)(b+1)/t\}.
\end{equation}
\end{lemma}
\begin{proof}
This is \cite[Appendix B, Lemma~20, (98)]{ABRII}, after raising the bridge by one, combined with the trivial probability bound by one.
\end{proof}

\begin{lemma}\label{lem:v2-log-bridge}
{
Use the Gaussian walk $(G_i)_{i=0}^t$ of
Section~\ref{sec:model-preliminaries}, with $G_0=x_0$,
satisfying \eqref{eq:v2-clock-hypothesis}.
}
 Fix an exponent $0<q<1/2$,
$K,M>0$, and a deterministic barrier $(f_i)_{i=0}^t$ with
$|f_t-f_0|\le Mt$. Put
\[
 c_i=\left(1-\frac it\right)f_0+\frac it f_t,\qquad
 d_i=\min(i,t-i),\qquad a=f_0-x_0,\quad b=f_t-x_t.
\]
If $f_i-c_i\le K(1+d_i)^q$ and $a,b\ge0$, then
\begin{equation}\label{eq:Gaussian-bridge-upper}
     \mathbb P_{{x_0,{\boldsymbol{\sigma}}}}(G_i\le f_i\ (1\le i\le t)\mid G_t=x_t)
 \le C\min\left\{1,\frac{(a+1)(b+1)}{t}\right\}.
\end{equation}
With $2{\Sigma_t}=t+O(1)$, define the restricted endpoint density by
\[
 \mathbb P_{{x_0,{\boldsymbol{\sigma}}}}\bigl(G_i\le f_i\ (1\le i\le t),\ G_t\in A\bigr)
 =\int_A q_t^f(x_0,x)\,dx
 \qquad(A\subseteq\mathbb R\text{ Borel}).
\]
Under the same upper-barrier hypothesis,
\begin{equation}\label{eq:lp-killed-density}
 q_t^f(x_0,x_t)\le Ct^{-1/2}\min\left\{1,\frac{(a+1)(b+1)}{t}\right\}
                     e^{-(x_t-x_0)^2/(2{\Sigma_t})}.
\end{equation}
If instead $c_i-f_i\le K(1+d_i)^q$, $a,b\ge a_*>0$ and
$a+b\le Mt$, then, for $\mathcal R_i\ge\mathcal R_*+d_i$
with $\mathcal R_*$ sufficiently large,
\begin{equation}
    \label{eq:Gaussian-bridge-lower}
    \mathbb P_{{x_0,{\boldsymbol{\sigma}}}}\left(G_i\le f_i,\ |g_i|\le\frac{\mathcal  R_i^2}{2}
        \ (1\le i\le t)\middle|G_t=x_t\right)
 \ge c\min\left\{1,\frac{ab}{t}\right\}.
\end{equation}
All constants depend only on $q,K,M$ and the constants in
\eqref{eq:v2-clock-hypothesis}, and, for the lower bound, on $a_*$.
\end{lemma}
\begin{proof}
Work under the conditional law $\mathbb P_{{x_0,{\boldsymbol{\sigma}}}}(\,\cdot\mid G_t=x_t)$, with expectations $\mathbb E_{{x_0,{\boldsymbol{\sigma}}}}[\,\cdot\mid G_t=x_t]$; if there is no ambiguity we abbreviate them as $\mathbb{P}$ and $\mathbb{E}$. We will use the fact that $(G_i)_{i=0}^t$ has the same law as standard Brownian motion $B$ started at $x_0$ and sampled at times $0,{\Sigma_1},\ldots,{\Sigma_t}$, and its conditional mean $\mathbb E_{{x_0,{\boldsymbol{\sigma}}}}[G_i\mid G_t=x_t]$ is $x_0+({\Sigma_i}/{\Sigma_t})(x_t-x_0)$. Define
\[
 c(s)=f_0+\frac{s}{{\Sigma_t}}(f_t-f_0),\qquad
 B_{{\Sigma_i}}=c({\Sigma_i})-G_i.
\]
Then $B_s=\ell_s+Z_s$ is a Brownian bridge from $a$ to $b$, where
\[
 \ell_s=\left(1-\frac{s}{{\Sigma_t}}\right)a+\frac{s}{{\Sigma_t}}b,\qquad
 \operatorname{Cov}(Z_s,Z_r)=\min(s,r)-\frac{sr}{{\Sigma_t}}.
\]
In particular,
\[
 \bigcap_{i=1}^t\{G_i\le f_i\}
 =
 \bigcap_{i=1}^t\{B_{{\Sigma_i}}\ge c({\Sigma_i})-f_i\}.
\]
The clock hypothesis gives ${\Sigma_t}\asymp t$ and $|{\Sigma_i}/{\Sigma_t}-i/t|\le Ct^{-1}$ and $|c({\Sigma_i})-c_i|\le CM$. Choose $C_2$ sufficiently large and put
\[
 g(s)=C_2\left(
 (1+s)^q+(1+{\Sigma_t}-s)^q-1-(1+{\Sigma_t})^q
 \right).
\]
This function satisfies $g(0)=g({\Sigma_t})=0$, $g''\le0$, and $ g({\Sigma_i})\asymp_{q,\sigma_0}C_2(1+d_i)^q$ for $1\le i<t$. Thus we may choose $C_2$, independently of $t$, so that uniformly over $1\le i<t$, $ g({\Sigma_i})\ge K(1+d_i)^q+|c({\Sigma_i})-c_i|$. Consequently, the barrier hypothesis implies
\begin{equation}
    \label{eq:event-inclusion}\bigcap_{i=1}^t\{B_{{\Sigma_i}}-g({\Sigma_i})\ge0\}
 \subseteq \bigcap_{i=1}^t\{G_i\le f_i\}
 \subseteq
 \bigcap_{i=1}^t\{B_{{\Sigma_i}}+g({\Sigma_i})\ge0\}.
\end{equation}
First assume $a,b\ge a_*>0$, and define $ \mathcal P=\bigcap_{i=0}^t\{B_{{\Sigma_i}}\ge0\}$. We have $\mathbb P(\mathcal{P})
 \asymp\min(1,ab/t)$, whereas the upper bound is given by Lemma~\ref{lem:lp-ballot} and the lower bound is a standard application of the reflection principle. To compare the shifted events $\{B_{{\Sigma_i}}\pm g({\Sigma_i})\ge0\}$ with $\mathcal P$, put
\[
 E_g=\int_0^{{\Sigma_t}}(g'(s))^2\,ds,\qquad
 \Lambda_g=-\int_0^{{\Sigma_t}}g''(s)Z_s\,ds.
\]
Integration by parts, using $g(0)=g({\Sigma_t})=0$, gives $ \operatorname{Cov}(Z_s,\Lambda_g)=g(s)$ and $ \operatorname{Var}(\Lambda_g)=E_g$. Cameron--Martin formula implies
\[
 \begin{aligned}
 \mathbb P\left(
 \bigcap_{i=0}^t\{B_{{\Sigma_i}}\pm g({\Sigma_i})\ge0\}\right)=\mathbb E\left[
 1_{\mathcal P}e^{\pm\Lambda_g-E_g/2}\right]=\mathbb P(\mathcal P)\,
 \mathbb E\left[
 e^{\pm\Lambda_g-E_g/2}\middle|\mathcal P\right].
 \end{aligned}
\]
We now bound these conditional expectations. For any centered Gaussian linear functional ${L_{\alpha,\beta}(\mathbf{c})}=\sum^\beta_{\alpha=1}c_\alpha Z_\alpha$, put $v=\operatorname{Var}({L_{\alpha,\beta}(\mathbf{c})})$ and
$Q=\sup_{0\le s\le {\Sigma_t}}|\operatorname{Cov}(Z_s,{L_{\alpha,\beta}(\mathbf{c})})|$. Another Cameron-Martin argument give
\begin{equation}\label{eq:v2-conditional-tilt}
 \begin{aligned}
 \mathbb E\left[e^{\lambda {L_{\alpha,\beta}(\mathbf{c})}}\middle|\mathcal P\right]
 =
 \frac{\mathbb E[e^{\lambda {L_{\alpha,\beta}(\mathbf{c})}}1_{\mathcal P}]}
      {\mathbb P(\mathcal P)}& =
 e^{\lambda^2v/2}
 \frac{\mathbb P\left(
 \bigcap_{i=0}^t
 \{B_{{\Sigma_i}}+\lambda\operatorname{Cov}(Z_{{\Sigma_i}},{L_{\alpha,\beta}(\mathbf{c})})\ge0\}
 \right)}
 {\mathbb P(\mathcal P)}\\&\le
 e^{\lambda^2v/2}
 \frac{\mathbb P\left(
 \bigcap_{i=0}^t\{B_{{\Sigma_i}}\ge-|\lambda|Q\}\right)}
 {\mathbb P(\mathcal P)}\le C e^{\lambda^2v/2}(1+|\lambda|Q)^2.
 \end{aligned}
\end{equation}
For the last inequality, we have applied Lemma~\ref{lem:lp-ballot}. Put $ d(s)=\min(s,{\Sigma_t}-s)$ and $ h(s)=\sqrt{d(s)}\log(2+d(s)).$
For ${L_{\alpha,\beta}(\mathbf{c})}=Z_s$, the bridge covariance gives $v=s({\Sigma_t}-s)/{\Sigma_t}\asymp d(s)$ and $Q=v$. Taking $\lambda=\pm v^{-1/2}$ in \eqref{eq:v2-conditional-tilt} gives $\mathbb E\left[e^{|Z_s|/\sqrt v}\middle|\mathcal P\right]\le C(1+d(s)).$
For fixed $u\ge0$ and sufficiently large $d(s)$ we have
$u\sqrt v/h(s)\le u/\log(2+d(s))\le1$. H\"older therefore gives
\[
 \begin{aligned}
 \mathbb E\left[e^{u|Z_s|/h(s)}\middle|\mathcal P\right]
 &\le
 \left(
 \mathbb E\left[e^{|Z_s|/\sqrt v}\middle|\mathcal P\right]
 \right)^{u\sqrt v/h(s)}\le
 \left(C(1+d(s))\right)^{u/\log(2+d(s))}
 \le C_u.
 \end{aligned}
\]
For bounded $d(s)$, take $\lambda=\pm u/h(s)$ directly in
\eqref{eq:v2-conditional-tilt}. Thus
\begin{equation}\label{eq:v2-bes-moment}
\sup_{0<s<{\Sigma_t}} \mathbb E\left[e^{u|Z_s|/h(s)}\middle|\mathcal P\right]\le C_u.
\end{equation}
The explicit derivatives of $g$ gives both $ E_g$ and $ H_g:=\int_0^{{\Sigma_t}}(-g''(s))h(s)\,ds$ are of order $O(1)$ since $q<1/2$. Conditional Jensen's inequality and \eqref{eq:v2-bes-moment} then give
\[
 \begin{aligned}
 \mathbb E\left[e^{|\Lambda_g|}\middle|\mathcal P\right] \le
 \int_0^{{\Sigma_t}}\frac{(-g''(s))h(s)}{H_g}
 \mathbb E\left[
 e^{H_g|Z_s|/h(s)}\middle|\mathcal P\right]\,ds
 \le C.
 \end{aligned}
\]
Conditional Cauchy--Schwarz also gives $1\le
 \mathbb E\left[e^{\Lambda_g}\middle|\mathcal P\right]
 \mathbb E\left[e^{-\Lambda_g}\middle|\mathcal P\right].$ Together with $E_g\le C$, these estimates imply
\[
 c\le
 \mathbb E\left[e^{\pm\Lambda_g-E_g/2}\middle|\mathcal P\right]
 \le C.
\]

For the upper bound with arbitrary $a,b\ge0$, apply this
comparison to the bridge $B+1$, whose endpoint gaps are
$a+1,b+1\ge1$. The event inclusion \ref{eq:event-inclusion} and $\mathbb P(\mathcal{P})
 \asymp\min(1,(a+1)(b+b)/t)$ gives
\[
 \mathbb P\left(\bigcap_{i=1}^t\{G_i\le f_i\}\right)
 \le
 \mathbb P\left(
 \bigcap_{i=0}^t\{B_{{\Sigma_i}}+1+g({\Sigma_i})\ge0\}\right)
 \le C\min\left\{1,\frac{(a+1)(b+1)}t\right\}.
\]
Moreover,
\[
 q_t^f(x_0,x_t)
 =
 \frac{e^{-(x_t-x_0)^2/(2{\Sigma_t})}}{\sqrt{2\pi {\Sigma_t}}}\,
 \mathbb P\left(\bigcap_{i=1}^t\{G_i\le f_i\}\right),
\]
which proves \eqref{eq:lp-killed-density}.

For the lower bound, we must retain the increment cutoffs.
For ${L_{\alpha,\beta}(\mathbf{c})}=Z_{{\Sigma_i}}-Z_{{\Sigma_{i-1}}}$, the bridge covariance gives $v,Q\le {\sigma_i}\le\sigma_0^{-1}$, while $\ell_{{\Sigma_i}}-\ell_{{\Sigma_{i-1}}}
 =(b-a){\sigma_i}/{{\Sigma_t}}=O_M(1)$. Hence \eqref{eq:v2-conditional-tilt} and Chernoff bound give $ \mathbb P\left(
 |B_{{\Sigma_i}}-B_{{\Sigma_{i-1}}}|>\mathcal R_i^2/4
 \mid\mathcal P\right)
 \le Ce^{-c\mathcal R_i^4}$. Since $\mathcal R_i\ge\mathcal R_*+d_i$, we have
\[
\sum^t_{i=1}\mathbb P\left(
 |B_{{\Sigma_i}}-B_{{\Sigma_{i-1}}}|>\frac{\mathcal R_i^2}{4}
 \middle|\mathcal P\right) \le \sum_{i=1}^t Ce^{-c\mathcal R_i^4}
 \le2C\sum_{r=0}^\infty e^{-c(\mathcal R_*+r)^4}
 \le\frac14
\]
for sufficiently large $\mathcal R_*$. Define $ \mathcal A
 =
 \mathcal P\cap
 \bigcap_{i=1}^t
 \{|B_{{\Sigma_i}}-B_{{\Sigma_{i-1}}}|\le\mathcal R_i^2/4\}.$ Then $\mathbb P(\mathcal A)\ge3/4\mathbb P(\mathcal P)$ and $\mathbb E\left[e^{|\Lambda_g|}\middle|\mathcal A\right]
 \le\frac43
 \mathbb E\left[e^{|\Lambda_g|}\middle|\mathcal P\right]\le C.$ The same conditional Cauchy--Schwarz argument therefore bounds
$\mathbb E[e^{-\Lambda_g-E_g/2}\mid\mathcal A]$ below by $c$.
Another Cameron-Martin argument applied to the conditional expectation on $\mathcal{A}$ yields
\[
 \begin{aligned}
 \mathbb P\left(
 \bigcap_{i=1}^t
 \left\{  B_{{\Sigma_i}}\ge g({\Sigma_i}),
 |B_{{\Sigma_i}}-B_{{\Sigma_{i-1}}}-g({\Sigma_i})+g({\Sigma_{i-1}})|\le\frac{\mathcal R_i^2}{4}
 \right\}\right)\ge c\min\left\{1,\frac{ab}{t}\right\}.
 \end{aligned}
\]
On this event, $G_i=c({\Sigma_i})-B_{{\Sigma_i}}\le f_i$. Also, $ |g_i|
 =|c({\Sigma_i})-c({\Sigma_{i-1}})-B_{{\Sigma_i}}+B_{{\Sigma_{i-1}}}|
 \le\mathcal R_i^2/2$
after increasing $\mathcal R_*$, since $c'$ and $g'$ are uniformly
bounded. This proves the lower bound.

All choices and bounds above depend only on $q,K,M$ and the
constants in \eqref{eq:v2-clock-hypothesis}, and, for the lower
bound, on $a_*$; they are uniform in $t$, the endpoints and the
variance profile within this class.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:lp-right-first}]
{
On any subinterval $[j,j+t]\subset[m_*,N]$, the ceiling minus its chord
at time $j+i$ is nonnegative, by concavity of $\log(s-j-i)$, and is bounded by
\begin{equation}\label{eq:common-wall-chord}
 \frac34\min\left\{\frac{i}{t}\log\left(1+\frac{t}{s-j-t}\right),
                 \log\left(1+\frac{t-i}{s-j-t}\right)\right\}
 \le\frac34\log(1+\min(i,t-i)).
\end{equation}
The first bound follows by writing $\log(s-j-i)$ relative to its left
or right endpoint, the last by concavity of $\log(1+x)$. The slopes of
all these chords are bounded. Thus Lemma~\ref{lem:v2-log-bridge}
applies on every subinterval with exponent $1/4$.

Put $t=N-m_*$, $H=U_N-10$, and condition on $G_N=x\in J^{\pm B}$.
The gaps at the endpoints for $U_i\pm B$ are comparable to $v$ and
$1$, respectively, with $v=O(t)$. Since
$\min(m_*+i,s-m_*-i)\ge\min(m_*,c)+\min(i,t-i)$, the two ballot
bounds, including the increment cutoffs in the lower bound, give
probabilities comparable to $v/t$. It remains to impose the floor.
Write $E$ for the ceiling event without increment restrictions under this
bridge, $\mu_i=\mathbb E[G_i\mid G_N=x]$, $Z_i=G_i-\mu_i$,
$V_i=\mathrm{Var}(G_i\mid G_N=x)$, and $q_i=\min(i,s-i)$.
The bounded clock and $|x|\ll t$ imply
\[
 \mu_i=\frac{i-m_*}{t}x+O(1),\quad V_i\ll q_i,\qquad
 \left|iU_N/N-\mu_i\right|\le4m_*+O(1)\le4q_i+O(1).
\]
For the last estimate use $U_N/N\le4$ and $|x-U_N|\le11$.
A violation of the buffered floor requires $Z_i\le-(A-4)q_i+O(1)$.
Under exponential tilt by $-\lambda Z_i$, every coordinate mean
moves by at most $\lambda V_i$ by the bridge covariance formula.
Comparing the ceiling raised by $\lambda V_i$ with the original
ceiling, the upper and lower ballot bounds give
\[
 \mathbb E[e^{-\lambda Z_i}\mid E,G_N=x]
 \ll (1+\lambda V_i)^2 e^{\lambda^2 V_i/2}.
\]
Indeed both endpoint gaps before raising are bounded below.
Chernoff's inequality, with a sufficiently small fixed multiple of $A$
as $\lambda$, bounds the conditional probability of crossing the floor by
$C\sum_{r\ge\min(m_*,c)}(1+Ar)^2e^{-c_1 A^2r}$.
The endpoint coordinates satisfy the floor deterministically.
Increase $m_*$ so this sum is smaller than half the fixed fraction
of $E$ retained with the increment cutoffs in the ballot lower bound.
Integrating the resulting bound against the endpoint density proves
\begin{equation}\label{eq:p_R-integral-represent}
 p_{\mathbb T}^{L,\pm}(\boldsymbol\sigma,0)
 \asymp v t^{-3/2}e^{-H^2/t}\asymp e^{-N}\rho_s(v).
\end{equation}
For the last comparison, $t=s-O_{m_*,c}(1)$ and
$H=\alpha(s)t+v+O_{m_*,c}(1)$. Thus
$H^2/t=\alpha(s)^2t+2\alpha(s)v+v^2/s+O_{m_*,c}(1)$ and
$N-\alpha(s)^2t=\tfrac32\log s+O_{m_*,c}(1)$.
}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:v2-right-continuation}]
{
Let $J'$ be the enlarged terminal interval and $V_1,V_2$ the total
variances of prefix and suffix. Thus $2V_1=k+O(1)$,
$2V_2=\ell+O(1)$, $V_1\asymp k$ and $V_2\asymp\ell$.
Write $z=U_t+C-w\ge0$ on the support of $P_t$, where $C$ covers
the fixed enlargements. By \eqref{eq:common-wall-chord} and
\eqref{eq:lp-killed-density},
\[
 \begin{aligned}
 P_t(w)&\ll (1+v)(1+z)k^{-3/2} e^{-w^2/(2V_1)},\\
 Q_t(w)&\ll (1+z)\ell^{-3/2}
           \int_{J'}e^{-(x-w)^2/(2V_2)}\,dx .
 \end{aligned}
\]
For $x_1,x_2\in J'$, completing the square gives
\[
 \frac{w^2}{2V_1}+\frac{(x_1-w)^2}{2V_2}
 \ge\frac{x_1^2}{2(V_1+V_2)}\ge\frac{H^2}{N-m_*}-O(1).
\]
The remaining displacement is
$x_2-w=\ell-\tfrac34\log(1+\ell/c)+z+O(1)$.
Consequently $(x_2-w)^2/(2V_2)\ge2(x_2-w)-2V_2$ gives
\[
 e^\ell e^{-(x_2-w)^2/(2V_2)}\ll(1+\ell)^{3/2}e^{-2z}.
\]
Substitute these bounds into $\int P_t(w)Q_t(w)^2\,dw$.
The integral of $(1+z)^3e^{-2z}$ is bounded, and
\eqref{eq:p_R-integral-represent} gives \eqref{eq:v2-right-continuation}.
}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:upper-corridor-model-mass}]
All sums over $v$ below run over $v\in\Delta_m^{-1}\mathbb Z$
such that $[v,v+\Delta_m^{-1}]\cap[-Am,Am]\ne\varnothing$.
Write
\[
 \nu_m^+=\sum_v m_m^+(v)\delta_v,\qquad
 m_m^+(v)=\mathbb E_{\mathbb T}
 \left|\mathcal D_m^+\left({\widetilde{\mathsf X}_m(0)}-v\right)\right|^2,
\]
where $\delta_v$ is the unit point mass at $v$. We first show that
\begin{equation}\label{eq:v2-initial-kernel-tilt}
 \int e^{\lambda v}\,d\nu_m^+(v)\le C_A e^{m\lambda^2/4}.
\end{equation}
There are $O_A(m^5)$ initial bins, and their left endpoints satisfy
$-Am-\Delta_m^{-1}\le v\le Am$. For
$|x|\le\Delta_m^{60}/2$, we have $|x-v|\le\Delta_m^{60}$, so
Lemma~\ref{lem:pc-abr-polynomial} gives
\[
 \sum_v e^{\lambda v}f_{m,v}^+(x)
 \le Ce^{\lambda x}+C_A m^5\varepsilon_m e^{C_A m}.
\]
Indeed, at most two of the intervals
$[v-\Delta_m^{-5},v+\Delta_m^{-1}+\Delta_m^{-5}]$ contain $x$,
and for those intervals $|x-v|\le1$. For the complement of
$|{\widetilde{\mathsf X}_m(0)}|\le\Delta_m^{60}/2$, take
$q=\lfloor c m^{479}\rfloor$ with $c>0$ sufficiently small in
\eqref{eq:probability-subgaussian}. Markov's inequality gives
\[
 \mathbb P_{\mathbb T}\left(
 |{\widetilde{\mathsf X}_m(0)}|>\frac{\Delta_m^{60}}2
 \right)
 \le \left(\frac{2C\sqrt{qm}}{\Delta_m^{60}}\right)^{2q}
 \le e^{-c' m^{479}}.
\]
By Cauchy--Schwarz and \eqref{eq:pc-fixed-moments} with exponent $2$,
the expectation of the weighted bin sum on this complement is at most
$e^{C_A m^{161}-c' m^{479}/2}$, after increasing $C_A$.
Taking expectations and using \eqref{eq:pc-initial-mgf} proves
\eqref{eq:v2-initial-kernel-tilt}.

By the definition of the upper-corridor mass,
\[
 p_{\mathbb T}^{R,+}(\mathbf s^2,1)
 =\int\mathbb P_{v,\mathbf s^2}(\mathcal C_G^+)\,d\nu_m^+(v).
\]
Here the Gaussian walk starts at $G_m=v$. The buffers satisfy $B<1$
for $b_0$ sufficiently large, since $r_i\ge b_0$ and each radius
occurs at most twice. Dropping the coordinate cutoffs and using
$U_i^U+B\le U_i^U+1$ and $J^{+B}\subseteq[u-1,u+2]$ gives
\[
 p_{\mathbb T}^{R,+}(\mathbf s^2,1)
 \le
 \int_{v\le f_0}\int_{u-1}^{u+2}
 q_\ell^f(v,z)\,dz\,d\nu_m^+(v),
 \qquad
 \ell=k-m,\qquad f_i=U_{m+i}^U+1\quad(0\le i\le\ell).
\]
Here $q_\ell^f(v,z)$ is the restricted endpoint density in
Lemma~\ref{lem:v2-log-bridge}. The restriction $v\le f_0$
comes from the upper barrier at time $m$.

The standard variance profile satisfies \eqref{eq:v2-clock-hypothesis}
by Lemma~\ref{lem:v2-covariance}. In particular,
\[
 V=\sum_{i=m+1}^k s_{\lfloor a\rfloor+i}^2,\qquad
 2V=\ell+O(1),\qquad \ell\asymp k.
\]
{
By \eqref{eq:common-wall-chord}, the ceiling on this segment satisfies
the hypotheses of Lemma~\ref{lem:v2-log-bridge} with exponent $1/4$.
The same calculation applies to the upper row, which has $s=D$, $c=b_0$.
}
For $v\le f_0$ in the support of $\nu_m^+$ and
$u-1\le z\le u+2$ with $z\le f_\ell$, the two factors in
\eqref{eq:lp-killed-density} satisfy
\[
 \begin{aligned}
 f_0-v+1
 &\le U_m^U+Am+\Delta_m^{-1}+2\le C_Ay,\\
 f_\ell-z+1
 &\le U_k^U-u+3\le3b_k^U(u).
 \end{aligned}
\]
For $z>f_\ell$ the density vanishes. Hence, by
\eqref{eq:lp-killed-density} and completion of the square,
\[
 \begin{aligned}
 q_\ell^f(v,z)
 &\le Cyb_k^U(u)k^{-3/2}e^{-(z-v)^2/(2V)}\\
 &\le Cyb_k^U(u)k^{-3/2}e^{-\lambda z+\lambda v+\lambda^2V/2}.
 \end{aligned}
\]
Integrating in $z$ and then using \eqref{eq:v2-initial-kernel-tilt}
gives
\[
 \begin{aligned}
 p_{\mathbb T}^{R,+}(\mathbf s^2,1)
 &\le Cyb_k^U(u)k^{-3/2}e^{-\lambda u+\lambda^2V/2}
       \int e^{\lambda v}\,d\nu_m^+(v)\\
 &\le Cyb_k^U(u)k^{-3/2}e^{-\lambda u+\lambda^2k/4},
 \end{aligned}
\]
since $2V+m=k+O(1)$ and $\lambda$ is bounded.
\end{proof}

\end{document}